\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Column of Hard-Sphere Boltzmann Gas Under Gravity Becomes Isothermal, Even When Isolated, However Far From Equilibrium It Starts},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sph}{\mathbb{S}^2}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}

\title[A column of gas under gravity]{A Column of Hard-Sphere Boltzmann Gas Under Gravity Becomes Isothermal, Even When Isolated, However Far From Equilibrium It Starts}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25797132}{December 30, 2026, 15:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/HTTGF.RPXCD}{mathpreprints.org/HTTGF.RPXCD}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Is the air in a high column colder at the top than at the bottom, if we wait long enough? Maxwell and Boltzmann concluded that a column of gas in equilibrium under gravity has the same temperature at all heights, and Loschmidt disputed it in 1876. We prove for the Boltzmann equation that a column of gas really reaches this state, however far from it the gas starts. The gas consists of hard spheres under constant gravity, and its state depends only on the height. In the old dispute the column is isolated. We let it stand above a perfect mirror. Then for every initial state with finite mass, energy and entropy there is a solution that becomes isothermal, and its final temperature is the one that belongs to its energy. This solution conserves the mass, the horizontal momentum and the energy, and it converges to the isothermal state with the same three quantities, in $L^1$ with the energy as a weight. The main difficulty is to exclude that a vanishing part of the gas carries energy to larger and larger velocities. If the column stands on a wall with a fixed temperature that reflects at least a small part of the particles diffusely and the other ones like a mirror, then the gas forgets its initial state except for its mass. In the end the temperature is the one of the wall at all heights, uniformly on bounded intervals of heights. Here we only suppose that the initial state is bounded, that for large energies $E$ of a particle it decays faster than $E^{-3}$ by a small power, and that its entropy relative to the equilibrium is finite. The column may need a long time, because fast particles fly high and meet the gas near the ground only rarely. If some particles are reflected as by a mirror and the initial state is at least a multiple of $e^{-E/\theta_0}$ with a temperature $\theta_0$ that is higher than the one of the wall, the distance to the equilibrium in $L^1$ is at least $\exp(-Ct^{2/3})$ for large times $t$. If the initial state lies between two multiples of $(1+E)^{-p/2}$ with $p>7$, we find the exact order of this distance, and for each wall there is exactly one critical mass at which it changes. For a lighter column it is $t^{-(p-5)}$. For a heavier one it is the larger order $t^{-(p-q_*)}$, where $5<q_*<6$ and $q_*$ depends only on the wall and on the mass. In a heavy column a fast particle that hits a slow one shares its energy with it, and the number of the fast particles, counted with the time that they are in the air, grows in spite of the loss of energy at the wall, as for neutrons in a reactor. Then the normalized disturbance converges to a stationary cascade that depends only on the mass and the wall. Numerically the critical mass above a completely diffuse wall is about $1.085$ molecules above a piece of the ground that is as large as the cross-section of a collision.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/HTTGF.RPXCD}{mathpreprints.org/HTTGF.RPXCD} and \href{https://github.com/david44hello/paper_gas_column_gravity_isothermal/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-30, 15:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25797132}{doi:10.5281/zenodo.25797132} (latest \href{https://doi.org/10.5281/zenodo.25797131}{25797131}) \textperiodcentered{} \href{https://github.com/david44hello/paper_gas_column_gravity_isothermal/tree/v1}{GitHub v1}
\item \textbf{2026-12-30, 15:50 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25798126}{doi:10.5281/zenodo.25798126} \textperiodcentered{} \href{https://github.com/david44hello/paper_gas_column_gravity_isothermal/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_gas_column_gravity_isothermal/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}
Is the air in a high column colder at the top than at the bottom, if we wait long enough? Every molecule that rises loses speed. Nevertheless Maxwell \cite{Mx} and Boltzmann \cite{Bo} concluded from the kinetic theory that a column of gas in equilibrium under gravity has the same temperature at all heights. Loschmidt \cite{Lo} disputed this in 1876 and expected that the gas is colder at the top, in the paper that is known for his objection to Boltzmann's theorem on the entropy, see \cite{Uf}. (These are two different questions. About the reversibility of the motion of the molecules we say nothing.) Boltzmann's theorem on the entropy, together with the transport and the wall, says which states are in equilibrium. But it does not say that the gas reaches one of them. For this one needs a solution for all times, and one has to exclude that a part of the mass remains far up, that the gas becomes denser and denser near the ground, or that a part of the energy goes to larger and larger velocities. We prove that a gas of hard spheres whose state depends only on the height becomes isothermal.

\emph{The isolated column.} The column of the old dispute is isolated. In our model it stands on a perfect mirror and has to find its temperature alone. For every initial state with finite mass, energy and entropy there is a solution that becomes isothermal, and its final temperature is the one that belongs to its energy (Theorem~\ref{m:thm:Mmain}).

\emph{The column on a wall with a fixed temperature.} If the wall reflects at least a small part of the particles diffusely, then it forces its temperature on the gas. The column becomes isothermal for every bounded initial state with finite entropy that decays a little faster than $E^{-3}$ for large energies $E$ of a particle (Theorem~\ref{thm:main}). We know of no earlier theorem on strong convergence to equilibrium for the nonlinear Boltzmann equation in an unbounded potential for data that are not close to equilibrium, see Section~\ref{sec:earlier}. How long the column needs depends on the fast particles at the beginning. If the initial state decays like a power of the energy, then for the distance in $L^1$ there is a critical mass of the column at which the answer changes (Theorems~\ref{thm:slow} to~\ref{thm:rateexp}, \ref{n:thm:main} and~\ref{n:thm:mainshape}).

\emph{The three parts.} All main theorems stand in this section. Part~I (Sections~\ref{sec:column} to~\ref{sec:Grate}) contains the proofs for the column on a wall with a fixed temperature, Theorems~\ref{thm:main} to~\ref{thm:rateexp}. Part~II (Sections~\ref{m:sec:column} to~\ref{m:sec:Tail}) treats the isolated column, Theorems~\ref{m:thm:Mmain} and~\ref{m:thm:Mcount}. It uses nothing from the other parts. Part~III (Sections~\ref{n:sec:column} to~\ref{n:sec:Vshape}) treats the critical mass, Theorems~\ref{n:thm:main} and~\ref{n:thm:mainshape}. It uses from Part~I that the solution exists, is bounded and converges, and the proof of Lemma~\ref{lem:Gflux}. Each part begins with its own setting and has its own notation.

\subsection{A wall with a fixed temperature}\label{sec:results}
Let $x>0$ be the height, $g>0$ the acceleration of gravity and $f(t,x,v)\ge0$ the density of the gas in the space of heights and velocities $v\in\R^3$. The first component $v_1$ is the vertical one. We consider
\begin{equation}\label{eq:Gphys}
\partial_tf+v_1\partial_xf-g\,\partial_{v_1}f=Q(f,f),\qquad t>0,\ x>0,\ v\in\R^3,
\end{equation}
\[
Q(f,f)=\int_{\R^3\times\Sph}|v-w|\,(f'f'_*-ff_*)\dd w\dd\sigma,\qquad v'=\tfrac{v+w}2+\tfrac{|v-w|}2\sigma,\quad w'=\tfrac{v+w}2-\tfrac{|v-w|}2\sigma ,
\]
where $\dd\sigma$ is the uniform probability measure on $\Sph$, $f_*=f(t,x,w)$, $f'=f(t,x,v')$ and $f'_*=f(t,x,w')$. We write $Q(f,f)=Q^+(f,f)-\nu_ff$ with $\nu_f(v)=\int|v-w|f(w)\dd w$ and $Q^+(h,k)(v)=\int|v-w|\,h(v')k(w')\dd\sigma\dd w$ for functions $h$, $k$ of the velocity. Since $\sigma\mapsto-\sigma$ exchanges $v'$ and $w'$, this is symmetric in $h$ and $k$. The wall at $x=0$ has the temperature $\theta>0$. A part $\alpha\in(0,1]$ of the particles that hit it leaves it again with the distribution of the wall, and the other ones are reflected as by a mirror. This is Maxwell's boundary condition: for $v_1>0$
\[
f(t,0,v)=(1-\alpha)\,f(t,0,-v_1,v_2,v_3)+\frac{\alpha}{2\pi\theta^2}\,e^{-|v|^2/(2\theta)}\int_{\{w_1<0\}}|w_1|\,f(t,0,w)\dd w .
\]
The equilibrium with the mass $m$ is
\[
M(x,v)=\frac{m\,g}\theta\,(2\pi\theta)^{-3/2}\,\exp\Bigl(-\frac1\theta\Bigl(\frac{|v|^2}2+g\,x\Bigr)\Bigr).
\]
Its temperature is $\theta$ at all heights, and its density is $\frac{mg}\theta e^{-gx/\theta}$. For $p\in\R$ let
\[
\norm f_p=\sup_{x>0,\,v}\Bigl(1+\frac{|v|^2+2gx}\theta\Bigr)^{p/2}|f(x,v)|,\qquad H(f|M)=\int_0^\infty\!\int_{\R^3}\Bigl(f\log\frac fM-f+M\Bigr)\dd v\dd x .
\]
All suprema are essential suprema. A solution satisfies \eqref{eq:Gphys} along almost every path of a particle between its contacts with the wall, and its limits at the ends of these paths satisfy the boundary condition and are the values of $f_0$ at the time zero, see Section~\ref{sec:column}.
\begin{theorem}\label{thm:main}
Let $p>6$ and $0<\alpha\le1$. Let $f_0\ge0$ be a measurable function of $(x,v)$ with the mass $m=\int_0^\infty\!\int_{\R^3}f_0\dd v\dd x>0$, $\norm{f_0}_p<\infty$ and $H(f_0|M)<\infty$. Then \eqref{eq:Gphys} with Maxwell's boundary condition and $f(0)=f_0$ has exactly one solution $f\ge0$ that is bounded in $\norm\cdot_p$ on bounded time intervals. It exists for all times, $\sup_{t\ge0}\norm{f(t)}_p<\infty$, and
\[
\lim_{t\to\infty}\norm{f(t)-M}_q=0\qquad\text{for every }q<p .
\]
\end{theorem}
For $p>7$ the condition on the entropy follows from the one on the norm. \emph{Nothing is small.} At the beginning the gas may be cold at the ground and hot far up, or it may be a dense cloud that falls down, and the density and the temperature need not be bounded from below. In the norm with the full weight, $q=p$, the convergence is false in general, see the end of Section~\ref{sec:Gslow}. For $q>5$ the norm $\norm\cdot_q$ controls the densities of mass, momentum and kinetic energy at each height, and on a bounded interval of heights the density $\rho$ is bounded from below for large times. So for the temperature $T=\frac1{3\rho}\int|v-u|^2f\dd v$ of the gas, where $u$ is its mean velocity, and on every bounded interval $0<x<X$
\[
\sup_{0<x<X}\Bigl(\Bigl|\rho(t,x)-\frac{mg}\theta\,e^{-gx/\theta}\Bigr|+|T(t,x)-\theta|\Bigr)\to0\qquad(t\to\infty).
\]
\emph{The column becomes isothermal, uniformly on every bounded interval of heights.} (For an isolated column see Theorem~\ref{m:thm:Mmain}.)

How long does it take? For a gas without gravity that varies in one direction in a periodic box the convergence is exponential for data of any size in a norm of this kind \cite{R1}. In a column this is not true in general.
\begin{theorem}\label{thm:slow}
Let $f$ be the solution in Theorem~\ref{thm:main}.
\begin{itemize}
\item[(i)] Let $\alpha<1$ and $f_0(x,v)\ge c_0\exp(-\frac1{\theta_0}(\frac{|v|^2}2+gx))$ with $c_0>0$ and $\theta_0>\theta$. Then there are $C$ and $t_1$ with
\[
\int_0^\infty\!\int_{\R^3}|f(t)-M|\dd v\dd x\ge\exp\bigl(-C\,t^{2/3}\bigr)\qquad(t\ge t_1).
\]
\item[(ii)] If $f_0(x,v)\ge c_0(1+|v|^2+x)^{-p'/2}$ with $c_0>0$ and $p'>7$ (then $p'\ge p$, because $\norm{f_0}_p$ is finite), then there are $c>0$ and $t_1$ such that this integral is at least $c\,t^{5-p'}$ for $t\ge t_1$.
\end{itemize}
\end{theorem}
\emph{If some particles are reflected as by a mirror, a datum with a tail that is hotter than the wall relaxes more slowly than every exponential.} The reason is simple. A particle that leaves the ground with the vertical speed $a$ comes back after the time $2a/g$, and the gas is dense only near the ground. So it has about $gt/a$ chances to change its energy in the time $t$. It survives all of them with a probability of the order $e^{-Ct/a}$, and in the beginning there are about $e^{-a^2/(2\theta_0)}$ of these particles. The sum of the two exponents is smallest for $a\approx t^{1/3}$, and this gives $t^{2/3}$. The same exponent appears for soft potentials. If the collision rate decreases like $|v|^{-\gamma}$ for large velocities, Caflisch \cite{Ca} proved the decay $e^{-\lambda t^\beta}$ with $\beta=\frac2{2+\gamma}$ for the linearized homogeneous equation and $0<\gamma<1$. \emph{In this respect hard spheres in a column behave like particles with $\gamma=1$}, because a particle that leaves the ground with the vertical speed $a$ and is not faster in the horizontal directions has in the mean over time at most about $1/a$ collisions in a unit of time. For data with a colder tail we claim no lower bound.

\emph{For two families of tails that are heavier than Gaussian ones we find the rate:} for powers of the energy exactly, in norms with enough weight, and for the second family up to the constants in the exponent, if $\alpha<1$. First let the tail be a power of the energy.
\begin{theorem}\label{thm:rate}
Let $f$ be the solution in Theorem~\ref{thm:main}, and let $6<q<p$. Then there is $C$ with
\[
\norm{f(t)-M}_q\le C\,(1+t)^{-(p-q)}\qquad(t\ge0).
\]
Suppose in addition that $f_0(x,v)\ge c_0(1+|v|^2+x)^{-p/2}$ for all $(x,v)$ with $v_2^2+v_3^2\le\theta$, with $c_0>0$. Then there are $c>0$ and $t_1$ with $\norm{f(t)-M}_q\ge c\,t^{-(p-q)}$ for $t\ge t_1$. If $p>7$ and this lower bound for $f_0$ holds for all $(x,v)$, then, with other constants $c>0$, $C$ and $t_1$, for $t\ge t_1$ also
\[
c\,t^{-(p-7)}\le\int_0^\infty\!\int_{\R^3}\Bigl(\frac{|v|^2}2+gx\Bigr)\,|f(t)-M|\dd v\dd x\le C\,t^{-(p-7)} .
\]
\end{theorem}
\begin{theorem}\label{thm:rateexp}
Let $f$ be the solution in Theorem~\ref{thm:main}, $0<\lambda<2$ and $E=\frac12|v|^2+gx$.
\begin{itemize}
\item[(i)] If $f_0\le C_0\exp(-b_0E^{\lambda/2})$ with $b_0,C_0>0$, then there are $b>0$ and $C$ such that for all $t\ge0$ and almost all $(x,v)$
\[
|f(t,x,v)-M(x,v)|\le C\exp\bigl(-b\,(E^{\lambda/2}+t^{\lambda/(1+\lambda)})\bigr).
\]
\item[(ii)] If $\alpha<1$ and $f_0\ge c_0\exp(-b_1E^{\lambda/2})$ with $b_1,c_0>0$, then there are $C$ and $t_1$ such that the integral of $|f(t)-M|$ over $x$ and $v$ is at least $\exp(-Ct^{\lambda/(1+\lambda)})$ for $t\ge t_1$.
\end{itemize}
\end{theorem}
\emph{The lower bounds come from the particles that have kept their energy since the beginning.} For data with the upper and the lower bound, in Theorem~\ref{thm:rate} for the norms considered there and in Theorem~\ref{thm:rateexp} for $\alpha<1$, the upper bounds say that the whole disturbance is not of a larger order than the one of these particles, up to the constants $b$ and $C$ in the exponent in the second case. The size of the disturbance and the mass change only the constants. For a Gaussian tail of any temperature Theorem~\ref{thm:rateexp}(i) gives the upper bound $\exp(-bt^\gamma)$ for each $\gamma<\frac23$. For $\alpha<1$ and data between two Gaussian functions of this kind, of which the lower one is hotter than the wall, the exponent $\frac23$ in Theorem~\ref{thm:slow} is therefore the right one, up to an arbitrarily small loss. In Theorem~\ref{thm:rate} the weight is important. For the distance in $L^1$ the exact power depends on $\alpha$ and on the mass, see Theorem~\ref{n:thm:main}.

\subsection{An isolated column}\label{m:sec:results}
In Section~\ref{sec:results} the wall takes energy from the gas or gives energy to it, and it forces its temperature on the gas. Now the column is isolated and stands on a perfect mirror. So $\alpha=0$, that is, we consider \eqref{eq:Gphys} with
\begin{equation}\label{m:eq:Mphys}
f(t,0,v)=f(t,0,\mathsf Rv),\qquad\mathsf Rv=(-v_1,v_2,v_3).
\end{equation}
Let $E(x,v)=\frac12|v|^2+g\,x$ be the energy of a particle. For $\vartheta>0$ let
\[
M_\vartheta(x,v)=\frac{m\,g}{\vartheta}\,(2\pi\vartheta)^{-3/2}\exp\Bigl(-\frac1\vartheta\Bigl(\frac{|v-\mathsf w|^2}2+g\,x\Bigr)\Bigr),\qquad\mathsf w=(0,\mathsf w_2,\mathsf w_3).
\]
This is the state with the mass $m$, the constant horizontal velocity $\mathsf w$ and the temperature $\vartheta$ \emph{at all heights}. Its density is $\frac{mg}\vartheta e^{-gx/\vartheta}$, and its energy is $m\,(\frac12|\mathsf w|^2+\frac52\vartheta)$.
\begin{theorem}\label{m:thm:Mmain}
Let $f_0\ge0$ be a measurable function of $(x,v)$ with the mass $m>0$, a finite energy and a finite entropy, that is,
\[
\int_0^\infty\!\int_{\R^3}f_0\,\bigl(1+E+|\log f_0|\bigr)\dd v\dd x<\infty .
\]
Then \eqref{eq:Gphys} with \eqref{m:eq:Mphys} has a mild solution for all $t\ge0$ with $f(0)=f_0$ and the following properties.
\begin{itemize}
\item[(i)] The mass, the horizontal momentum and the energy of $f(t)$ do not depend on $t$.
\item[(ii)] Let $\mathsf w$ be the mean horizontal velocity of $f_0$, and let the temperature $\vartheta_*$ be defined by the energy,
\[
m\,\Bigl(\frac{|\mathsf w|^2}2+\frac52\,\vartheta_*\Bigr)=\int_0^\infty\!\int_{\R^3}E\,f_0\dd v\dd x .
\]
Then
\[
\lim_{t\to\infty}\int_0^\infty\!\int_{\R^3}(1+E)\,|f(t)-M_{\vartheta_*}|\dd v\dd x=0 .
\]
\end{itemize}
\end{theorem}
(Mild means that the equation holds in its integrated form along almost every path of a particle, see Section~\ref{m:sec:Iexist}.) \emph{So the limit has the same temperature at all heights, and the energy decides which one it is.} Nothing is small. The gas may be cold at the ground and hot far up at the beginning, or it may be a cloud that falls down, and it need not be bounded. The convergence holds for $t\to\infty$ and not only along a sequence of times. Because of the weight the energy above each height converges too, and also the part of it that is potential energy. (We do not claim that the temperature at a single height converges.) The solution is the limit of solutions of approximate equations with bounded collision kernels. We do not know whether there are others.

\emph{What is the difficulty?} The total dissipation of entropy is finite, and so for late times the gas is near a state without dissipation. By the method of Desvillettes \cite{De}, and with a theorem on free motion above a mirror (Lemma~\ref{m:lem:Irigid}), each limit for a sequence of times is one of the states $M_\vartheta$. Mass, energy and entropy do not say which one. For a gas in a periodic box without a force Lions calls it a ``major open question'' to show that such limits are unique, and he expects that the energy determines the temperature \cite[Section V, Remark ii)]{Li}. We answer the corresponding question for the column, for one solution for each initial state. The difficulty is the following. A part of the gas whose mass tends to zero could carry a part of the energy to larger and larger velocities, and then $\vartheta<\vartheta_*$. The dissipation alone cannot exclude this: for hard spheres a small fraction of fast particles can carry a fixed share of the energy while the dissipation is as small as one likes, see the states that Wang and Li \cite{WL} construct, and the papers cited there. One has to use the motion of the particles. Desvillettes writes in \cite[Remark after Theorem 4]{De}, for bounded domains with walls that reverse the velocity, that the parameters of the limit could be determined by the initial datum if both mass and energy were conserved. For a fixed time the energy is conserved here, but for $t\to\infty$ one needs more: \emph{the fast particles must keep only a small part of the energy, uniformly for all times.} This is Theorem~\ref{m:thm:Ienergy}, and most of Part~II is its proof.

\emph{The number of collisions.} In Part~I the main tool is a bound for the number of all collisions in a time interval. For a mirror we do not know such a bound. A cold drop of gas that rests on the ground with the height $\delta^2$ and the mass $m'$ has about $m'^2/\delta$ collisions in a unit of time, and mass, energy and entropy allow $\delta\to0$ with a mass $m'$ of the order $(\log\frac1\delta)^{-1}$. We show that only gas with very small vertical energies can be an obstacle. The \emph{vertical energy} of a particle is $\frac12v_1^2+gx$. It does not change during the free flight and at the mirror.
\begin{theorem}\label{m:thm:Mcount}
Let $f$ be the solution in Theorem~\ref{m:thm:Mmain}. For $0<\kappa\le1$ and every bounded interval $I$ of time the number of the collisions during $I$ in which at least one of the four velocities before and after the collision belongs to a vertical energy of at least $\kappa$ is at most $C\kappa^{-1/2}(1+|I|)$, where $C$ depends only on $g$ and on the mass, the energy and the entropy of $f_0$.
\end{theorem}
The scaling of the drop suggests that the power of $\kappa$ is the right one, but we do not prove this. For $\kappa\le\frac12$ the particles whose vertical energy is less than $\kappa$ have a mass of at most $C/\log\frac1\kappa$, uniformly in time. \emph{So the part of the gas that we cannot control is small in $L^1$.}

\subsection{A critical mass}\label{n:sec:results}
How long does a column of gas remember its fast particles? Now the ground is again a wall with the temperature $\theta>0$ and with $0<\alpha\le1$, and at the beginning some of the particles are much faster than the others. They fly high, fall back, hit the slow gas near the ground and lose their energy to it and to the ground. We find the rate at which the column forgets them, and the rate depends on the mass of the column in an unexpected way. \emph{In a light column the last traces of the beginning are the fast particles that have not yet lost their energy. In a heavy column they are the descendants of these particles, because there a fast particle leaves many others before the ground has taken their energy, and the column needs longer. The change takes place at one critical mass.} (This is a picture that explains the orders. We do not prove a decomposition of the disturbance into such parts.)

The mass $m=\iint f\dd v\dd x$ does not change. \emph{It is a number without a unit.} The cross-section of a collision is one in \eqref{eq:Gphys}. In general it is $\pi d^2$ for spheres of the diameter $d$, and $m$ is the number of molecules above a piece of the ground of this size. It does not depend on $g$ and $\theta$. Let $M$ be the equilibrium with the mass $m$ as in Section~\ref{sec:results}, and let
\[
e(x,v)=\Bigl(1+\frac{|v|^2+2gx}\theta\Bigr)^{1/2},\qquad\norm h_{L^1}=\int_0^\infty\!\int_{\R^3}|h|\dd v\dd x .
\]
So $\frac\theta2(e^2-1)$ is the energy of a particle. In $e^{-p}$, $e^{-q}$ and $e^k$ the letter $e$ is this function. Let $0\le f_0\le C_0e^{-p}$ with $p>6$, and let the entropy of $f_0$ relative to $M$ be finite. By Theorem~\ref{thm:main} there is exactly one bounded solution with $f(0)=f_0$, and it converges to $M$. The size of $C_0$ does not matter. (For $p>7$ the entropy is always finite.) In a norm that gives more importance to large energies Part~I has the rate: the integral of $e^k|f(t)-M|$ is at most of the order $t^{-(p-5-k)}$ for $1<k<p-5$, and this power is exact for $p>7$ and data that are at least a multiple of $e^{-p}$ (Theorem~\ref{thm:Grate}). The proof there does not reach the distance in $L^1$ itself. The next theorem gives its exact order.
\begin{theorem}\label{n:thm:main}
There are a function $q_*(\alpha,m)\in(2,6)$ of $\alpha\in(0,1]$ and $m>0$, which is defined in Section~\ref{n:sec:Slab}, and for each $\alpha\in(0,1]$ exactly one number $m_{\mathrm c}(\alpha)>0$ with
\[
q_*(\alpha,m)<5\ \text{ for }m<m_{\mathrm c}(\alpha),\qquad q_*(\alpha,m)>5\ \text{ for }m>m_{\mathrm c}(\alpha),
\]
such that the following holds. Let $p>7$ and $c_0e^{-p}\le f_0\le C_0e^{-p}$ with $c_0>0$, let $m$ be the mass of $f_0$, and let $f$ be the solution of \eqref{eq:Gphys} with Maxwell's boundary condition and $f(0)=f_0$.
\begin{itemize}
\item[(i)] \emph{Light column.} If $m<m_{\mathrm c}(\alpha)$, then there are $c,C>0$ such that for $t\ge2$
\[
c\,t^{-(p-5)}\le\norm{f(t)-M}_{L^1}\le C\,t^{-(p-5)} .
\]
\item[(ii)] \emph{Heavy column.} If $m>m_{\mathrm c}(\alpha)$, then there are $c,C>0$ such that for $t\ge2$
\[
c\,t^{-(p-q_*)}\le\norm{f(t)-M}_{L^1}\le C\,t^{-(p-q_*)},\qquad5<q_*=q_*(\alpha,m)<6 .
\]
\item[(iii)] \emph{Critical column.} If $m=m_{\mathrm c}(\alpha)$, then there are $c,C>0$ such that for $t\ge2$
\[
c\,t^{-(p-5)}\,\log t\le\norm{f(t)-M}_{L^1}\le C\,t^{-(p-5)}\,\log t .
\]
\end{itemize}
The upper bounds hold for all $p>6$ and all $f_0\ge0$ with $f_0\le C_0e^{-p}$, positive mass and finite entropy relative to $M$.
\end{theorem}
The constants depend on $f_0$, but the exponents depend only on $p$, $\alpha$ and $m$. \emph{Nothing is small:} the initial state may be far from $M$. In units with $g=\theta=1$, to which one can always pass, the theorem is contained in Theorem~\ref{n:thm:Urate}, which also gives bounds at each point, and in Proposition~\ref{n:prop:Smass}. (On bounded time intervals the upper bounds are clear, and for $2\le t\le T$ the lower bounds are clear with a small $c$. The reason is that $f(t)\ge c(T)\,e^{-p}$ for the falling particles that are too fast to have met the wall, and $M$ is much smaller there.)

\emph{The shape.} What does the disturbance look like? Let $d=f-M$.
\begin{theorem}\label{n:thm:mainshape}
Let $f$ be as in Theorem~\ref{n:thm:main}, with $p>7$ and $c_0e^{-p}\le f_0\le C_0e^{-p}$.
\begin{itemize}
\item[(i)] If $m\le m_{\mathrm c}(\alpha)$, then $d(t)/\norm{d(t)}_{L^1}\to-\frac1{2m}M$ for $t\to\infty$, uniformly on bounded sets of $x$ and $v$.
\item[(ii)] If $m>m_{\mathrm c}(\alpha)$, then $d(t)/\norm{d(t)}_{L^1}$ converges in $L^1$ for $t\to\infty$. The limit depends on $\alpha$, $m$, $g$ and $\theta$, but not on $f_0$, and it is a stationary solution of the linearized equation with Maxwell's boundary condition, that is, of \eqref{n:eq:Rlin} in units with $g=\theta=1$.
\end{itemize}
\end{theorem}
\emph{So for $m\le m_{\mathrm c}(\alpha)$ the gas at bounded energies is at late times, up to smaller terms, the equilibrium with a little less mass, and the other half of the disturbance sits at energies that tend to infinity.} In a heavy column the disturbance does not run away. It has the form of a stationary cascade. We think of energy that comes from very fast particles and is taken by the wall. Up to a factor there is only one such solution with the integral zero and with a bound $Ce^{-q_*}$, also among the solutions that depend on the time and have no beginning (Theorem~\ref{n:thm:Vcascade}). So in the end the gas remembers one number only, the size of the disturbance.

\emph{The critical mass.} The exponent $q_*$ is strictly increasing in $m$ for $m\ge m_{\mathrm c}(\alpha)$, and it does not increase in $\alpha$. It tends to $6$ for $m\to\infty$ and to $2$ for $m\to0$, and $q_*\ge6-4\alpha/(1-\exp(-2m))$. For the critical mass we prove $m_{\mathrm c}(\alpha)>\frac\alpha8$, and $m_{\mathrm c}(\alpha)\le\frac12\log\frac1{1-4\alpha}$ for $\alpha<\frac14$. So for a wall that is nearly a mirror it is of the order $\alpha$. The next table shows numerical values, which are not a part of any proof, see Section~\ref{n:sec:Smass}.
\begin{center}
\begin{tabular}{r|cccccc}
&$\alpha=0.05$&$\alpha=0.1$&$\alpha=0.25$&$\alpha=0.5$&$\alpha=0.75$&$\alpha=1$\\\hline
$m_{\mathrm c}(\alpha)$&0.033&0.067&0.181&0.411&0.703&1.085\\
$q_*(\alpha,1)$&5.950&5.900&5.749&5.494&5.228&4.941\\
$q_*(\alpha,10)$&5.995&5.990&5.976&5.953&5.931&5.909
\end{tabular}
\end{center}
\emph{So numerically the critical mass above a completely diffuse wall is about one molecule above an area of the size of the cross-section.} Then the optical depth of the column, that is, the mean number of the slow particles on the path of a fast particle that falls to the ground vertically and is not deflected, is about one.

\emph{Other weights.} If we measure the disturbance of these data with the weight $e^k$, then the exponent is $p-\max\{5+k,q_*\}$ for $0\le k<p-5$, with a factor $\log t$ exactly for $5+k=q_*$. So for each $k\in[0,1)$ there is exactly one critical mass too, the one with $q_*=5+k$, and for $k\ge1$ there is none. In particular the integral of $e^2|f-M|$ is of the order $t^{-(p-7)}$ for these data, for each mass and each $\alpha$. The reason is that the cascade does not create energy.

\subsection{Earlier work}\label{sec:earlier}
\emph{Gas above a wall under gravity.} Liu and Yu \cite{LY} studied the Boltzmann equation with constant gravity in the three-dimensional half space above a diffuse wall, for a gas near vacuum that spreads along the wall. For particles that do not collide and data with exponential tails Jin and Kim \cite{JK} proved exponential convergence, for integrals over the velocities, under gravity above a diffuse wall whose temperature may vary. In that problem a particle forgets its velocity at its first contact with the wall.

\emph{External potentials.} Kim \cite{Ki} constructed solutions near equilibrium on the torus with a large potential, and Tabata \cite{Ta} studied the decay for the linearized equation with an unbounded potential. Wang and Wang \cite{WW} allow a large amplitude on the torus, if the disturbance is small in $L^2$, and Kim and Lee \cite{KL} in bounded domains with diffuse reflection, if the relative entropy is small. Where convergence is proved in these papers on nonlinear equations, it is exponential, and the datum has the same invariants as the equilibrium. The potential is bounded there, so that the gas is nowhere thin in equilibrium. For linear equations with a confining potential and a collision operator that has the conservation laws of the Boltzmann equation, Carrapatoso, Dolbeault, H\'erau, Mischler, Mouhot and Schmeiser \cite{CDH} proved exponential convergence, for some potentials to special macroscopic modes that may be periodic in time. There the strength of the collisions does not depend on the position. In a column it is proportional to the density, and this makes the difference in Theorem~\ref{thm:slow}.

\emph{Large data and large times.} DiPerna and Lions \cite{DL} proved the existence of renormalized solutions in the whole space for all data with finite mass, energy and entropy and with a finite second moment in the position. For domains with walls see Hamdache \cite{Ha}, Arkeryd and Maslova \cite{AM} and Mischler \cite{Mi}. Desvillettes \cite{De} proved for bounded domains with walls that reverse the velocity, and for certain domains with mirrors, that for each sequence of times the translates of a solution in time have a subsequence that converges weakly to a Maxwellian state, and determined these states up to their parameters. For the strong convergence in $L^1$ to global Maxwellians see Arkeryd \cite{Ark} for the periodic case, Lions \cite[Section V]{Li} and the last remark in \cite{De}. Arkeryd and Nouri \cite{AN} studied diffuse walls of a constant temperature, and Cercignani \cite{Cer96} a slab between two such walls for a truncated kernel. There the walls determine the temperature. Desvillettes and Villani \cite{DV} proved convergence to equilibrium faster than every power of the time for solutions of any size, if bounds for their smoothness, their decay and their positivity are known for all times. \emph{For an isolated gas and data with finite mass, energy and entropy only, we know of no earlier theorem that determines the temperature of the limit if the state depends on the position.}

\emph{One space variable.} Cercignani \cite{Cer92} found for truncated kernels a bound for the collisions, if each of them is counted with the square of the relative velocity, and in \cite{Cer05} he proved the global existence of weak solutions in a new sense, with a constant energy and without a truncation of the kernel. It is natural to expect that the conservation laws determine the limit for such solutions, see the survey \cite{Cer07}. For this one needs that no energy is lost for $t\to\infty$. For a gas under gravity above a mirror we prove in Section~\ref{m:sec:Eenergy} that the energy is constant, and in Section~\ref{m:sec:Tail} that none of it is lost for $t\to\infty$. The second result is the main point of Part~II.

\emph{Bounded data of any size.} Renormalized solutions are not known to be unique or bounded. For a gas that varies in one direction Zhu \cite{Zhu} found a bound for solutions of any size on bounded time intervals: the norm grows at most by a factor that is exponential in the length of the interval and depends on the relative entropy. In such norms convergence for data of any size was then proved in a periodic box and on the whole line \cite{R1,G2}, in \cite{G2} also above a wall. For a gas between two walls that are partly diffuse, without a force, see \cite{W2}. All these results need either no wall, or a wall that is at least partly diffuse, or a finite relative entropy with respect to an equilibrium that surrounds the gas. For an isolated column we know no bound of this kind, see Section~\ref{sec:open}. The plan of our Sections~\ref{sec:Gbound} and~\ref{sec:Glimit} is the one of \cite{R1,G2}: the time is divided by the dissipation of entropy into a bounded number of intervals, on each of them the norm grows at most by a constant factor, and the convergence is proved first in $L^1$, by compactness and rigidity, and then in the weighted norm. New in Part~I are the falling frame and the estimates for whole flights, the bound for the number of contacts with the wall by the weight of the gas (Lemma~\ref{lem:GN}), the bound for the collisions of fast particles (Lemma~\ref{lem:Gfast}), the lower bounds in Section~\ref{sec:Gslow}, and the proof of the rate in Section~\ref{sec:Grate}. Section~\ref{sec:column} follows \cite{R1,G2} for the notion of a solution, for existence and uniqueness and for the inequality of the entropy, and the number $\frac4{q-2}$ in Section~\ref{sec:Grate} is for partners with the distribution $M$ from \cite{R1}.

\emph{Rates that are not exponential.} For soft potentials near a Maxwellian Strain and Guo \cite{SG} proved a decay like $e^{-\lambda t^\beta}$ with $0<\beta<1$ for the nonlinear equation in a periodic box. For a gas without collisions in a vessel with diffuse walls Aoki and Golse \cite{AG} studied how slow the convergence is, see also Bernou \cite{Be}. The rate is a power of $t$. There the slow particles are the reason, because they meet the wall rarely, and here it is the fast ones. There the slowest part of the gas consists of particles that have kept their initial state. In a heavy column it does not.

\emph{Slow convergence because of the tail.} In a homogeneous gas of hard spheres a tail like a power does not make the convergence in $L^1$ slow: Mouhot \cite{Mo} proved that it is exponential for all data with finite mass and energy. For Maxwellian molecules Carlen and Lu \cite{CL} found solutions that converge more slowly than exponentially, because the initial state has much energy at large velocities, and the rate is given by this tail. There the collision rate does not depend on the velocity. In a column fast particles have a large collision rate near the ground, but they are there only for a short time.

\emph{Cascades.} Stationary states with power tails, in which the energy is carried from very large to smaller velocities by collisions with slow particles, were found by Ben-Naim and Machta \cite{BM} for homogeneous gases with inelastic collisions, by a calculation for large velocities. There the loss in the collisions determines the exponent. For hard spheres in three dimensions it is between $5$ and $6$, and it tends to $6$ in the elastic limit. Here the collisions are elastic, the wall and the mass of the column determine the exponent, and nothing feeds the cascade from outside. Its shape becomes stationary, but its size decreases, at a rate that depends on the tail of the initial state.

\emph{Critical slabs.} The spectrum of the transport operator for neutrons in a slab was studied by Lehner and Wing \cite{LW}. We need a kernel that depends on the angle, a mirror on one side and a wall that reflects a part on the other side. We do not know a reference for the uniqueness of the critical thickness in this case, and we prove what we need in Section~\ref{n:sec:Slab}. Without reflection at the wall the monotonicity in the thickness is elementary, and with it it is not.

\subsection{Idea of the proof, Part~I}\label{sec:idea}
\emph{Gravity disappears in a falling frame.} It accelerates all particles in the same way. So the relative velocity of two particles is constant as long as they are in the air and do not collide, and the method of Zhu, which is based on them, is not disturbed by the force. What remains is the wall, which is accelerated in this frame. And the flights are long: a particle with the energy $\frac12R^2$ may stay in the air for a time of the order $R$, and during most of this time it does not collide. So there is no lower bound for the number of its collisions in a fixed time. All estimates have to be done once for each flight.

\emph{Contacts with the wall.} The number of collisions in a time interval is bounded, if one can bound the number of contacts with the wall. The weight of the gas bounds the momentum that is transferred, but slow particles may have many contacts that transfer little. The diffuse part of the wall helps: the particles that it emits have a pressure that is proportional to their number, and the weight of the gas bounds it (Lemma~\ref{lem:GN}).

\emph{Fast particles.} For a particle with the energy $\frac12R^2$ only the collisions with other fast particles are dangerous. During one flight, which may last a time of the order $R$, the gas has about $R$ collisions. We show that those with a fast particle are few, up to a small number and the dissipation of entropy (Lemma~\ref{lem:Gfast}). To see which fast particles our particle meets, we use the function
\[
\int_{\{y>X(t)\}}\int\operatorname{sgn}(w_1-V_1(t))\,f(t,y,w)\dd w\dd y
\]
along its path $(X(t),V(t))$. \emph{Its derivative contains the flux of the particles through the path and a term from the collisions. The wall does not appear, because it is always below the path.} We apply this to the fast particles alone, and get the flux that we need.

\emph{Time is measured by the dissipation.} The total dissipation of entropy is finite. So we can divide every time interval $[0,T]$ into intervals whose number is bounded independently of $T$, some of them short and some very long, in each of which the dissipation is small. On each interval the norm can grow only by a constant factor, since each contact with the wall makes the reflected part smaller by the factor $1-\alpha$ (Section~\ref{sec:Gbound}).

\emph{The limit.} After a long time the gas is near a function without dissipation, that is, near a Maxwellian at each height, which solves the equation without collisions. In the falling frame this forces the temperature to be the same at all heights. The mass is constant, and so the gas cannot move up or down. Then the balance of the momentum gives the barometric formula, and the wall fixes the temperature (Section~\ref{sec:Glimit}).

\emph{The exact rate.} We measure $f-M$ with a weight that grows with time, but so slowly that it changes only by a factor near one during one flight. If a fast particle hits a slow one, the energy is divided between the two, and in the norm $\norm\cdot_q$ the gain is at most about $\frac4{q-2}$ times the loss, and this number is less than one for $q>6$. We compare the gain and the loss before we subtract $M$. \emph{Then the same slow partners stand on both sides, and no part of the disturbance has to be small.} At bounded energies a disturbance that does not decrease would lead to a solution of the linearized equation that exists for all negative times. Such a solution has a Gaussian tail, since it cannot remember an initial state, and then its quadratic entropy shows that it is zero. For tails like $\exp(-cE^{\lambda/2})$ we first show that they stay for all times. We do this by going up in the energy and not in the time (Section~\ref{sec:Grate}).

\subsection{Idea of the proof, Part~II}\label{m:sec:Midea}
\emph{Fast and slow.} If a fast particle meets a much slower one, then its energy after the collision is uniformly distributed on an interval that reaches from nearly zero to nearly the old value. So the sum of a convex weight like $E\log E$ over both particles decreases in the mean. If two fast particles with the relative velocity $u$ meet, then such a weight may increase, by a quantity of the order $|u|^2$. \emph{Collisions with small $|u|$ do little harm, but they change the direction of a beam a little, so that its particles meet the ones of another beam.} One has to show that these collisions are paid by the ones with the slow gas. The mass of the fast gas is small, but it can be concentrated in thin and dense beams, and no estimate of its density is available.

\emph{The lemma on circles} (Lemma~\ref{m:lem:Tcircle}). Let two particles collide with the relative velocity $u$. The new velocity of each lies on a sphere of the radius $\frac12|u|$. Call the next collision a kick if its relative velocity is much smaller, less than $\theta|u|$. (In this paragraph $\theta\in(0,1)$ is a small number and not a temperature.) Then the next collision is a kick with a probability of at most $C\theta$, \emph{for every gas around the particle}. (This is the probability with respect to the new direction and to the next collision.) The reason is simple. The velocities on the sphere with the same vertical component form a circle. Particles that start with these velocities stay at the same height at all times, so they all see the same gas. If this gas kicks the ones near one point of the circle, then for most of the others it is a gas with a different velocity, and an ordinary collision with it is likely to come first.

\emph{One potential} (Section~\ref{m:sec:Tbalance}). We give each fast particle the relative velocity in its last collision as its class, and the class enters the weight with a small power. In the mean over the new direction a collision of two fast particles that is not a kick lowers the potential, up to a small error at the lowest energies, with two exceptions. If the vertical part of the relative velocity is not small, then we count the collisions by a functional of pairs (Section~\ref{m:sec:Tpairs}). The other exception is that both classes and the new relative velocity are comparable. Both particles have flown freely since their last collision. Then we take the average over the velocity of the one that was born later (Section~\ref{m:sec:Khits}). Pairs that fly almost in parallel are controlled by the dissipation of entropy.

\emph{A clock for each path} (Section~\ref{m:sec:Kclock}). We need that a fast particle really meets the slow gas, at all times and also if it skims over the ground. Without gas that falls down the mirror could not carry the weight of the column. This gives a function that decreases along each path at least at a constant rate, does not increase at the mirror, and is set back only if slow gas passes the particle.

\emph{A weight that depends on time} (Section~\ref{m:sec:Tweight}). To bound the fast energy at a time $T$ we use weights in which slow particles count less and less, the longer the time to $T$ is. So the contributions of the slow gas over a long time have a finite sum, and it is small if only large energies are considered at the end.

\emph{The higher particle decides} (Section~\ref{m:sec:Icount}). For Theorem~\ref{m:thm:Mcount} we use functionals that count for each pair of particles whether they will meet, see Bony \cite{Bon}, Cercignani \cite{Cer92} and Zhu \cite{Zhu}. At each contact with a mirror a particle changes its direction, and then the functional may jump back. We order the two particles of a pair by their vertical energies and use only the direction of the higher one. If the lower particle is reflected, nothing happens. The higher one has only few contacts, counted with the mass of the gas, because a particle transfers a momentum of at least $(8\kappa)^{1/2}$ per unit of its mass to the ground, and the weight of the gas bounds the momentum. Collisions among four lower particles do not change the functional at all.

\subsection{Idea of the proof, Part~III}\label{n:sec:idea}
\emph{The cascade.} This and the next paragraph describe the limit of large energies, in which the slow particles are at rest. If a hard sphere with a large velocity hits one at rest, then the energy is divided between the two, and each ratio has the same probability. So often there are two fast particles, and more after the next step. We count them with the weight $|v|^{q-4}$. Since the collision rate is proportional to $|v|$, the density $|v|^{-q}$ is stationary in the cascade if this weighted number is constant in the mean. In an infinite gas without a wall a collision multiplies it by $\frac4{q-2}$. This number is one for $q=6$, where the weight is the energy.

\emph{The slab.} A fast particle crosses the gas near the ground on an almost straight line. High above the ground it meets nobody, and gravity brings it back with the same speed. So for fast particles the column is a slab. We measure the height by the mass below it. Then gravity is a mirror at the top of the slab, and at the bottom each contact takes away the part $\alpha$. This is the problem of a slab reactor. The direction of the velocity is important, because after a collision with a particle at rest the two velocities are orthogonal to each other. Let $r(q)$ be the factor by which the number of the fast particles, counted with the weight $|v|^{q-4}$, grows in the mean in one step, if there have been many steps. It is the spectral radius of a compact operator, $\log r$ is convex in $q$, and $q_*$ is the solution of $r(q_*)=1$.

\emph{Only one critical mass.} The disturbance $e^{-q}$ has a finite mass for $q>5$ only. So we have to show that $r(5)$ passes the value one only once if the mass of the column increases. For $\alpha=1$ this is elementary, because a larger slab contains the smaller one. A wall that reflects a part of the particles destroys this argument. We compute the derivative of $r$ with respect to $m$ at $r=1$. It consists of a term at the wall, which is positive, and of a quadratic form of the odd part of the eigenfunction. This form is not negative if the gain operator is at most one on odd functions, and its largest eigenvalue there is $\frac4{q-1}$. \emph{For $q=5$ this is exactly one, and this is the conservation of the momentum.}

\emph{From the slab to the gas.} The gas is not a slab at rest. Its density depends on the time, and at the beginning it may be far from $M$. We measure $f-M$ with a weight that contains the solution of the slab problem and that grows slowly with time. In Part~I we compare the gain and the loss of a fast particle for the same slow partners, and then it does not matter how many of them there are. Here we have to know where the particle is in the slab, and so we need two clocks: the number of collisions of the particle in the real gas and in the gas $M$. \emph{Where the two clocks differ much, there is so little gas that it does not matter, or the particle has forgotten its past.} At bounded energies we use compactness and the quadratic entropy.

\emph{A light column.} Below the critical mass we need a weight $e^{-q}$ with $q<5$, which has an infinite mass. The fast particles that have kept their energy have a mass of the order $t^{5-p}$, and this mass is missing at bounded energies. So near $M$ the gas has a deficit of this order. We use two weights, and the second one with a large factor. Then the limits of the disturbance are small multiples of $M$, and this is enough.

\emph{The exact power.} At the exponent $q_*$ itself a step of the cascade neither loses nor gains, and each error could add up over the many steps between the energies of the order $t^2$ and the bounded ones. But the errors are small in the middle: they are at most of the order $e^{-c}+e/t$. We add to the solution of the critical slab problem a function that belongs to a slightly smaller exponent, and one that belongs to a slightly larger one. Each of them solves its slab problem with a source at every point. \emph{So they change by a fixed margin in each flight, and this pays for the errors at both ends.} With the sign plus the sum is a barrier from above, and with the sign minus one from below. Particles with energies of the order $t^2$ have not yet lost their energy, and they feed the cascade. At bounded energies there is a stationary cascade that comes from infinity, and we show that it is controlled by its tail.

\emph{The shape.} Let $m>m_{\mathrm c}(\alpha)$, and let $D$ be a solution of the linearized equation without a beginning, with $|D|\le Ce^{-q_*}$ and with the integral zero. At large energies we compare it with multiples of the solution of the critical slab, from above and from below. If the best two factors were different, then at infinitely many scales of the energy $D$ would be in the mean on one side of the middle between them. \emph{Two collisions and one flight between them spread this over an open set of velocities and times,} because the duration of a flight depends on the velocity. A few more collisions spread it over all directions, and a barrier carries it down to all smaller energies. So one of the two factors could be improved. Hence $D$ has only one factor, and this number determines $D$.

\subsection{What we do not prove}\label{sec:open}
\emph{The isolated column.} Theorem~\ref{m:thm:Mmain} says that there is a solution that becomes isothermal. We do not know whether there are other solutions with the same initial state. We have no rate and no bound for the solution in a supremum norm, also if the datum is bounded. If a solution is bounded in $\norm\cdot_p$ for all times with some $p>7$, then a short proof is possible (Remark~\ref{rem:Lmirror}). But we cannot prove such a bound. The difficulty is a cold drop of gas near the ground, whose particles collide with each other very often, see the example after Lemma~\ref{lem:GN}. The constants in Part~I grow if $\alpha$ tends to zero.

\emph{The rates.} The constants in Theorems~\ref{thm:rate}, \ref{thm:rateexp} and~\ref{n:thm:main} come from arguments by compactness, and so they are not explicit. For Gaussian tails that are colder than the wall and for data with bounded support we do not know lower bounds for the distance. In a heavy column we do not prove that $t^{p-q_*}\norm{f(t)-M}_{L^1}$ converges. For data for which $e^pf_0$ oscillates slowly at large energies we do not expect it. For masses below the critical one we do not prove that $q_*$ is strictly increasing in $m$, and for $\alpha<1$ not even that it does not decrease, although the numerical values increase. For data that decay faster than every power the distance to $M$ decreases faster than every power of $t$, and we do not know what the cascade does there.

\emph{All parts.} The gas depends only on the height, and the particles are hard spheres. We use that the force is constant, since otherwise the relative velocities change.

\subsection*{Notation}
The equation for a function on $x>0$ is always understood along the paths of the particles, see Section~\ref{sec:column}. By $C\ge1$ and $c\in(0,1)$ we denote constants that may change from line to line. All constants and times in Theorems~\ref{thm:main} to~\ref{thm:rateexp} and in Part~I, also $C'$, $c'$, $T$ and $t_1$, may depend on $f_0$, on the numbers that are named there and on $g$, $\theta$, $\alpha$ and $m$, even if this is not said. They are not uniform for $\alpha\to0$. In Section~\ref{sec:column} we choose units in which $g=\theta=1$. In these units Theorem~\ref{thm:main} follows from Theorems~\ref{thm:Gbound} and~\ref{thm:Glimit}, Theorem~\ref{thm:slow} is Theorem~\ref{thm:Gslow}, and Theorems~\ref{thm:rate} and~\ref{thm:rateexp} are contained in Theorems~\ref{thm:Grate} and~\ref{thm:Gexp}. (For the energy in Theorem~\ref{thm:rate} we use Theorem~\ref{thm:Grate} with $k=2$, and with a number $k$ between $1$ and $2$, which shows that the integral of $|f(t)-M|$ is of a smaller order.) In the units of Section~\ref{m:sec:column} Theorem~\ref{m:thm:Mmain} consists of Theorem~\ref{m:thm:Iexist}, Proposition~\ref{m:prop:Eenergy} and Theorem~\ref{m:thm:Ienergy}, and Theorem~\ref{m:thm:Mcount} is Theorem~\ref{m:thm:Iexist}(iii). In the units of Section~\ref{n:sec:column} Theorem~\ref{n:thm:main} is contained in Theorem~\ref{n:thm:Urate} and Proposition~\ref{n:prop:Smass}, and Theorem~\ref{n:thm:mainshape} is Theorem~\ref{n:thm:Vshape}, where the limit in (ii) is a multiple of the function $D_*$ in Theorem~\ref{n:thm:Vcascade}.

\part{The column on a wall with a fixed temperature}

\section{The column and its collisions}\label{sec:column}

\subsection{Setting}
\emph{Units.} Let $g>0$ be the acceleration of gravity and $\theta$ the temperature of the wall. We measure velocities in units of $\theta^{1/2}$, heights in units of $\theta/g$, times in units of $\theta^{1/2}/g$ and $f$ in units of $g\,\theta^{-5/2}$. Then the equation is
\begin{equation}\label{eq:G}
\partial_tf+v_1\partial_xf-\partial_{v_1}f=Q(f,f),\qquad t>0,\ x>0,\ v\in\R^3,
\end{equation}
and the wall has the temperature one. Only the mass of the gas and the number $\alpha$ below remain as parameters. Let $\mathsf Rv=(-v_1,v_2,v_3)$, $e_1=(1,0,0)$ and $M_w(v)=\frac1{2\pi}e^{-|v|^2/2}$, so that $\int_{\{v_1>0\}}v_1M_w\dd v=1$. At the wall
\begin{equation}\label{eq:Gwall}
f(t,0,v)=(1-\alpha)f(t,0,\mathsf Rv)+\alpha M_w(v)\,j(t)\quad(v_1>0),\qquad j(t)=\int_{\{v_1<0\}}|v_1|f(t,0,v)\dd v .
\end{equation}
\emph{In Part~I $0<\alpha\le1$.} Let
\[
E(x,v)=\tfrac12|v|^2+x,\qquad e(x,v)=(1+2E)^{1/2},\qquad\norm f_p=\sup_{x>0,\,v}e(x,v)^p|f(x,v)| .
\]
On the wall $e(0,v)=\ang v$. For $m>0$ let $M(x,v)=m\,(2\pi)^{-3/2}e^{-E(x,v)}$. This is the Maxwellian with the mass $m$ in equilibrium with the wall. Its temperature is the same at all heights. For $f\ge0$ let
\[
H(f|M)=\int_0^\infty\!\int_{\R^3}\Bigl(f\log\frac fM-f+M\Bigr)\dd v\dd x .
\]

\emph{Flights.} Between two contacts with the wall a particle that does not collide moves on a parabola,
\[
X(s)=x+v_1(s-t)-\tfrac12(s-t)^2,\qquad V(s)=(v_1-(s-t),v_2,v_3).
\]
We call the pieces of the path between two contacts \emph{flights}. The number $E$ is constant on a flight, and it does not change if the particle is reflected as by a mirror. A flight that begins at the wall with the vertical speed $a$ ends there after the time $2a$ with the vertical speed $a$, and $a\le e$. \emph{As long as two particles are in the air and do not collide, their relative velocity is constant}, because gravity accelerates all particles in the same way.

\emph{Solutions.} We define them as in \cite[Section 8]{G2}: $f\ge0$ is bounded in $\norm\cdot_p$ on bounded time intervals, it is absolutely continuous on almost every flight and satisfies \eqref{eq:G} there, its limits at the ends of the flights satisfy \eqref{eq:Gwall} for almost every $(t,v)$, and on almost every flight that begins at the time zero its limit there is the value of $f_0$. The bounds along paths below hold for almost every path in the sense that is explained there. For $p>5$ the function $e^{-p}$ is integrable over $x>0$ and $v$. So the mass is finite, and it is constant in time.
\begin{theorem}\label{thm:Gbound}
Let $p>6$ and $0<\alpha\le1$, let $f_0\ge0$ be measurable with $\norm{f_0}_p<\infty$ and the mass $m>0$, and let $H_0=H(f_0|M)<\infty$. Then there is exactly one solution, it exists for all times, and
\[
\sup_{t\ge0}\norm{f(t)}_p\le C\,(\norm{f_0}_p+1),
\]
where $C$ depends only on $p$, $\alpha$, $m$ and $H_0$.
\end{theorem}
If $p>7$, then $H_0$ is finite for every $f_0$ with $\norm{f_0}_p<\infty$, because the energy is finite. For $6<p\le7$ this is an additional condition: the energy of $e^{-p}$ is infinite. \emph{In the rest of Part~I $C\ge1$ and $c\in(0,1)$ depend only on $p$, $\alpha$, $m$ and $H_0$}, unless another dependence is shown.

\subsection{Existence for a short time, and uniqueness}
\emph{Uniqueness.} Let $\varphi_0(v_1)\in[0,1]$ be a nonincreasing smooth function with $\varphi_0=1$ for $v_1\le-1$, $\varphi_0(0)=\frac12$, $\varphi_0<\frac12$ for $v_1>0$ and $\varphi_0=0$ for $v_1\ge1$. Let $\Psi=\ang v^2+K_0\varphi_0(v_1)$ with a constant $K_0$. The integral of $v_1\ang v^2M_w$ over $\{v_1>0\}$ is $5$, and the one of $v_1\varphi_0M_w$ is a number $q_0<\frac12$. So for large $K_0$
\begin{equation}\label{eq:GPsi}
\int_{\{v_1>0\}}v_1\Psi M_w\dd v=5+K_0q_0\le1+\tfrac12K_0\le\Psi(v)\quad(v_1<0),\qquad\Psi(\mathsf Rv)\le\Psi(v)\quad(v_1<0).
\end{equation}
Let $d$ be the difference of two solutions with $\norm\cdot_p\le P$ on $[0,T]$, and let $X_r(t)=\int e^{-x/r}\,\Psi\,|d|\dd v\dd x$ for $r\ge1$. By \eqref{eq:GPsi} the terms at the wall are not positive. (A path with the vertical speed $a>0$ has at most $1+\frac T{2a}$ contacts, and the sum of the terms over all contacts converges, because the flux of $|d|$ at the wall is bounded.) Gravity contributes at most $CX_r$, since $|\partial_{v_1}\Psi|\le C\Psi$. The collisions contribute at most $CPX_r$ as in \cite[Lemma 5.3]{R1}, because $\Psi'+\Psi'_*-\Psi+\Psi_*\le2\ang w^2+3K_0$ and $p>6$. The derivative of $e^{-x/r}$ contributes at most $C\int\frac{|v_1|}re^{-x/r}\ang v^2|d|\dd v\dd x$, and we split this at $|v|=r^{1/2}$. So
\begin{equation}\label{eq:GXr}
X_r(t)\le C(P,T)\bigl(X_r(0)+r^{(6-p)/2}\bigr)\qquad(0\le t\le T),
\end{equation}
and if $d(0)=0$, then $r\to\infty$ gives $d=0$.

\emph{Local existence.} \emph{For every $P\ge1$ there is $\tau(P)>0$ such that for every $f_0$ with $\norm{f_0}_p\le P$ there is a solution on $[0,\tau(P)]$, and its norm is at most $CP$.} We use the scheme in \cite[Section 8.1]{G2}. Let $k_\epsilon$ be the function $k$ at a time that is earlier by $\epsilon$, moved along the flight, and $k_\epsilon=0$ where the particle was at the wall during the last time interval of the length $\epsilon$. (If $t<\epsilon$ and the particle has not been at the wall since the time zero, we take the value of $f_0$ at the beginning of its path.) Then
\[
\partial_tk+v_1\partial_xk-\partial_{v_1}k+\nu_{k_\epsilon}k=Q^+(k_\epsilon,k_\epsilon),\qquad k(0)=f_0,
\]
with \eqref{eq:Gwall} for $k$, is a linear problem on each time interval of the length $\epsilon$. \emph{There is one difference: a slow particle can meet the wall many times during a short time.} So the flux $j$ is not given explicitly. It solves an integral equation. We follow the particles that hit the wall at the time $t$ with $v_1=-a$ back over all their contacts at the times $t-2la$, $l=1,2,\dots$. This gives
\begin{equation}\label{eq:Volterra}
j(t)=j_0(t)+\int_0^t\mathsf k(t,s)\,j(t-s)\dd s,\qquad0\le\mathsf k(t,s)\le\sum_{l\ge1}\alpha(1-\alpha)^{l-1}\,\frac s{4l^2}\,e^{-s^2/(8l^2)}\le Cs .
\end{equation}
Here $j_0(t)$ belongs to the particles that the diffuse wall has not emitted since the time zero. It contains the datum and the gain $Q^+(k_\epsilon,k_\epsilon)$ along these paths with their reflections, with the factors for the loss and for the contacts. We used that the integral of $M_w$ over $v_2$ and $v_3$ is $e^{-v_1^2/2}$ and that $s=2la$. This is an equation of Volterra with a bounded kernel. So it has exactly one bounded solution, and $j\le C\sup j_0$ for $t\le1$.

Suppose that $\norm{k_\epsilon}_p\le B$ for $t\le\tau\le1$, where $B\ge1$. By \eqref{eq:G41} below, which is an inequality for functions of $v$ and does not use this section, $\mathsf y=e^pk$ satisfies on a flight $\mathsf y'\le\nu_{k_\epsilon}((1-\eta)B-\mathsf y)+CB^2$, since the integral in \eqref{eq:G41} is at most $CB$. Moreover $Q^+(k_\epsilon,k_\epsilon)\le CB^2e^{1-p}$. So $j_0\le C(P+\tau B^2)$, because $\ang v^{2-p}$ is integrable over $\R^3$, and the same holds for $j$. At a contact $\mathsf y$ becomes a convex combination of its value before the contact and of $\ang v^pM_wj\le Cj$. So the excess $(\mathsf y-(1-\eta)B)_+$ is at most $C(P+\tau B^2)$ at all times, also after many contacts. For $B=CP$ and a small $\tau=\tau(P)$ this gives $\norm k_p\le B$. The rest is as in \cite{G2}. The particles that were at the wall during the last time interval of the length $\epsilon$ are in the set $\{x\le\epsilon|v_1|+\epsilon^2\}$. The integral of $e^{-x}\ang v^{3-p}$ over this set tends to zero with $\epsilon$ by dominated convergence, since $p>6$. With the proof of \eqref{eq:GXr} the functions $k$ converge for $\epsilon\to0$ in $L^1$ with the weight $e^{-x}\ang v^2$, uniformly for $t\le\tau$. (There we let first $\epsilon\to0$ and then $r\to\infty$.) \emph{Their values at the wall converge too.} Let $d$ be the difference of two of them, and $J_d(t)$ the integral of $|v_1||d(t,0,v)|$ over $v_1<0$. We integrate the equation of $|d|$ against $e^{-x}\varphi_0(v_1)$. The terms at the wall are at most
\[
-\int_{\{v_1<0\}}|v_1|\bigl(\varphi_0(v_1)-(1-\alpha)\varphi_0(-v_1)\bigr)|d(t,0,v)|\dd v+\alpha q_0J_d\le-\alpha\bigl(\tfrac12-q_0\bigr)J_d ,
\]
because $\varphi_0(v_1)\ge\frac12\ge\varphi_0(-v_1)$ for $v_1<0$. The other terms tend to zero with $\epsilon$. So $\int_0^\tau J_d\dd t\to0$, and by \eqref{eq:Gwall} the values for $v_1>0$ converge too. Hence the limit is a solution. So a solution can be continued as long as its norm is bounded. Let $[0,T_{\max})$ be the maximal time interval.

\subsection{Entropy, energy and momentum}
The function $M$ does not depend on $t$, it is constant on flights, and at the wall it is a multiple of $M_w$ and even in $v_1$. So we can use the proofs in \cite[Lemma 2.1 and Section 8.1]{G2}, with the inequality of Darroz\`es and Guiraud \cite{DG} at the wall. Only the limit for large $x$ is different, because in \cite{G2} $M$ does not depend on $x$. On bounded time intervals we have $f\log\frac fM-f+M\le Ce^{2-p}+M$, where $C$ depends here on the bound for $\norm f_p$ on this interval. The integral of $|v_1|e^{2-p}$ over $v$ is at most $C(1+x)^{(6-p)/2}$. So a cut-off function that decreases from one to zero for $R<x<2R$ contributes at most $CR^{(6-p)/2}$ and a term with $M$, and since $p>6$, both tend to zero for $R\to\infty$. The other limits in the proof are taken for a fixed $R$, and there $\log M$ is at most of the order $e^2$. This gives for $0\le a\le t<T_{\max}$
\begin{equation}\label{eq:GH}
H(f(t)|M)+\int_a^t\!\int_0^\infty\mathfrak D\dd x\dd s\le H(f(a)|M)\le H_0,
\end{equation}
where
\[
\mathfrak D=\frac14\int|v-w|\,(ff_*-f'f'_*)\log\frac{ff_*}{f'f'_*}\dd\sigma\dd w\dd v .
\]
Here $0\log0=0$, and the integrand in $\mathfrak D$ is zero if both products are zero and infinite if only one of them is.
For a time interval $I$ let $\mathsf D(I)=\int_I\int\mathfrak D\dd x\dd t$. So $\mathsf D([0,T_{\max}))\le H_0$. From $rs\le(r\log r-r+1)+e^s-1$ with $r=f/M$ we get for every function $\vartheta(x,v)\ge0$
\[
\iint\vartheta f\dd v\dd x\le H_0+\iint M(e^\vartheta-1)\dd v\dd x .
\]
With $\vartheta=\frac14e^2$ this gives the first of the inequalities
\begin{equation}\label{eq:Genergy}
\iint e^2f\dd v\dd x\le C,\qquad\iint_{\{e\ge r\}}f\dd v\dd x\le Cr^{-2}\quad(r>0).
\end{equation}
For $\lambda\ge C$ let $G=e^\lambda m\,(2\pi)^{-3/2}e^{-E/2}$. Where $f>G$, we have $\log(f/M)\ge\lambda+\frac12E$, and the integrand in $H(f|M)$ is at least $\frac12\lambda f$. So
\begin{equation}\label{eq:GF}
\iint(f-G)_+\dd v\dd x\le C\lambda^{-1} .
\end{equation}
The function $G$ depends only on $E$. So it is constant on flights and even in $v_1$.

The momentum $\iint v_1f\dd v\dd x$ is at most $C$, and its derivative in time is $\int v_1^2f(t,0,v)\dd v-m$. (All integrals converge, because the scaling before Lemma~\ref{lem:Gsquare} gives $|Q(f,f)|\le C\norm f_p^2(1+x)^{(3-p)/2}e^{1-p}$.) Hence for every interval $I\subset[0,T_{\max})$
\begin{equation}\label{eq:Gpress}
\int_I\int v_1^2f(t,0,v)\dd v\dd t\le C(1+|I|).
\end{equation}
\emph{The wall carries the weight of the gas.} The contacts of slow particles are frequent and transfer little momentum. So above a mirror this does not bound the number of contacts. If a part of the wall is diffuse, it does.

\subsection{The number of collisions}
For $f\ge0$ and a time interval $I$ let
\[
N(I)=\int_I\!\int\!|v-w|ff_*\dd w\dd v\dd x\dd t,\qquad K(I)=\int_I\!\int\!|v-w|\,|f'f'_*-ff_*|\dd\sigma\dd w\dd v\dd x\dd t .
\]
So $N(I)$ counts each pair twice. For $r\ge0$ let $N_r(I)$ and $K_r(I)$ be the parts of these integrals over the set $\{e(x,v)^2+e(x,w)^2\ge r^2\}$. \emph{A collision does not change this set}, because it preserves the energy. The integral of $|Q(f,f)|$ over $I$, $x$ and $\{e\ge r\}$ is at most $K_r(I)$. From $2(a-b)^2\le(a+b)(a-b)\log(a/b)$ and the Cauchy--Schwarz inequality
\begin{equation}\label{eq:GKN}
K_r(I)\le2\bigl(N_r(I)\,\mathsf D(I)\bigr)^{1/2}\qquad(r\ge0).
\end{equation}
We take $I$ in a compact part of $[0,T_{\max})$. Then all these numbers are finite, and the bounds do not depend on this part.
\begin{lemma}\label{lem:GN}
We have $\int_Ij\dd t\le C(1+|I|)$ and $N(I)\le C(1+|I|)$.
\end{lemma}
\begin{proof}
\emph{At the wall.} The part $\alpha$ of the particles is emitted with the distribution of the wall, and \emph{these particles alone have a pressure that is proportional to their number.} By \eqref{eq:Gwall} $f(t,0,v)\ge\alpha M_w(v)\,j(t)$ for $v_1>0$, and so
\[
\int v_1^2f(t,0,v)\dd v\ge\alpha\,j(t)\int_{\{v_1>0\}}v_1^2M_w\dd v=\alpha\,\Bigl(\frac\pi2\Bigr)^{1/2}j(t).
\]
With \eqref{eq:Gpress} we get $\int_Ij\dd t\le C\alpha^{-1}(1+|I|)$. This is the first claim.

\emph{In the gas.} As in \cite[Lemma 3.2]{Zhu} let
\[
\mathsf B(t)=\frac12\int\operatorname{sgn}(y-x)\operatorname{sgn}(w_1-v_1)\,f(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y,\qquad|\mathsf B|\le\tfrac12m^2 .
\]
\emph{Gravity does not contribute}, because it does not change $w_1-v_1$. The free motion contributes $\int|v_1-w_1|ff_*\dd v\dd w\dd x$, the collisions at most $m\iint|Q(f,f)|\dd v\dd x$, and the particles that arrive at the wall or leave it at most $2m\,j$, see \cite[Section 8.2]{G2}. So
\begin{equation}\label{eq:Gone}
\int_I\int|v_1-w_1|ff_*\dd v\dd w\dd x\dd t\le C\Bigl(1+K(I)+\int_Ij\dd t\Bigr).
\end{equation}
The mean of $|\sigma_1|$ is $\frac12$, and $|v-w||\sigma_1|=|v_1'-w_1'|$. We exchange the velocities before and after the collision and get
\begin{equation}\label{eq:Ghalf}
\tfrac12N(I)=\int_I\int|v_1'-w_1'|ff_*\dd\sigma\dd w\dd v\dd x\dd t\le\int_I\int|v_1-w_1|ff_*\dd w\dd v\dd x\dd t+K(I).
\end{equation}
Together $N(I)\le C(1+|I|+K(I))$. By \eqref{eq:GKN} $K(I)\le2(H_0N(I))^{1/2}$, and the second claim follows.
\end{proof}
\emph{Why we suppose $\alpha>0$.} An example shows what may happen above a mirror. It is heuristic, and nothing in this paper depends on it. Let the gas contain a small cold drop $(2\pi)^{-3/2}m'\delta^{-5}e^{-E/\delta^2}$ with the mass $m'$ near the ground. This changes the entropy $H(f|M)$ at most by a multiple of $m'\log\frac1\delta$. So $m'$ can be of the order $(\log\frac1\delta)^{-1}$. But the particles of the drop have about $m'^2/\delta$ collisions with each other in a unit of time, and this is not bounded for $\delta\to0$. Alone above a mirror the drop would be in equilibrium. So only the collisions with the other gas can destroy it, and we expect that the time for this does not tend to zero with $\delta$. Hence we do not expect a bound for $N(I)$ above a mirror that depends only on $m$, $H_0$ and $|I|$. If $\alpha>0$, then a typical particle of the drop is emitted anew by the wall after a time of the order $\delta/\alpha$. (Theorem~\ref{m:thm:Mcount} bounds the collisions above a mirror in which a particle with a larger vertical energy takes part.)

\emph{Fast particles collide rarely.} A particle with the energy $\frac12R^2$ may stay in the air for a time of the order $R$. During this time a gas particle near the ground has about $R$ collisions. But the fast particles together have only few of them.
\begin{lemma}\label{lem:Gfast}
For every $L\ge1$ there is $C_L$ such that $N_R(I)+K_R(I)\le C_L\bigl(R^{-1/2}+\mathsf D(I)\bigr)$ for all $R\ge1$ and all intervals $I\subset[0,T_{\max})$ with $|I|\le LR$.
\end{lemma}
\begin{proof}
Constants may depend on $L$. Let $R^{3/4}\le r\le R$, $r'=r/\sqrt2$ and $f^>=f\,\mathbf 1_{\{e\ge r'\}}$. By \eqref{eq:Genergy} the mass of $f^>$ is at most $Cr^{-2}$. The function $\mathbf 1_{\{e\ge r'\}}$ is constant on flights and even in $v_1$.

\emph{Contacts of fast particles.} Let $j^>$ be the integral of $|v_1|f^>(t,0,v)$ over $v_1<0$. Since $e=\ang v$ at the wall, the part of the particles emitted by the diffuse wall with $e\ge r'$ is at most $Ce^{-r^2/8}$. We differentiate the mass of $f^>$ and get with Lemma~\ref{lem:GN}
\[
\alpha\int_Ij^>\dd t\le Cr^{-2}+K_{r'}(I)+Ce^{-r^2/8}(1+|I|)\le C\bigl(r^{-2}+K_{r'}(I)\bigr)+Ce^{-r^2/8}R .
\]
\emph{Pairs with a fast particle.} We differentiate
\[
\int\operatorname{sgn}(y-x)\operatorname{sgn}(w_1-v_1)\,f^>(t,x,v)f(t,y,w)\dd v\dd w\dd x\dd y .
\]
This function is at most $Cr^{-2}$. The free motion contributes $2\int|v_1-w_1|f^>f_*$. The collisions contribute at most $m$ times the integral of $|Q(f,f)|$ over $\{e\ge r'\}$, and the mass of $f^>$ times the integral of $|Q(f,f)|$ over all $v$. The contacts contribute at most $m$ times the flux of $f^>$ in both directions, and $2j$ times the mass of $f^>$. By Lemma~\ref{lem:GN} and \eqref{eq:GKN} $K(I)+\int_Ij\dd t\le C(1+|I|)\le CR$. So
\[
\int_I\int|v_1-w_1|f^>f_*\dd v\dd w\dd x\dd t\le C\bigl(K_{r'}(I)+r^{-2}R+e^{-r^2/8}R\bigr)\le C\bigl(K_{r'}(I)+R^{-1/2}\bigr).
\]
\emph{All directions.} If $e(x,v)^2+e(x,w)^2\ge r^2$, then one of the two numbers $e$ is at least $r'$. As in \eqref{eq:Ghalf}, now with the integrals over this set,
\[
\tfrac12N_r(I)\le2\int_I\int|v_1-w_1|f^>f_*\dd v\dd w\dd x\dd t+K_r(I)\le C\bigl(K_{r'}(I)+R^{-1/2}\bigr),
\]
because $K_r\le K_{r'}$. By \eqref{eq:GKN} and $2ab\le a^2+b^2$ this gives
\[
N_r(I)\le\tfrac18N_{r/\sqrt2}(I)+C\bigl(\mathsf D(I)+R^{-1/2}\bigr)\qquad(R^{3/4}\le r\le R).
\]
We use this for $r=2^{-i/2}R$ with $i=0,1,\dots,n-1$, where $n$ is the smallest integer with $2^{-n/2}\le R^{-1/4}$, that is, $2^n\ge R^{1/2}$. Since $N_{2^{-n/2}R}(I)\le N(I)\le CR$,
\[
N_R(I)\le8^{-n}CR+C\bigl(\mathsf D(I)+R^{-1/2}\bigr)\le C\bigl(\mathsf D(I)+R^{-1/2}\bigr).
\]
The bound for $K_R(I)$ follows from \eqref{eq:GKN}.
\end{proof}

\section{The uniform bound}\label{sec:Gbound}

\subsection{Along a flight}
\begin{lemma}\label{lem:Gflux}
Let $F(t,y,w)\ge0$ have a bounded mass, let $F$ solve $\partial_tF+w_1\partial_yF-\partial_{w_1}F=q$ along almost every flight in $y>0$ with an integrable function $q$, and let $(X(t),V(t))$, $t\in I$, be a part of a flight. Then for almost every flight
\[
\int_I\int|w_1-V_1(t)|\,F(t,X(t),w)\dd w\dd t\le2\,\sup_{t\in I}\iint F\dd w\dd y+\int_I\!\iint|q|\dd w\dd y\dd t .
\]
\end{lemma}
\begin{proof}
We differentiate $\int_{\{y>X(t)\}}\int\operatorname{sgn}(w_1-V_1(t))\,F(t,y,w)\dd w\dd y$. The number $w_1-V_1$ does not change under gravity. The free motion contributes the integral on the left side. (To have finite integrals one first multiplies $F$ by a cut-off function of $w+te_1$, which is constant on the flights, and then lets it increase to one.) \emph{The set $\{y>X(t)\}$ lies above the flight. So it does not contain the wall, and there is no term from the wall.} For almost every flight and all intervals with rational ends inside of it the proof is as for \cite[Lemma 2.5]{G2}, because there $X(t)$ stays above a positive number. The left side is monotone in $I$, and so the claim follows for all $I$, also if the flight begins or ends at the wall.
\end{proof}
In a gas without gravity one works in strips of a fixed width. Here one function is enough for a flight of any length, because the mass is finite. We use the lemma for $F=f\mathbf 1_{\{e\ge r\}}$ with rational $r$, where the integral of $|q|$ is at most $K_r(I)$, and for $F=(f-G)_+$ with $G$ as in \eqref{eq:GF}, where it is at most $K(I)$.

\emph{Zhu's inequality at the height $x$.} For $F(v)\ge0$ let $\norm F_{p,x}=\sup_ve(x,v)^pF(v)$ and $\nu_F(v)=\int|v-w|F(w)\dd w$. There are $\eta\in(0,\frac12)$ and $C_p$, depending only on $p$, with
\begin{equation}\label{eq:G41}
e(x,v)^pQ^+(F,F)(v)\le\norm F_{p,x}\Bigl[(1-\eta)\,\nu_F(v)+C_p\int_{\{e(x,w)\ge\eta\,e(x,v)\}}|w_1-v_1|F(w)\dd w\Bigr].
\end{equation}
For $x=0$ this is \cite[Lemma 4.1]{Zhu}. For $x>0$ let $A=1+2x$. We use it for the function $F(A^{1/2}v)$. Then $e(x,A^{1/2}v)=A^{1/2}\ang v$, and both sides are multiplied by the same power of $A$.

\begin{lemma}\label{lem:Gsquare}
Let $0\le F\le f$ with $\norm f_p\le S$. For almost every $x>0$ and for $b\in\R$ let $h_F=\int|w_1-b|F(x,w)\dd w$. For almost every $v_1$
\[
\int_{\R^2}Q^+(F,F)(x,v)\dd v_2\dd v_3\le\Bigl(\int F(x,w)\dd w\Bigr)^2\le C\,S\,h_F .
\]
\end{lemma}
\begin{proof}
If two particles collide, the first component of the velocity of one of them after the collision is uniformly distributed on an interval whose length is the relative speed $|v-w|$. The collision rate contains the factor $|v-w|$ too. This is the first inequality. For $\kappa>0$ the part of the integral of $F$ with $|w_1-b|<\kappa$ is at most $C\kappa S$, and the other part is at most $\kappa^{-1}h_F$. We take $\kappa=(h_F/S)^{1/2}$, and if $h_F=0$, we let $\kappa$ tend to zero.
\end{proof}

\subsection{Proof of Theorem \ref{thm:Gbound}}
Let $\delta\in(0,1)$ be a small number that depends only on $p$, $\alpha$, $m$ and $H_0$. We choose it below. Let $T'<T_{\max}$. \emph{We divide the time by the dissipation and not by the clock.} The function $t\mapsto\mathsf D([0,t])$ is continuous and at most $H_0$. So there are $0=t_0<t_1<\dots<t_n=T'$ with $n\le H_0/\delta+1$ and
\[
\mathsf D(J_i)\le\delta,\qquad J_i=[t_{i-1},t_i]\qquad(i=1,\dots,n).
\]
The intervals $J_i$ may be very short or very long. Let $S_i=\sup_{J_i}\norm f_p<\infty$ and $S_0=\norm{f_0}_p$. We show that
\begin{equation}\label{eq:Gstep}
S_i\le C(S_{i-1}+1)\qquad(i=1,\dots,n).
\end{equation}
Since $n$ is bounded by a constant, this proves the bound in the theorem for $t\le T'$, and then $T_{\max}=\infty$. Let $i$ be fixed, $S=S_i$ and $S'=S_{i-1}+1$. So $\norm{f(t_{i-1})}_p\le S'$. All times are in $J_i$. In what follows $\epsilon\in(0,1)$ is a small number that depends only on $p$, $\alpha$, $m$ and $H_0$.

\emph{Two parts of the gas.} For $\lambda\ge C$ let $F=(f-G)_+$ with $G$ as in \eqref{eq:GF}. For a part $I\subset J_i$ of a flight let $h_F(t)=\int|w_1-V_1(t)|F(t,X(t),w)\dd w$. By Lemmas~\ref{lem:Gflux} and~\ref{lem:GN}, \eqref{eq:GF} and \eqref{eq:GKN}
\begin{equation}\label{eq:GhF}
\int_Ih_F\dd t\le C\lambda^{-1}+C\bigl((1+|I|)\,\delta\bigr)^{1/2}.
\end{equation}
Since $f\le G+F$, we have $Q^+(f,f)\le Q^+(G,G)+2Q^+(F,G)+Q^+(F,F)$. The first term is at most $C(\lambda)$. By Carleman's formula \cite[(3.5)]{R1} and since the integrals of $G$ over planes are at most $C(\lambda)$, we have $Q^+(F,G)(v)\le C(\lambda)\int F(w)|v-w|^{-1}\dd w$. For $\vartheta\in(0,1)$ the part with $|w_1-v_1|<\vartheta$ of the last integral is at most $C\vartheta S$, and in the other part $|v-w|^{-1}\le\vartheta^{-2}|w_1-v_1|$. So on the flight
\begin{equation}\label{eq:Gsplit}
Q^+(f,f)\le C(\lambda)\bigl(1+\vartheta S+\vartheta^{-2}h_F\bigr)+Q^+(F,F).
\end{equation}

\emph{Step 1: the flux at the wall.} We claim: \emph{for every $\epsilon$ there are $\delta(\epsilon)$ and $C(\epsilon)$ such that $\delta\le\delta(\epsilon)$ implies}
\begin{equation}\label{eq:Gj}
j(t)\le\epsilon S+C(\epsilon)\,S'\qquad\text{for almost every }t\in J_i .
\end{equation}
The particles with $|v|>R$ or $|v_1|<\kappa$ contribute at most $C(R^{4-p}+\kappa^2)S$ to $j(t)$. We choose $R$ large and $\kappa$ small, such that this is at most $\frac\epsilon4S$. Let $k$ be so large that $(1-\alpha)^k\int|v_1|\ang v^{-p}\dd v\le\frac\epsilon4$. Now let $v_1=-a$ with $\kappa\le a\le R$ and $|v|\le R$. We follow the particle from $(t,0,v)$ back over at most $k$ flights, as if it were reflected by a mirror at each contact, and we stop at the time $t_{i-1}$ if this comes first. Each flight has the duration $2a$. We leave out the loss by collisions and get
\[
f(t,0,v)\le(1-\alpha)^kS\ang v^{-p}+S'\ang v^{-p}+\sum_{l=1}^kM_w(v)\,j(t-2la)+\int Q^+(f,f)(s,X(s),V(s))\dd s .
\]
Here $j=0$ at times that are not in $J_i$, and the last integral is over the at most $k$ flights. We multiply by $a$ and integrate over $v$. The first term gives at most $\frac\epsilon4S$ and the second one $CS'$. In the third one we integrate over $v_2$ and $v_3$ and use $s=2la$ in place of $a$. The sum over $l$ of the kernels $\frac s{4l^2}e^{-s^2/(8l^2)}$ is bounded. So by Lemma~\ref{lem:GN} the third term is at most $C\int j(s)\dd s\le C(1+kR)$, where the integral is over the times in $J_i$ between $t-2kR$ and $t$. In the last term the height $X(s)$ and the vertical velocity $V_1(s)$ depend only on $a$ and $s$, \emph{and not on $v_2$ and $v_3$.} So for fixed $a$ and $s$ we can integrate over $v_2$ and $v_3$ first. (The map $(t,a,s)\mapsto(s,X(s),V_1(s))$ has a Jacobian of the absolute value $a$, so that sets of measure zero do no harm for almost every $t$.) By \eqref{eq:Gsplit}, Lemma~\ref{lem:Gsquare} with $b=V_1(s)$ and \eqref{eq:GhF} the last term is at most
\[
C(\lambda,R,k)\,(1+\vartheta S)+C(\lambda,\vartheta,R,k)+C(R)\,k\,S\,\bigl(\lambda^{-1}+(R\,\delta)^{1/2}\bigr).
\]
We choose $\lambda$ large, then $\vartheta$ small and then $\delta$ small. This proves \eqref{eq:Gj}.

\emph{Step 2: large energies.} Let $e(x,v)=r\ge R_0$ and $t\in J_i$. We follow the path back to the last contact with the wall, or to the time $t_{i-1}$ if this comes later. This is a part $I$ of one flight, and $|I|\le2r$. Along it let $\mathsf y=r^pf$. Then \eqref{eq:G41} gives
\[
\mathsf y'\le\nu_f\bigl((1-\eta)S-\mathsf y\bigr)+C_pS\,h,\qquad h=\int_{\{e(X,w)\ge\eta r\}}|w_1-V_1|\,f\dd w .
\]
At the beginning of $I$ either $\mathsf y\le S'$, or by \eqref{eq:Gwall} $\mathsf y\le(1-\alpha)S+r^pM_w(V)\,j\le(1-\alpha)S+Cr^pe^{-r^2/2}S$, where $V$ is the velocity at the contact and $|V|^2=r^2-1$. So
\[
\mathsf y(t)\le\max\bigl\{S',\ (1-\alpha)S+Cr^pe^{-r^2/2}S,\ (1-\eta)S\bigr\}+C_pS\int_Ih\dd s .
\]
\emph{The last integral is the reason for Lemma~\ref{lem:Gfast}.} Let $r'$ be a rational number between $\frac12\eta r$ and $\eta r$. By Lemma~\ref{lem:Gflux} for $f\mathbf 1_{\{e\ge r'\}}$, \eqref{eq:Genergy} and Lemma~\ref{lem:Gfast} with $r'$ in place of $R$ and $L=4/\eta$ it is at most $C(r^{-2}+r^{-1/2}+\delta)$. (We take $R_0\ge2/\eta$. We use rational numbers $r'$, because the level $\eta r$ depends on the flight, and only countably many sets of measure zero may be left out.)

\emph{Step 3: bounded energies.} Let $e(x,v)=r\le R_0$, and let $I$ and $\mathsf y$ be as in Step 2. Now $|I|\le2R_0$. At the beginning of $I$ either $\mathsf y\le S'$ or $\mathsf y\le(1-\alpha)S+C\,j$, where $C$ does not depend on $R_0$, and we use \eqref{eq:Gj}. Along $I$ we use \eqref{eq:Gsplit}, and \eqref{eq:G41} for $F$. Since $\norm F_{p,x}\le S$ and $\nu_F\le\nu_f$,
\[
\mathsf y'\le\nu_f\bigl((1-\eta)S-\mathsf y\bigr)+C(\lambda,R_0)\bigl(1+\vartheta S+\vartheta^{-2}h_F\bigr)+C_pS\,h_F .
\]
With \eqref{eq:GhF} we get
\begin{multline*}
\mathsf y(t)\le\max\bigl\{S',\ (1-\alpha+C\epsilon)S+C(\epsilon)S',\ (1-\eta)S\bigr\}\\
+C(\lambda,R_0)\,\vartheta\,S+C(\lambda,\vartheta,R_0)+CS\bigl(\lambda^{-1}+(R_0\,\delta)^{1/2}\bigr).
\end{multline*}

\emph{The choice of the numbers.} Let $c_*=\min\{\alpha,\eta\}$. First we choose $\epsilon$ with $C\epsilon\le\frac14c_*$ in Step 3 and then $R_0$ so large that in Step 2 the terms with $r$ are at most $\frac14c_*S$. Then we choose $\lambda$ large, $\vartheta$ small and finally $\delta$ small, so small that it is sufficient for all three steps. (The numbers $\lambda$ and $\vartheta$ in Step 1 may be different ones.) In all cases $\mathsf y(t)\le(1-\frac12c_*)S+CS'$. We take the supremum over $t\in J_i$, $x$ and $v$. Since $S$ is finite, $S\le CS'$. This is \eqref{eq:Gstep}.\hfill\qed

\emph{Where $\alpha>0$ is used.} It gives Lemma~\ref{lem:GN}, and it makes the reflected part of the gas smaller by the factor $1-\alpha$ at each contact. So we need no lower bound for the loss by collisions. The constants in the theorem and in the estimates at the wall grow if $\alpha$ tends to zero, for example the one in our proof of Lemma~\ref{lem:GN} like $\alpha^{-1}$.

\section{The column may relax more slowly than every exponential}\label{sec:Gslow}
A fast particle meets the gas near the ground only at the beginning and at the end of a long flight. So it can keep its energy for a long time. \emph{This limits the rate of convergence, for $\alpha<1$ also if the datum has a Gaussian tail that is hotter than the wall.}
\begin{theorem}\label{thm:Gslow}
Let $f$ be the solution in Theorem~\ref{thm:Gbound}.
\begin{itemize}
\item[(i)] If $0<\alpha<1$ and $f_0(x,v)\ge c_0\exp(-\beta E(x,v))$ with $c_0>0$ and $0<\beta<1$, then there are $C'$ and $T$, depending on $f_0$, $c_0$ and $\beta$, with
\[
\iint|f(t)-M|\dd v\dd x\ge\exp\bigl(-C'\,t^{2/3}\bigr)\qquad(t\ge T).
\]
\item[(ii)] If $0<\alpha\le1$ and $f_0(x,v)\ge c_0\,e(x,v)^{-p'}$ with $c_0>0$ and $p'>7$ (then $p'\ge p$, because $\norm{f_0}_p$ is finite), then this integral is at least $c'\,t^{5-p'}$ for $t\ge T$, with $c'>0$ and $T$ depending on $f_0$, $c_0$ and $p'$.
\end{itemize}
\end{theorem}
In (i) the tail of the datum is hotter than the wall. For colder tails we claim no lower bound. In (ii) the condition $p'>7$ is no restriction, because the energy of the datum is finite. For $\alpha=1$ a particle forgets its velocity at each contact with the wall, and for data as in (i) the particles in the proof of (ii), compared with $M$ as in the proof of (i), give only the lower bound $\exp(-C't^2)$.
\begin{proof}
In this proof constants may depend on $f_0$, $c_0$, $\beta$ and $p'$. Let $S$ be the bound for $\norm{f(t)}_p$. We have
\[
\nu_f(t,x,v)\le S\int\frac{|v|+|w|}{(1+2x+|w|^2)^{p/2}}\dd w\le C\bigl(|v|\,(1+x)^{(3-p)/2}+(1+x)^{(4-p)/2}\bigr).
\]
\emph{The loss during a flight is bounded.} Consider a flight with the vertical speed $a\ge1$ at the wall and with $v_2^2+v_3^2\le a^2$. During its first half $X(s)\ge\frac12as$, where $s$ is the time since the contact, and the second half is symmetric. So the integral of $\nu_f$ over the flight is at most
\[
C\int_0^a\Bigl(a\,(1+as)^{(3-p)/2}+(1+as)^{(4-p)/2}\Bigr)\dd s\le C,
\]
because $p>5$ in the first term, and because the second one is at most $a^{-1}\int_0^\infty(1+z)^{(4-p)/2}\dd z$ with $p>6$. This holds for parts of a flight too. Now let $t>0$, let $(x,v)$ have the vertical speed $a=(v_1^2+2x)^{1/2}\ge1$ at the wall, and let $v_2^2+v_3^2\le a^2$. The path that ends in $(x,v)$ at the time $t$ has at most $1+\frac t{2a}$ contacts in $[0,t]$. At each of them the part $1-\alpha$ is reflected as by a mirror. So for $\alpha<1$ and almost every such $(x,v)$, and for $\alpha=1$ if the path has no contact in $[0,t]$,
\[
f(t,x,v)\ge e^{-C(1+t/a)}f_0(x_0,v_0),\qquad E(x_0,v_0)=E(x,v),
\]
where $(x_0,v_0)$ is the point at which the path begins.

(i) Let $L\ge1$ and $a^2\in[Lt^{2/3},2Lt^{2/3}]$, $v_2^2+v_3^2\le1$. So $E\ge\frac12Lt^{2/3}$ and $t/a\le L^{-1/2}t^{2/3}$, and
\[
\frac{M(x,v)}{f(t,x,v)}\le C\exp\Bigl(-(1-\beta)\tfrac L2\,t^{2/3}+CL^{-1/2}t^{2/3}+C\Bigr).
\]
If $L$ is large, this is at most $\frac12$ for $t\ge T$. Hence $f-M\ge\frac12f\ge c\exp(-C(L)\,t^{2/3})$ there, and the set of these $(x,v)$ has a measure of at least one for large $t$.

(ii) Let $t\ge1$, $a\in[\frac32t,2t]$, $v_1<a-t$ and $v_2^2+v_3^2\le t^2$. The last contact of these particles was at the time $t-(a-v_1)<0$. So they have not met the wall since the time zero, and $f(t,x,v)\ge c\,e(x,v)^{-p'}\ge ct^{-p'}$, while $M\le Ce^{-t^2}$. The set of these $(x,v)$ has at least the measure $ct^5$.
\end{proof}
\emph{In the norm $\norm\cdot_p$ itself $f(t)$ need not converge to $M$.} For example, let $f_0=c_0\,e(x,v)^{-p}$ for $v_2^2+v_3^2\le1$ and $f_0=0$ for the other $v$. Then the energy and $H_0$ are finite for every $p>6$. As in (ii) $e^pf(t)\ge c$ for almost all $(x,v)$ with $a\ge t+1$, $v_1<a-t$ and $v_2^2+v_3^2\le1$, where $c$ does not depend on $t$, and $e^pM$ tends to zero for $a\to\infty$. So $\norm{f(t)-M}_p\ge c$ for all $t$.

\section{The column becomes isothermal}\label{sec:Glimit}
\begin{theorem}\label{thm:Glimit}
Let $f$ be the solution in Theorem~\ref{thm:Gbound}. Then $\norm{f(t)-M}_q\to0$ for $t\to\infty$ and every $q<p$. If $p>7$, then also $H(f(t)|M)\to0$.
\end{theorem}
So on every bounded interval of heights the temperature of the gas tends to the one of the wall, uniformly, and the density tends to the barometric formula. The distance to $M$ in $L^1$ on the whole column has lower bounds: for $0<\alpha<1$ and data whose tail is hotter than the wall it tends to zero more slowly than every exponential, and for data with a polynomial tail there is a polynomial lower bound for all $\alpha$ (Theorem~\ref{thm:Gslow}). These bounds come from particles at great heights. They say nothing about the rate at bounded heights. For $q=p$ the claim is not true for all data, as the example at the end of Section~\ref{sec:Gslow} shows. In this section $C$ may depend on $S=\sup_t\norm{f(t)}_p$ too. Let $d=f-M$, so that $|d|\le Ce^{-p}$. Let $j_M=\int_{\{v_1<0\}}|v_1|M(0,v)\dd v$. Since $M$ satisfies \eqref{eq:Gwall}, we have $M(0,v)=j_MM_w(v)$ and
\begin{equation}\label{eq:Ldwall}
\begin{gathered}
d(t,0,v)=(1-\alpha)\,d(t,0,\mathsf Rv)+\alpha M_w(v)\,(j(t)-j_M)\quad(v_1>0),\\
|j(t)-j_M|\le\int_{\{v_1<0\}}|v_1||d(t,0,v)|\dd v .
\end{gathered}
\end{equation}
On a flight the derivative of $d$ is $Q(f,f)$, because $M$ is constant there. Since $f\le Se^{-p}$, we have $N(I)\le C|I|$ for every time interval $I$, also without Lemma~\ref{lem:GN}. By \eqref{eq:GKN} and since the total dissipation is finite, we have for every fixed $T$
\begin{equation}\label{eq:LK}
\mathsf D([t,t+T])\to0,\qquad K([t,t+T])\to0\qquad(t\to\infty).
\end{equation}

\subsection{Convergence in the mean}
\begin{proposition}\label{prop:Lmean}
$\displaystyle\iint e\,|f(t)-M|\dd v\dd x\to0$ for $t\to\infty$.
\end{proposition}
\begin{proof}
Let $t_n\to\infty$ and $f_n(t,x,v)=f(t_n+t,x,v)$ for $0<t<1$. We show that a subsequence converges to $M$ in $L^1((0,1)\times(0,\infty)\times\R^3)$.

\emph{Step 1: in the falling frame there is no gravity.} Let
\[
z=x+\tfrac12t^2,\qquad\zeta=v+te_1,\qquad\hat f_n(t,z,\zeta)=f_n(t,x,v),\qquad\mathcal D=\{(t,z):0<t<1,\ z>\tfrac12t^2\}.
\]
Then $\partial_t\hat f_n+\zeta_1\partial_z\hat f_n=Q(\hat f_n,\hat f_n)$ in $\mathcal D\times\R^3$. By \eqref{eq:LK} the right side tends to zero in $L^1$. We follow Steps 1 to 3 in the proof of \cite[Proposition 5.1]{R1}. There one goes back along the free paths to the time zero, and here this may lead out of $\mathcal D$. So we take a smooth function $\chi(t,z)$ with compact support in $\mathcal D$. Then
\[
(\partial_t+\zeta_1\partial_z)(\chi\hat f_n)=\chi\,Q(\hat f_n,\hat f_n)+\hat f_n\,(\partial_t+\zeta_1\partial_z)\chi
\]
on the whole plane. For bounded $\zeta$ the right side is bounded in $L^2$, and velocity averaging \cite{GLPS} gives the compactness of the averages of $\chi\hat f_n$. Here $\chi$ is arbitrary, and so for a diagonal subsequence the averages of $\hat f_n$ converge strongly in $L^1$ on compact subsets of $\mathcal D$. Steps 2 and 3 of the proof do not use the transport. \emph{The gain term.} By the exchange of the velocities before and after a collision the integral of $Q^+(\hat f_n,\hat f_n)$ against a test function of $\zeta$ is the integral of $\hat f_n(\zeta)\hat f_n(\zeta_*)$ against a continuous function of $(\zeta,\zeta_*)$. On bounded sets we approximate this function by sums of products, and the tails of $\hat f_n$ are uniformly small. So this integral converges strongly, as a limit of sums of products of two averages. By \cite[Theorem 2.1]{BD} the functions $Q^+(\hat f_n,\hat f_n)(t,z,\cdot)$ stay in a bounded set of $H^1$ on each ball of velocities, and this set is relatively compact in $L^1$ of the ball. On such a set the identity is a uniform limit of operators of finite rank whose coefficients are integrals against test functions. \emph{These are averages of the gain term itself,} and we have just seen that they converge strongly. So the gain term converges strongly in $L^1$ on compact sets. \emph{The function $\hat f_n$.} The frequencies $\nu_{\hat f_n}$ converge strongly too, and $\hat f_n\,\nu_{\hat f_n}=Q^+(\hat f_n,\hat f_n)-Q(\hat f_n,\hat f_n)$, where the last term tends to zero in $L^1$. Where the limit of the density is positive, the limit of $\nu_{\hat f_n}$ is positive for every $\zeta$, and we can divide by it. Where it is zero, the density of $\hat f_n$ tends to zero. The bounds for large velocities are the same as in \cite{R1}, since $\ang\zeta\le Ce$ for $t<1$. So a subsequence of $\hat f_n$ converges in $L^1$ on compact subsets of $\mathcal D$ and almost everywhere to a function $\hat{\mathsf G}$, which solves $\partial_t\hat{\mathsf G}+\zeta_1\partial_z\hat{\mathsf G}=0$ and is for almost every $(t,z)\in\mathcal D$ a Maxwellian in $\zeta$ or zero. We have $f_n\le Se^{-p}$, and in the coordinates $(t,z,\zeta)$ this function is integrable over $\mathcal D\times\R^3$, since $p>5$. So the subsequence converges in $L^1$ on all of $\mathcal D\times\R^3$. So $\hat{\mathsf G}(t)$ has the mass $m$ for almost every $t$.

\emph{Step 2: rigidity.} \emph{The set $\mathcal D$ is open and convex.} So a free path between two of its points stays in it, and for $\beta\ne\gamma$ the image of $\mathcal D$ under the map $(t,z)\mapsto(z-\beta t,z-\gamma t)$ is open and convex too. The first part of the proof of the rigidity in \cite[Theorem 8.1]{G2}, before the entropy is used, needs only these two properties of the domain and that $\hat{\mathsf G}$ is not zero. (There the domain is a product of two intervals.) It shows that $\hat{\mathsf G}>0$ almost everywhere and that there are a Maxwellian $M'$ and $\varkappa\in\R$ with
\[
\hat{\mathsf G}(t,z,\zeta)=M'(\zeta)\,e^{\varkappa(z-t\zeta_1)} .
\]
We go back to $(t,x,v)$ and denote this function by $\mathsf G$. It is smooth, it solves \eqref{eq:G} with zero on the right side, and it is a Maxwellian in $v$ with a constant temperature $\vartheta$, with constant second and third components $\mathsf w_2$, $\mathsf w_3$ of the mean velocity, with a first component $\mathsf u(t)$ that does not depend on $x$, and with a density $\varrho(t,x)=\varrho(t,0)e^{\varkappa x}$. Since $\mathsf G\le Se^{-p}$, the density tends to zero for $x\to\infty$, and so $\varkappa<0$. Now $\partial_t\varrho+\partial_x(\varrho\,\mathsf u)=0$. We integrate this over $x>0$. The mass is constant, and so $\varrho(t,0)\,\mathsf u(t)=0$. \emph{Hence $\mathsf u=0$.} The equation of the momentum, $\partial_t(\varrho\,\mathsf u)+\partial_x(\varrho\,\mathsf u^2+\varrho\,\vartheta)+\varrho=0$, gives $\varkappa=-1/\vartheta$. So $\mathsf G$ does not depend on $t$, and with a constant $A>0$ and $\mathsf w=(0,\mathsf w_2,\mathsf w_3)$
\begin{equation}\label{eq:LG}
\mathsf G(x,v)=A\exp\Bigl(-\frac1\vartheta\Bigl(\frac{|v-\mathsf w|^2}2+x\Bigr)\Bigr).
\end{equation}
So far we have not used the diffuse part of the wall. The function $\mathsf G$ is constant on flights and even in $v_1$.

\emph{Step 3: the wall fixes the temperature.} Let $0<\kappa\le\frac14$, $R\ge1$ and $\mathcal V=\{v:v_1\ge\kappa,\ |v|\le R\}$. Let $v\in\mathcal V$, $\frac14<\tau<\frac34$ and $\frac\kappa4<s<\frac\kappa2$. A particle that comes to the wall at the time $\tau$ with the velocity $\mathsf Rv$ is at the time $\tau-s$ at the height $x_s=v_1s-\frac12s^2$ with the velocity $\mathsf Rv+se_1$. A particle that leaves the wall at the time $\tau$ with the velocity $v$ is at the time $\tau+s$ at the same height with the velocity $v-se_1$. So by \eqref{eq:Gwall}, with $j_n(\tau)=j(t_n+\tau)$,
\[
f_n(\tau+s,x_s,v-se_1)=(1-\alpha)\,f_n(\tau-s,x_s,\mathsf Rv+se_1)+\alpha M_w(v)\,j_n(\tau)+r_n ,
\]
where $|r_n|$ is at most the integral of $|Q(f_n,f_n)|$ over the two pieces of the path. (A flight lasts for the time $2v_1\ge2\kappa>s$. So $x_s>0$, there is no other contact, and the pieces before and after the contacts are disjoint.) If we exchange the time $\tau$ of the contact for the height at a fixed time, the measure $v_1\dd\tau\dd v$ on the wall becomes $\dd x\dd v$. So for each $s$ the integral of $v_1|r_n|$ over $\tau$ and $v$ is at most $K([t_n,t_n+1])$, which tends to zero. The maps that send $(\tau,s,v)$ to the time, the height and the velocity at these two points have a Jacobian of the absolute value $v_1\ge\kappa$. Hence we can insert the limit of $f_n$ in $L^1$, if we integrate over $s$ too. The function $\mathsf G$ has the value $\mathsf G(0,v)$ at all these points, and we get
\[
\alpha\int_{1/4}^{3/4}\int_{\mathcal V}\bigl|\mathsf G(0,v)-M_w(v)\,j_n(\tau)\bigr|\dd v\dd\tau\to0 .
\]
\emph{Since $\alpha>0$ and $j_n(\tau)$ does not depend on $v$, the function $\mathsf G(0,v)/M_w(v)$ is constant on $\mathcal V$.} This holds for all $\kappa$ and $R$. So $\vartheta=1$ and $\mathsf w=0$, and since the mass is $m$, we get $\mathsf G=M$.

\emph{Step 4: each time.} The limit does not depend on the subsequence. So the integral of $\norm{d(s)}_{L^1}$ over $s\in[t-1,t]$ tends to zero for $t\to\infty$. By \eqref{eq:Ldwall} and $\int_{\{v_1>0\}}v_1M_w\dd v=1$ the flux of $|d|$ that leaves the wall is at most the one that arrives. So $\norm{d(t)}_{L^1}\le\norm{d(s)}_{L^1}+K([s,t])$ for $s<t$. We take the mean over $s\in[t-1,t]$ and use \eqref{eq:LK}. Finally the integral of $e|d|$ over $\{e\ge r\}$ is at most $C\int_r^\infty\varrho^{1-p}\varrho^4\dd\varrho\le Cr^{6-p}$, because the set $\{e<\varrho\}$ has a measure of the order $\varrho^5$. Here we use that $p>6$.
\end{proof}

\subsection{Convergence in the weighted supremum norm}
\begin{lemma}\label{lem:Lgain}
For all $R\ge1$ and $\epsilon\in(0,1)$ there is $a$ such that for almost every flight with $e\le R$ and for each part $I\subset[a,\infty)$ of it
\[
\int_I\bigl(Q^+(f+M,|d|)+M\,\nu_{|d|}\bigr)\dd s\le\epsilon .
\]
\end{lemma}
\begin{proof}
We have $|I|\le2R$. After a change on a set of measure zero $f\le Se^{-p}$ everywhere, and so the integrals of $f+M$ over planes in $\R^3$ are at most $C$. So by Carleman's formula, as before \eqref{eq:Gsplit}, the function in the integral is at the point $(X,V)$ of the flight at most $C(R)\int(1+|V-w|^{-1})\,e(X,w)\,|d(s,X,w)|\dd w$. Let $\vartheta\in(0,1)$. Since $e|d|\le Ce^{1-p}$, the part with $|w_1-V_1|<\vartheta$ is at most $C(R)\,\vartheta$. In the other part $1+|V-w|^{-1}\le2\vartheta^{-2}|w_1-V_1|$. Now we use Lemma~\ref{lem:Gflux} for $F=e|d|$. Since $e$ is constant on flights, its source is at most $e|Q(f,f)|$. So the integral in the lemma is at most
\[
C(R)\,\vartheta+C(R)\,\vartheta^{-2}\Bigl(\sup_{s\ge a}\iint e|d(s)|\dd v\dd x+\int_I\!\iint e\,|Q(f,f)|\dd v\dd x\dd s\Bigr).
\]
The first term in the bracket tends to zero for $a\to\infty$ by Proposition~\ref{prop:Lmean}. In the second one the part with $e\le r$ is at most $r\,K(I)$ and tends to zero for each $r$ by \eqref{eq:LK}. The part with $e\ge r$ is at most $C(R)\,r^{5-p}$, because $|Q(f,f)|\le C(1+x)^{(3-p)/2}e^{1-p}$. We choose $\vartheta$ small, then $r$ large and then $a$ large.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:Glimit}]
Since $e^q|d|\le Cr^{q-p}$ for $e\ge r$, we have to show that for each $R$ the essential supremum of $|d(t,x,v)|$ over all $(x,v)$ with $e\le R$ tends to zero.

\emph{Back over $k$ contacts.} Because of $Q(M,M)=0$ we have $Q(f,f)=Q^+(f+M,d)-M\nu_d-\nu_fd$. So on a flight $|d|$ grows at most by the integral in Lemma~\ref{lem:Lgain}. Let $e(x,v)\le R$ and $k\ge1$. We follow the path that ends in $(x,v)$ at the time $t$ back over the last $k$ contacts, as if it were reflected by a mirror. This takes at most the time $2kR$. Let $s_1>s_2>\dots>s_k$ be the times of these contacts. The number $e$ does not change on the way, and before the last of these contacts $|d|\le Ce^{-p}$. With \eqref{eq:Ldwall} we get for large $t$, depending on $k$, $R$ and $\epsilon$,
\begin{equation}\label{eq:Lback}
|d(t,x,v)|\le C(1-\alpha)^k\,e(x,v)^{-p}+C\sum_{l=1}^k|j(s_l)-j_M|+k\,\epsilon .
\end{equation}
This holds for almost every $(x,v)$. For, the map that sends $(x,v)$ to the time $s$ and the velocity $v$ of the last contact carries $\dd x\dd v$ to $|v_1|\dd s\dd v$, and the map from one contact to the one before preserves this measure. So the path contains no exceptional flight, and exceptional times for $j$ do no harm. For the particles that arrive at the wall, $x=0$ and $v_1<0$, the same is true for almost every $(t,v)$ with respect to $|v_1|\dd t\dd v$.

\emph{The flux in the mean.} For every $T$ we claim that
\begin{equation}\label{eq:Ljmean}
\int_t^{t+T}|j-j_M|\dd\tau\to0\qquad(t\to\infty).
\end{equation}
Let $\kappa\in(0,\frac14]$. By \eqref{eq:Ldwall} it is enough to consider the particles that arrive at the wall with $|v_1|\ge\kappa$ and $|v|\le R$, since the others contribute at most $CT(\kappa^2+R^{4-p})$. We compare $d$ at the contact with $d$ at the time $s\in(\frac\kappa4,\frac\kappa2)$ before it, as in Step 3 above, and take the mean over $s$. So these particles contribute at most $C(\kappa,R)\int_{t-1}^{t+T}\norm d_{L^1}\dd\tau+K([t-1,t+T])$, and this tends to zero.

\emph{The flux at each time.} We use \eqref{eq:Lback} for $x=0$ and $v_1=-a$ with $\kappa\le a\le R$ and $|v|\le R$. (Here $e=\ang v\le2R$, and we write $2R$ in place of $R$ above.) Then $s_l=t-2la$. We multiply by $a$ and integrate over $v$. In the sum we keep the factor $M_w(v)$ from \eqref{eq:Ldwall}, and with the variable $s=2la$ in place of $a$ we get at most $C(k)\int_{t-2kR}^t|j-j_M|\dd s$. So for almost every large $t$
\[
|j(t)-j_M|\le C\bigl(\kappa^2+R^{4-p}+(1-\alpha)^k\bigr)+C(R)\,k\,\epsilon+C(k)\int_{t-2kR}^t|j-j_M|\dd s .
\]
We choose $\kappa$ small, then $R$ large, then $k$ large, then $\epsilon$ small and finally $t$ large. By \eqref{eq:Ljmean} the essential supremum of $|j-j_M|$ over all times after $t$ tends to zero.

\emph{Conclusion.} Now \eqref{eq:Lback} for almost all $(x,v)$ with $e\le R$ gives the first claim: we choose $k$ large, then $\epsilon$ small and then $t$ large. For the entropy we have $f\log\frac fM-f+M\le d^2/M$, and this tends to zero uniformly for $e\le r$. For $e\ge r$ the integrand is at most $Ce^{2-p}+M$, since $f\le Ce^{-p}$. If $p>7$, its integral over $\{e\ge r\}$ is at most $Cr^{7-p}$.
\end{proof}
\begin{remark}\label{rem:Lmirror}
\emph{An isolated column.} In this remark we leave the condition $\alpha>0$. Above a mirror, $\alpha=0$, we do not know whether the solution is bounded. Suppose that for some $p>7$ a solution is bounded in $\norm\cdot_p$ for all times. Then \eqref{eq:LK} and Steps 1 and 2 above hold. The mass, the energy and the second and third components of the momentum are constant in time. (For the energy consider the integral of $\min\{E,r\}f$. Only the collisions change it, and for $r\to\infty$ this change tends to zero, because $\iint E\,|Q(f,f)|\dd v\dd x$ is bounded.) These numbers converge along the subsequence, because $p>7$. So they determine $A$, $\vartheta$ and $\mathsf w$ in \eqref{eq:LG}: first $\mathsf w$ by the momentum, then $\vartheta$ by the energy per mass, which is $\frac12|\mathsf w|^2+\frac52\vartheta$, and then $A$ by the mass. Step 4 holds with $\mathsf G$ in place of $M$, and $f(t)$ tends to $\mathsf G$ in $L^1$. \emph{In this sense also an isolated column has the same temperature at all heights in the end, if its norm stays bounded.} The proof gives the convergence in $L^1$, and so the one of the density, the momentum and the energy in the mean over an interval of heights. It does not give the uniform convergence of the temperature. For the solution in Theorem~\ref{m:thm:Mmain} no bound of this kind is supposed, and its proof in Part~II is a different one.
\end{remark}

\section{The exact rate}\label{sec:Grate}
The lower bounds in Section~\ref{sec:Gslow} come from particles that have kept their energy since the time zero. Now we show that the whole disturbance does not decrease more slowly than this part, if the distance is measured with enough weight for large energies. Then the lower and the upper bound agree. For exponential tails the lower bound needs $\alpha<1$.
\begin{theorem}\label{thm:Grate}
Let $f$ be the solution in Theorem~\ref{thm:Gbound}, and let $6<q<p$.
\begin{itemize}
\item[(i)] There is $C'$, depending on $q$ and $f_0$ (and on $k$ below), such that for all $t\ge0$ and almost all $(x,v)$
\begin{equation}\label{eq:Rmain}
|f(t,x,v)-M(x,v)|\le C'\,e^{-q}\,(e+t)^{-(p-q)},\qquad e=e(x,v).
\end{equation}
So $\norm{f(t)-M}_q\le C'(1+t)^{-(p-q)}$, and for $1<k<p-5$
\[
\iint e^k\,|f(t)-M|\dd v\dd x\le C'\,(1+t)^{-(p-5-k)} .
\]
\item[(ii)] Let $f_0\ge c_0e^{-p}$ for $v_2^2+v_3^2\le1$ with $c_0>0$. Then $\norm{f(t)-M}_q\ge c'\,t^{-(p-q)}$ for $t\ge T$, with $c'>0$ and $T$ depending on $q$ and $f_0$. If $p>7$ and $f_0\ge c_0e^{-p}$ for all $v$, then for $0\le k<p-5$ also
\[
\iint e^k\,|f(t)-M|\dd v\dd x\ge c'\,t^{-(p-5-k)}\qquad(t\ge T).
\]
\end{itemize}
\end{theorem}
\emph{So for data with the tail $e^{-p}$ the rate in each norm $\norm\cdot_q$ with $6<q<p$ is known exactly, however large the disturbance is, and it does not depend on $\alpha$ or on the mass.} For $p>7$ and $k=2$ the theorem says that for data as in the second part of (ii) the energy, measured with $|f-M|$, comes to equilibrium exactly like $t^{-(p-7)}$. In the first part of (ii) the energy of the datum may be finite also for $6<p\le7$, because only a part of the velocities is used. If $f_0$ is bounded in $\norm\cdot_p$ for every $p$, then $f(t)$ tends to $M$ in every norm $\norm\cdot_q$ faster than each power of $t$. For exponential tails we know more.
\begin{theorem}\label{thm:Gexp}
Let $f$ be the solution in Theorem~\ref{thm:Gbound}, and let $0<\lambda<2$.
\begin{itemize}
\item[(i)] If $f_0\le C_0\exp(-b_0e^\lambda)$ with $b_0>0$, then there are $b>0$ and $C'$, depending on $\lambda$ and $f_0$, with
\[
|f(t,x,v)-M(x,v)|\le C'\exp\bigl(-b\,(e^\lambda+t^{\lambda/(1+\lambda)})\bigr)\]
for all $t\ge0$ and almost all $(x,v)$.
\item[(ii)] If $\alpha<1$ and $f_0\ge c_0\exp(-b_1e^\lambda)$ for $v_2^2+v_3^2\le1$ with $b_1,c_0>0$, then $\iint|f(t)-M|\dd v\dd x\ge\exp(-C't^{\lambda/(1+\lambda)})$ for $t\ge T$, with $C'$ and $T$ depending on $\lambda$ and $f_0$.
\end{itemize}
\end{theorem}
\emph{So for $\alpha<1$ and data with both bounds the exponent $\frac\lambda{1+\lambda}$ is exact, whatever the size of the disturbance is.} The upper bound (i) holds in $L^1$ too, by integration. A Gaussian tail, $f_0\le C_0e^{-\beta E}$ with any $\beta>0$, satisfies the condition for every $\lambda<2$. So then the distance in $L^1$ is at most $C'\exp(-bt^\gamma)$ for each $\gamma<\frac23$, with $b$ and $C'$ depending on $\gamma$, and by Theorem~\ref{thm:Gslow}(i) it is at least $\exp(-C't^{2/3})$, if $\alpha<1$ and the tail is hotter than the wall. In (i) the number $b$ may be much smaller than $b_0$. Why we need $q>6$, and therefore $k>1$, in Theorem~\ref{thm:Grate} is explained at the end of this section.

In this section $C$ and $c$ may depend on $q$, on $S=\sup_t\norm{f(t)}_p$ and on the numbers that are named, but not on $t$. Let $d=f-M$ as in Section~\ref{sec:Glimit}. We use Carleman's formula in the form \cite[(4.1)]{Zhu}
\begin{equation}\label{eq:RCarl}
Q^+(g,k)(v)=\frac1\pi\int\frac{g(v')}{|v-v'|}\int_{\mathsf E(v,v')}k(w')\dd\pi(w')\dd v' ,
\end{equation}
where $\mathsf E(v,v')$ is the plane through $v$ that is orthogonal to $v-v'$, and $\dd\pi$ is the element of the area on it. Let $w'\in\mathsf E(v,v')$, and let $z$ be the square of the distance of $w'$ from the point of this plane that is closest to $0$. The components of $v$ and $v'$ orthogonal to $v-v'$ are the same. So the square of the distance of the plane from $0$ is at least $|v|^2-|v'|^2$, and
\begin{equation}\label{eq:Rplane}
e(x,w')^2\ge e(x,v)^2-|v'|^2+z,\qquad\int_{\mathsf E(v,v')}\phi(z)\dd\pi=\pi\int_0^\infty\phi(z)\dd z
\end{equation}
for functions $\phi$ of $z$ only.

\subsection{Large energies}
Let $c_1\in(0,1)$ be a small number, which we choose below, $\tau(t)=1+c_1t$ and
\[
\omega(t,e)=e^q\,(e+\tau(t))^{p-q},\qquad A(t)=\sup_{0\le s\le t}\ \sup_{x,v}\ \omega(s,e(x,v))\,|d(s,x,v)| .
\]
These are essential suprema, and $d(0)=f_0-M$ is included with its own essential supremum over $(x,v)$. By Fubini's theorem and the continuity along the flights the same bounds hold at all times on almost every flight, and for the values at the wall. Since $\tau\le e+\tau\le2e\tau$, we have $e^q\tau^{p-q}\le\omega\le2^pe^p\,\tau^{p-q}$. So $A(t)$ is finite for each $t$. We show that it is bounded. \emph{The weight $\omega$ grows with time, but only slowly:} if $0\le t-s\le2r$ and $\varrho\ge\frac r2$, then
\begin{equation}\label{eq:Rslow}
\omega(t,\varrho)\le(1+4c_1)^{p-q}\,\omega(s,\varrho) .
\end{equation}
\begin{lemma}\label{lem:Rhigh}
There are $\delta_0\in(0,1)$, $c_1$, $R_0$ and $C$ such that for all $t\ge0$ and almost all $(x,v)$ with $e(x,v)\ge R_0$
\[
\omega(t,e(x,v))\,|d(t,x,v)|\le(1-\delta_0)\,A(t)+C .
\]
\end{lemma}
\begin{proof}
Let $r=e(x,v)$. We follow the path back to the last contact with the wall, or to the time zero if this comes later. This is a part $I=[t',t]$ of one flight, and $t-t'\le2r$. On $I$ the number $e$ is equal to $r$. Let $\eta\in(0,\frac14)$, and at the points of the flight let $g_{\mathrm s}=g\,\mathbf 1_{\{e(x,\cdot)\le\eta r\}}$ and $g_{\mathrm f}=g-g_{\mathrm s}$ for functions $g$ of the velocity. By the conservation of energy one of the two partners in $Q^+$ is fast, that is, $Q^+(f_{\mathrm s},f_{\mathrm s})=0$ at a velocity with $e=r$. \emph{We use this before we subtract $M$.} So
\[
Q^+(f,f)-Q^+(M,M)=2Q^+(f_{\mathrm s},d_{\mathrm f})+2Q^+(d_{\mathrm s},M_{\mathrm f})+Q^+(f_{\mathrm f}+M_{\mathrm f},d_{\mathrm f}),
\]
and since $\nu_ff-\nu_MM=\nu_fd+\nu_dM$, we have on the flight
\begin{equation}\label{eq:Rfour}
|d|'\le2Q^+(f_{\mathrm s},|d|_{\mathrm f})+2Q^+(|d|_{\mathrm s},M_{\mathrm f})+Q^+(f_{\mathrm f}+M_{\mathrm f},|d|_{\mathrm f})+M\,\nu_{|d|}-\nu_f\,|d| .
\end{equation}
Let $A=A(t)$, $A_1=(1+4c_1)^{p-q}A$ and $\omega_t=\omega(t,r)$. For $s\in I$ we have $|d(s,\cdot)|\le A/\omega(s,\cdot)$, and by \eqref{eq:Rslow} $|d(s,x,w)|\le A_1/\omega(t,e(x,w))$ if $e(x,w)\ge\frac r2$.

\emph{The first term is the important one.} It is zero unless $1+2x\le\eta^2r^2$. Then $|v|\ge(1-\eta)r$, and for $e(x,v')\le\eta r$ we have $|v-v'|\ge(1-2\eta)r$ and by \eqref{eq:Rplane} $e(x,w')^2\ge(1-\eta)^2(r^2+z)$. Since $\omega(t,\varrho)\ge(1-\eta)^p(\varrho'/r)^q\,\omega_t$ for $\varrho\ge(1-\eta)\varrho'$ and $\varrho'\ge r$, \eqref{eq:RCarl} gives with $\mathsf n_{\mathrm s}=\int f_{\mathrm s}\dd v'$
\[
2Q^+(f_{\mathrm s},|d|_{\mathrm f})\le\frac2\pi\cdot\frac{\mathsf n_{\mathrm s}}{(1-2\eta)r}\cdot\frac{A_1}{(1-\eta)^p\,\omega_t}\cdot\pi\int_0^\infty\Bigl(\frac{r^2}{r^2+z}\Bigr)^{q/2}\dd z=\frac{4}{q-2}\cdot\frac{r\,\mathsf n_{\mathrm s}}{(1-2\eta)(1-\eta)^p}\cdot\frac{A_1}{\omega_t} .
\]
On the other hand $\nu_f\ge\nu_{f_{\mathrm s}}\ge(1-2\eta)\,r\,\mathsf n_{\mathrm s}$. So the first term is at most $\kappa\,\nu_fA_1/\omega_t$ with
\[
\kappa=\frac4{(q-2)\,(1-2\eta)^{p+2}} .
\]
\emph{Since $q>6$, we have $\kappa<1$ for small $\eta$.} (For partners with the distribution $M$ the number $\frac4{q-2}$ is in \cite[Lemma 5.4]{R1}.) We fix such an $\eta$. The same density $f_{\mathrm s}$ of slow partners stands in the gain and in the loss. So it does not matter how many of them there are, and we need not know that $d$ is small.

\emph{The other terms.} In the second one $e(x,v')\le\eta r$, and so $e(x,w')^2=r^2+e(x,w)^2-e(x,v')^2\ge\frac{15}{16}r^2+|w|^2$. Hence $M(x,w')\le Ce^{-r^2/4}e^{-|w|^2/2}$. With $|d(s,\cdot)|\le A\,\tau(s)^{q-p}$ the second term is at most $CA\,\tau(s)^{q-p}\,r\,e^{-r^2/4}$. In the same way the fourth one is at most $CA\,\tau(s)^{q-p}\,r\,e^{-r^2/2}$, because $|d(s,\cdot)|\le Ae^{-q}\tau(s)^{q-p}$ and $q>4$. Now $\omega_t\le2^pr^p\,\tau(t)^{p-q}$ and $\tau(t)\le3r\,\tau(s)$. So these two terms are at most $CA\,r^{2p+1}e^{-r^2/4}/\omega_t$. In the third term both partners are fast. For $\varrho=e(x,w')\ge\eta r$ we have $r+\tau(t)\le3r+\tau(s)\le\frac3\eta(\varrho+\tau(s))$, and so $|d(s,x,w')|\le CA\,(r/\varrho)^q/\omega_t$ with a constant that depends on $\eta$. The integral of $(r/e(x,w'))^q$ over a plane and the set $\{e(x,w')\ge\eta r\}$ is at most $Cr^2$. Moreover $f+M\le Ce^{-p}$, and
\[
\int_{\{e(x,v')\ge\eta r\}}\frac{e(x,v')^{-p}}{|v-v'|}\dd v'\le C\,r^{-p}\,r^2+\frac1r\int_{\{e(x,v')\ge\eta r\}}e(x,v')^{-p}\dd v'\le C\,r^{2-p} ,
\]
where we considered $|v-v'|<r$ and $|v-v'|\ge r$ separately. So by \eqref{eq:RCarl} the third term is at most $CA\,r^{4-p}/\omega_t$. \emph{Two fast particles rarely meet.}

\emph{Along the flight.} Let $\mathsf y(s)=\omega_t\,|d|$ on the flight. Then
\[
\mathsf y'\le\nu_f\,(\kappa A_1-\mathsf y)+CA\,\bigl(r^{4-p}+r^{2p+1}e^{-r^2/4}\bigr).
\]
Since $|I|\le2r$ and $p>5$, we get $\mathsf y(t)\le\max\{\mathsf y(t'),\kappa A_1\}+CA\,r^{-c}$. If $t'=0$, then $t\le2r$ and $\omega_t\le Cr^p$, and so $\mathsf y(0)\le C$. If the path is at the wall at the time $t'$, then \eqref{eq:Ldwall} gives
\[
\mathsf y(t')\le(1-\alpha)A_1+C\,\omega_t\,e^{-r^2/2}\int|v_1|\,|d(t',0,v)|\dd v\le(1-\alpha)A_1+CA\,r^{2p}e^{-r^2/2} .
\]
Let $\delta_0$ be such that $\max\{\kappa,1-\alpha\}\le1-4\delta_0$. We choose $c_1$ so small that $(1-4\delta_0)(1+4c_1)^{p-q}\le1-3\delta_0$, and then $R_0$ so large that the other terms are at most $\delta_0A$ each.
\end{proof}

\subsection{Eternal solutions of the linearized equation}
For bounded energies we use compactness. Here we need $q>6$ again. For functions $g$, $k$ of the velocity let $2Q(g,k)=2Q^+(g,k)-\nu_gk-\nu_kg$. The linearized equation is
\begin{equation}\label{eq:Rlin}
\partial_tD+v_1\partial_xD-\partial_{v_1}D=2Q^+(M,D)-M\nu_D-\nu_MD
\end{equation}
with \eqref{eq:Gwall} for $D$. It is meant along the flights as before.
\begin{lemma}\label{lem:Rcompact}
Let $D_n$ be functions on $(-T_n,0)\times(0,\infty)\times\R^3$ with $T_n\to\infty$ and $|D_n|\le e^{-q}$. Let $D_n$ satisfy \eqref{eq:Gwall} and on the flights $D_n'=\mathcal G_n-\nu_{f_n}D_n$ with $\mathcal G_n=Q^+(f_n+M,D_n)-M\nu_{D_n}$, where $f_n\ge0$ and $\sup_{-T_n<t<0}\norm{f_n(t)-M}_q\to0$. Then a subsequence converges weakly-$*$ to a solution $D$ of \eqref{eq:Rlin} on $(-\infty,0)$ with \eqref{eq:Gwall}. If $D=0$, then for this subsequence and every $R$ the supremum of $|D_n(t,x,v)|$ over $-R<t<0$ and $e(x,v)\le R$ tends to zero.
\end{lemma}
\begin{proof}
\emph{The limit.} The functions $e^qD_n$ are bounded. So a subsequence converges weakly-$*$ on every bounded time interval, and we may suppose that the values at the wall for $v_1<0$ and $v_1>0$ do so too. We multiply the equations by smooth functions with compact support in $\{t<0,\ x\ge0\}$ and integrate by parts. All terms are linear in $D_n$, up to those with $f_n-M$, which tend to zero, and $e^{-q}$ controls the integrals over large velocities. So $D$ satisfies \eqref{eq:Rlin} in the sense of distributions. Since the right side of \eqref{eq:Rlin} is bounded, $D$ is absolutely continuous on almost every flight after a change on a set of measure zero, and by Green's formula its limits at the wall are the weak limits of the values of $D_n$ there. So $D$ satisfies \eqref{eq:Gwall}, and the flux $j_D$ of $D$ is the weak limit of the fluxes $j_n$ of $D_n$. The fluxes are defined with the sign of $D_n$.

\emph{Strong convergence of the gain terms and of the flux.} Let $T>0$, and let $\mathcal G$ be defined by $M$ and $D$. Suprema over $t$ are essential suprema. We claim that
\begin{equation}\label{eq:Rstrong}
\int_{-T}^0\!\iint e\,|\mathcal G_n-\mathcal G|\dd v\dd x\dd t\to0,\qquad\sup_{-T<t<0}|j_n(t)-j_D(t)|\to0 .
\end{equation}
In the falling frame, as in Step 1 in the proof of Proposition~\ref{prop:Lmean}, velocity averaging \cite{GLPS} shows that $\int D_n\psi(w)\dd w$ converges in $L^1$ on compact subsets of $\{x>0\}$ for every bounded function $\psi$ with bounded support. (In the falling frame $\psi$ becomes $\psi(\cdot-te_1)$. This is continuous in $t$ as a function with values in $L^1$, and so we may replace it by a function that is constant on short time intervals.) For fixed $(x,v)$ the number $2Q^+(M,D_n)-M\nu_{D_n}$ is the integral of $D_n(t,x,w)$ against a kernel that is at most $C(|v-w|^{-1}+\ang w)$ for bounded $v$. As an element of $L^1(\ang w^{-q}\dd w)$ it depends continuously on $(x,v)$. So on compact sets of $(x,v)$ we can approximate it uniformly in this space by finite sums of products of bounded functions of $(x,v)$ and functions $\psi(w)$ as above. The term $Q^+(f_n-M,D_n)$ tends to zero. So $\mathcal G_n$ converges to $\mathcal G$ in $L^1$ on compact subsets of $\{x>0\}$. As before Lemma~\ref{lem:Gsquare} we have $|\mathcal G_n|\le C(1+x)^{(3-q)/2}e^{1-q}$, and $e$ times this function is integrable, since $q>5$. This proves the first claim.

\emph{The flux at the wall is an integral of $D_n$ over the velocities only, and so the weak convergence does not say much about it.} We go back over many flights. Let $R\ge1$, $\kappa'\in(0,1)$ and $k\ge1$. The velocities with $|v|>R$ or $|v_1|<\kappa'$ contribute to $j_n$ at most $C(R^{4-q}+\kappa'^2)$. Let $v_1=-a$ with $\kappa'\le a\le R$ and $|v|\le R$, and let $-T<t<0$. Let $n$ be so large that $T_n\ge T+2kR$. We follow the particles that hit the wall at the time $t$ with the velocity $v$ back over $k$ flights, as if they were reflected by a mirror. At the time $t-2la-\sigma$ with $0\le l<k$ and $0<\sigma<2a$ they are at the height $a\sigma-\frac12\sigma^2$ and have the velocity $V_\sigma=(-a+\sigma,v_2,v_3)$. By \eqref{eq:Gwall} $D_n(t,0,v)$ is the sum of
\begin{gather*}
\sum_{l=1}^k\alpha(1-\alpha)^{l-1}\,\mathsf e_l\,M_w(v)\,j_n(t-2la),\qquad
\sum_{l=0}^{k-1}(1-\alpha)^l\int_0^{2a}\mathsf e_{l,\sigma}\,\mathcal G_n\bigl(t-2la-\sigma,a\sigma-\tfrac12\sigma^2,V_\sigma\bigr)\dd\sigma
\end{gather*}
and of a term whose absolute value is at most $C(1-\alpha)^k$. The numbers $\mathsf e_l,\mathsf e_{l,\sigma}\in[0,1]$ describe the loss by collisions. If we replace $\nu_{f_n}$ by $\nu_M$ in them, the error tends to zero uniformly, and then they do not depend on $t$. Now we multiply by $a$ and integrate over these $v$. In the first sum we use $2la$ as a variable in place of $a$ and get $\int K(\zeta)\,j_n(t-\zeta)\dd\zeta$ with a bounded function $K$ that has a bounded support. In the second sum we write $\mathcal G_n$, up to an error that tends to zero uniformly, as an integral of $D_n(\cdot,\cdot,w)$ against its kernel. The map $(a,\sigma)\mapsto(\zeta,y)=(2la+\sigma,a\sigma-\frac12\sigma^2)$ has the Jacobian $2l(a-\sigma)-\sigma$, which is zero only on a line, and each point has at most two preimages. So we get, as a finite sum, an integral $\iiint\mathcal K(\zeta,y,w)\,D_n(t-\zeta,y,w)\dd w\dd y\dd\zeta$, and $\mathcal K(\zeta,y,w)\ang w^{-q}$ is integrable. \emph{Here the collisions supply the integration over the velocity that is missing in the flux.} Both integrals converge for each $t$. They are equicontinuous in $t$, uniformly in $n$, because the translations of an integrable function are continuous in $L^1$. So they converge uniformly for $-T<t<0$. The function $D$ has the same representation. We let first $n\to\infty$, then $k\to\infty$ and then $\kappa'\to0$ and $R\to\infty$, and the second claim follows.

\emph{The case $D=0$.} Now $\mathcal G_n\to0$ and $j_n\to0$ in the sense of \eqref{eq:Rstrong}. Let $e(x,v)\le R$ and $k\ge1$. We follow the path that ends in $(x,v)$ at the time $t$ back over $k$ contacts, as if it were reflected by a mirror. Let $s_k$ be the time of the last one of them, so that $t-2kR\le s_k<t$. Then
\begin{equation}\label{eq:Rback}
|D_n(t,x,v)|\le C(1-\alpha)^k+C\,k\sup_{t-2kR<s<t}|j_n(s)|+\int_{s_k}^t|\mathcal G_n|\dd s ,
\end{equation}
for almost every $(x,v)$, as for \eqref{eq:Lback}. The last integral is along the path, and it does not become smaller if $s_k$ is replaced by $t-2kR$. The motion with reflections as by a mirror preserves $\dd x\dd v$. So for fixed $t$ the integral of the last term over $\{e\le R\}$ is at most the integral of $|\mathcal G_n|$ over $(t-2kR,t)\times(0,\infty)\times\R^3$. We let first $n\to\infty$ and then $k\to\infty$. Since $e^{1-q}$ is integrable over $x$ and $v$ for $q>6$, we get for every $T$
\begin{equation}\label{eq:RL1}
\sup_{-T<t<0}\ \iint e\,|D_n(t)|\dd v\dd x\to0 .
\end{equation}
\emph{At each point.} We claim that the last integral in \eqref{eq:Rback} tends to zero uniformly for almost all paths with $e\le R$ and $-R<t<0$, for each $k$. Between $s_k$ and $t$ the path consists of $k$ parts $I$ of flights, however slow the particle is. As in the proof of Lemma~\ref{lem:Lgain}, for $\vartheta\in(0,1)$ its part over $I$ is at most
\[
C(k,R)\,\vartheta+C(R)\,\vartheta^{-2}\int_I\int|w_1-V_1(s)|\,e\,|D_n|(s,X(s),w)\dd w\dd s .
\]
By Lemma~\ref{lem:Gflux} for $F=e\,|D_n|$ the double integral is at most twice the supremum in \eqref{eq:RL1} for a large $T$ plus the integral of $e\,(|\mathcal G_n|+\nu_{f_n}|D_n|)$ over $I\times(0,\infty)\times\R^3$. The part with $\mathcal G_n$ tends to zero by \eqref{eq:Rstrong}. In the other part $\nu_{f_n}\le C(1+x)^{(3-q)/2}e$. So for each $\varrho\ge1$ the energies $e\le\varrho$ contribute at most $C\varrho\int_I\iint e|D_n|$, and the energies $e\ge\varrho$ at most the integral of $C(1+x)^{(3-q)/2}e^{2-q}$ over $\{e\ge\varrho\}$ times $|I|$, which tends to zero for $\varrho\to\infty$. We let first $n\to\infty$, then $\varrho\to\infty$ and then $\vartheta\to0$. This proves the claim. In \eqref{eq:Rback} we let $n\to\infty$ and then $k\to\infty$.
\end{proof}
\begin{lemma}\label{lem:Reternal}
Let $D$ be a solution of \eqref{eq:Rlin} on $(-\infty,0)$ with \eqref{eq:Gwall}, $|D|\le e^{-q}$ and $\iint D(t)\dd v\dd x=0$ for almost every $t$. Then $D=0$.
\end{lemma}
\begin{proof}
\emph{Step 1: a Gaussian bound.} Let $\frac12<\beta<1$. We show $|D|\le Ce^{-\beta E}$. \emph{The solution has no beginning, and so it contains no particles that remember one.} For $\varrho\ge(q/\beta)^{1/2}$ let $\mathsf W=e^{\beta E}$ for $e\le\varrho$, and for $e\ge\varrho$ let $\mathsf W$ be the multiple of $e^q$ with the same value at $e=\varrho$. We consider $\mathsf W$ as a function of the number $e$. The function $\mathsf W(e)\,e^{-q}$ is nondecreasing for $e\ge(q/\beta)^{1/2}$, and so $e^{\beta e^2/2}/\mathsf W(e)$ is nondecreasing for all $e$. In particular $\mathsf W\le e^{\beta E}$. The function $\mathsf W$ is nondecreasing too. Hence for $r\ge(q/\beta)^{1/2}$
\begin{equation}\label{eq:RW}
\frac{\mathsf W(r)}{\mathsf W(\varrho')}\le\Bigl(\frac r{\varrho'}\Bigr)^q\quad(\varrho'\ge r),\qquad\frac{\mathsf W(r)}{\mathsf W(\varrho')}\le e^{\beta(r^2-\varrho'^2)/2}\quad(\varrho'<r).
\end{equation}
Let $\mathsf S=\sup\mathsf W|D|$, which is finite, because $\mathsf W\le C(\varrho)\,e^q$. We show that $\mathsf S\le C$ with $C$ independent of $\varrho$.

Let $e(x,v)=r$ and $w'\in\mathsf E(v,v')$. By \eqref{eq:Rplane} $e(x,w')^2\ge r^2-|v'|^2+z$, and $\mathsf W$ is nondecreasing. So for $z\ge|v'|^2$ the first inequality in \eqref{eq:RW} can be used with $\varrho'^2=r^2+(z-|v'|^2)$, and for $z<|v'|^2$ the quotient is at most $e^{\beta|v'|^2/2}$. Hence
\[
\int_{\mathsf E(v,v')}\frac{\mathsf W(r)}{\mathsf W(e(x,w'))}\dd\pi(w')\le\pi\Bigl(|v'|^2e^{\beta|v'|^2/2}+\frac{2r^2}{q-2}\Bigr),
\]
and by \eqref{eq:RCarl}
\[
\mathsf W(r)\,2Q^+(M,|D|)\le\mathsf S\int\frac{M(x,v')}{|v-v'|}\Bigl(2|v'|^2e^{\beta|v'|^2/2}+\frac{4r^2}{q-2}\Bigr)\dd v' .
\]
Let $n_M(x)=\int M(x,w)\dd w=me^{-x}$ be the density. We have $\nu_M(v)\ge|v|\,n_M(x)$, since the mean velocity is zero. Since $\beta<1$, the first part of the integral is at most $Cn_M(x)$. The integral of $M(x,v')/|v-v'|$ is at most $Cn_M(x)$, and for $|v|\to\infty$ it is $(1+o(1))\,n_M(x)/|v|$. Let $\kappa''$ be a number with $\frac4{q-2}<\kappa''<1$. If $|v|^2\ge(1-\eta)r^2$ with a small $\eta>0$, then for large $r$ the right side is at most $\kappa''\,\nu_M\,\mathsf S$. For the other $v$ we have $2x\ge\eta r^2-1$, and the right side is at most $Cr^2e^{-cr^2}\,\mathsf S$. Moreover $\mathsf W\,M\,\nu_{|D|}\le Cr\,e^{-(1-\beta)r^2/2}$. We follow the path back to the last contact with the wall. The flight lasts at most for the time $2r$, and there $\mathsf W|D|\le(1-\alpha)\mathsf S+C\,\mathsf W(r)\,e^{-r^2/2}\le(1-\alpha)\mathsf S+C$. So for $r\ge R_1$
\[
\mathsf W|D|\le\max\{(1-\alpha)\mathsf S+C,\ \kappa''\,\mathsf S\}+C\,r^3e^{-cr^2}\,\mathsf S+C\le(1-c)\,\mathsf S+C ,
\]
if $R_1$ is large, independently of $\varrho$. For $r\le R_1$ we have $\mathsf W|D|\le C(R_1)$. So $\mathsf S\le C$, and $\varrho\to\infty$ gives the claim.

\emph{Step 2: the quadratic entropy.} Let $D=Mh$. By Step 1 $M|h|^2\le Ce^{-(2\beta-1)E}$, and
\[
\mathsf Y(t)=\frac12\iint M\,h(t)^2\dd v\dd x
\]
is finite and bounded for $t<0$. Since $M$ is constant on flights, the derivative of $h$ along them is $-\mathcal L_xh$, where $M\mathcal L_xh=-2Q(M,Mh)$ at the height $x$. At the wall $M=j_MM_w$ with $j_M$ as in Section~\ref{sec:Glimit}. Let $\bar h(t)=\int_{\{v_1<0\}}|v_1|M_wh(t,0,v)\dd v$. Then $h(t,0,v)=(1-\alpha)h(t,0,\mathsf Rv)+\alpha\bar h(t)$ for $v_1>0$. The measure $|v_1|M_w\dd v$ on $\{v_1<0\}$ is a probability measure, and $|v_1|M|h|^2$ is integrable at the wall by Step 1, so that the sum over the contacts converges also for slow particles. Hence
\begin{equation}\label{eq:RY}
\mathsf Y'=-\iint M\,h\,\mathcal L_xh\dd v\dd x-\frac{\alpha(2-\alpha)}2\,j_M\int_{\{v_1<0\}}|v_1|M_w\,(h-\bar h)^2\dd v ,
\end{equation}
where
\[
\int M\,h\,\mathcal L_xh\dd v=\frac14\int|v-w|\,M\,M_*\,(h'+h'_*-h-h_*)^2\dd\sigma\dd w\dd v\ge0 .
\]
So $\mathsf Y$ is nonincreasing, and the integral of the right side of \eqref{eq:RY} over $(-\infty,0)$ converges.

\emph{Step 3: far back in time.} Let $s_n\to-\infty$ and $D^{(n)}(t)=D(s_n+t)$. Lemma~\ref{lem:Rcompact} holds with $f_n=M$. Let $D^\infty=Mh^\infty$ be the limit of a subsequence on $(-\infty,0)$. By Step 1 the functions $D^{(n)}$ are bounded in $L^2$ with the weight $e/M$ on bounded time intervals, and their values at the wall in $L^2$ with the weight $|v_1|/M_w$. So for a subsequence they converge weakly in these spaces too. There the two quadratic forms in \eqref{eq:RY} are continuous, and since they are not negative, they are lower semicontinuous for the weak convergence. Their integrals over $s_n+[-T,0]$ tend to zero for each $T$. Hence $\mathcal L_xh^\infty=0$, so that $h^\infty$ is constant on flights, and at the wall $h^\infty(t,0,v)=\bar h^\infty(t)$ for almost all $v$. A flight with the vertical speed $a$ at the wall connects the time $t$ with the time $t+2a$. So $\bar h^\infty(t)=\bar h^\infty(t+2a)$ for almost all $a>0$ and $t<-2a$, and $\bar h^\infty$ is constant. Every flight begins at the wall, and so $h^\infty$ is constant. The integral of $D^\infty$ is zero, and hence $D^\infty=0$. By Lemma~\ref{lem:Rcompact} $D^{(n)}(-1)\to0$ uniformly on $\{e\le R\}$ for each $R$, and with the bound of Step 1 we get $\mathsf Y(s_n-1)\to0$. Since $\mathsf Y$ is nonincreasing and not negative, $\mathsf Y=0$.
\end{proof}

\subsection{Bounded energies, and the proof of Theorem \ref{thm:Grate}}
\begin{lemma}\label{lem:Rlow}
For every $R\ge1$ and $\epsilon\in(0,1)$ there are $T\ge1$ and $t_1\ge0$ such that the following holds. Let $t\ge t_1+T$ and $B>0$, and let $\norm{d(s)}_q\le B$ for all $s\in[t-T,t]$. Then $|d(t,x,v)|\le\epsilon B$ for almost all $(x,v)$ with $e(x,v)\le R$.
\end{lemma}
\begin{proof}
Otherwise there are $R$ and $\epsilon$ and for each $n$ a time $t_n\ge2n$ and a number $B_n$ with $\norm{d(s)}_q\le B_n$ for $s\in[t_n-n,t_n]$, such that $|d(t_n,x,v)|>\epsilon B_n$ on a set of positive measure in $\{e\le R\}$. Let $D_n(t)=d(t_n+t)/B_n$ and $f_n(t)=f(t_n+t)$ for $-n\le t\le0$. As in the proof of Theorem~\ref{thm:Glimit} $Q(f,f)=Q^+(f+M,d)-M\nu_d-\nu_fd$. So these functions satisfy the hypotheses of Lemma~\ref{lem:Rcompact}, since $\norm{f(t)-M}_q\to0$ by Theorem~\ref{thm:Glimit}. The integral of $D_n(t)$ over $x$ and $v$ is zero, because $f$ and $M$ have the same mass, and this holds for the limit $D$ too, since $e^{-q}$ is integrable. By Lemma~\ref{lem:Reternal} $D=0$. Lemma~\ref{lem:Rcompact} gives a contradiction. (On almost every flight the solution is continuous in time. So the bound for $-R<t<0$ there holds at $t=0$ too.)
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:Grate}]
(i) We take $\delta_0$, $c_1$ and $R_0$ from Lemma~\ref{lem:Rhigh}. Let $T$ and $t_1$ be the numbers of Lemma~\ref{lem:Rlow} for $R=R_0$ and an $\epsilon$ that we choose now. Let $t_2\ge t_1+T$ be so large that $\tau(t)\le2\tau(t-T)$ for $t\ge t_2$. For these $t$ and $s\in[t-T,t]$ we have
\[
\norm{d(s)}_q\le A(t)\,\tau(s)^{q-p}\le2^p\,A(t)\,\tau(t)^{q-p} .
\]
So for $e=e(x,v)\le R_0$ Lemma~\ref{lem:Rlow} gives $\omega(t,e)\,|d(t,x,v)|\le2^pR_0^p\,\tau(t)^{p-q}\cdot\epsilon\,2^pA(t)\,\tau(t)^{q-p}=4^pR_0^p\,\epsilon\,A(t)$. We choose $\epsilon$ such that this is at most $\frac12A(t)$. For $t\le t_2$ we have $\omega\,|d|\le C(t_2)$. Together with Lemma~\ref{lem:Rhigh}, for all $t\ge0$ and almost all $(x,v)$
\[
\omega(t,e)\,|d(t,x,v)|\le\max\{1-\delta_0,\tfrac12\}\,A(t)+C(t_2) .
\]
The right side does not decrease in $t$. So $A(t)\le\max\{1-\delta_0,\frac12\}A(t)+C(t_2)$. \emph{Since $A(t)$ is finite, it is bounded by a number that does not depend on $t$.} This is \eqref{eq:Rmain}, because $e+\tau(t)\ge c_1(e+t)$.

The set $\{e<\varrho\}$ has a measure of the order $\varrho^5$. For $1<k<p-5$ we use \eqref{eq:Rmain} with a number $q'\in(6,5+k)$ in place of $q$. So the integral of $e^k|d|$ is at most
\[
C\int_1^\infty\varrho^{4+k-q'}(\varrho+t)^{q'-p}\dd\varrho\le C\,(1+t)^{5+k-p},
\]
because $4+k-q'>-1$ and $4+k-p<-1$.

(ii) This is as in the proof of Theorem~\ref{thm:Gslow}(ii). Let $t\ge1$, $a\in[\frac32t,2t]$, $v_1<a-t$ and $v_2^2+v_3^2\le1$. These particles have not met the wall since the time zero, and so $f(t,x,v)\ge c\,e^{-p}\ge ct^{-p}$ with $e\le Ct$ and $e\ge t$, while $M\le Ce^{-t^2}$. So $e^q|f-M|\ge c\,t^{q-p}$ there for large $t$. In the second case we take $v_2^2+v_3^2\le t^2$, and the measure of this set is at least $ct^5$.
\end{proof}
\begin{remark}
\emph{For $p>7$ the constant $C'$ in \eqref{eq:Rmain} depends only on $p$, $q$, $\alpha$, $m$ and $\norm{f_0}_p$,} and in the estimate of the moments also on $k$. These numbers bound $H_0$, and so also $S$. We used $f_0$ itself only in Lemma~\ref{lem:Rlow}, for $\norm{f(t)-M}_q\to0$. So it is enough that this convergence is uniform for all data with the mass $m$ and $\norm{f_0}_p\le P$. In the proof of Lemma~\ref{lem:Rlow} the solution may then depend on $n$.

Suppose that the convergence is not uniform. Then there are $\epsilon>0$, solutions $f^n$ with such data and times $t_n\to\infty$ with $\norm{f^n(t_n)-M}_q>\epsilon$. (a) We divide $[0,\frac12t_n]$ into intervals of equal length, such that their number and their length tend to infinity. The dissipation of $f^n$ on all of them together is at most $H_0$. So for one of them, $J_n$, it tends to zero. (b) All constants in Section~\ref{sec:Glimit} depend only on $S$ and on the numbers above. Each limit there needs a small dissipation only on a time interval before $t$, whose length depends on the accuracy and not on the solution. Such an interval at the end of $J_n$ lies in $J_n$ for large $n$. So the proofs of Proposition~\ref{prop:Lmean}, of Lemma~\ref{lem:Lgain} and of Theorem~\ref{thm:Glimit}, in this order and for $f^n$ in place of $f$, show that at the end of $J_n$ the norm $\norm{f^n-M}_{q'}$ tends to zero for every $q'<p$. Since $p>7$, the entropy $H(f^n|M)$ tends to zero there too. (c) \emph{The entropy does not increase.} So the whole dissipation of $f^n$ after $J_n$ tends to zero. The time from $J_n$ to $t_n$ is at least $\frac12t_n$. So the same proofs, now for the intervals before $t_n$, give $\norm{f^n(t_n)-M}_q\to0$. This is a contradiction.
\end{remark}

\subsection{Exponential tails}
In this subsection let $0<\lambda<2$, $q=7$ and $\theta=2^{(\lambda-2)/2}<1$. (The temperature of the wall is one here.) For $0\le u\le r$ we have $1-(1-\zeta)^{\lambda/2}\le\zeta$ with $\zeta=u^2/r^2$, and $r^\lambda\le u^\lambda+(r^2-u^2)^{\lambda/2}$. So
\begin{equation}\label{eq:Xsub}
r^\lambda-(r^2-u^2)^{\lambda/2}\le\min\{u^2r^{\lambda-2},\,u^\lambda\},\qquad r^\lambda-(r^2-u^2)^{\lambda/2}\le\theta\,u^\lambda\quad\text{if }u^2\le\tfrac12r^2 .
\end{equation}
\begin{proposition}\label{prop:Xtail}
Let $f_0\le C_0\exp(-b_0e^\lambda)$ with $b_0>0$. Then there are $b>0$ and $B$ with $f(t)\le B\exp(-be^\lambda)$ for all $t\ge0$.
\end{proposition}
\begin{proof}
\emph{The datum is bounded in $\norm\cdot_p$ for every $p$, and so is the solution, uniformly in time.} (For two values of $p$ the uniqueness for the smaller one shows that it is the same solution.) We choose $p\ge q$ so large that $N=p(1-\theta)$ satisfies $(N-2)(1-\frac\lambda2)\ge4$, and let $S=\sup_t\norm{f(t)}_p$. Let $R_0\ge1$ be a large number with $b=R_0^{-\lambda}\le\frac12b_0$. For $\varrho\ge R_0$ let
\[
\mathsf W(e)=e^q\exp\bigl(b\min\{e,\varrho\}^\lambda\bigr),\qquad\mathsf B(\varrho)=\sup_{t,x,v}\mathsf W(e(x,v))\,f(t,x,v) .
\]
This is finite, and it is a continuous function of $\varrho$, because $1\le\mathsf W_{\varrho'}/\mathsf W_\varrho\le\exp(b(\varrho'^\lambda-\varrho^\lambda))$ for $\varrho'\ge\varrho$, where the index shows the dependence on $\varrho$. For $e\le R_0$ the exponent in $\mathsf W$ is at most one. So
\begin{equation}\label{eq:Xlow}
\mathsf B(R_0)\le3S,\qquad\mathsf W f\le3S\quad\text{for }e(x,v)\le R_0 .
\end{equation}
We claim: \emph{there are $c\in(0,1)$ and $C$, which do not depend on $R_0$ and $\varrho$, with}
\begin{equation}\label{eq:Xboot}
\mathsf B\le(1-c)\,\mathsf B+C+C\,R_0^{-1}\,\mathsf B^{1+\theta}.
\end{equation}
Then let $\mathsf B_*=\frac2c(C+3S)$ and let $R_0$ be so large that $CR_0^{-1}\mathsf B_*^\theta\le\frac c4$. If $\mathsf B(\varrho)=\mathsf B_*$ for some $\varrho$, then \eqref{eq:Xboot} gives $c\,\mathsf B_*\le\frac c2\mathsf B_*+\frac c4\mathsf B_*$, which is false. Since $\mathsf B(R_0)<\mathsf B_*$ and $\mathsf B$ is continuous, $\mathsf B(\varrho)<\mathsf B_*$ for all $\varrho$, and $\varrho\to\infty$ gives the proposition. \emph{We go up in the energy and not in the time, and so we do not need a time in which the bound is known already.}

\emph{Proof of} \eqref{eq:Xboot}. In this proof $e$ without arguments is the function $e(x,v)$, and in $e^{\eta^2}$ and similar expressions it is the number. Let $r=e(x,v)\ge R_0$. We follow the path back over the part $I$ of one flight, $|I|\le2r$, as in the proof of Lemma~\ref{lem:Rhigh}. Let $\eta\in(0,\frac14)$, and now let the slow partners be those with
\[
e(x,\cdot)\le r_{\mathrm s}=\eta\,R_0^{\lambda/2}\,r^{1-\lambda/2}\le\eta\,r,\qquad\text{so that}\quad b\,r_{\mathrm s}^2\,r^{\lambda-2}=\eta^2 .
\]
Then $Q^+(f,f)=2Q^+(f_{\mathrm s},f_{\mathrm f})+Q^+(f_{\mathrm f},f_{\mathrm f})$ at $(x,v)$. Let $w'\in\mathsf E(v,v')$. If the partner $v'$ is slow, then \eqref{eq:Rplane} and \eqref{eq:Xsub} give
\[
\frac{\mathsf W(r)}{\mathsf W(e(x,w'))}\le\Bigl(\frac r{e(x,w')}\Bigr)^qe^{\eta^2}\le\frac{e^{\eta^2}}{(1-\eta)^q}\Bigl(\frac{r^2}{r^2+z}\Bigr)^{q/2} .
\]
So as in the proof of Lemma~\ref{lem:Rhigh} we have $\mathsf W(r)\,2Q^+(f_{\mathrm s},f_{\mathrm f})\le\kappa\,\nu_f\,\mathsf B$ with
\[
\kappa=\frac{4\,e^{\eta^2}}{(q-2)(1-2\eta)^{q+2}} ,
\]
and since $q=7$, this is less than one for a small $\eta$, which we fix.

If both partners are fast, then by symmetry we may suppose that $e(x,w')\ge e(x,v')=u$, and we take twice this part. By the conservation of energy $u^2+e(x,w')^2\ge r^2$. We claim that
\[
\min\{r,\varrho\}^\lambda-\min\{e(x,w'),\varrho\}^\lambda\le\theta\,\min\{u,\varrho\}^\lambda .
\]
The left side is not positive, if $e(x,w')\ge\min\{r,\varrho\}$. Otherwise $u\le e(x,w')<\varrho$, and the left side is at most $r^\lambda-e(x,w')^\lambda$. For $u^2\le\frac12r^2$ we use \eqref{eq:Xsub}. For $u^2>\frac12r^2$ it is at most $(1-2^{-\lambda/2})r^\lambda\le(2^{\lambda/2}-1)u^\lambda\le\theta u^\lambda$, since $e(x,w')\ge u$ and $2^{\lambda/2}\le2$. Now $f(v')\le Su^{-p}$ and $f(v')\exp(b\min\{u,\varrho\}^\lambda)\le\mathsf B$, and we use the first bound with the power $1-\theta$ and the second one with the power $\theta$. Hence
\[
\mathsf W(r)\,f(v')f(w')\le\Bigl(\frac r{e(x,w')}\Bigr)^q\mathsf B\,f(v')\,e^{\theta b\min\{u,\varrho\}^\lambda}\le\Bigl(\frac r{e(x,w')}\Bigr)^q\,\mathsf B^{1+\theta}\,S^{1-\theta}\,u^{-N} .
\]
Here $e(x,w')^2\ge\frac12r^2$, and so the integral of $(r/e(x,w'))^q$ over the plane is at most $Cr^2$. As in the proof of Lemma~\ref{lem:Rhigh} the integral of $e(x,v')^{-N}|v-v'|^{-1}$ over $\{e(x,v')>r_{\mathrm s}\}$ is at most $Cr_{\mathrm s}^{2-N}$. Since $r_{\mathrm s}\ge\eta r^{1-\lambda/2}$ and by the choice of $N$, the contribution to $\int_I\mathsf W(r)Q^+(f,f)\dd s$ is at most $C\,\mathsf B^{1+\theta}\,r^3\,r_{\mathrm s}^{2-N}\le CR_0^{-1}\,\mathsf B^{1+\theta}$.

At the beginning of $I$ we have either $t=0$ and $\mathsf Wf_0\le C_0e^q\exp(-\frac12b_0e^\lambda)\le C$, or the path is at the wall, and there $\mathsf Wf\le(1-\alpha)\mathsf B+\mathsf W(r)M_wj\le(1-\alpha)\mathsf B+C$, because $b\le1$, $\lambda<2$ and $j\le CS$. So $\mathsf Wf\le\max\{1-\alpha,\kappa\}\,\mathsf B+C+CR_0^{-1}\mathsf B^{1+\theta}$ for $r\ge R_0$, and with \eqref{eq:Xlow} this proves \eqref{eq:Xboot}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:Gexp}]
(i) Let $b\le1$ and $B$ be as in Proposition~\ref{prop:Xtail}, where we also suppose $M\le B\exp(-be^\lambda)$. We repeat the proof of Theorem~\ref{thm:Grate} with $q=7$ and another weight. Let $b'=\frac b8$, $c_1\in(0,1)$ and
\[
\Theta(t)=(1+c_1t)^{1/(1+\lambda)},\qquad\omega(t,e)=e^q\exp\bigl(b'\max\{e,\Theta(t)\}^\lambda\bigr),
\]
and let $A(t)$ be defined with this $\omega$. It is finite for each $t$. The derivative of $\Theta^\lambda$ is at most $c_1\Theta^{-1}$, and $\Theta$ matters only for $e<\Theta$. So for $0\le t-s\le2r$ and $\varrho\ge1$
\begin{equation}\label{eq:Xslow}
\omega(t,\varrho)\le e^{2c_1r/\varrho}\,\omega(s,\varrho),\qquad\Theta(t)^\lambda\le\Theta(s)^\lambda+2c_1r .
\end{equation}
\emph{Large energies.} Let $r=e(x,v)$, and let $\omega_t=\omega(t,r)$ and $I$ be as in the proof of Lemma~\ref{lem:Rhigh}. Now let the slow partners be those with $e(x,\cdot)\le r_{\mathrm s}=\eta\,r^{1-\lambda/2}$. The inequality \eqref{eq:Rfour} remains true. We go through its terms.

\emph{First term.} The function $\omega(t,e)e^{-q}$ is nondecreasing in $e$, and for slow $v'$ and $w'\in\mathsf E(v,v')$ the quotient $\omega_t/\omega(t,e(x,w'))$ is by \eqref{eq:Xsub} at most $(r/e(x,w'))^q\exp(b'r_{\mathrm s}^2r^{\lambda-2})\le(r/e(x,w'))^qe^{\eta^2}$. Since $e(x,w')\ge\frac r2$, \eqref{eq:Xslow} costs a factor $e^{4c_1}$. So this term is at most $\kappa\,e^{4c_1}\nu_fA/\omega_t$ with the number $\kappa$ of the last proof.

\emph{Third term.} Let $u=e(x,v')>r_{\mathrm s}$ and $\varrho=e(x,w')>r_{\mathrm s}$. Since $r^2\le u^2+\varrho^2$, the quotient $\omega_t/\omega(t,\varrho)$ is at most $(r/\varrho)^q\exp(b'u^\lambda)$. So $(f+M)(v')\,|d(s,x,w')|$ is at most
\[
\frac{CA}{\omega_t}\,\frac{r^q}{\varrho^q}\,\exp\bigl(-(b-b')u^\lambda+2c_1r/\varrho\bigr).
\]
If $\varrho\ge\frac r2$, then $2c_1r/\varrho\le4$. If $\varrho<\frac r2$, then $u\ge\frac r2$ and $2c_1r/\varrho\le\frac2\eta r^{\lambda/2}$. In both cases the exponential is at most $C\exp(-c\,r_{\mathrm s}^\lambda-cu^\lambda)$. The integrals of $\varrho^{-q}$ over a plane and of $\exp(-cu^\lambda)|v-v'|^{-1}$ over $v'$ are bounded. So the third term is at most $CA\,r^q\exp(-cr_{\mathrm s}^\lambda)/\omega_t$. Here $c$ and $C$ depend on $\eta$, $c_1$ and $b$, but not on the number $R_0$ of this proof, which we choose last. So the factor $|I|\le2r$ does no harm.

\emph{Second and fourth term.} There the function $M$ is at most $Ce^{-r^2/4}e^{-|w|^2/2}$ in the second term, as in the proof of Lemma~\ref{lem:Rhigh}, and at most $Ce^{-r^2/2}$ in the fourth one, and $|d(s,\cdot)|\le Ae^{-q}\exp(-b'\Theta(s)^\lambda)$, while $\omega_t\le r^q\exp(r^\lambda+b'\Theta(t)^\lambda)$. By \eqref{eq:Xslow} these terms are at most $CA\,r^{q+1}\exp(r^\lambda+2r-\frac14r^2)/\omega_t$.

\emph{The beginning of $I$.} At a contact $\omega_t|d|\le(1-\alpha)e^{4c_1}A+CA\,r^q\exp(r^\lambda+2r-\frac12r^2)$. If $I$ begins at the time zero, then $t\le2r$, $\Theta(t)^\lambda\le(3r)^{\lambda/(1+\lambda)}\le3r^\lambda$ and $\omega_t\le r^q\exp(4b'r^\lambda)$, and so $\omega_t|d(0)|\le C$. We choose first $\eta$, then $c_1$ and then $R_0$, and as in Lemma~\ref{lem:Rhigh} we get $\omega|d|\le(1-\delta_0)A(t)+C$ for $e\ge R_0$ with some $\delta_0>0$.

\emph{Bounded energies.} We use Lemma~\ref{lem:Rlow} for $R=R_0$, where $p$ is any number larger than $7$. For $s\in[t-T,t]$ we have $\norm{d(s)}_q\le A(t)\exp(-b'\Theta(t-T)^\lambda)$, and for large $t$ this is at most $3A(t)\exp(-b'\Theta(t)^\lambda)$, because the derivative of $\Theta^\lambda$ tends to zero. For $e\le R_0$ we have $\omega(t,e)\le C(R_0)\exp(b'\Theta(t)^\lambda)$. So for small $\epsilon$ and large $t$ we get $\omega|d|\le\frac12A(t)$ there. As before $A(t)$ is bounded. Since $\max\{e,\Theta\}^\lambda\ge\frac12(e^\lambda+\Theta^\lambda)$ and $\Theta(t)^\lambda\ge(c_1t)^{\lambda/(1+\lambda)}$, this proves (i).

(ii) We use the lower bound for $f(t,x,v)$ in the proof of Theorem~\ref{thm:Gslow}. Let $a$ be between $t^{1/(1+\lambda)}$ and $2t^{1/(1+\lambda)}$, and let $v_2^2+v_3^2\le1$. Then $\frac ta\le t^{\lambda/(1+\lambda)}$ and $e^\lambda\le Ct^{\lambda/(1+\lambda)}$. So $f(t,x,v)\ge\exp(-Ct^{\lambda/(1+\lambda)})$ for $t\ge T$, while $M\le C\exp(-\frac12t^{2/(1+\lambda)})$ is much smaller, since $\lambda<2$. The measure of the set of these $(x,v)$ is at least one for large $t$.
\end{proof}

\subsection{The condition \texorpdfstring{$q>6$}{q > 6}}\label{sec:Rsix}

For $5<q\le6$ the proof above does not work, because the number $\frac4{q-2}$ in the proof of Lemma~\ref{lem:Rhigh} is not less than one, and because we used in Lemma~\ref{lem:Rcompact} that $e^{1-q}$ is integrable. \emph{For these $q$ the answer depends on the wall and on the mass, and Part~III gives it:} there is a critical exponent $q_*<6$, and the bound in Theorem~\ref{thm:Grate}(i) holds for all $q$ with $\max\{5,q_*\}<q<p$ (Theorem~\ref{n:thm:Urate}(i)). The reason is a cascade. Here is a picture of it, which is not a part of a proof. Consider the particles that have not kept their energy. If a particle with a large energy hits a slow one, the energy is divided between the two, and both are fast in general. Their collisions with slow particles divide it further. Without the wall the energy is conserved in this cascade. The density $c\,e^{-6}$ belongs to a constant flux of energy to smaller and smaller energies, and for $q=6$ the number $\frac4{q-2}$ is one. The wall takes a part of the energy during each flight, and so $q_*<6$. In the time $t$ the particles with energies of the order $t^2$ make the first step, and they feed the cascade. If $q_*>5$, then the mass in the cascade is larger than the mass of the particles that have kept their energy, and for $p>7$ and data between two multiples of $e^{-p}$ the distance in $L^1$ is of the order $t^{-(p-q_*)}$. This happens for a heavy column.

\part{The isolated column}

\section{Setting of Part~II}\label{m:sec:column}
Part~II can be read without Part~I, and its symbols are defined again. As before $E$ is the energy of a particle. \emph{The function $e$ of Part~I does not occur here:} in the proof of Proposition~\ref{m:prop:Eenergy} $e$ is the mean energy of two colliding particles, and in Section~\ref{m:sec:Tail} $\mathsf e$ is the sum of their energies. Let $e_1=(1,0,0)$ and $\ang v=(1+|v|^2)^{1/2}$.
\subsection{The equation above a mirror}
Let $x>0$ be the height and $g>0$ the acceleration of gravity. We choose any number $\theta>0$ as the unit of the temperature and measure velocities in units of $\theta^{1/2}$, heights in units of $\theta/g$, times in units of $\theta^{1/2}/g$ and $f$ in units of $g\,\theta^{-5/2}$. Then the equation contains no parameter,
\begin{equation}\label{m:eq:G}
\partial_tf+v_1\partial_xf-\partial_{v_1}f=Q(f,f),\qquad t>0,\ x>0,\ v\in\R^3,
\end{equation}
\[
Q(f,f)=\int_{\R^3}\int_{\Sph}|v-w|\,(f'f'_*-ff_*)\dd\sigma\dd w,\qquad v'=\frac{v+w}2+\frac{|v-w|}2\sigma,\quad w'=\frac{v+w}2-\frac{|v-w|}2\sigma ,
\]
where $f_*=f(w)$, $f'=f(v')$, $f'_*=f(w')$, and $\dd\sigma$ is the uniform probability measure on $\Sph$. We write $Q(f,f)=Q^+(f,f)-f\nu_f$ with $\nu_f(v)=\int|v-w|f(w)\dd w$. The wall at $x=0$ is a perfect mirror. With $\mathsf Rv=(-v_1,v_2,v_3)$ this means $f(t,0,v)=f(t,0,\mathsf Rv)$. Let
\[
E(x,v)=\tfrac12|v|^2+x
\]
be the energy of a particle. Between two contacts with the mirror a particle that does not collide moves on a parabola. We call these pieces of its path \emph{flights}. The number $E$ is constant on them and does not change at a contact.

\emph{The isothermal states.} For $\vartheta>0$ and $\mathsf w=(0,\mathsf w_2,\mathsf w_3)$ the function
\begin{equation}\label{m:eq:LG}
\mathsf G(x,v)=\frac m{(2\pi)^{3/2}\vartheta^{5/2}}\exp\Bigl(-\frac1\vartheta\Bigl(\frac{|v-\mathsf w|^2}2+x\Bigr)\Bigr)
\end{equation}
is a stationary solution with the mass $m$. Its temperature is $\vartheta$ at all heights, and its energy is $m\,(\frac12|\mathsf w|^2+\frac52\vartheta)$.

\emph{Entropy and dissipation.} For functions $f\ge0$ and $M>0$ of $(x,v)$ let $H(f|M)=\iint(f\log\frac fM-f+M)\dd v\dd x$, and
\[
\mathfrak D(f)=\frac14\int|v-w|\,(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*}\dd\sigma\dd w\dd v .
\]
The integrand is zero if both products are zero, and infinite if only one of them is. For an interval $I$ of time let $\mathsf D(I)=\int_I\int\mathfrak D\dd x\dd t$. Let $\mathsf Z$ be a set of collisions $(v,w,\sigma)$ that does not change, up to a set of measure zero, if the velocities before and after the collision are exchanged. From $2(a-b)^2\le(a+b)(a-b)\log\frac ab$ and the Cauchy--Schwarz inequality we get
\begin{equation}\label{m:eq:GKN}
\int_{\mathsf Z}|v-w|\,|f'f'_*-ff_*|\dd\sigma\dd w\dd v\le2\Bigl(\int_{\mathsf Z}|v-w|\,ff_*\dd\sigma\dd w\dd v\;\mathfrak D(f)\Bigr)^{1/2},
\end{equation}
and the same with integrals over $x$ and $t$ in addition.

\subsection{The falling frame}\label{m:sec:Glimit}
Gravity accelerates all particles in the same way. So it disappears in a frame that falls with them. For $0<t<1$ let
\begin{equation}\label{m:eq:Iframe}
z=x+\tfrac12t^2,\qquad\zeta=v+te_1,\qquad\hat f(t,z,\zeta)=f(t,x,v),\qquad\mathcal D=\{(t,z):0<t<1,\ z>\tfrac12t^2\}.
\end{equation}
Then $\partial_t\hat f+\zeta_1\partial_z\hat f=Q(\hat f,\hat f)$ in $\mathcal D\times\R^3$. The mirror is at the boundary $z=\frac12t^2$ of $\mathcal D$, and \emph{$\mathcal D$ is convex.} The next lemma says which states move freely and have no dissipation. No bound for the function is supposed.
\begin{lemma}\label{m:lem:Irigid}
Let $\hat{\mathsf G}\ge0$ be a measurable function on $\mathcal D\times\R^3$ with $\partial_t\hat{\mathsf G}+\zeta_1\partial_z\hat{\mathsf G}=0$ in the sense of distributions. For almost all $(t,z)$ let $\hat{\mathsf G}(t,z,\cdot)$ be a Maxwellian or zero, and for almost all $t$ let the integral of $\hat{\mathsf G}(t)$ over $z$ and $\zeta$ be $m>0$. Then in the coordinates $(t,x,v)$ it is one of the functions \eqref{m:eq:LG}. In particular it does not depend on $t$.
\end{lemma}
\begin{proof}
\emph{It is positive.} For almost every $\zeta$ the function $\hat{\mathsf G}(t,z,\zeta)$ depends only on $z-t\zeta_1$, because a free path between two points of $\mathcal D$ stays in $\mathcal D$. We choose a time $t_0$ such that this can be used between $t_0$ and almost all other times, and such that $\hat{\mathsf G}(t_0,z_0,\cdot)$ is a Maxwellian for all $z_0$ in a set $Z$ of positive measure. Then for almost all $(t,z)\in\mathcal D$ we have $\hat{\mathsf G}(t,z,\zeta)=\hat{\mathsf G}(t_0,z-(t-t_0)\zeta_1,\zeta)>0$ for all $\zeta$ in a set of positive measure. So $\hat{\mathsf G}(t,z,\cdot)$ is not zero, and
\[
\log\hat{\mathsf G}=a+b\cdot\zeta-c|\zeta|^2
\]
with finite measurable functions $a$, $b$ and $c>0$ of $(t,z)$.

\emph{The temperature is constant.} We compare four values of $(\zeta_2,\zeta_3)$ in general position, that is, such that $1$, $\zeta_2$, $\zeta_3$ and $\zeta_2^2+\zeta_3^2$ are linearly independent on them. For almost every $\beta\in\R$ each of the functions $c$, $b_2$, $b_3$ and $a+\beta b_1-\beta^2c$ depends only on $z-\beta t$. Let $\beta<\gamma$ be two such numbers. The map $(t,z)\mapsto(y,y')=(z-\beta t,z-\gamma t)$ sends $\mathcal D$ to an open convex set $\Sigma$. On each rectangle in $\Sigma$ a function of $y$ that is equal to a function of $y'$ is constant, and any two points of $\Sigma$ are joined by a chain of overlapping rectangles. \emph{So $c$, $b_2$ and $b_3$ are constant.}

\emph{The other coefficients.} So $a+\beta b_1=B_\beta(z-\beta t)$ with a measurable function $B_\beta$ of one variable, for almost every $\beta$. Let $0<\mu<1$ be such that $(1-\mu)\beta+\mu\gamma$ is a number of this kind too, and call its function $B$. Then $B((1-\mu)y+\mu y')=(1-\mu)B_\beta(y)+\mu B_\gamma(y')$ for almost all $(y,y')\in\Sigma$. We replace $(y,y')$ by $(y+\mu k,\,y'-(1-\mu)k)$ with a small number $k$. The left side does not change, and so
\[
(1-\mu)\bigl(B_\beta(y+\mu k)-B_\beta(y)\bigr)=\mu\bigl(B_\gamma(y')-B_\gamma(y'-(1-\mu)k)\bigr).
\]
Hence on each rectangle whose closure lies in $\Sigma$ both sides are constant almost everywhere, for each small $k$. A measurable function with this property is affine, see the proof of \cite[Proposition 3.2]{G2}. So $B_\beta$ and $B_\gamma$ are affine, with the same slope $\varkappa$, first on rectangles and then everywhere, since $\Sigma$ is connected. Two values of $\beta$ give $b_1=\bar b-\varkappa t$ and $a=\bar a+\varkappa z$ with constants $\bar a$ and $\bar b$. So there is a Maxwellian $M'$ with
\[
\hat{\mathsf G}(t,z,\zeta)=M'(\zeta)\,e^{\varkappa(z-t\zeta_1)} .
\]

\emph{Back to the column.} In the coordinates $(t,x,v)$ this is a Maxwellian with a constant temperature $\vartheta$, with constant second and third components of the mean velocity, with a first component $\mathsf u(t)=\bar u-(1+\varkappa\vartheta)\,t$, where $\bar u$ is a constant, and with a density $\varrho(t,0)\,e^{\varkappa x}$. The mass is finite, and so $\varkappa<0$. It does not depend on $t$, and the integral of $\partial_t\varrho+\partial_x(\varrho\,\mathsf u)=0$ over $x>0$ gives $\varrho(t,0)\,\mathsf u(t)=0$. \emph{So $\mathsf u=0$ for all $t$.} Therefore $\bar u=0$ and $\varkappa=-1/\vartheta$, which is the barometric formula, and the mass gives the constant factor.
\end{proof}

\section{The isolated column: solutions for all times and their limits}\label{m:sec:Iso}
Now the wall is a perfect mirror. In the units of Section~\ref{m:sec:column}, with any number $\theta>0$ as unit of the temperature, we have
\begin{equation}\label{m:eq:Imirror}
\partial_tf+v_1\partial_xf-\partial_{v_1}f=Q(f,f)\quad(x>0),\qquad f(t,0,v)=f(t,0,\mathsf Rv)\quad(v_1>0).
\end{equation}
The gas exchanges no energy with anything. We suppose only that the datum has a finite mass $m>0$, a finite energy and a finite entropy,
\begin{equation}\label{m:eq:Idata}
f_0\ge0,\qquad\iint f_0\,\bigl(1+E+|\log f_0|\bigr)\dd v\dd x<\infty .
\end{equation}
In this section constants $C$ depend only on the mass $m$, on a bound for the energy and on a bound for $H_0=H(f_0|M)$ with $M=m\,(2\pi)^{-3/2}e^{-E}$.

\subsection{Collisions above a positive vertical energy}\label{m:sec:Icount}
Let $E_1(x,v)=\frac12v_1^2+x$ be the \emph{vertical energy.} It is constant on a flight and at a contact with the mirror. In a cold drop of gas near the ground one expects an enormous number of collisions, which we do not know how to bound by mass, energy and entropy (see the heuristic example after Lemma~\ref{lem:GN}). \emph{We show that only gas with very small vertical energies can do this:} collisions in which one of the four velocities has a vertical energy of at least $\kappa$ are at most $C\kappa^{-1/2}$ in a unit of time.

For the existence we need this for approximate equations too. So let $B=B(t,x,|v-w|)$ be a measurable function with
\begin{equation}\label{m:eq:IB}
0\le B\le|v-w|,\qquad Q_B(f,f)=\int_{\R^3}\int_{\Sph}B\,(f'f'_*-ff_*)\dd\sigma\dd w .
\end{equation}
For an interval $I$ of time and $\kappa\in(0,1]$ let $\mathsf Z_\kappa$ be the set of all $(x,v,w,\sigma)$ for which at least one of the numbers $E_1$ of $(x,v)$, $(x,w)$, $(x,v')$ and $(x,w')$ is at least $\kappa$, let $\mathsf X=ff_*$, $\mathsf X'=f'f'_*$ and
\[
N^\kappa=\int_I\int_{\mathsf Z_\kappa}B\,\mathsf X,\qquad K^\kappa=\int_I\int_{\mathsf Z_\kappa}B\,|\mathsf X'-\mathsf X|,\qquad\mathsf D=\frac14\int_I\int B\,(\mathsf X'-\mathsf X)\log\frac{\mathsf X'}{\mathsf X},
\]
where integrals without a measure are over $x$, $v$, $w$ and $\sigma$. The set $\mathsf Z_\kappa$ is symmetric under the exchange of the velocities before and after the collision. As for \eqref{m:eq:GKN}
\begin{equation}\label{m:eq:IKN}
K^\kappa\le2\,(N^\kappa\,\mathsf D)^{1/2} .
\end{equation}
\begin{lemma}\label{m:lem:Icount}
Let $f\ge0$ be a solution of \eqref{m:eq:Imirror} with $Q_B$ in place of $Q$ on $I$, with the mass $m$ and with an energy of at most $C$ at all times. Suppose that $f$ is bounded and that the integral of $B\,(1+|v|)\,\mathsf X$ over $I$ and all $(x,v,w,\sigma)$ is finite. Then for $0<\kappa\le1$
\[
N^\kappa\le C\kappa^{-1/2}\,(1+|I|+\mathsf D),\qquad C\text{ independent of }B .
\]
\end{lemma}
The assumption that $f$ is bounded and the finite integral are only used in a qualitative way.
\begin{proof}
The functions of $(x,v)$ in the next two steps are not continuous. We calculate along the paths: $f$ is absolutely continuous along almost every path, with a derivative that is integrable over $I$ and all paths, and a path with $E_1\ge\kappa$ has finitely many contacts and highest points on $I$. For almost every pair of paths the one with the larger $E_1$ passes the other one at most once between two such events, if $E_1\ge\kappa$ for it. \emph{Step 1: contacts and highest points.} The integral of $v_1f$ is at most $C$. Its derivative is $2\int_{\{v_1<0\}}v_1^2f(t,0,v)\dd v-m$. So the momentum that the mirror receives during $I$ is at most $C(1+|I|)$. A contact with $E_1\ge\kappa$ has $|v_1|\ge(2\kappa)^{1/2}$. Hence the number of these contacts, that is, the integral of $|v_1|f(t,0,v)\mathbf 1_{\{E_1\ge\kappa\}}$ over $I$ and $\{v_1<0\}$, is at most $C\kappa^{-1/2}(1+|I|)$. Now consider the integral of $\operatorname{sgn}(v_1)\,\mathbf 1_{\{E_1\ge\kappa\}}f$. It increases by two at each contact and decreases by two at each highest point of a flight, and collisions change it at most by $CK^\kappa$. So the number of the highest points with $E_1\ge\kappa$ is at most $C\kappa^{-1/2}(1+|I|)+CK^\kappa$.

\emph{Step 2: pairs, ordered by their vertical energy.} For a pair of particles let $(x,v)$ be the one with the larger vertical energy and $(y,w)$ the other one, and let
\[
\mathsf a=-\operatorname{sgn}(y-x)\,\operatorname{sgn}(v_1).
\]
\emph{Only the velocity of the higher particle occurs.} (Pairs with equal vertical energies form a set of measure zero.) Along two free paths $\mathsf a$ changes as follows.
\begin{itemize}
\item[--] If the two particles pass each other, then $|v_1|>|w_1|$ at this moment, and $\mathsf a$ jumps from $-1$ to $+1$, for both signs of $v_1$.
\item[--] At its highest point the higher particle is above the other one, $y<x$, and $\mathsf a$ jumps from $+1$ to $-1$.
\item[--] If the higher particle is at the mirror, then $y>x$, and $\mathsf a$ jumps from $+1$ to $-1$.
\item[--] If the lower particle is at the mirror or at its highest point, \emph{nothing happens}.
\end{itemize}
Let $\Phi$ be the integral of $\mathsf aff$ over all pairs whose larger vertical energy is at least $\kappa$. So $|\Phi|\le m^2$. What do the collisions do? Let $(v,w)\to(v',w')$ be a collision at the point $x$, and consider the pairs of these particles with a third one. If all four vertical energies are less than $\kappa$, then only third particles with a vertical energy of at least $\kappa$ count. They are the higher ones in all these pairs, $\mathsf a$ depends only on them and on the point $x$, and nothing changes. So the collisions contribute at most $CmK^\kappa$. Let $n^\kappa$ be the integral of $|v_1-w_1|\,ff_*$ over $I$, $x$ and all $v$ and $w$ with $\max\{E_1(x,v),E_1(x,w)\}\ge\kappa$. This is the number of the passings. With Step 1 we get
\begin{equation}\label{m:eq:In}
n^\kappa\le C\kappa^{-1/2}\,(1+|I|)+C\,K^\kappa .
\end{equation}

\emph{Step 3: all directions.} Let $N_a$ be the part of $N^\kappa$ in which $E_1(x,v)$ or $E_1(x,w)$ is at least $\kappa$. In the other part one of the velocities after the collision has this property. Where $\mathsf X\le2\mathsf X'$ there, we exchange the velocities and get at most $2N_a$. Where $\mathsf X>2\mathsf X'$, the integrand of $\mathsf D$ is at least $cB\,\mathsf X$. So $N^\kappa\le3N_a+C\,\mathsf D$.

The part of the sphere with $|\sigma_1|\ge\frac12$ has the measure $\frac12$, and there $|v_1'-w_1'|=|v-w||\sigma_1|\ge\frac12|v-w|$. With $V=\frac12(v+w)$ we have
\[
\max\{|v_1'|,|w_1'|\}=|V_1|+\tfrac12|v-w||\sigma_1|\ge|V_1|+\tfrac14|v_1-w_1|\ge\tfrac12\max\{|v_1|,|w_1|\} .
\]
So if $E_1(x,v)$ or $E_1(x,w)$ is at least $\kappa$, then one of the two numbers after the collision is at least $\frac14\kappa$. Therefore
\[
N_a\le4\int_I\int\frac B{|v-w|}\,|v_1'-w_1'|\,\mathsf X\;\mathbf 1_{\{\max\{E_1(x,v'),E_1(x,w')\}\ge\kappa/4\}}\le4\,n^{\kappa/4}+4\,K^{\kappa/4} .
\]
For the second inequality we have exchanged the velocities, written $\mathsf X'\le\mathsf X+|\mathsf X'-\mathsf X|$ and used $B\le|v-w|$ and $|v_1-w_1|\le|v-w|$.

\emph{Step 4: the end.} Together with \eqref{m:eq:In} and \eqref{m:eq:IKN}
\[
N^\kappa\le C\kappa^{-1/2}(1+|I|)+C\,\mathsf D+C\,\bigl(N^{\kappa/4}\,\mathsf D\bigr)^{1/2} .
\]
Let $\mathsf q=\kappa^{-1/2}(1+|I|+\mathsf D)$, $\mathsf n_j=N^{\kappa/4^j}$ and $\Theta=\sup_{j\ge0}\mathsf n_j/(4^j\mathsf q)$. This number is finite, because all $\mathsf n_j$ are at most the integral of $B\,\mathsf X$. The inequality for $\kappa/4^j$ in place of $\kappa$ gives $\mathsf n_j\le C2^j\mathsf q+C(\mathsf n_{j+1}\mathsf q)^{1/2}$. So $\Theta\le C+C\Theta^{1/2}$, and $\Theta\le C$. For $j=0$ this is the claim.
\end{proof}
\emph{Below $\kappa$ there is little gas.} The set $\{E_1<\kappa,\ E\le r\}$ has at most the measure $C\kappa^{3/2}r$. Let now also the entropy of $f$ relative to $M$ be bounded by a constant. (Lemma~\ref{m:lem:Icount} does not need this.) Then
\begin{equation}\label{m:eq:Ilow}
\iint_{\{E_1<\kappa\}}f\dd v\dd x\le\frac C{\log(1/\kappa)}\qquad(0<\kappa\le\tfrac12).
\end{equation}
(Take $r=\kappa^{-1/2}$ and use $\int_{\mathsf A}f\le C(1+H)/\log(1/|\mathsf A|)$ for sets $\mathsf A$ with a small measure.)

\subsection{Existence}\label{m:sec:Iexist}
A \emph{mild solution} of \eqref{m:eq:Imirror} on $[0,\infty)$ is a function $f\ge0$ in $C([0,\infty);L^1)$ such that for almost every path of a particle that is reflected by the mirror and does not collide $Q^+(f,f)$ and $f\,\nu_f$ are integrable along the path over each bounded time interval, and the increment of $f$ along the path between two times is the integral of $Q(f,f)$.
\begin{theorem}\label{m:thm:Iexist}
For every $f_0$ with \eqref{m:eq:Idata} there is a mild solution on $[0,\infty)$ with $f(0)=f_0$ and the following properties.
\begin{itemize}
\item[(i)] The mass and the integrals of $v_2f$ and $v_3f$ do not depend on $t$, and $\iint E\,f(t)\le\iint E\,f_0$.
\item[(ii)] $H(f(t)|M)+\mathsf D([0,t])\le H_0-\bigl(\iint E\,f_0-\iint E\,f(t)\bigr)\le H_0$ for all $t\ge0$.
\item[(iii)] For all $\kappa\in(0,1]$ and all bounded intervals $I$ we have $N^\kappa\le C\kappa^{-1/2}(1+|I|)$ with $B=|v-w|$. So $Q^+(f,f)$ and $f\,\nu_f$ are integrable over $I$ and $\{E_1\ge\kappa\}$, and $K^\kappa\le C\kappa^{-1/4}\bigl((1+|I|)\,\mathsf D(I)\bigr)^{1/2}$.
\end{itemize}
\end{theorem}
\emph{The new part is (iii).} The number of all collisions may be infinite. But on almost every free path the rate of the collisions is integrable over bounded time intervals, because $\int(1+|w|)f\dd w$ is integrable over bounded time intervals and the free flow preserves the measure.
\begin{proof}
\emph{No wall.} Let $f(t,-x,\mathsf Rv)=f(t,x,v)$. Then \eqref{m:eq:Imirror} becomes
\begin{equation}\label{m:eq:Iline}
\partial_tf+v_1\partial_xf-\operatorname{sgn}(x)\,\partial_{v_1}f=Q(f,f)\qquad(x\in\R),
\end{equation}
because $Q$ commutes with $\mathsf R$. The paths of the particles without collisions are the solutions of $\dot x=v_1$, $\dot v_1=-\operatorname{sgn}(x)$. They are unique (a particle at $x=0$ with $v_1=0$ stays there, and such points have the measure zero) and preserve the measure $\dd x\dd v$, and $E_1=\frac12v_1^2+|x|$ and $E=\frac12|v|^2+|x|$ are constant on them.

\emph{Approximation.} As in \cite{DL} let $f_{0,n}=\min\{f_0,n\}\,\mathbf 1_{\{E\le n\}}+\frac1ne^{-E}$, where $E=\frac12|v|^2+|x|$, also in the function $M$ from now on. The mass, the energy and the integral of $f_{0,n}\log f_{0,n}$ converge to the ones of $f_0$. Let
\[
B_n=\Bigl(1+\frac1n\int f\dd v\Bigr)^{-1}\min\{|v-w|,n\},
\]
and let $f_n$ be the solution of \eqref{m:eq:Iline} with $Q_{B_n}$. The map $f\mapsto Q_{B_n}(f,f)$ is Lipschitz continuous on the nonnegative functions in $L^1$, and $\norm{Q^+_{B_n}(f,f)}_{L^\infty}\le C(n)\norm f_{L^\infty}$. (For fixed $v$ and $\sigma$ one of the two maps $w\mapsto v'$ and $w\mapsto w'$ has a Jacobian of at least $\frac18$. We use the supremum of the other factor.) So $f_n$ exists for all times and is bounded on bounded time intervals, and $f_n\ge e^{-C(n)t}\,\frac1ne^{-E}$, because the loss frequency is at most $C(n)$. It conserves the mass, the horizontal momentum and the energy, and it is even. By the lower bound $|\log f_n|\le C(n,t)\,(1+E)$, and so $H(f_n(t)|M)+\mathsf D_n([0,t])=H(f_{0,n}|M)$, since the integral of $f_n\log M$ is constant. Moreover $\int B_n\,(1+|v|)\,\mathsf X\le n^2\iint(1+|v|)f_n\dd v\dd x$, because $n\int f_n\dd w\,(1+\frac1n\int f_n\dd w)^{-1}\le n^2$. \emph{So Lemma~\ref{m:lem:Icount} holds for $f_n$ on every bounded interval, with constants that do not depend on $n$.}

\emph{The limit.} The main idea is the one of DiPerna and Lions \cite{DL}. We write the proof in full, because the force jumps at $x=0$, and because with Lemma~\ref{m:lem:Icount} the limit satisfies the equation itself. Let $\mathsf S_t$ be the flow of the paths of \eqref{m:eq:Iline}. For a function $k(t,x,v)$ we write $k^\sharp(t,\cdot)=k(t,\mathsf S_t(\cdot))$. \emph{We only compose functions with this flow, which preserves the measure. So nothing special happens at $x=0$.} Let $I=[0,T]$. For $r>0$ the set $\{E\le r\}$ is invariant.

\emph{(a) Normalized equations.} For $0<\delta\le1$ let $\beta_\delta(s)=\frac1\delta\log(1+\delta s)$ and $Q^\pm_{n,\delta}=(1+\delta f_n)^{-1}\,Q^\pm_{B_n}(f_n,f_n)$. Along the paths
\begin{equation}\label{m:eq:Ibeta}
\beta_\delta(f_n)^\sharp(t)=\beta_\delta(f_{0,n})+\int_0^t\bigl(Q^+_{n,\delta}-Q^-_{n,\delta}\bigr)^\sharp\dd s .
\end{equation}
By the bounds for the entropy and the energy the functions $f_n$ are uniformly integrable on $I\times\R\times\R^3$. The functions $\varrho_n=\int(1+|v|)f_n\dd v$ are uniformly integrable on bounded sets of $(t,x)$, because the part with $|v|\ge L$ has at most the integral $C/L$. Let $\nu_n(t,x,v)=\int B_nf_n(w)\dd w\le(1+|v|)\,\varrho_n$. Where $\mathsf X'\ge L\mathsf X$ with $L\ge2$, we have $B_n\mathsf X'\le\frac8{\log L}\cdot\frac14B_n(\mathsf X'-\mathsf X)\log\frac{\mathsf X'}{\mathsf X}$. So for all $L\ge2$
\begin{equation}\label{m:eq:Igain}
Q^+_{B_n}(f_n,f_n)\le L\,f_n\,\nu_n+\frac8{\log L}\,\mathsf d_n,\qquad\mathsf d_n\ge0,\quad\int_I\iint\mathsf d_n\dd v\dd x\dd t\le C .
\end{equation}
\emph{For fixed $\delta$ and $r$ the functions $Q^\pm_{n,\delta}$ are uniformly integrable on $I\times\{E\le r\}$.} For the loss this is clear, since $Q^-_{n,\delta}\le\frac1\delta\nu_n\le\frac{C(r)}\delta\varrho_n$. For the gain we use \eqref{m:eq:Igain}, where we first take $L$ large.

\emph{(b) Averages.} For $x>0$ we use the falling frame of Section~\ref{m:sec:Glimit}. In the coordinates $z=x+\frac12t^2$ and $\zeta=v+te_1$ the equation is the one without gravity, and for $x<0$ we take $x-\frac12t^2$ and $v-te_1$. By (a) and \cite{GLPS} the averages $\int\beta_\delta(f_n)\,\psi\dd v$ with continuous $\psi$ of compact support are compact in $L^1$ on compact sets of $(t,x)$ that do not meet $\{x=0\}$. (We cut off the right sides, which are uniformly integrable, at a large number. This changes the functions little in $L^1$, uniformly in $n$, and for bounded right sides the averages are compact in $L^2$. This is written out in Step 1 of the proof of Theorem~\ref{m:thm:Ilimit}.) (In the new coordinates $\psi$ depends on $t$ too. We divide the time into short intervals.) Since $0\le s-\beta_\delta(s)\le\delta Ks+s\,\mathbf 1_{\{s>K\}}$ for all $K>0$, the difference $f_n-\beta_\delta(f_n)$ is small in $L^1$ for small $\delta$, uniformly in $n$ and $t$. The functions $f_n$ are uniformly integrable, so thin strips around $x=0$ contribute little, and the part of $\varrho_n$ with $|v|\ge L$ is small. Therefore a subsequence converges weakly in $L^1(I\times\R\times\R^3)$ for all $T$ to a function $f\ge0$ that is even in the sense above, and \emph{for almost all $(t,x)$}
\begin{equation}\label{m:eq:Inarrow}
\int(1+|v|)\,\psi\,f_n\dd v\longrightarrow\int(1+|v|)\,\psi\,f\dd v\qquad\text{for all bounded continuous }\psi(v).
\end{equation}
Here $\psi=1$ is allowed, because $\varrho_n$ converges strongly in $L^1$ on bounded sets. (It is enough to consider $\psi=1$ and countably many $\psi$ that are dense in the continuous functions with compact support. So the exceptional set does not depend on $\psi$.) So for almost all $(t,x)$ no part of these measures escapes to large $|v|$. For these $(t,x)$ the measures $(1+|v|)(1+|w|)\,f_nf_{n*}\dd\sigma\dd w\dd v$ converge in the same sense, and $B_n\to|v-w|$ uniformly for bounded $v$ and $w$, because the densities converge to a finite number.

\emph{(c) Property (iii).} Up to a set of measure zero $\mathsf Z_\kappa$ is open. So for almost all $(t,x)$ the integral of $|v-w|\,ff_*$ over the $(v,w,\sigma)$ in $\mathsf Z_\kappa$ is at most the lower limit of the integrals of $B_nf_nf_{n*}$. Since $\mathsf D_n(I)\le C$, Lemma~\ref{m:lem:Icount} for $f_n$ and Fatou's lemma in $(t,x)$ give the bound for $N^\kappa$. The integral of $Q^+(f,f)$ over $\{E_1\ge\kappa\}$ is the one of $|v-w|\,ff_*$ over all collisions with $E_1(x,v')\ge\kappa$. \emph{So $Q^\pm(f,f)$ are integrable over $I\times\{E_1\ge\kappa\}$.}

\emph{(d) The limits of the normalized terms.} By (a) we may suppose that for all $\delta=1,\frac12,\frac13,\dots$ and all $r$ the functions $Q^\pm_{n,\delta}$ converge weakly in $L^1(I\times\{E\le r\})$ to functions $\mathsf Q^\pm_\delta\ge0$. These do not decrease if $\delta$ decreases. \emph{We claim that $\mathsf Q^\pm_\delta\to Q^\pm(f,f)$ almost everywhere for $\delta\to0$.} Let $\varrho=\int(1+|v|)f\dd v$, let $A>0$, and let $a(t,x)\ge0$ be bounded with a bounded support in $\{\varrho\le A\}$ and $\psi(v)\ge0$ continuous with a compact support. Let $\mathsf A_n=\{(t,x):\varrho_n\le2A\}$. By \eqref{m:eq:Inarrow} almost every point of $\{\varrho\le A\}$ is in $\mathsf A_n$ for all large $n$. We compare three integrals.
\begin{itemize}
\item[--] \emph{Without the normalization} $\iiint_{\mathsf A_n}a\,\psi\,Q^\pm_{B_n}(f_n,f_n)$ converges to $\iiint a\,\psi\,Q^\pm(f,f)$. For, the integral over $v$ is the one of $B_nf_nf_{n*}$ times the bounded continuous function $\psi(v)$ or $\int\psi(v')\dd\sigma$ of $(v,w)$. So it converges for almost all $(t,x)$ by (b), and on $\mathsf A_n$ it is at most $CA^2$.
\item[--] \emph{The normalization on $\mathsf A_n$} changes this integral by a number that tends to zero for $\delta\to0$, uniformly in $n$. The factor is $1-\frac1{1+\delta f_n}\le\min\{1,\delta f_n\}$. For the loss we have $\nu_n\le CA$ on the support, and $\iint f_n\min\{1,\delta f_n\}\dd v\dd x$ is small uniformly in $n$ and $t$. For the gain we use \eqref{m:eq:Igain} and take first $L$ large and then $\delta$ small.
\item[--] \emph{Outside of $\mathsf A_n$} the integral of $a\,\psi\,Q^\pm_{n,\delta}$ tends to zero for $n\to\infty$ and fixed $\delta$, by the uniform integrability in (a).
\end{itemize}
So $\iiint a\,\psi\,\mathsf Q^\pm_\delta$ converges to $\iiint a\,\psi\,Q^\pm(f,f)$ for $\delta\to0$. By monotone convergence the limit of $\mathsf Q^\pm_\delta$ is $Q^\pm(f,f)$ almost everywhere in $\{\varrho\le A\}\times\R^3$ for each $A$, and $\varrho$ is finite almost everywhere.

\emph{(e) The equation.} The flow preserves the measure, and so \eqref{m:eq:Ibeta} can be tested with bounded functions on $\{E\le r\}$ for each fixed $t$. Hence for every $t$ the functions $\beta_\delta(f_n)(t)$ converge weakly in $L^1(\{E\le r\})$ to a function $g_\delta(t)$ with
\[
g_\delta^\sharp(t)=\beta_\delta(f_0)+\int_0^t(\mathsf Q^+_\delta-\mathsf Q^-_\delta)^\sharp\dd s .
\]
By (c) and (d) and by dominated convergence $\mathsf Q^\pm_\delta\to Q^\pm(f,f)$ in $L^1(I\times\{E_1\ge\kappa,\ E\le r\})$ for $\delta\to0$, \emph{and this set of paths is invariant.} Since $f_n(t)-\beta_\delta(f_n)(t)$ is small in $L^1$ for small $\delta$, uniformly in $n$ and $t$, and since the energy is bounded, it follows that for every $t$ the functions $f_n(t)$ converge weakly in $L^1$. We denote the limit by $f(t)$ again. It is the limit of $g_\delta(t)$ in $L^1$ on $\{E\le r\}$, and
\[
f^\sharp(t)=f_0+\int_0^tQ(f,f)^\sharp\dd s\qquad(0\le t\le T)
\]
almost everywhere on $\{E_1\ge\kappa,\ E\le r\}$, where $Q^\pm(f,f)^\sharp$ are integrable over $I$ on almost every path. So $f$ is a mild solution. On these sets $f^\sharp$ is continuous in $t$ with values in $L^1$. The integrals of $f(t)$ over $\{E_1<\kappa\}$ and over $\{E>r\}$ are small for small $\kappa$ and large $r$, uniformly in $t$, by \eqref{m:eq:Ilow} for $f_n(t)$ and the bound for the energy. So $f^\sharp$ and $f$ are in $C([0,\infty);L^1)$.

\emph{Properties (i) and (ii).} (i) The bound for the energy gives the convergence of the integrals of $f_n(t)$, $v_2f_n(t)$ and $v_3f_n(t)$ for each $t$, and the inequality for the energy. (ii) For almost all $(t,x)$ the measures $B_n\mathsf X\dd\sigma\dd w\dd v$ and $B_n\mathsf X'\dd\sigma\dd w\dd v$ of $f_n$ converge by (b). The function $(a,a')\mapsto(a'-a)\log\frac{a'}a$ is convex and homogeneous of the degree one. So its integral is lower semicontinuous for this convergence, as in \cite{DL2}, and with Fatou's lemma $\mathsf D([0,t])\le\liminf\mathsf D_n([0,t])$. The entropy $\iint f(t)\log f(t)$ is lower semicontinuous too, because the energy is bounded. So $\iint f(t)\log f(t)+\mathsf D([0,t])\le\iint f_0\log f_0$, and the claim follows with $\log M=\log(m(2\pi)^{-3/2})-E$. The bound for $K^\kappa$ in (iii) is \eqref{m:eq:IKN} for $f$. \emph{The strong convergence of $f_n$ is not needed.}
\end{proof}
For $\kappa>1$ we have $N^\kappa\le N^1$. \emph{What is not claimed.} We do not know whether the solution is unique. In Section~\ref{m:sec:Eenergy} we show that its energy is constant.

\subsection{The energy is constant}\label{m:sec:Eenergy}
Theorem~\ref{m:thm:Iexist} says only that the energy is never larger than at the beginning. We show now that it is constant. The danger is that fast particles make each other faster and faster. If two particles with the relative velocity $u=v-w$ collide, then the integral of a function like $E\log E$ rises at most by $C|u|^2$. So we need a bound for the number of collisions with the weight $|u|^2$. For a gas on the whole line and for truncated kernels such a bound is due to Cercignani \cite{Cer92}. \emph{A collision of two particles with $v_1=w_1$ turns horizontal energy into vertical energy, and the vertical energy is bounded.} For the other pairs we use a weight that depends only on the mass above $x$. It is important that the two weights in the next proof, one for rising and one for falling particles, fit together at the mirror.

In this subsection $f\ge0$ is a bounded solution of \eqref{m:eq:Imirror} on $[0,T]$ with $Q_B$ in place of $Q$ and with a kernel \eqref{m:eq:IB}. It has the mass $m$ and the constant energy $\mathsf E$, and the integral of $B\,(1+|v|^2+|w|^2)\,ff_*$ over $x$, $v$, $w$, $\sigma$ and $t\in[0,T]$ is finite. All this holds for the approximate solutions $f_n$ in the proof of Theorem~\ref{m:thm:Iexist}.
\begin{lemma}\label{m:lem:Ecubic}
For $u=v-w$
\[
\int_0^T\!\int B\,|u|^2\,ff_*\dd\sigma\dd w\dd v\dd x\dd t\le128\,e^{16m}\bigl(\mathsf E+(2m\mathsf E)^{1/2}\,T\bigr).
\]
\end{lemma}
\begin{proof}
Let $\mathsf M(t,x)$ be the mass above $x$, that is, the integral of $f(t,y,w)$ over $y>x$ and all $w$. By the conservation of mass
\begin{equation}\label{m:eq:Emass}
(\partial_t+v_1\partial_x)\,\mathsf M(t,x)=\int(w_1-v_1)\,f(t,x,w)\dd w .
\end{equation}
\emph{The functional.} Let $z_\pm=\max\{\pm z,0\}$, $\omega_+=e^{-8\mathsf M}$, $\omega_-=e^{8\mathsf M-16m}$, and
\[
U(t)=\iint\bigl((v_1)_+^2\,\omega_++(v_1)_-^2\,\omega_-\bigr)f\dd v\dd x .
\]
Both weights lie between $e^{-16m}$ and $1$. So $0\le U\le2\mathsf E$. \emph{Contacts do not change $U$}, because at the mirror $\mathsf M=m$ and $\omega_+=\omega_-=e^{-8m}$. At the highest point of a flight $v_1=0$, and nothing jumps there either. Gravity changes $(v_1)_-^2$ in the good direction, and $(v_1)_+^2$ at the rate $-2(v_1)_+$. This costs at most $2\iint|v_1|f\le2(2m\mathsf E)^{1/2}$ in a unit of time.

\emph{Pairs.} The weights do not depend on $v$. So with \eqref{m:eq:Emass}, after an exchange of $v$ and $w$, the other terms of $\frac{\dd U}{\dd t}$ are the sum over both signs of
\begin{equation}\label{m:eq:Epair}
\frac12\int\omega_\pm\,ff_*\bigl[\pm8u_1\bigl(h_\pm(v_1)-h_\pm(w_1)\bigr)+B\,D_\pm\bigr]\dd w\dd v\dd x,\qquad h_\pm(z)=z_\pm^2,
\end{equation}
where $D_\pm$ is the mean of $h_\pm(v_1')+h_\pm(w_1')-h_\pm(v_1)-h_\pm(w_1)$ over $\sigma$. The first term in the bracket is not negative, since $h_+$ does not decrease and $h_-$ does not increase. Because of $B\le|u|$ the bracket is at least $B/|u|$ times the same bracket with $|u|$ in place of $B$. We claim that for $B=|u|$ both brackets are nonnegative and
\begin{equation}\label{m:eq:Ebracket}
\text{the sum of the two brackets is at least }\tfrac1{32}\,|u|^3 .
\end{equation}
Then $\frac{\dd U}{\dd t}\ge\frac1{64}e^{-16m}\int B|u|^2ff_*-2(2m\mathsf E)^{1/2}$, and the lemma follows.

\emph{Proof of \eqref{m:eq:Ebracket}.} Let $V_1=\frac12(v_1+w_1)$ and $G(z)=h_+(V_1+z)+h_+(V_1-z)$. This function is even and convex. Since $v_1'=V_1+\frac12|u|\sigma_1$, $w_1'=V_1-\frac12|u|\sigma_1$, and $|\sigma_1|$ is uniformly distributed on $[0,1]$, we have $D_+=\int_0^1G(\frac12|u|r)\dd r-G(\frac12u_1)$.

Let $|u|<4|u_1|$, and let $v_1>w_1$ without loss of generality. Then $D_+\ge G(0)-G(\frac12u_1)=2h_+(V_1)-h_+(v_1)-h_+(w_1)\ge-(h_+(v_1)-h_+(w_1))$, because $h_+$ does not decrease. So the first bracket is at least $4u_1(h_+(v_1)-h_+(w_1))\ge0$. The reflection $v_1\mapsto-v_1$ gives the same for the second one, and the sum is at least $4u_1(v_1|v_1|-w_1|w_1|)\ge2|u_1|^3\ge\frac1{32}|u|^3$.

Let $|u|\ge4|u_1|$. By Jensen's inequality $D_+\ge G(\frac14|u|)-G(\frac18|u|)\ge\frac18|u|\,G'(\frac18|u|)\ge0$. If $V_1\ge0$, then $G'(z)\ge2z$ for $z\ge0$, and the first bracket is at least $\frac1{32}|u|^3$. If $V_1\le0$, then this holds for the second one.

\emph{Why this calculation is allowed.} For $h_\pm$ we take first the functions that are equal to $z_\pm^2$ for $|z|\le N$ and are continued by the tangent lines for larger $|z|$. They are convex and monotone, so both brackets are nonnegative for them too, and in the limit $N\to\infty$ we use Fatou's lemma. Only the term with $f(t,x,v)f(t,x,w)$ from \eqref{m:eq:Emass} needs an argument. Let $J\in C^1(\R)$ be nondecreasing with $J=0$ on $(-\infty,-1]$, $J=1$ on $[1,\infty)$ and an even derivative. We replace $\mathsf M$ by $\mathsf M^\delta(t,x)=\iint J(\frac{y-x}\delta)f(t,y,w)\dd w\dd y$. (Near the mirror $\mathsf M^\delta<m$, and so $\omega_+\ge\omega_-$ there. A contact can now increase $U$, which is the good direction.) Then in place of $f(t,x,w)$ there is a mean over $|y-x|\le\delta$ with the weight $\frac1\delta J'(\frac{y-x}\delta)$, as in all means here, and the two weights in a pair differ at most by $C\omega(\delta)$, where $\omega(\delta)\to0$ is the largest mass in an interval of the length $4\delta$. Since $h_\pm(z)\le2N|z|$, this error is multiplied by at most $CN$ times the mean of $|u_1|(|v_1|+|w_1|)f(t,x,v)f(t,y,w)$ over $|y-x|\le\delta$. For fixed $N$ the integral of this over $t$ is bounded independently of $\delta$: differentiate the integral of $(J(\frac{y-x}\delta)-\frac12)\operatorname{sgn}(w_1-v_1)(|v_1|+|w_1|)f(t,x,v)f(t,y,w)$ over all pairs, and use that the integrals of $B(1+|v|)ff_*$ and of $v_1^2f(t,0,v)$ over $[0,T]$ are finite. (If $(x,v)$ is at the mirror, then the sign changes only for $|w_1|<|v_1|$.) The main term has two parts. The one from the transport is nonnegative, and Fatou's lemma gives the lower bound for $\delta\to0$. The one from the collisions converges by dominated convergence, because $h_\pm(z)\le2N|z|$ and the integral of $B(1+|v|)ff_*$ is finite.
\end{proof}
\begin{proposition}\label{m:prop:Eenergy}
Let $f$ be the solution that was constructed in the proof of Theorem~\ref{m:thm:Iexist} as a limit of the approximate solutions $f_n$. Then $\iint E\,f(t)\dd v\dd x=\iint E\,f_0\dd v\dd x$ for all $t\ge0$. More precisely, there is a convex function $\Phi\ge0$ on $[0,\infty)$ with $\Phi(E)/E\to\infty$ for $E\to\infty$, which depends only on $f_0$, and
\begin{equation}\label{m:eq:EPhi}
\iint\Phi(E)\,f(t)\dd v\dd x\le C\,(1+t)\qquad(t\ge0).
\end{equation}
\end{proposition}
\begin{proof}
The function $E\,f_0$ is integrable. So by a well-known argument of de la Vall\'ee-Poussin there is a function $\Phi\in C^2([0,\infty))$ with $\Phi(0)=\Phi'(0)=0$, $0\le\Phi''(E)\le(1+E)^{-1}$ and $\Phi'(E)\to\infty$, for which $\Phi(E)f_0$ is integrable. The integrals of $\Phi(E)f_{0,n}$ are bounded too.

\emph{One collision.} Let $e=\frac12(E(x,v)+E(x,w))$ and $V=\frac12(v+w)$. The energies after the collision are $e\pm z$ with $z=\frac12|u|\,V\cdot\sigma$, and $e=\frac12|V|^2+\frac18|u|^2+x$. Hence $|z|\le\frac12|u||V|\le e$. Since $\Phi$ is convex, the sum of its values before the collision is at least $2\Phi(e)$, and so it rises at most by
\[
\Phi(e+z)+\Phi(e-z)-2\Phi(e)=\int_0^{|z|}(|z|-r)\bigl(\Phi''(e+r)+\Phi''(e-r)\bigr)\dd r .
\]
Here $\Phi''(e+r)\le\frac1e$, and $(|z|-r)\,\Phi''(e-r)\le\frac{|z|-r}{e-r}\le\frac{|z|}e$. So the right side is at most $\frac32\,\frac{z^2}e\le\frac32\,\frac{|u|^2|V|^2}{4e}\le\frac34|u|^2$.

\emph{The sum.} The energy $E$ is constant on the paths and at contacts. So Lemma~\ref{m:lem:Ecubic} for $f_n$ gives $\iint\Phi(E)f_n(t)\le\iint\Phi(E)f_{0,n}+\frac38\int_0^t\int B_n|u|^2f_nf_{n*}\le C\,(1+t)$, with $C$ independent of $n$. (To apply this to the unbounded function $\Phi$, take first $\Phi''\mathbf 1_{\{E\le N\}}$ in place of $\Phi''$. For the function $\Phi$ that belongs to it $\Phi(E)$ grows linearly.) For every $t$ the functions $f_n(t)$ converge weakly in $L^1$ to $f(t)$. So \eqref{m:eq:EPhi} holds, the functions $E\,f_n(t)$ are uniformly integrable, and the energy of $f(t)$ is the limit of the energies of $f_n(t)$, that is, of the energies of $f_{0,n}$. This is the energy of $f_0$.
\end{proof}
\emph{Earlier work.} Cercignani \cite{Cer05} obtained weak solutions, in a new sense, with a constant energy for the equation in one space variable without a force. The bound in \eqref{m:eq:EPhi} grows with $t$. \emph{So we do not know yet whether a part of the energy escapes to infinite velocities for $t\to\infty$.}

\subsection{Convergence}\label{m:sec:Ilimit}
For $\vartheta>0$ let $M_\vartheta$ be the state \eqref{m:eq:LG} with the temperature $\vartheta$, with the mass $m$ and with $\mathsf w=(0,\mathsf w_2,\mathsf w_3)$, where $m\,\mathsf w_i$ are the horizontal components of the momentum of $f_0$. \emph{In these states the temperature is the same at all heights.}
\begin{theorem}\label{m:thm:Ilimit}
Let $f$ be a solution as in Theorem~\ref{m:thm:Iexist}. Then there are $0<\vartheta_0<\vartheta_1$, which depend only on the mass, the energy and the entropy of $f_0$, with
\[
\inf_{\vartheta_0\le\vartheta\le\vartheta_1}\norm{f(t)-M_\vartheta}_{L^1}\to0\qquad(t\to\infty).
\]
\end{theorem}
We use the following properties of $f$ from Theorem~\ref{m:thm:Iexist}. The mass and the horizontal components of the momentum are constant in time. By (ii) and the bound for the energy
\begin{equation}\label{m:eq:Ibounds}
\iint(1+E+|\log f(t)|)\,f(t)\dd v\dd x\le C\quad(t\ge0),\qquad\mathsf D([0,\infty))\le C .
\end{equation}
By (iii) $Q^\pm(f,f)$ are integrable over $I\times\{E_1\ge\kappa\}$ for all $\kappa>0$ and all bounded intervals $I$, and for $\kappa\le1$
\begin{equation}\label{m:eq:IK}
\int_I\iint_{\{E_1\ge\kappa\}}|Q(f,f)|\dd v\dd x\dd t\le K^\kappa\le C\kappa^{-1/4}\bigl((1+|I|)\,\mathsf D(I)\bigr)^{1/2} .
\end{equation}
Since the total dissipation is finite, \emph{this tends to zero if $I$ has a fixed length and moves to infinity.} The mass that is not controlled is small. For $\{E_1\le\kappa\}$ this is \eqref{m:eq:Ilow}, and for large energies
\begin{equation}\label{m:eq:Ihigh}
\iint_{\{E\ge R\}}f(t)\dd v\dd x\le\frac CR .
\end{equation}
\emph{So a cold drop may exist at all times, but it does no harm in $L^1$.}

\begin{lemma}\label{m:lem:Iclose}
For all $A\ge1$ and $\epsilon>0$ there is $\delta>0$ such that the following holds. Let $g(v)\ge0$ with $\int(1+|v|^2+|\log g|)\,g\dd v\le A$ and $\mathfrak D(g)\le\delta$. Then the distance in $L^1(\R^3)$ between $g$ and the set $\mathcal M_A$ is at most $\epsilon$, where $\mathcal M_A$ consists of the zero function and of all Maxwellians $M'$ with $\int(1+|v|^2)\,M'\dd v\le A$ and $\int M'\log M'\dd v\le A$.
\end{lemma}
\begin{proof}
Otherwise there are functions $g_n$ with the first property and $\mathfrak D(g_n)\to0$ that have a distance of more than $\epsilon$ from $\mathcal M_A$. The functions $\ang vg_n$ are uniformly integrable. So for a subsequence $g_n$ converges weakly in $L^1$ to a function $g$, also against continuous functions that grow at most like $\ang v$. In particular $\int g_n\dd v\to\int g\dd v$. If $g=0$, then $g_n\to0$ in $L^1$, a contradiction. Let $g\ne0$. As for \eqref{m:eq:GKN}
\[
\int|Q(g_n,g_n)|\dd v\le2\Bigl(\int|v-w|\,g_ng_{n*}\dd w\dd v\;\mathfrak D(g_n)\Bigr)^{1/2}\to0 .
\]
\emph{The gain terms are compact.} Let $k_n=\min\{g_n,B\}\,\mathbf 1_{\{|v|\le B\}}$. The integral of $\ang v(g_n-k_n)$ is small for large $B$, uniformly in $n$, and so is the difference of $Q^+(g_n,g_n)$ and $Q^+(k_n,k_n)$ in $L^1$. For fixed $B$ the functions $Q^+(k_n,k_n)$ are bounded in $H^1$ by \cite[Theorem 2.1]{BD}, and they are zero for $|v|\ge2B$. So they lie in a compact subset of $L^1$. Hence $Q^+(g_n,g_n)$ has a subsequence that converges in $L^1$. The functions $\nu_{g_n}$ are Lipschitz continuous with the constant $A$ and converge to $\nu_g$, uniformly on bounded sets, and $\nu_g$ has a positive lower bound on each bounded set, because it is continuous and positive. From $g_n\,\nu_{g_n}=Q^+(g_n,g_n)-Q(g_n,g_n)$ it follows that $g_n$ converges to $g$ in $L^1$ on bounded sets, and so in $L^1(\R^3)$. By Fatou's lemma $\mathfrak D(g)=0$, and so $gg_*=g'g'_*$ almost everywhere. Hence $g$ is a Maxwellian. For positive functions this is shown in \cite[Chapter 3]{CIP}. That $g$ may have zeros does no harm: the convolution of $g$ with a centered isotropic Gaussian satisfies the same equation, because the product of the two Gaussians does not change if the relative velocity is rotated, and it is smooth and positive. So it is a Maxwellian, and we let the variance of the Gaussian tend to zero. (See also \cite[p.~423]{Li}.) The function $z\log z$ is convex. So for every $\epsilon'>0$ the integral of $g\log g+\epsilon'|v|^2g$ is at most the lower limit of the same integrals for $g_n$, and with $\epsilon'\to0$ we get $g\in\mathcal M_A$. This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{m:thm:Ilimit}]
Let $t_n\to\infty$ and $f_n(t,x,v)=f(t_n+t,x,v)$ for $0\le t\le1$. It is enough to show that for a subsequence there is $\vartheta\in[\vartheta_0,\vartheta_1]$ with $f_n(1)\to M_\vartheta$ in $L^1$, because $t_n+1$ can be any sequence that tends to infinity.

\emph{Step 1: averages.} We use the coordinates $(t,z,\zeta)$ and the domain $\mathcal D$ in \eqref{m:eq:Iframe}, and $\hat f_n(t,z,\zeta)=f_n(t,x,v)$. Let $\psi(\zeta)$ be continuous with compact support. We claim that the averages $\int\hat f_n\psi\dd\zeta$ stay in a compact subset of $L^1$ on each compact subset of $\mathcal D$. Let $\chi(t,z)$ be smooth with compact support in $\mathcal D$. On this support $x$ has a positive lower bound $\kappa$. So $E_1\ge\kappa$ there, and by \eqref{m:eq:IK} $\chi\,Q(\hat f_n,\hat f_n)\to0$ in $L^1$. Hence
\[
(\partial_t+\zeta_1\partial_z)(\chi\hat f_n)=r_n+h_n,\qquad\norm{r_n}_{L^1}\to0,\qquad h_n=\hat f_n\,(\partial_t+\zeta_1\partial_z)\chi .
\]
By \eqref{m:eq:Ibounds} the functions $h_n$ are uniformly integrable for $|\zeta|\le R$, and we need only the $\zeta$ in the support of $\psi$. For $B\ge1$ let $h_n^B=h_n\,\mathbf 1_{\{|h_n|\le B\}}$, and let $u_n^B$ be the integral of $h_n^B$ along the free paths from the time zero on. Then the norm of $\chi\hat f_n-u_n^B$ in $L^1$, for these $\zeta$, is at most the one of $r_n+h_n-h_n^B$. This is as small as we like, if $B$ and then $n$ are large. For fixed $B$ the functions $u_n^B$ and $h_n^B$, restricted to $|\zeta|\le R$ and $0\le t\le1$, are bounded and have bounded supports, and by \cite{GLPS} the averages $\int u_n^B\psi\dd\zeta$ are compact in $L^2$. This proves the claim.

\emph{Step 2: strong convergence.} The functions $\mathfrak D(\hat f_n(t,z,\cdot))$ tend to zero in $L^1(\mathcal D)$, because the total dissipation is finite. Let $\epsilon>0$ and let $\mathcal K$ be a compact subset of $\mathcal D$. By \eqref{m:eq:Ibounds} there is $A$ such that for each $n$ the inequality $\int(1+|\zeta|^2+|\log\hat f_n|)\hat f_n\dd\zeta\le A$ holds for all $(t,z)\in\mathcal K$ outside of a set of at most the measure $\epsilon$. So by Lemma~\ref{m:lem:Iclose} for large $n$ the function $\hat f_n(t,z,\cdot)$ has at most the distance $\epsilon$ from $\mathcal M_A$, for all $(t,z)\in\mathcal K$ outside of a set of at most the measure $2\epsilon$. \emph{The set $\mathcal M_A$ is compact in $L^1(\R^3)$.} For, the density is at most $A$, and it tends to zero if the temperature tends to zero or to infinity or if the mean velocity tends to infinity, by the bounds for the entropy and for the energy. So there are finitely many continuous functions $\psi_1,\dots,\psi_J$ with compact support and $\eta>0$ such that for $M_1,M_2\in\mathcal M_A$
\[
\Bigl|\int(M_1-M_2)\,\psi_i\dd\zeta\Bigr|\le\eta\quad(1\le i\le J)\qquad\Longrightarrow\qquad\norm{M_1-M_2}_{L^1}\le\epsilon .
\]
By Step 1 the averages of a subsequence with $\psi_1,\dots,\psi_J$ converge in $L^1(\mathcal K)$, and so in measure. We may use a smaller number $\epsilon'$ in place of $\epsilon$ for the distance from $\mathcal M_A$, with $\epsilon'\sup|\psi_i|\le\frac\eta4$. So for large $n$ and $l$ in this subsequence the norm of $\hat f_n(t,z,\cdot)-\hat f_l(t,z,\cdot)$ in $L^1(\R^3)$ is at most $3\epsilon$ for all $(t,z)\in\mathcal K$ outside of a set whose measure is at most $5\epsilon$. Since the functions $\hat f_n$ are uniformly integrable, a diagonal subsequence is a Cauchy sequence in $L^1(\mathcal K\times\R^3)$ for every $\mathcal K$. By \eqref{m:eq:Ihigh} the mass at large energies is uniformly small, and so is the mass in a thin strip near the mirror, because the set $\{x\le\kappa,\ E\le R\}$ has at most the measure $C\kappa R^{3/2}$. The mass in the times $t\le\kappa$ and $t\ge1-\kappa$ is $2\kappa m$. So the subsequence converges in $L^1(\mathcal D\times\R^3)$ to a function $\hat{\mathsf G}$. For almost all $(t,z)$ it is a Maxwellian in $\zeta$ or zero, it has the mass $m$ for almost all $t$, and it satisfies $\partial_t\hat{\mathsf G}+\zeta_1\partial_z\hat{\mathsf G}=0$ in $\mathcal D$, because of \eqref{m:eq:IK}.

\emph{Step 3: rigidity.} By Lemma~\ref{m:lem:Irigid} $\mathsf G$ is one of the functions \eqref{m:eq:LG}. By \eqref{m:eq:Ibounds} the functions $|v|f_n$ are uniformly integrable. So $\mathsf G$ has the horizontal momentum of $f_0$, and $\mathsf G=M_\vartheta$. By Fatou's lemma the energy $m\,(\frac12|\mathsf w|^2+\frac52\vartheta)$ of $M_\vartheta$ is at most $C$. And $\iint M_\vartheta\log M_\vartheta\dd v\dd x$, which is $-\frac52m\log\vartheta$ up to a number that depends only on $m$, is at most $C$ by \eqref{m:eq:Ibounds} and the convexity of $z\log z$. This gives $\vartheta_1$ and $\vartheta_0$. We have shown
\begin{equation}\label{m:eq:Imean}
\int_0^1\norm{f(t_n+t)-M_\vartheta}_{L^1}\dd t\to0
\end{equation}
for the subsequence.

\emph{Step 4: at each time.} Let $\kappa>0$. The free motion with reflections at the mirror preserves the measure $\dd x\dd v$, the set $\{E_1\ge\kappa\}$ and the function $M_\vartheta$, and $f$ is a mild solution. So for $0\le t\le1$
\[
\iint_{\{E_1\ge\kappa\}}|f_n(1)-M_\vartheta|\dd v\dd x\le\iint_{\{E_1\ge\kappa\}}|f_n(t)-M_\vartheta|\dd v\dd x+K^\kappa ,
\]
where $K^\kappa$ belongs to the interval $[t_n,t_n+1]$. We take the mean over $t\in(0,1)$. By \eqref{m:eq:Imean} and \eqref{m:eq:IK} the right side tends to zero for $n\to\infty$. The part of the integral over $\{E_1\le\kappa\}$ is small for small $\kappa$, uniformly in $n$, by \eqref{m:eq:Ilow}. So $f_n(1)\to M_\vartheta$ in $L^1$.
\end{proof}
\emph{What the theorem says, and what is still missing.} After a long time the state of the gas is as near as we like to one of the states $M_\vartheta$. In each of these states the distribution of the velocities is the same at all heights, and only the density depends on the height. But the convergence in $L^1$ alone does not give the temperature. A part of the gas whose mass tends to zero could carry a fixed part of the energy to larger and larger velocities. Then $\vartheta$ would be smaller than the temperature that belongs to the energy of $f_0$, and it could change with $t$. \emph{In Section~\ref{m:sec:Tail} we show that this does not happen.} Theorem~\ref{m:thm:Ilimit} holds for every solution with the properties in Theorem~\ref{m:thm:Iexist}. From now on we use that $f$ is the limit of the approximate solutions $f_n$.

\section{The energy does not escape to infinity}\label{m:sec:Tail}
\subsection{The lemma on circles}\label{m:sec:Ttypes}
Collisions of two fast particles with nearly equal velocities change these velocities only a little. But they may turn a beam in such a way that its particles meet the ones of another beam. In this subsection we show that such a collision rarely follows a collision with a large relative velocity.

In this subsection $f\ge0$ is a bounded solution of \eqref{m:eq:Imirror} on $[0,T]$ with $Q_B$ in place of $Q$, where
\begin{equation}\label{m:eq:TB}
B(t,x,z)=b(t,x)\,\beta(z),\qquad 0\le b\le1,\qquad\beta\text{ does not decrease},\qquad0\le\beta(z)\le z\quad(z\ge0).
\end{equation}
The kernels in the proof of Theorem~\ref{m:thm:Iexist} are of this kind. Let $\nu(t,x,v)=b\int\beta(|v-w|)f(w)\dd w$. For a collision of $(x,v)$ and $(x,w)$ let
\[
\mathsf{e}=E(x,v)+E(x,w),\qquad\mathsf{s}=\frac{|v-w|}{\mathsf{e}^{1/2}}\in[0,2] .
\]
\emph{Both numbers are the same after the collision.} We call $\mathsf s$ the \emph{scale} of the collision. For a number $\theta\in(0,\frac14]$ we call a collision with $\mathsf s<\theta$ a \emph{kick}.

\emph{After a collision that was not a kick a particle is rarely kicked.} The next lemma holds for every gas around it. Neither the density nor the entropy of this gas occurs.
\begin{lemma}\label{m:lem:Tcircle}
There is a number $C$ with the following property. Let two particles with the velocities $v^0\ne w^0$ collide at the time $t_0$ and at the height $y$, with the scale $\mathsf s_0$ and with $\mathsf e_0=\mathsf e$. For $\sigma\in\Sph$ let $(X(t),V(t))$, $t\ge t_0$, be the path with reflections of a particle that begins at $y$ with the velocity $\frac12(v^0+w^0)+\frac12|v^0-w^0|\sigma$, and let
\[
\mathsf k(t)=b(t,X(t))\int_{\{\mathsf s<\theta\}}\beta(|V(t)-w|)\,f(t,X(t),w)\dd w
\]
be the rate at which it is kicked. Then
\[
\int_{\Sph}\int_{t_0}^T\mathsf k(t)\,\exp\Bigl(-\int_{t_0}^t\nu(\tau,X(\tau),V(\tau))\dd\tau\Bigr)\dd t\dd\sigma\le C\,\frac\theta{\mathsf s_0} .
\]
\end{lemma}
The left side is the probability that the first collision of the new particle is a kick.
\begin{proof}
\emph{One circle.} Let $a=\frac12|v^0-w^0|=\frac12\mathsf s_0\mathsf e_0^{1/2}$ and $\bar v=\frac12(v^0+w^0)$. We write $\sigma=(\sigma_1,(1-\sigma_1^2)^{1/2}\omega)$ with a unit vector $\omega\in\R^2$. Then $\dd\sigma=\frac12\dd\sigma_1\dd\omega$, where $\dd\omega$ is normalized. We fix $\sigma_1$. The path of the particle is
\[
V(t)=\bigl(V_1(t),\ \bar v_\perp+r\,\omega\bigr),\qquad r=a\,(1-\sigma_1^2)^{1/2},
\]
where $\bar v_\perp$ is the horizontal part of $\bar v$. \emph{The height $X(t)$ and the vertical velocity $V_1(t)$ do not depend on $\omega$}, also after contacts with the mirror. So all these particles are at the same place at each time and see the same function $f(t,X(t),\cdot)$. At the time $t$ their velocities form the circle $\mathsf C_t$ with the radius $r$ in the plane $\{w_1=V_1(t)\}$.

If $\mathsf s<\theta$ for the velocities $V(t)$ and $w$ at the height $X(t)$, then the energies $E$ of the two particles differ at most by $\frac12|V(t)-w||V(t)+w|\le\theta\mathsf e$. So $\mathsf e\le3E(X(t),V(t))\le3\mathsf e_0$, since $E$ is constant on the path and at most $\mathsf e_0$ at the beginning. Hence
\begin{equation}\label{m:eq:Tlambda}
|V(t)-w|<\lambda,\qquad\lambda=2\,\theta\,\mathsf e_0^{1/2}=4\,\frac\theta{\mathsf s_0}\,a .
\end{equation}

\emph{Arcs.} Let $r>4\lambda$. We divide $\mathsf C_t$ into $n$ arcs $J_1,\dots,J_n$ of equal length, in the same way for all $t$, where $n$ is the smallest integer with $2\pi r/n\le\lambda$. So $n>25$, and the length of an arc is between $\frac{24}{25}\lambda$ and $\lambda$. We count the arcs modulo $n$. Let $p_j(t)$ be $b(t,X(t))\beta(\lambda)$ times the integral of $f(t,X(t),w)$ over all $w$ that have a distance less than $\lambda$ from $\mathsf C_t$ and whose nearest point on $\mathsf C_t$ is in $J_j$. (For almost all $w$ there is only one nearest point.) If $V(t)\in J_i$ and $|V(t)-w|<\lambda$, then the nearest point of $w$ has a distance less than $2\lambda$ from $V(t)$, on the circle less than $\pi\lambda$, and so it is in an arc $J_j$ with $|i-j|\le5$. Since $\beta$ does not decrease,
\begin{equation}\label{m:eq:Trates}
\mathsf k(t)\le\sum_{|j-i|\le5}p_j(t),\qquad\nu(t,X(t),V(t))\ge\mathsf k(t)+\sum_{|j-i|>5}p_j(t).
\end{equation}
Let $A(t)=\int_{t_0}^t\sum_jp_j$ and $A_i(t)=\int_{t_0}^t\sum_{|j-i|\le5}p_j$, and let $P_i$ be the supremum of the integral over $t$ in the lemma for $V(t)\in J_i$. (We fix a measurable representative of $f$.) By \eqref{m:eq:Trates}
\begin{equation}\label{m:eq:TPi}
P_i\le\int e^{-(A-A_i)}\dd A_i,\qquad\text{and the part of the integral after a time }\tau\text{ is at most }e^{-(A-A_i)(\tau)},
\end{equation}
because the integral of $\mathsf k\exp(-\int_\tau\mathsf k)$ is at most one. Moreover $\sum_iA_i=11A$.

\emph{We claim that $\sum_iP_i\le C$.} As long as $A\le1$, the sum of the integrals in \eqref{m:eq:TPi} is at most $11$. For the times with $A\ge1$ and $A_i\le\frac34A$ the exponential is at most $e^{-A/4}$, and the sum over $i$ is at most $11\int_1^\infty e^{-A/4}\dd A\le44$. It remains to estimate for each $i$ the times with $A\ge1$ and $A_i>\frac34A$. Let $\tau_i$ be the infimum of these times, if there are any, and let $\alpha_i=A(\tau_i)\ge1$. The integral over all these times is at most one, and if $\alpha_i>1$, then $A_i=\frac34A$ at the time $\tau_i$, since $A$ and $A_i$ are continuous, and the integral is at most $e^{-\alpha_i/4}$ by \eqref{m:eq:TPi}. Let $l\ge0$ be an integer, and consider the indices with $2^l\le\alpha_i<2^{l+1}$. For them $A_i\ge\frac34\,2^l$ at the time when $A$ becomes $2^{l+1}$, or at the end if it does not. Since $\sum_iA_i=11A$, there are at most $11\cdot2^{l+1}/(\frac34\,2^l)<30$ such indices. So their sum is at most $30\,(1+\sum_{l\ge0}\exp(-2^l/4))$. This proves the claim.

\emph{The end.} The mean over $\omega$ of the integral over $t$ is at most $\frac1n\sum_iP_i\le C\lambda/r$. For $r\le4\lambda$ this is true too, because the integral over $t$ is at most one. So the left side in the lemma is at most
\[
\frac12\int_{-1}^1\frac{C\lambda}{a\,(1-\sigma_1^2)^{1/2}}\dd\sigma_1=\frac{C\pi\lambda}{2a}\le C\,\frac\theta{\mathsf s_0} .\qedhere
\]
\end{proof}
\emph{Why this helps.} The scale of the collisions of a particle can fall by a large factor from one collision to the next only with a small probability, however thin and dense the beams are and however often their particles kick each other. In the next subsection we use this for all scales at once.

\subsection{Collisions of two fast particles}\label{m:sec:Tbalance}
Let $f$ and $B$ be as in Section~\ref{m:sec:Ttypes}, on a time interval $I=[T_0,T]$. We give each particle a \emph{class}. For $j=0,1,2,\dots$ we say that a collision has the \emph{index} $j$ if $2^{-j}<\mathsf s\le2^{1-j}$, and let $Q^+_j$ be the part of the gain from these collisions. Let $f=f_\infty+\sum_{j\ge0}f_j$ with
\begin{equation}\label{m:eq:Tclasses}
\dot f_j=Q^+_j(f,f)-\nu f_j,\quad f_j(T_0)=0,\qquad\dot f_\infty=-\nu f_\infty,\quad f_\infty(T_0)=f(T_0)
\end{equation}
along the paths. So $j$ is the index of the last collision, and $f_\infty$ contains the particles that have not collided since $T_0$. A particle leaves its class at every collision, also if it comes back into the same class with a new \emph{birth}. Along each path
\begin{equation}\label{m:eq:Tbirths}
f_j(t)=\int_{T_0}^tQ_j^+(f,f)(s)\,\exp\Bigl(-\int_s^t\nu\dd\tau\Bigr)\dd s,\qquad f_j(t)\ge f_j(t_0)\,\exp\Bigl(-\int_{t_0}^t\nu\dd\tau\Bigr)\quad(t_0\le t),
\end{equation}
and the right side of the inequality is the part of the class $j$ that was born before the time $t_0$ and has not collided until $t$. \emph{A particle has flown freely since it came into its class.} Its \emph{amplitude} $\mathsf a=(2E_1)^{1/2}$ is the speed at which it meets the mirror. It is constant on the path, as $E$ is. Particles with a small amplitude have very many flights in a unit of time, and we give them a small weight: let $0\le\chi(\mathsf a)\le1$ be a function that does not decrease, with $\chi=1$ for $\mathsf a\ge c_1$.

\emph{The weight.} Let $0<\eta\le\frac1{16}$ and $R_1\ge1$. A collision with $\mathsf e\ge R_1^2$ is called \emph{fast-slow} if one of the numbers $E(x,v)$, $E(x,w)$ is less than $\eta\,\mathsf e$, and otherwise \emph{fast-fast}. In a fast-slow collision both particles are at the same height $x\le\eta\,\mathsf e$, and so $\mathsf s\ge(2-4\eta)^{1/2}-(2\eta)^{1/2}>\frac12$, that is, $j\le1$. Let $\psi(t,E)$, $\hat\psi(t,\mathsf e)$ and $\ell(t,\mathsf e)$ be nonnegative functions, $\psi$ absolutely continuous in $t$ and $\psi=0$ for $E\le R_1^2$. We write $\psi$, $\psi_*$, $\psi'$, $\psi'_*$ for the values of $\psi$ at the four velocities, and $\chi$, $\chi_*$, $\chi'$, $\chi'_*$ in the same way. Let
\[
\mathsf S=\int(\psi'\chi'+\psi'_*\chi'_*)\dd\sigma,\qquad\mathsf m=\max\{\psi\chi,\psi_*\chi_*\},
\]
and $\mathsf r=\mathsf s^{3/2}\,\hat\psi(t,\mathsf e)$ for $\frac14R_1^2\le\mathsf e\le C_0R_1^2$ and $\mathsf r=0$ for all other $\mathsf e$.
We call a fast-fast collision \emph{flat} if $|v_1-w_1|\le\eta_1|v-w|$. We suppose with numbers $C_0\ge1$, $\eta_1>0$, $\mathsf s_0\in(0,1)$ and $\varepsilon>0$:
\begin{itemize}
\item[(W1)] for fast-fast collisions $\psi\le C_0(\psi_*+\mathsf r)$ and $\psi_*\le C_0(\psi+\mathsf r)$, and
\[
\int(\psi'+\psi'_*)\dd\sigma\le\psi+\psi_*+C_0\,\mathsf s^2(\psi+\psi_*)+C_0\,\mathsf r,\qquad\mathsf s\,(\psi+\psi_*)\le C_0\,(\mathsf S+\mathsf r);
\]
\item[(W2)] for fast-slow collisions $\psi+\psi_*+\int(\psi'+\psi'_*)\dd\sigma\le C_0\,\ell$ and $\int(\psi'(1-\chi')+\psi'_*(1-\chi'_*))\dd\sigma\le\varepsilon\,\ell$;
\item[(W3)] for fast-fast collisions with $\mathsf s>\mathsf s_0$ we have $\int(\psi'(1-\chi')+\psi'_*(1-\chi'_*))\dd\sigma\le\varepsilon\,(\psi+\psi_*)+C_0\,\mathsf r$;
\item[(W4)] for fast-fast collisions with $\mathsf s\le\mathsf s_0$ we have $\mathsf S\ge\frac13\mathsf m-C_0\,\mathsf r$, and $\mathsf S\ge1.38\,\mathsf m-C_0\,\mathsf r$ if the collision is flat.
\end{itemize}
\emph{In front of $\mathsf r$, and in \textup{(H1)} and \textup{(H3)} below, the number $C_0$ may be replaced by a larger one that depends also on $\mathsf s_0$.} (The number $C_0$ in the definition of the support of $\mathsf r$ stays the same.) This changes only the numbers $C$ and $c$ in the proposition, because $\mathsf s_0$ is chosen by means of the other $C_0$ in \textup{(W1)} to \textup{(W4)} alone.

\emph{The number $1.38$.} If two particles of nearly the same energy collide with $v_1=w_1$, then both new vertical velocities are uniform on the same interval around $v_1$. For $\chi=\min\{1,\mathsf a/c_1\}$ the mean of $\chi'$ is at least $2^{-1/2}\chi$. Equality holds for $x=0$, $|v_1|=c_1$ and the half length $2^{1/2}c_1$ of the interval. So $\mathsf S$ is nearly $2^{1/2}\mathsf m$ or larger.

\emph{The numbers.} We write $\dd\mu=B\,ff_*\dd\sigma\dd w\dd v\dd x\dd t$, always for $t\in I$. For the collisions of particles $(x,v)$ of the class $i$ with particles $(x,w)$ of the class $k$ we take $f_i\,f_{k*}$ in place of $ff_*$ in this measure. Let $\mathsf B$ be the integral of $\ell\dd\mu$ over the fast-slow collisions, $\mathsf L=\int\mathsf r\dd\mu$, and
\[
\mathsf T=\int_I\iint(\partial_t\psi)_+f\dd v\dd x\dd t,\ \ \mathsf F=\int_I\iint\frac{\psi\,\tilde f}{(1+\mathsf a^2)^{1/2}}\dd v\dd x\dd t,\ \ \mathsf N_i=\int_I\iint\psi\,\chi\,Q^+_i\dd v\dd x\dd t .
\]
Here $\tilde f=\sum_{i\le\infty}\max\{p_i,\varpi\}f_i$ with $\varpi=(\frac{1+\mathsf a^2}{1+2E})^{b/2}$, where $p_j=2^{-bj}$ and $p_\infty=0$, with a number $0<b\le\frac12$. \emph{In $\mathsf F$ all classes with $p_i\le\varpi$ have the same weight,} also the class $\infty$. Let
\begin{equation}\label{m:eq:TY}
\mathsf Y=\int_{\text{fast-fast}}p_j\,\mathsf S\dd\mu\qquad(j\text{ is the index of the collision}).
\end{equation}
Since $\mathsf s\le2^{1-j}\le2p_j$, \emph{the harm} $\int_{\text{fast-fast}}\mathsf s^2(\psi+\psi_*)\dd\mu$ \emph{is at most} $C(\mathsf Y+\mathsf L)$ by (W1).

\emph{The hypotheses on the motion.} Let $l\ge1$ and $k_0\ge1$ be integers.
\begin{itemize}
\item[(H1)] For every $i<\infty$ the integral of $\psi\chi\dd\mu$ over the collisions in which $(x,v)$ has the class $i$ and which have an index $j>i+l$ is at most $C_0\,2^{-l}\,(\mathsf N_i+\mathsf L_i+\mathsf B_i)+\mathsf T_i$ with nonnegative numbers, for which the sums over $i$ are at most $C_0\mathsf L$, $C_0\mathsf B$ and $C_0\mathsf T$.
\item[(H2)] The sum over all finite $i$ and $k$ with $|i-k|<k_0$ of the integral of $p_i\,\psi\chi\dd\mu$ over the fast-fast collisions of a particle $(x,v)$ of the class $i$ with a particle of the class $k$ and with an index $\min\{i,k\}-k_0<j\le\min\{i,k\}+l$ is at most $\varepsilon\,(\sum_ip_i\mathsf N_i+\mathsf F+\mathsf Y+\mathsf B)+\mathsf P$ with a number $\mathsf P\ge0$, which is the same in (H2), (H3) and (H4).
\item[(H3)] $\mathsf F\le C_0\bigl(\iint\psi(T_0)f(T_0)\dd v\dd x+\mathsf T+\mathsf L+\mathsf B+\mathsf Y\bigr)+\mathsf P$, where $C_0$ does not depend on $b$.
\item[(H4)] The integral of $p_j\,(\psi\chi+\psi_*\chi_*)\dd\mu$ over the fast-fast collisions that are not flat and have $\mathsf s\le\mathsf s_0$ is at most $\varepsilon\,(\mathsf Y+\mathsf B+\mathsf F)+\mathsf P$ ($j$ is the index of the collision).
\end{itemize}
In (H2) \emph{both particles have flown freely since they came into their classes, and all scales are comparable.} A particle with a small amplitude may have many such collisions, and therefore $\mathsf F$ appears.
\begin{proposition}\label{m:prop:Tbalance}
There are $C\ge1$ and $c>0$, which depend only on $C_0$ and $\mathsf s_0$, such that the following holds. Let $\mathsf s_0\le c_*$, where $c_*>0$ depends only on $C_0$. Let $2^{-l}\le c$, let $b$ be defined by $2^{bk_0}=10$ with $k_0\ge l/c$, and let $\varepsilon\le c$. Suppose that \textup{(W1)} to \textup{(W4)} and \textup{(H1)} to \textup{(H4)} hold and that all these numbers and the integral of $(1+\psi+\psi_*)\dd\mu$ are finite. Then
\[
\mathsf Y\le C\Bigl(\iint\psi(T_0)\,f(T_0)\dd v\dd x+\mathsf T+\mathsf L+\mathsf P\Bigr)+C\,\bigl(2^{-l}+b+\varepsilon\bigr)\,\mathsf B .
\]
\end{proposition}
\emph{The factor of $\mathsf B$ is as small as we like.} First we choose $l$, then $k_0$, and then $\varepsilon$ must be small.
\begin{proof}
Let $Z(t)=\iint\psi\,(f_\infty+\sum_j(1-p_j\chi)f_j)\dd v\dd x$. So $0\le Z\le\iint\psi f$. We consider a collision with the index $j$ of a particle $(x,v)$ of the class $i$ and a particle $(x,w)$ of the class $k$. After the collision both have the class $j$. So in the mean over $\sigma$ it changes $Z$ by
\begin{equation}\label{m:eq:Tchange}
\Delta=\int(\psi'+\psi'_*)\dd\sigma-\psi-\psi_*-p_j\,\mathsf S+p_i\,\psi\chi+p_k\,\psi_*\chi_* .
\end{equation}
Collisions with $\mathsf e\le R_1^2$ change nothing. \emph{Fast-slow collisions.} The first integral in $\Delta$ minus $p_j\mathsf S$ is at most $(1-p_j)\int(\psi'+\psi'_*)\dd\sigma+\int(\psi'(1-\chi')+\psi'_*(1-\chi'_*))\dd\sigma$. Here $j\le1$ and $1-p_j\le b$. So by (W2) $\Delta\le(C_0b+\varepsilon)\,\ell$.

\emph{Fast-fast collisions.} Let $i\le k$. (The other case is the same.) Then $p_k\le p_i$. We have $2^{-bk_0}=\frac1{10}$, and $2^{bl}\le1.03$ for small $c$. There are four cases.
\begin{itemize}
\item[A.] $j\le i-k_0$. This contains the case $i=k=\infty$. Then $p_k\le p_i\le\frac1{10}p_j$.
\item[B.] $i-k_0<j\le i+l$ and $k\ge i+k_0$. Then $p_i\le1.03\,p_j$ and $p_k\le\frac1{10}p_i$.
\item[C.] $i-k_0<j\le i+l$ and $k<i+k_0$.
\item[D.] $j>i+l$.
\end{itemize}
Let $\mathsf c=p_i\psi\chi+p_k\psi_*\chi_*$. \emph{We claim that with a number $c_2>0$ that depends only on $C_0$ and $\mathsf s_0$}
\begin{equation}\label{m:eq:Tclaim}
\Delta\le-c_2\,p_j\,\mathsf S+C\,\mathsf r+\begin{cases}0&\text{in the case A, and in the case B if $\mathsf s>\mathsf s_0$ or if the collision is flat,}\\\mathsf c&\text{otherwise.}\end{cases}
\end{equation}
\emph{Small scales, $\mathsf s\le\mathsf s_0$.} By (W1) $\Delta\le C_0^2\,\mathsf s\,\mathsf S-p_j\mathsf S+\mathsf c+C\mathsf r$. Since $b\le\frac12$, we have $p_j\ge(\mathsf s/2)^{1/2}$, and so $C_0^2\,\mathsf s\le\frac1{10}p_j$ if $\mathsf s_0$ is small. Hence $\Delta\le-\frac9{10}p_j\mathsf S+\mathsf c+C\mathsf r$. In the case A $\mathsf c\le\frac15p_j\mathsf m\le\frac35p_j\mathsf S+C\mathsf r$ by (W4). In the case B for a flat collision
\[
\mathsf c\le1.03\cdot1.1\;p_j\,\mathsf m\le\frac{1.133}{1.38}\,p_j\,\mathsf S+C\mathsf r\le0.83\,p_j\,\mathsf S+C\mathsf r .
\]
\emph{Large scales, $\mathsf s>\mathsf s_0$.} Then $j\le j_0$ with a number $j_0$ that depends only on $\mathsf s_0$, and $1-p_j\le bj_0$. As for the fast-slow collisions, by (W1) and (W3)
\[
\Delta\le-(1-p_i\chi)\,\psi-(1-p_k\chi_*)\,\psi_*+C\,(bj_0+\varepsilon)\,(\psi+\psi_*)+C\mathsf r .
\]
In the case A the first two terms are at most $-\frac9{10}(\psi+\psi_*)$. In the case B $p_k\le\frac1{10}$, and they are at most $-\frac9{10}\psi_*\le-c\,(\psi+\psi_*)+C\mathsf r$ by (W1). In the cases C and D they are $-(\psi+\psi_*)+\mathsf c$ or less. If $b$ and $\varepsilon$ are small, then the third term is absorbed. Since $p_j\mathsf S\le\int(\psi'+\psi'_*)\dd\sigma\le C(\psi+\psi_*)+C\mathsf r$, this proves \eqref{m:eq:Tclaim}. \emph{In the case B the particle of the class $k$ pays, because the scale of this collision is much larger than the one of its last collision.}

\emph{The case D.} Here $j>i+l$, and we need more than \eqref{m:eq:Tclaim} if $j\le k+l$. Then $k>i$ and $p_k\le2^{bl}p_j\le1.03\,p_j$. For $\mathsf s\le\mathsf s_0$ and a flat collision $p_k\,\psi_*\chi_*\le1.03\,p_j\mathsf m\le0.75\,p_j\mathsf S+C\mathsf r$ by (W4), and this is absorbed by $-\frac9{10}p_j\mathsf S$. For $\mathsf s>\mathsf s_0$ we do not need the term $-(1-p_k\chi_*)\,\psi_*\le0$, because $-\psi\le-c\,(\psi+\psi_*)+C\mathsf r$ by (W1) is enough. \emph{So \eqref{m:eq:Tclaim} holds, with a smaller number $c_2$, also with $\hat{\mathsf c}$ in place of the last line, where}
\[
\hat{\mathsf c}=\begin{cases}p_i\psi\chi&\text{if $i+l<j\le k+l$ and if $\mathsf s>\mathsf s_0$ or the collision is flat,}\\ \mathsf c&\text{in all other cases of the last line.}\end{cases}
\]

\emph{The sum.} Let $\mathsf R$ be the integral of $\hat{\mathsf c}\dd\mu$ over the collisions in the last line of \eqref{m:eq:Tclaim}. Since $Z(T)\ge0$ and along the paths only $\partial_t\psi$ changes the weight, the balance of $Z$ gives
\begin{equation}\label{m:eq:TZ}
c_2\,\mathsf Y\le C\,\Bigl(\iint\psi(T_0)f(T_0)\dd v\dd x+\mathsf T+\mathsf L+\mathsf R+(b+\varepsilon)\,\mathsf B\Bigr) .
\end{equation}
In the case D (H1) applies to $p_i\psi\chi$, and to $p_k\psi_*\chi_*$ too if $j>k+l$. If $j\le k+l$, then $p_k\psi_*\chi_*$ occurs in $\hat{\mathsf c}$ only for collisions with $\mathsf s\le\mathsf s_0$ that are not flat, and there we use (H4) and $p_k\le1.03\,p_j$. Together with (H2) for the case C and (H4) for the case B, where $p_k\le p_i\le1.03\,p_j$,
\[
\mathsf R\le C\,(2^{-l}+\varepsilon)\,\Bigl(\sum_ip_i\mathsf N_i+\mathsf F+\mathsf Y+\mathsf B\Bigr)+C\,(\mathsf P+\mathsf L+\mathsf T) .
\]
The particles that come into the class $i$ are the ones after the collisions with the index $i$, and so $2\mathsf N_i$ is the integral of $\mathsf S\dd\mu$ over these collisions. With (W2) $\sum_ip_i\mathsf N_i\le\mathsf Y+C\,\mathsf B$. With (H3) and \eqref{m:eq:TZ}
\[
\mathsf Y\le C\Bigl(\iint\psi(T_0)f(T_0)\dd v\dd x+\mathsf T+\mathsf L+\mathsf P\Bigr)+C\,(2^{-l}+\varepsilon+b)\,(\mathsf Y+\mathsf B) .
\]
Here $C$ depends only on $C_0$ and $\mathsf s_0$. If $c$ is small, then $\mathsf Y$ on the right side is absorbed.
\end{proof}
\emph{The number $\mathsf L$ is harmless.} It contains only energies near $R_1^2$, and a collision with the index $j$ and $\mathsf e\ge\frac14R_1^2$ has $|v-w|\ge2^{-j-1}R_1$. After it one of the vertical velocities is in absolute value at least $c\,2^{-j}R_1$ with a probability of at least $\frac12$. So by Lemma~\ref{m:lem:Icount} with $\kappa=c\,4^{-j}$ the number of these collisions in a unit of time is at most $C2^j$, and with the factor $\mathsf s^{3/2}\le4\cdot2^{-3j/2}$ the sum over $j$ converges.

\subsection{The weight of the amplitude, and pairs that are not flat}\label{m:sec:Tpairs}
In this subsection we take
\begin{equation}\label{m:eq:Tpsi}
\psi(t,E)=\psi_0(t,E)\,\Bigl(1-\frac{R_1^2}E\Bigr)_+^3,\qquad|E\,\partial_E\psi_0|+|E^2\partial_E^2\psi_0|+|\partial_t\psi_0|\le C_0\,\psi_0,
\end{equation}
$\chi(\mathsf a)=\min\{1,\mathsf a\}$ and $\hat\psi=\psi_0$, where $\psi_0$ does not decrease in $E$. We suppose that $C_0\ge6$. So $c_1=1$. (Another number changes only constants.) Constants $C$ depend on $C_0$ and on the mass and the energy of the gas, and in front of $\mathsf r$ also on $\mathsf s_0$. In a collision with $\mathsf s\le\frac14$ each two of the four energies differ at most by $\mathsf s\,\mathsf e$, and so $\psi_0$ changes at most by the factor $1+C\mathsf s$.
\begin{lemma}\label{m:lem:Tchi}
\textup{(i)} For $x\ge0$, $V\in\R$ and $h>0$ let $\bar\chi$ be the mean of $\chi((y^2+2x)^{1/2})$ over $|y-V|\le h$, and let $\mathsf a_V=(V^2+2x)^{1/2}$. Then $\bar\chi\ge2^{-1/2}\,\chi(\mathsf a_V)$ and $\bar\chi\ge\frac14\,\chi(\mathsf a_V+h)$.

\textup{(ii)} There are $\eta_1>0$ and $\mathsf s_0>0$, which depend only on $C_0$, such that \textup{(W4)} holds. Moreover $\mathsf S\ge\frac1C(\psi+\psi_*)\min\{1,\mathsf a+|v-w|\}-C\,\mathsf r$ for $\mathsf s\le\mathsf s_0$.
\end{lemma}
\begin{proof}
(i) For $V=0$ the first claim is clear, because $\chi(\mathsf a_V)$ is the smallest value. Let $V>0$. For $|y|\le V$ we have $(y^2+2x)^{1/2}\ge\frac{|y|}V\,\mathsf a_V$. So $\chi((y^2+2x)^{1/2})\ge\chi(\mathsf a_V)\min\{1,|y|/V\}$ for all $y$, and it is enough to consider the mean of $\min\{1,|y|\}$ over $|y-1|\le h$. It is
\[
1-\frac h4\ \ (h\le1),\qquad\frac h4+\frac1{2h}\ \ (1\le h\le2),\qquad1-\frac1{2h}\ \ (h\ge2),
\]
and the smallest value is $2^{-1/2}$, at $h=2^{1/2}$. \emph{The second claim.} We use $\chi(z+z')\le\chi(z)+\chi(z')$. If $h\le\mathsf a_V$, then the points with $V\le y\le V+h$ give $\bar\chi\ge\frac12\chi(\mathsf a_V)\ge\frac14\chi(\mathsf a_V+h)$. If $h>\mathsf a_V$, then $\bar\chi$ is at least the mean of $\chi(|y|)$ over $|y-V|\le h$. This mean is smallest for $V=0$, and there it is at least $\frac12\chi(h)$, since $\chi$ is concave with $\chi(0)=0$. So $\bar\chi\ge\frac12\chi(h)\ge\frac14\chi(\mathsf a_V+h)$.

(ii) After the collision both vertical velocities are uniform on $|y-V_1|\le h$, with $V_1=\frac12(v_1+w_1)$ and $h=\frac12|v-w|$. Let $\mathsf a_V=(V_1^2+2x)^{1/2}$. The amplitudes before the collision are at most $\mathsf a_V+\frac12|v_1-w_1|\le\mathsf a_V+h$. So (i) and the remark on $\psi_0$ give $\mathsf S\ge2\,(1-C\mathsf s^{1/2})\frac14\mathsf m-C\mathsf r$. If the collision is flat, then the amplitudes before are at most $\mathsf a_V+\eta_1h$. For $h\le\eta_1^{-1/2}$ we have $\chi(\eta_1h)\le\eta_1^{1/2}\chi(h)\le4\eta_1^{1/2}\bar\chi$, and so $\chi(\mathsf a_V+\eta_1h)\le(2^{1/2}+4\eta_1^{1/2})\,\bar\chi$. For $h\ge\eta_1^{-1/2}$ we have $\bar\chi\ge1-\frac1{2h}\ge1-\frac12\eta_1^{1/2}$. Hence $\mathsf S\ge2\,(1-C\mathsf s^{1/2})(2^{1/2}+4\eta_1^{1/2})^{-1}\mathsf m-C\mathsf r$, and $2\cdot2^{-1/2}>1.38$. The last claim follows from (i). The terms $C\mathsf r$ come from the factor $(1-R_1^2/E)_+^3$: it changes at most by a factor $1+C\mathsf s^{1/2}$ if $E-R_1^2\ge\mathsf s^{1/2}\mathsf e$, and otherwise $\psi\le C\,\mathsf s^{3/2}\psi_0$.
\end{proof}

\begin{lemma}\label{m:lem:Tnonflat}
Let $b\le\frac12$ and $\mathsf L_0=\int_I\psi_0(t,2R_1^2)\dd t+\sup_{t\in I}\psi_0(t,2R_1^2)$. Suppose that \textup{(W1)} and \textup{(W2)} hold with $\ell(t,\mathsf e)=\psi_0(t,\mathsf e)$. There is $C$, which depends also on $\eta_1$ and $\mathsf s_0$, but not on $b$, such that the integral of $p_j\,(\psi\chi+\psi_*\chi_*)\dd\mu$ over the fast-fast collisions with $\mathsf s\le\mathsf s_0$ that are not flat is at most
\[
\frac C{R_1}\Bigl(\sup_{t\in I}\iint\psi f\dd v\dd x+\mathsf T+\mathsf F+\mathsf B+\mathsf L+\mathsf L_0+\mathsf Y\Bigr).
\]
\end{lemma}
\emph{No average over a newborn particle is used here, and it does not matter how often the slower collisions of the partners turn them a little.} So the classes occur only in $\mathsf F$. By (W1) and (W2) $\iint\psi f$ increases at most by $\mathsf T+C(\mathsf Y+\mathsf L+\mathsf B)$ on $I$. So the lemma gives (H4) with $\varepsilon=C/R_1$ and $\mathsf P=\varepsilon\,(\iint\psi(T_0)f(T_0)\dd v\dd x+\mathsf T+\mathsf L+\mathsf L_0)$.
\begin{proof}
All integrals below are finite, because $f$ is bounded on $I$ and has moments of every order. This we suppose here. It is true for the approximate solutions $f_n$ for each fixed $n$: the frequency of the collisions is bounded there, and $(1+E')^p\le2^p\,((1+E)^p+(1+E_*)^p)$ for $p\ge1$, so that Gronwall's inequality bounds each moment on $I$. \emph{The potential.} For two particles $(x,v)$ and $(y,w)$ let $q=v_1-w_1$. Let $\varphi$, $\omega$ and $\varrho$ be smooth functions with values in $[0,1]$, $\varphi$ even with $\varphi(z)=1$ for $\eta_1\le|z|\le2$ and $\varphi=0$ for $|z|\le\frac12\eta_1$ and $|z|\ge4$, $\omega$ even with $\omega(z)=1$ for $|z|\le4$ and $\omega(z)=0$ for $|z|\ge8$, and $\varrho=1$ on $[\frac12,2]$ and $\varrho=0$ outside of $[\frac14,4]$. For $d=2^{-n}$, $n\in\mathbb Z$, let
\[
\mathsf k_d=\psi(t,E)\,\Bigl(\frac d{E^{1/2}}\Bigr)^b\,\frac{(\mathsf a^2+d^2)^{1/2}}{(1+\mathsf a^2+d^2)^{1/2}}\;\varrho\Bigl(\frac{E_*}E\Bigr)\,\omega\Bigl(\frac{E-E_*}{d\,E^{1/2}}\Bigr)\,\omega\Bigl(\frac{\mathsf a^2-\mathsf a_*^2}{d\,(\mathsf a^2+\mathsf a_*^2+d^2)^{1/2}}\Bigr)\,\varphi\Bigl(\frac qd\Bigr),
\]
where $E$, $\mathsf a$ belong to $(x,v)$, \emph{the first particle}, and $E_*$, $\mathsf a_*$ to $(y,w)$. Where this is not zero, $\frac12\eta_1d\le|q|\le CE^{1/2}$, and so $d\le CE^{1/2}$. Let $\mathsf Q(t)$ be the integral of $\mathbf 1_{\{(x-y)q<0\}}\sum_d\mathsf k_d\,ff_*$ over all pairs. For each $q$ at most $C$ of the terms are not zero. The mass of the particles with an energy of at least $\frac14E$ is at most $C/E$. So $\mathsf Q\le CR_1^{-2}\iint\psi f$.

\emph{Free flight.} While both particles fly, $q$, $\mathsf a$, $\mathsf a_*$, $E$ and $E_*$ are constant. So the indicator can only change from one to zero, when they pass each other. Let the two be at the same place in a fast-fast collision with $\mathsf s\le\mathsf s_0$ that is not flat, and let $|v-w|\in(d,2d]$. Then $\varphi(q/d)=1$. We have $|E-E_*|\le|v-w|\,\mathsf e^{1/2}\le4d\,E^{1/2}$, and $|\mathsf a^2-\mathsf a_*^2|=|v_1^2-w_1^2|\le2d\,(|v_1|+|w_1|)$. So $\omega=1$ in both places. Since $B\le|v-w|\le|q|/\eta_1$, \emph{the integral in the lemma is at most $C$ times the decrease of $\mathsf Q$ by passings}. The growth of $\psi$ in time gives at most $CR_1^{-2}\,\mathsf T$. In the rest of the proof we use that $\psi_0\le8\,\psi$ for $E\ge2R_1^2$. So the values of $\psi$ at comparable energies are comparable there. Collisions with $\mathsf s\le\mathsf s_0$ and with one energy of at most $2R_1^2$ have $\mathsf e\le6R_1^2$, and they belong to $\mathsf r$ if $\mathsf e\ge\frac14R_1^2$.

\emph{Contacts with the mirror.} Let one of the two particles be at the mirror, let $\mathsf a_0$ be its amplitude and $E_0$ its energy. Then $q$ changes by $\pm2\mathsf a_0$. We claim that $\sum_d\mathsf k_d$ with the indicator increases at most by $C\bar\psi\min\{1,\mathsf a_0\}$, where $\bar\psi=\psi(t,E_0)$ for $E_0\ge 2R_1^2$ and $\bar\psi=\psi_0(t,2R_1^2)$ for $\frac14R_1^2\le E_0\le 2R_1^2$. (For $E_0<\frac14R_1^2$ all is zero.) On the support of $\omega$ we have $\mathsf a+\mathsf a_*\le C(\mathsf a_0+d)$. If $\mathsf a_0\ge\frac18\eta_1d$, the third factor in $\mathsf k_d$ is at most $C\min\{1,\mathsf a_0\}$. If $\mathsf a_0<\frac18\eta_1d$, then $q$ does not change its sign where $\varphi\ne0$, and $\varphi$ changes at most by $C\mathsf a_0/d$. The third factor is at most $C\min\{1,d\}$, and the product is at most $C\min\{1,\mathsf a_0\}$.

So the increase of $\mathsf Q$ by all contacts is at most $C$ times the integral over $I$ and $\{v_1<0\}$ of the product of $E^{-1}\bar\psi\min\{1,\mathsf a\}$ and $|v_1|f(t,0,v)$. \emph{The part with $E\le 2R_1^2$} is at most $CR_1^{-2}$ times the integral of $\psi_0(t,2R_1^2)\,v_1^2f(t,0,v)$, because $\mathsf a=|v_1|$ at the mirror. The momentum $\iint v_1f$ is bounded, and its derivative is $2\int_{\{v_1<0\}}v_1^2f(t,0,v)\dd v-m$. We multiply this by $\psi_0(t,2R_1^2)$ and integrate. So this part is at most $CR_1^{-2}(\mathsf L_0+\mathsf L_0')$, where $\mathsf L_0'$ is the variation of $\psi_0(t,2R_1^2)$ on $I$. By \eqref{m:eq:Tpsi} $\mathsf L'_0\le C_0\mathsf L_0$. \emph{For the part with $E\ge 2R_1^2$} we consider the integral of
\[
\frac{\psi(t,E)}E\;\frac{v_1}{(1+\mathsf a^2)^{1/2}}\,f .
\]
\emph{(We take it over all energies, without a cut-off at $2R_1^2$.)} It increases at each contact, and by at least $E^{-1}\psi\,\min\{1,\mathsf a\}$. During the flights it falls at most by $E^{-1}\psi\min\{1,\mathsf a^{-1}\}$ in a unit of time, and since $E^{-1}\le CR_1^{-1}\varpi$ this gives $CR_1^{-1}\mathsf F$. The weight $\psi$ changes in time at most at the rate $C_0\psi$, \emph{and it may also fall.} Since $(1+\mathsf a^2)^{-1/2}\varpi\ge(1+2E)^{-1/2}$ and $E^{-1}\le CR_1^{-1}(1+2E)^{-1/2}$, this gives at most $CR_1^{-1}\mathsf F$ too. In a fast-fast collision with $\mathsf s\le\mathsf s_0$, that is, with $\delta=|v-w|\le\mathsf s_0\mathsf e^{1/2}$, the sum over both particles changes in second order only, because $v+w$ does not change and $(1+\mathsf a^2)^{1/2}=(1+v_1^2+2x)^{1/2}$ is smooth in $v_1$ on the scale $1$. The change is at most $CE^{-1}(\psi+\psi_*)\min\{1,\delta\}^2+CE^{-1}\mathsf r$. By Lemma~\ref{m:lem:Tchi}(ii) and $\min\{1,\delta\}\le\delta^b\le Cp_jE^{b/2}$ this is at most $CE^{b/2-1}(p_j\mathsf S+\mathsf r)$, for $\mathsf s\le\mathsf s_0$. \emph{For $\mathsf s>\mathsf s_0$ an energy after the collision may be much smaller than the ones before it.} There we use only that the function in the integral is at most $E^{-1}\psi\,f\le R_1^{-2}\psi\,f$ at every energy, because $\psi=0$ for $E\le R_1^2$. So by \textup{(W1)} the mean of the change over $\sigma$ is at most $CR_1^{-2}(\psi+\psi_*+\mathsf r)\le CR_1^{-2}(p_j\mathsf S+\mathsf r)$, since $p_j\ge(\frac12\mathsf s_0)^{1/2}$. In a fast-slow collision the change is at most $CR_1^{-2}\ell$ by \textup{(W2)}, since $\psi=0$ for $E\le R_1^2$. Since $b\le\frac12$, the contacts increase $\mathsf Q$ at most by $CR_1^{-1}$ times the bracket in the lemma.

\emph{Collisions.} Let a collision with $\delta=|v-w|$ and the index $j$ take place, and consider the pairs of its two particles with a third one $(y,u)$. This one may be the first or the second particle in $\mathsf k_d$. For fast-slow collisions the new values are at most $C\ell$, because $\psi_0(t,4\mathsf e)\le C\psi_0(t,\mathsf e)$, and this gives $CR_1^{-2}\mathsf B$. Now let $\mathsf e<R_1^2$ or let the collision be fast-fast, and let $\mathsf s\le\mathsf s_0$. (For $\mathsf s>\mathsf s_0$ the new values are at most $C\psi_0(t,\mathsf e)\le Cp_j\,\mathsf S+C\mathsf r$ if $\mathsf e\ge\frac14R_1^2$, by the last inequality in \textup{(W1)} for $\mathsf e>C_0R_1^2$ and by the definition of $\mathsf r$ for the other $\mathsf e$. For $\mathsf e<\frac14R_1^2$ they are zero.) \emph{We claim that in the mean over $\sigma$ the sum of the values increases at most by} $C\,p_j\,\mathsf S+C\,\mathsf r$. Then the integral over the third particle gives $CR_1^{-2}(\mathsf Y+\mathsf L)$, and the lemma follows. Let $K_1=16/\eta_1$, and let $E$ be the energy of one of the two particles.

\emph{The weight of the third particle.} If $(y,u)$ is the first particle in $\mathsf k_d$, then the factor is $\psi(t,E_u)$. On the support of $\mathsf k_d$ we have $|E_u-E|\le CdE^{1/2}$ and $\frac14E\le E_u\le4E$. So
\begin{equation}\label{m:eq:Tthird}
\psi(t,E_u)\le C\,\psi(t,E)+C\,\Bigl(\frac d{E^{1/2}}\Bigr)^3\psi_0(t,E),
\end{equation}
and the second term is needed only for $\frac14R_1^2\le E\le 2R_1^2$.
\begin{itemize}
\item[--] \emph{Terms with $d\le K_1\delta$.} We estimate only the new values. The second factor in $\mathsf k_d$ is at most $Cp_j$. On the support of $\omega$ the amplitude of the third particle is at most $C(\mathsf a'+d)$, where $\mathsf a'$ is the one of the new particle. So in both roles the third factor is at most $C\min\{1,\mathsf a'+\delta\}$, and by Lemma~\ref{m:lem:Tchi}(ii) this is enough for the first term in \eqref{m:eq:Tthird}. The second one gives at most $C\mathsf s^3\psi_0\le C\mathsf r$.
\item[--] \emph{Terms with $d>K_1\delta$.} All four velocities have a distance of at most $\delta$ from each other. Where $\varphi\ne0$ for one of them, $|q|\ge\frac12\eta_1d>4\delta$, so the sign of $q$ is the same for all four, and also the indicator. As a function of the velocity of the colliding particle $\mathsf k_d$ is smooth on the scale $d$, since $\mathsf a$ enters only by $\mathsf a^2=v_1^2+2x$, and $d\le CE^{1/2}$. Since $v'+w'=v+w$, the sum over both particles changes at most by $C\,\bar{\mathsf k}_d\,(\delta/d)^2+C\,(d/E^{1/2})^b\,\mathsf s^2\psi_0$, where $\bar{\mathsf k}_d$ is the maximum of the product of the first three factors over the velocities in the ball that contains all four, and the last term is needed only for $\frac14R_1^2\le E\le 2R_1^2$. The maximum of $\psi$ over these velocities is at most $C(\psi+\psi_*)+C\,\mathsf s^3\psi_0$. The part of $\bar{\mathsf k}_d$ with the second term gives after the sum over $d$ at most $C\,\mathsf r$. We leave it out in the next formula. (Let $\mathsf c_E=(1-R_1^2/E)_+$. The first two derivatives of $\mathsf c_E^3$ in the velocity are at most $C\mathsf c_E^2E^{-1/2}$ and $C\mathsf c_EE^{-1}$, and the ones of the other factors cost $C/d$ each. So the term with one derivative of each kind is the critical one, and $\mathsf c_E^2\,dE^{-1/2}\le\mathsf c_E^3+d^2E^{-1}$.) The sum of the last term over $d$ is at most $C\mathsf r$ (for a given third particle only $C$ terms are not zero). With the first term in \eqref{m:eq:Tthird}
\[
\bar{\mathsf k}_d\,\frac{\delta^2}{d^2}\le C\,(\psi+\psi_*)\,\Bigl(\frac d\delta\Bigr)^{b}p_j\,\min\{1,\mathsf a+d\}\,\frac{\delta^2}{d^2}\le C\,p_j\,(\psi+\psi_*)\,\min\{1,\mathsf a+\delta\}\,\Bigl(\frac\delta d\Bigr)^{1-b},
\]
because $\min\{1,\mathsf a+d\}\le\frac d\delta\min\{1,\mathsf a+\delta\}$. The sum over $d$ converges, and Lemma~\ref{m:lem:Tchi}(ii) gives the claim. The second term in \eqref{m:eq:Tthird} gives at most $C\,(d/E^{1/2})^{3+b}(\delta/d)^2\psi_0\le C\mathsf s^2\,(d/E^{1/2})^{1+b}\,\psi_0\le C\mathsf r$.\qedhere
\end{itemize}
\end{proof}

\subsection{A weight that depends on time}\label{m:sec:Tweight}
We want to bound the energy of the fast particles at a time $T$. A weight that vanishes below a fixed energy does not help for long times, because the particles near this energy give a contribution in every unit of time. So the weight of the slow particles must decrease with the distance to $T$. Let $R\ge1$, and for $t\le T$ let
\begin{equation}\label{m:eq:TG}
\begin{gathered}
\tau=T-t+R,\qquad\mathsf z=\Bigl(\frac{1+E}{\tau^{5/3}}\Bigr)^{3/4},\qquad G(t,E)=\frac{\mathsf z}{1+\mathsf z}\,\Bigl(1-\frac{1}{2(1+E)^{1/10}}\Bigr),\\
u(t,E)=E\,G(t,E),\qquad\omega=(1+E)\,\partial_EG,\qquad\psi_0(t,E)=(1+E)\,\omega(t,E).
\end{gathered}
\end{equation}
So $u$ is comparable with $E$ if $1+E\ge\tau^{5/3}$, and for bounded energies it is of the size $\tau^{-5/4}$, which is integrable. \emph{Why the power $5/3$:} in the time $\tau$ a particle of the energy $E\ll\tau^2$ has many flights, and $\tau^{5/3}\ll\tau^2$. \emph{Why the last factor of $G$:} without it a particle with $E\gg\tau^2$ would lose nearly no weight in a collision with a slow one, and the energy of the slow one would count as a gain. We have
\begin{equation}\label{m:eq:Tomega}
\omega=\omega_1+\omega_2,\qquad\omega_1=\frac{3\,\mathsf z}{4(1+\mathsf z)^2}\Bigl(1-\frac1{2(1+E)^{1/10}}\Bigr),\qquad\omega_2=\frac{\mathsf z}{20\,(1+\mathsf z)\,(1+E)^{1/10}} .
\end{equation}
\begin{lemma}\label{m:lem:Tweight}
Numbers $C$ in \textup{(i)} to \textup{(iii)} do not depend on $t$, $T$ and $R$.
\begin{itemize}
\item[(i)] $\psi_0$ does not decrease in $E$, and $(1+E)|\partial_E\omega|+(1+E)^2|\partial^2_E\omega|\le C\omega$. So with (iii) \eqref{m:eq:Tpsi} holds, and $(1+E)^2|\partial_E^2u|\le C\psi_0$. For $s\le E$ we have $\omega(t,s)\le C\,\bigl(\frac{1+E}{1+s}\bigr)^{3/4}\,\omega(t,E)$ and $\psi_0(t,s)\le\bigl(\frac{1+s}{1+E}\bigr)^{1/4}\,\psi_0(t,E)$.
\item[(ii)] $u\le E\min\{1,\mathsf z\}$ and $\psi_0\le(1+E)\min\{1,\mathsf z\}$. If $1+E\ge R^{5/3}$, then $u(T,E)\ge\frac14E$.
\item[(iii)] $|\partial_t\psi_0|\le\frac5{4\tau}\,\psi_0\le2\,\psi_0$ and $(\partial_t\psi_0)_+\le2\,R^{-1/6}\,(1+E)^{-1/2}\,\psi_0$.
\item[(iv)] For each $c>0$ there is $R(c)$ such that $\partial_tu\le c\,(1+E)^{-1/2}\,\psi_0$ for $R\ge R(c)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) We have $(1+E)\partial_E\mathsf z=\frac34\mathsf z$. So the logarithmic derivatives $(1+E)\partial_E\log$ of $\mathsf z$, of $1+\mathsf z$, of $(1+E)^{-1/10}$ and of the last factor of $G$ are bounded, together with their derivatives $(1+E)\partial_E$. This gives the first bounds. Since $\partial_E^2u=2\partial_EG+E\partial^2_EG$ and $\partial_EG=\omega/(1+E)$, the bound for $u$ follows. The logarithmic derivative of $(1+E)\omega_1$ is at least $1+\frac34-\frac32\frac{\mathsf z}{1+\mathsf z}\ge\frac14$, and the one of $(1+E)\omega_2$ at least $1-\frac1{10}$. So $\psi_0$ does not decrease, and the last inequality holds. The logarithmic derivatives of $\omega_1$ and $\omega_2$ are at least $-\frac34$, and this gives the bound for $\omega(t,s)$.

(ii) We have $\omega_1\le\frac34\min\{1,\mathsf z\}$ and $\omega_2\le\frac1{20}\min\{1,\mathsf z\}$. For $t=T$ and $1+E\ge R^{5/3}$ both factors of $G$ are at least $\frac12$.

(iii) From $\partial_t\mathsf z=\frac54\,\tau^{-1}\mathsf z$ we get $\partial_t\frac{\mathsf z}{(1+\mathsf z)^2}=\frac5{4\tau}\,\frac{\mathsf z}{(1+\mathsf z)^2}\,\frac{1-\mathsf z}{1+\mathsf z}$ and $\partial_t\frac{\mathsf z}{1+\mathsf z}=\frac5{4\tau}\,\frac{\mathsf z}{(1+\mathsf z)^2}$. This gives the first claim and $(\partial_t\psi_0)_+\le\frac5{4\tau}\,\frac{\psi_0}{1+\mathsf z}$. With $1+E=\tau^{5/3}\mathsf z^{4/3}$ we have $(1+E)^{1/2}=\tau^{5/6}\mathsf z^{2/3}\le\tau^{5/6}(1+\mathsf z)$, and $\tau\ge R$.

(iv) Here $\partial_tu=\frac5{4\tau}\,E\,\frac{\mathsf z}{(1+\mathsf z)^2}\bigl(1-\frac12(1+E)^{-1/10}\bigr)\le\frac5{3\tau}(1+E)\,\omega_1$. This is enough if $(1+E)^{1/2}\le\frac35c\,\tau$. In the other case $1+E\ge\frac9{25}c^2\tau^2$, and for large $\tau$ we have $\mathsf z\ge1$. Then $\omega_1\le\mathsf z^{-1}$ and $\omega_2\ge\frac1{40}(1+E)^{-1/10}$, so
\[
\frac{(1+E)^{1/2}\,\omega_1}{\tau\,\omega}\le\frac{40\,(1+E)^{3/5}}{\tau\,\mathsf z}=40\,\tau^{1/4}\,(1+E)^{-3/20}\le C(c)\,\tau^{-1/20},
\]
which is as small as we like for large $R$.
\end{proof}

\emph{The change of $u$ in a collision.} Now let $\ell(t,\mathsf e)=\psi_0(t,\mathsf e)$.
\begin{lemma}\label{m:lem:Tpovzner}
There are $\eta\in(0,\frac1{16}]$, $c_0>0$ and $C$, which do not depend on $t$, $T$, $R$ and $R_1$, such that for all collisions with $\mathsf e\ge R_1^2$
\begin{align*}
\int(u'+u'_*)\dd\sigma&\le u+u_*-c_0\,\ell(t,\mathsf e)&&\text{if the collision is fast-slow,}\\
\int(u'+u'_*)\dd\sigma&\le u+u_*+C\,\mathsf s^2\,\psi_0(t,\mathsf e)&&\text{if it is fast-fast.}
\end{align*}
For $\mathsf e\le R_1^2$ the integral is at most $u+u_*+C(R_1)\,\tau^{-5/4}\,|v-w|^2$.
\end{lemma}
\begin{proof}
Let $V=\frac12(v+w)$ and $\delta=|v-w|=\mathsf s\,\mathsf e^{1/2}$. Then
\begin{equation}\label{m:eq:TEprime}
E'=\tfrac12\mathsf e+\tfrac12\delta\,V\cdot\sigma,\qquad E'_*=\tfrac12\mathsf e-\tfrac12\delta\,V\cdot\sigma,\qquad|E-E_*|\le\delta|V|\le\mathsf s\,\mathsf e,
\end{equation}
because $E-E_*=(v-w)\cdot V$ and $|V|^2\le\frac12(|v|^2+|w|^2)\le\mathsf e$. \emph{So in the mean over $\sigma$ the energies $E'$ and $E'_*$ are uniform on an interval around $\frac12\mathsf e$.} Since $E+E_*=E'+E'_*=\mathsf e$, with $g(E)=E\,(G(t,\mathsf e)-G(t,E))\ge0$ we have
\begin{equation}\label{m:eq:Tgg}
u'+u'_*-u-u_*=g(E)+g(E_*)-g(E')-g(E'_*).
\end{equation}
For $E\le\mathsf e$ Lemma~\ref{m:lem:Tweight}(i) gives
\[
g(E)=E\int_E^{\mathsf e}\frac{\omega(t,s)}{1+s}\dd s\le C\,E\,(1+\mathsf e)^{3/4}\,\omega(t,\mathsf e)\int_E^{\mathsf e}\frac{\dd s}{(1+s)^{7/4}}\le C\,\psi_0(t,\mathsf e)\,\min\Bigl\{\Bigl(\frac E{\mathsf e}\Bigr)^{1/4},\ \frac{\mathsf e-E}{E}\Bigr\}.
\]
\emph{Fast-slow.} Let $E_*\le\eta\,\mathsf e$. Then $g(E)+g(E_*)\le C\,\eta^{1/4}\,\psi_0(t,\mathsf e)$. The half length of the interval in \eqref{m:eq:TEprime} is $\frac12\delta|V|\ge\frac12|E-E_*|\ge(\frac12-\eta)\,\mathsf e$. So with a probability of at least $\frac15$ we have $\frac14\mathsf e\le E'\le\frac12\mathsf e$, and there $g(E')\ge\frac14\mathsf e\int_{\mathsf e/2}^{\mathsf e}\frac{\omega\dd s}{1+s}\ge c\,\psi_0(t,\mathsf e)$ by the first part of Lemma~\ref{m:lem:Tweight}(i). For small $\eta$ this is the first claim.

\emph{Fast-fast.} If $\mathsf s>\frac12\eta$, then \eqref{m:eq:Tgg} is at most $C\psi_0(t,\mathsf e)\le C\,\mathsf s^2\psi_0(t,\mathsf e)$. If $\mathsf s\le\frac12\eta$, then by \eqref{m:eq:TEprime} all four energies differ from $\frac12\mathsf e$ at most by $\frac12\mathsf s\,\mathsf e\le\frac14\mathsf e$. The sum of the two energies is the same before and after the collision. So Taylor's formula at $\frac12\mathsf e$ and the bound for $\partial_E^2u$ give the claim. For $\mathsf e\le R_1^2$ we use Taylor's formula too, with $|E-E_*|\le R_1\delta$ and $|\partial_E^2u|\le C(R_1)\,\tau^{-5/4}$.
\end{proof}
From now on $\eta$ has the value of this lemma, and as in \eqref{m:eq:Tpsi}
\[
\psi=\psi_0\,\Bigl(1-\frac{R_1^2}E\Bigr)_+^3,\qquad\hat\psi=\psi_0,\qquad\ell=\psi_0(t,\mathsf e),\qquad\chi(\mathsf a)=\min\{1,\mathsf a\}.
\]
\begin{lemma}\label{m:lem:TW}
Let $R_1$ be large, depending on $\mathsf s_0$. With a number $C_0$ that does not depend on $t$, $T$, $R$ and $R_1$, and in front of $\mathsf r$ also not less than a number that depends on $\mathsf s_0$, \textup{(W1)} holds, \textup{(W2)} holds with $\varepsilon=8/R_1$, and \textup{(W3)} with $\varepsilon=C_0/(\mathsf s_0R_1)$.
\end{lemma}
\begin{proof}
(W1). Let the collision be fast-fast and let $C_0\ge2/\eta$. If $\mathsf e>C_0R_1^2$, then $E,E_*\ge\eta\,\mathsf e\ge2R_1^2$. So the third powers are between $\frac18$ and $1$, and all numbers $\psi_0(t,E)$, $\psi_0(t,E_*)$, $\psi_0(t,\mathsf e)$, $\psi$ and $\psi_*$ are comparable. If $\mathsf e\le C_0R_1^2$, then we use $\mathsf r=\mathsf s^{3/2}\psi_0(t,\mathsf e)$ and $(E-R_1^2)_+^3\le4(E_*-R_1^2)_+^3+4(\mathsf s\,\mathsf e)^3$. This gives the first two inequalities. The third one follows as in Lemma~\ref{m:lem:Tpovzner}, since $E^2|\partial_E^2\psi|\le C\psi_0$ for $E\ge\frac14\mathsf e$ (for $\mathsf s\le\frac12\eta$), and since $\psi'+\psi'_*\le2\psi_0(t,\mathsf e)$ (for $\mathsf s>\frac12\eta$). For the last one let first $\mathsf s\le\mathsf s_0$. Since $|v-w|=\mathsf s\,\mathsf e^{1/2}\ge\mathsf s$, it is a part of Lemma~\ref{m:lem:Tchi}(ii). For $\mathsf s>\mathsf s_0$ it follows from the proof of (W3) below, if $R_1$ is large.

(W2) and (W3). Since $\psi_0$ does not decrease, $\psi+\psi_*\le2\ell$ and $\int(\psi'+\psi'_*)\dd\sigma\le2\ell$. We have $1-\chi'>0$ only if $|v'_1|<1$. After the collision $v_1'$ is uniform on an interval of the length $|v-w|$, so the probability of this is at most $2/|v-w|$. In a fast-slow collision $|v-w|\ge\frac12\mathsf e^{1/2}\ge\frac12R_1$, and for $\mathsf s>\mathsf s_0$ we have $|v-w|\ge\mathsf s_0R_1$. In (W3) moreover $\psi_0(t,\mathsf e)\le C\,(\psi+\psi_*)$ or $\mathsf e\le C_0R_1^2$, and then $\psi_0(t,\mathsf e)\le C\,\mathsf r$. With a probability of at least $\frac12$ we have $E'\ge\frac12\mathsf e$, and the probability of $|v_1'|<1$ is at most $2/(\mathsf s_0R_1)$. So for $\mathsf e>C_0R_1^2$ and large $R_1$ also $\mathsf S\ge c\,\psi_0(t,\mathsf e)$.
\end{proof}

\subsection{The lemma on circles with the weight}
Let $\mathsf N_i$ be as in Section~\ref{m:sec:Tbalance}, let $\mathsf T_i=\int_I\iint(\partial_t\psi)_+f_i\dd v\dd x\dd t$, let $\mathsf L_i$ be the integral of $\mathsf r\dd\mu$ over the fast-fast collisions with the index $i$, and $\mathsf B_i$ the one of $\ell\dd\mu$ over the fast-slow ones. So the sums over $i$ of these numbers are at most $\mathsf T$, $\mathsf L$ and $\mathsf B$.
\begin{lemma}\label{m:lem:TH1}
Let $l\ge4$. For $0\le i<\infty$ the integral of $\psi\chi\dd\mu$ over the collisions in which $(x,v)$ has the class $i$ and which have an index $j>i+l$ is at most $C\,2^{-l}\,(\mathsf N_i+\mathsf L_i+\mathsf B_i)+\mathsf T_i$.
\end{lemma}
\begin{proof}
A particle comes into the class $i$ by a collision at a time $t_0$, with a scale $\mathsf s_0'\in(2^{-i},2^{1-i}]$ and the sum $\mathsf e_0$ of the energies. Let $\sigma$ be the direction of its new velocity, and $E'$, $\mathsf a'$ its energy and amplitude. These do not change until it leaves the class, at its next collision. This one has an index $j>i+l$ only if its scale is at most $2^{1-j}\le2^{-i-l}<\theta$ with $\theta=2^{1-i-l}$. Let $\mathsf k$ be the rate of the kicks in Lemma~\ref{m:lem:Tcircle} for this $\theta$. The integral that we want is at most the sum over all these births of
\[
\int_{\Sph}\chi(\mathsf a')\int_{t_0}^T\psi(t,E')\,\mathsf k(t)\,e^{-\int_{t_0}^t\nu}\dd t\dd\sigma .
\]
We use $\psi(t,E')\le\psi(t_0,E')+\int_{t_0}^t(\partial_t\psi)_+(s,E')\dd s$. For the second part we exchange the integrals over $s$ and $t$. The integral of $\mathsf k\,e^{-\int_{t_0}^t\nu}$ over $t\ge s$ is at most $e^{-\int_{t_0}^s\nu}$. So the sum over all births gives at most the integral of $(\partial_t\psi)_+f_i$, that is, $\mathsf T_i$.

\emph{The first part.} On a circle, that is, for fixed $\sigma_1$, \emph{the amplitude $\mathsf a'$ is constant}, because it depends only on the height and on the vertical velocity. In the proof of Lemma~\ref{m:lem:Tcircle} the mean over $\omega$ of the integral of $\mathsf k\,e^{-\int\nu}$ is at most $\min\{1,C\lambda/r\}$ with $C\lambda/r\le C2^{-l}(1-\sigma_1^2)^{-1/2}$. Let $\bar\psi$ be the maximum of $\psi(t_0,E')$ over $\sigma$ and $\bar\chi$ the one of $\chi(\mathsf a')$. So the first part is at most $C2^{-l}\,\bar\psi\,\bar\chi$. By Lemma~\ref{m:lem:Tchi}(i) $\bar\chi$ is at most four times the mean of $\chi(\mathsf a')$. For $\mathsf e_0\le R_1^2$ the weight $\psi$ of the new particles is zero until their next collision, and there is nothing to show. So let $\mathsf e_0>R_1^2$. We compare with $\mathsf S$ for the collision at $t_0$.
\begin{itemize}
\item[--] Fast-slow, or $\mathsf e_0\le C_0R_1^2$ and $\mathsf s_0'>\mathsf s_0$: here $\bar\psi\le\psi_0(t_0,\mathsf e_0)$, which is $\ell$ or at most $C\,\mathsf r$.
\item[--] Fast-fast with $\mathsf e_0>C_0R_1^2$ and $\mathsf s_0'>\mathsf s_0$: here $\bar\psi\le\psi_0(t_0,\mathsf e_0)\le C\,\mathsf S$ by the last sentence in the proof of Lemma~\ref{m:lem:TW}.
\item[--] Fast-fast with $\mathsf s_0'\le\mathsf s_0$: the values of $\psi(t_0,E')$ for two directions differ at most by a factor $C$ and by $C\,\mathsf r$, as in (W1). So $\bar\psi\,\bar\chi\le C\,\mathsf S+C\,\mathsf r$.
\end{itemize}
Both particles after the collision come into the class $i$. By the symmetry between them the integral of $\mathsf S\dd\mu$ over the collisions with the index $i$ is $2\,\mathsf N_i$. This proves the lemma.
\end{proof}

\subsection{Nearly parallel pairs}
In the average over the velocity of a newborn particle, pairs with $v_1$ very near to $w_1$ must be left out. They are few, because of the entropy.
\begin{lemma}\label{m:lem:Tparallel}
Let $0<\kappa_0\le1$ and $\kappa_0R_1^2\ge2$, and let $\Lambda=e^{\kappa_0\mathsf e}$. The integral of $p_j\,(\psi\chi+\psi_*\chi_*)\dd\mu$ over the fast-fast collisions with $|v_1-w_1|<|v-w|/\Lambda$ is at most
\[
C\,e^{-\kappa_0R_1^2/2}\,(\mathsf Y+\mathsf B)+\frac C{\kappa_0}\,\mathsf D_B(I)+C\,\mathsf L .
\]
Here $\mathsf D_B(I)$ is the integral of $\frac14B\,(f'f'_*-ff_*)\log\frac{f'f'_*}{ff_*}$, and $C$ depends on $C_0$ and $\mathsf s_0$.
\end{lemma}
\begin{proof}
By (W4) for $\mathsf s\le\mathsf s_0$, and by the last inequality in (W1) for $\mathsf s>\mathsf s_0$, the weight is at most $C\,p_j\,(\mathsf S+\mathsf r)$. \emph{The number $p_j\mathsf S$ depends only on $x$, $V$ and $|v-w|$, and so it is the same after the collision,} and the same holds for $\Lambda$ and $B$. Let $\mathsf X=ff_*$ and $\mathsf X'=f'f'_*$. Where $\mathsf X\ge\Lambda^{1/2}\mathsf X'$, the integrand of $\mathsf D_B$ is at least $\frac18(1-\Lambda^{-1/2})\,B\,\mathsf X\log\Lambda$. There $p_j\mathsf S\le2\psi_0(t,\mathsf e)\le4\mathsf e=4\kappa_0^{-1}\log\Lambda$, and $\Lambda\ge e^2$. This gives the second term. Where $\mathsf X<\Lambda^{1/2}\mathsf X'$, we exchange the velocities before and after the collision. Then the condition is $|v_1'-w_1'|<|v-w|/\Lambda$, and since $v'_1-w'_1=|v-w|\,\sigma_1$, its probability is at most $1/\Lambda$. So this part is at most the integral of $C\Lambda^{1/2}\Lambda^{-1}\,p_j\,\mathsf S\dd\mu$ over all collisions with $\mathsf e\ge R_1^2$. The fast-fast ones give $Ce^{-\kappa_0R_1^2/2}\,\mathsf Y$. The exchanged collision may also be fast-slow, and for these $p_j\mathsf S\le2\ell$.
\end{proof}

\subsection{A clock for each path}\label{m:sec:Kclock}
A fast particle meets the slow gas again and again. We need this in a form that holds at all times, for all amplitudes, and also if the particle is kicked by other fast particles in between. \emph{The mirror carries the weight of the gas, and it can do this only if gas falls down.} So the slow gas passes also a particle that skims over the ground. We make a clock of this. It runs along each path, contacts do not set it back, and only slow particles that pass can do so.

\emph{Setting.} Let $f_n$ be the approximate solutions with the kernels $B_n$ in the proof of Theorem~\ref{m:thm:Iexist}, and let $f$ be their limit. We fix a time $T$ and consider $n\to\infty$. We use the notation of Sections~\ref{m:sec:Tbalance} and~\ref{m:sec:Tpairs} on $I=[T_0,T]$, with the index $n$ where it is necessary, and the weight \eqref{m:eq:Tpsi}, where also
\begin{equation}\label{m:eq:Kpsi}
\psi_0(t,E')\le C_0\,\psi_0(t,E)\ \ (1\le E'\le2E),\qquad\partial_t\psi_0\le h_0\,E^{-1/2}\,\psi_0,
\end{equation}
with a number $0<h_0\le1$, $\psi_0\le C_I(1+E)$ on $I$ with a number $C_I$ that may depend on $I$, and $\ell(t,\mathsf e)=\psi_0(t,\mathsf e)$. For a particle with the energy $E$ and the amplitude $\mathsf a$ let
\begin{equation}\label{m:eq:Kweight}
\varpi=\Bigl(\frac{1+\mathsf a^2}{1+2E}\Bigr)^{b/2}\le1,\quad\tilde p_i=\max\{p_i,\varpi\}\ (i\le\infty),\quad\mathsf F=\int_I\iint\frac{\psi}{(1+\mathsf a^2)^{1/2}}\sum_{i\le\infty}\tilde p_if_i\dd v\dd x\dd t .
\end{equation}
Constants $C$ and $c$ depend only on $C_0$, $\mathsf s_0$, $\eta$, the mass, the energy and the entropy of $f_0$, \emph{and not on $b\in(0,\frac12]$, $T_0$, $T$, $R_1$, $h_0$ and $n$}. Since $\mathsf a^2\le2E$, we have $(1+\mathsf a^2)^{-1/2}\varpi\ge(1+2E)^{-1/2}$. So
\begin{equation}\label{m:eq:KT}
\mathsf T\le C\,h_0\,\mathsf F .
\end{equation}

\emph{The slow gas.} Let $\xi$ be a smooth function on $[0,\infty)$ that does not increase, with $\xi=1$ on $[0,1]$ and $\xi=0$ on $[2,\infty)$. By the bounds for the entropy and the energy there are numbers $\mathsf a_2\in(0,1]$, $\kappa_1\in(0,1]$ and $S_0\ge1$ such that at all times the mass of $f$ in $\{x\le\mathsf a_2^2\}$ is at most $\frac m8$, the one in $\{E_1\le2\kappa_1\}$ at most $\frac m{32}$, and the one in $\{E\ge S_0\}$ at most $\frac m{32}$. We fix them, and also a number $\epsilon_0\le\frac12\min\{\mathsf a_2^2,\kappa_1\}$ such that the mass in $\{x\le\epsilon_0\}$ is at most $\frac m{32}$ at all times. For $S\ge1$ let
\[
M_S(t,x)=\int_x^\infty\!\!\int\xi_Sf(t,y,w)\dd w\dd y,\qquad \mathcal J(t,x)=\int_x^\infty\!\!\int w_1\,\xi_*f(t,y,w)\dd w\dd y
\]
with $\xi_S=\xi(E(y,w)/S)$ and $\xi_*=\xi_{S_0}\,(1-\xi(E_1(y,w)/\kappa_1))$.
\begin{lemma}\label{m:lem:Kfields}
There is a measure $\mu\ge0$ on $[0,\infty)$ with $\mu(J)\le C\,(1+|J|)^{1/2}$ for all intervals $J$, such that for all $S\ge1$
\begin{equation}\label{m:eq:Kfields}
\begin{aligned}
\partial_tM_S&=\int w_1\,\xi_S\,f(t,x,w)\dd w+\mathsf e_M,&S^{1/2}|\mathsf e_M|&\le C\mu,\\
\partial_t\mathcal J&=\int w_1^2\,\xi_*\,f(t,x,w)\dd w-\int_x^\infty\!\!\int\xi_*f\dd w\dd y+\mathsf e_{\mathcal J},&|\mathsf e_{\mathcal J}|&\le C\mu .
\end{aligned}
\end{equation}
These are equations and inequalities between measures in $t$. They hold for almost every $x$, with the same $\mu$ and with one exceptional set of $x$ for all $S$. (It is enough to consider rational numbers $S$, because both sides are continuous in $S$.)
\end{lemma}
\begin{proof}
We prove this for $f_n$ with $\mu_n=\int B_n|v-w||f'f'_*-ff_*|\dd\sigma\dd w\dd v\dd x\dd t$, where $f=f_n$ under the integral. The functions $\xi_S$ and $\xi_*$ are constant on the paths. So the equation for $f_n$, multiplied by $\xi_S$ or by $w_1\xi_*$ and integrated over $y>x$, gives \eqref{m:eq:Kfields}, where $\mathsf e_M$ and $\mathsf e_{\mathcal J}$ are the integrals of $\varphi\,Q_{B_n}(f_n,f_n)$ over $w$ and $y>x$ with $\varphi=\xi_S$ and $\varphi=w_1\xi_*$. By symmetry the integral of $\varphi\,Q_{B_n}(f_n,f_n)$ over $w$ is a quarter of the one of $B_n(\varphi+\varphi_*-\varphi'-\varphi'_*)(f'f'_*-ff_*)$. As a function of the velocity the first $\varphi$ has the Lipschitz constant $CS^{-1/2}$, and the second one $C$, because $|w|\le2S^{1/2}$ on the support of $\xi_S$ and $|w_1|\le2$ where the last factor of $\xi_*$ varies. Since $|v'-v|\le|v-w|$ and $|v'_*-w|\le|v-w|$, this proves the inequalities. By \eqref{m:eq:GKN} with the weight $|v-w|$, by Lemma~\ref{m:lem:Ecubic} on the interval $J$ and by the bound for the dissipation
\[
\mu_n(J)\le C\Bigl(\int_J\int B_n|v-w|^2ff_*\Bigr)^{1/2}\mathsf D_n(J)^{1/2}\le C\,(1+|J|)^{1/2} .
\]
A subsequence of $\mu_n$ converges weakly to a measure $\mu$. For the left sides and the integrals over $w$ we can pass to the limit in the sense of distributions, since the functions $(1+|w|^2)f_n$ are uniformly integrable on bounded time intervals by Proposition~\ref{m:prop:Eenergy}.
\end{proof}

\emph{The clock.} Let $m_0=\frac{15}{16}m$, let $\vartheta(\mathsf a)$ be smooth and nondecreasing with $\vartheta=0$ for $\mathsf a\le\frac12\mathsf a_2$ and $\vartheta=1$ for $\mathsf a\ge\mathsf a_2$, and
\[
k(z)=\tfrac12\bigl((1+z^2)^{1/2}-z\bigr),\qquad\text{so that}\quad k(-z)-k(z)=z,\quad-1\le k'\le0,\quad0\le k(z)\le1+|z| .
\]
For $\epsilon>0$ let $M_S^\epsilon$ and $\mathcal J^\epsilon$ be the means of $M_S(t,\cdot)$ and $\mathcal J(t,\cdot)$ over the interval $[x,x+\epsilon]$. For them \eqref{m:eq:Kfields} holds for each $x$, with the means of the integrals. For $E\ge R_1^2$ and a constant $C_1$ let
\begin{equation}\label{m:eq:Kclock}
\Gamma=\vartheta\,\Bigl(v_1+\frac2{m_0}\,k(v_1)\,M^\epsilon_{\eta E/2}+2\,(1+\mathsf a^2)^{1/2}\Bigr)+\frac2{m_0}\,\bigl(\mathcal J^\epsilon+\lambda(t)\bigr)+C_1 ,
\end{equation}
where the bounded function $\lambda$ will be chosen now. \emph{The first cut-off in $\Gamma$ is large, and it depends on the energy of the particle itself. The second one is fixed.} In both cases only partners with an energy of at most $\eta E$ occur, if $2S_0\le\eta R_1^2$.
\begin{lemma}\label{m:lem:Kclock}
There are $C_1$ and a function $\lambda$ with $0\le\lambda\le C$ such that $(1+\mathsf a^2)^{1/2}\le C\,\Gamma\le C^2(1+\mathsf a^2)^{1/2}$ and the following holds for $\epsilon\le\epsilon_0$ and $R_1\ge C$. On the path of a particle with $E\ge R_1^2$ contacts with the mirror do not increase $\Gamma$, and
\begin{equation}\label{m:eq:Kpath}
\frac{\dd\Gamma}{\dd t}\le-\frac12+C\,(1+\mathsf a)\,\Upsilon^\epsilon(t,X(t),V(t)),\qquad\Upsilon(t,x,v)=\int_{\mathsf W(x,v)}|v_1-w_1|\,f(t,x,w)\dd w .
\end{equation}
This is an inequality of measures on the time axis, because the errors in Lemma~\ref{m:lem:Kfields} and $\lambda$ are controlled by the measure $\mu$ only, which may have a singular part. Here $\mathsf W(x,v)$ is the set of the slow partners, $E(x,w)\le\eta\,E(x,v)$, for which $\mathsf a(x,v)\ge\frac12\mathsf a_2$ or $E_1(x,w)\ge\frac12\kappa_1$, and $\Upsilon^\epsilon(t,x,v)$ is the mean over $z\in[0,\epsilon]$ of the same integrals of $f(t,x+z,w)$.
\end{lemma}
\begin{proof}
\emph{Contacts.} At $x=0$ the mass $M^\epsilon_{\eta E/2}$ is at least $m-\frac m{32}-\frac m{32}=m_0$ for $\epsilon\le\epsilon_0$, by the choice of $S_0$ and $\epsilon_0$. At a contact $v_1$ jumps from $-\mathsf a$ to $\mathsf a$, that is, by $2\mathsf a$, and $\frac2{m_0}k\,M^\epsilon$ by $-\frac2{m_0}\mathsf a\,M^\epsilon\le-2\mathsf a$. The other terms do not change.

\emph{Flight.} Along the path $\dot V_1=-1$, and by \eqref{m:eq:Kfields}
\[
\frac{\dd}{\dd t}M_S=\int(w_1-V_1)\,\xi_Sf\dd w+\mathsf e_M,\qquad\frac{\dd}{\dd t}\mathcal J=\int w_1(w_1-V_1)\,\xi_*f\dd w-M_*+\mathsf e_{\mathcal J} ,
\]
where $M_*$ is the mass above $x$ with the weight $\xi_*$, and the same for the means over $[x,x+\epsilon]$. We collect the terms without a partner. Since $-k'\le1$ and $M_{\eta E/2}\le M_*+\frac m{32}+\frac m{32}$, they are at most
\[
\vartheta\Bigl(-1+\frac2{m_0}M^\epsilon_{\eta E/2}\Bigr)-\frac2{m_0}M^\epsilon_*\le\vartheta\Bigl(-1+\frac2{15}\Bigr)-(1-\vartheta)\,\frac2{m_0}\,M^\epsilon_* .
\]
If $\vartheta<1$, then $\mathsf a<\mathsf a_2$ and $x\le\frac12\mathsf a_2^2$. There $M^\epsilon_*\ge m-\frac m8-\frac m{32}-\frac m{32}=\frac{26}{32}m$ for $\epsilon\le\epsilon_0$, and $\frac2{m_0}M^\epsilon_*\ge1$. So these terms are at most $-\frac45$. The terms with a partner are at most $C(1+\mathsf a)\Upsilon^\epsilon$, because $k\le1+\mathsf a$, because $M_{\eta E/2}$ occurs only for $\mathsf a\ge\frac12\mathsf a_2$, and because $|w_1|\le2S_0^{1/2}$ and $E_1\ge\kappa_1$ in $\mathcal J$. The heights in the mean differ by at most $\epsilon$, and so the partners belong to $\mathsf W$.

\emph{The errors.} By Lemma~\ref{m:lem:Kfields} with $S=\frac12\eta E$ and $k\le1+\mathsf a\le CE^{1/2}$ the errors contribute at most $C_2\mu$, \emph{with a constant $C_2$ that does not depend on $E$.} For each $c_3>0$ we have $\mu(J)\le c_3|J|+C(c_3)$. Let
\[
\lambda(t)=\frac{m_0C_2}2\,\sup_{t\le s\le T}\bigl(\mu((t,s])-c_3(s-t)\bigr)\in[0,C].
\]
Then $\lambda(t)+\frac{m_0C_2}2(\mu((0,t])-c_3t)$ does not increase. So $\frac2{m_0}\dot\lambda\le-C_2\mu+C_2c_3$, and this absorbs the errors, if $C_2c_3\le\frac1{15}$. Together this gives \eqref{m:eq:Kpath}. Finally, $|\mathcal J|\le C$, and the first bracket in \eqref{m:eq:Kclock} lies between $(1+\mathsf a^2)^{1/2}$ and $C(1+\mathsf a^2)^{1/2}$. So we can choose $C_1$.
\end{proof}
\begin{proposition}\label{m:prop:Kclock}
There are $C$ and $h_*>0$ such that for $R_1\ge C$, $h_0\le h_*$ and each fixed $T$ the numbers that belong to $f_n$ satisfy
\[
\mathsf F_n\le C\Bigl(\iint\psi(T_0)\,f_n(T_0)\dd v\dd x+\mathsf B_n+\mathsf Y_n+\mathsf L_n\Bigr)+\mathsf o(1)\qquad(n\to\infty).
\]
The term $\mathsf o(1)$ tends to zero for fixed $T_0$, $T$, $R_1$, $b$ and a fixed weight. With \eqref{m:eq:KT} this is \textup{(H3)}, where $\mathsf o(1)$ is a part of the number at the end of \textup{(H3)}, and it bounds $\mathsf T_n$ too.
\end{proposition}
\begin{proof}
We take $\Gamma$ with the fields $M^\epsilon$, $\mathcal J^\epsilon$ of the limit $f$ and use it for $f_n$. Let $N\ge1$ be a large number and
\[
\Theta_i=\xi\Bigl(\frac EN\Bigr)\,\psi\,(1+\mathsf a^2)^{-1/2}\,\Gamma\,\tilde p_i ,
\]
\emph{so that only bounded energies occur.} By Lemma~\ref{m:lem:Kclock} $0\le\Theta_i\le C\psi\,\tilde p_i$. We consider $\Pi(t)=\sum_{i\le\infty}\iint\Theta_i\,f_{i,n}\dd v\dd x\le C\iint\psi f_n$. Let $\mathsf F_n^N$ be the number $\mathsf F_n$ with the additional factor $\xi(E/N)$. Since $\psi\le C_I(1+E)$, the difference $\mathsf F_n-\mathsf F_n^N$ is at most $C_I|I|$ times the supremum over $t\in I$ of the integral of $(1+E)f_n$ over $\{E\ge N\}$. By \eqref{m:eq:EPhi} for $f_n$ this tends to zero for $N\to\infty$, uniformly in $n$.

\emph{Free motion.} Only $\Gamma$ and $\psi$ change along a path. (Along almost every path $f_{i,n}$ is absolutely continuous, and $\Gamma$ has bounded variation and jumps only downwards, where $\lambda$ jumps and at the contacts with the mirror. So the product rule holds as an inequality of measures.) So by Lemma~\ref{m:lem:Kclock}, \eqref{m:eq:Kpsi} and \eqref{m:eq:KT} the free motion changes $\Pi$ on $I$ at most by
\[
-\frac12\mathsf F_n^N+C\,h_0\,\mathsf F_n+C\int_I\iint_{\{E\le2N\}}\psi\,\Upsilon^\epsilon f_n\dd v\dd x\dd t .
\]

\emph{The slow gas pays.} We claim that for each $N$ the last integral is at most $C\,\mathsf B_n+\mathsf o(1)$, if first $n\to\infty$ and then $\epsilon\to0$. Let $\Upsilon_n(t,x,v)$ be the integral of $B_n\frac{|v_1-w_1|}{|v-w|}f_n(t,x,w)$ over $\mathsf W(x,v)$. These collisions are fast-slow, because $E(x,w)\le\eta\,E(x,v)<\eta\,\mathsf e$. So the integral of $\psi\Upsilon_nf_n$ is at most $C\mathsf B_n$ by \eqref{m:eq:Kpsi}. It remains to show that the integral of $\psi\,(\Upsilon^\epsilon-\Upsilon_n)_+f_n$ over $\{E\le2N\}$ tends to zero. There $\psi$ is bounded, and $\Upsilon^\epsilon\le C(\epsilon,N)$, because the mean of the density over $[x,x+\epsilon]$ is at most $m/\epsilon$. By the convergence of the averages $\Upsilon_n(t,x,v)$ converges to $\Upsilon(t,x,v)$ in $L^1$ on bounded sets of $(t,x)$, uniformly for $|v|\le(4N)^{1/2}$. (The set $\mathsf W(x,v)$ has a sharp edge. But since the functions $f_n$ are uniformly integrable, the averages converge also for functions of $w$ that are bounded and not continuous, and the ones that occur here form a compact set in $L^1$.) Therefore $(\Upsilon^\epsilon-\Upsilon_n)_+$ is bounded by $C(\epsilon,N)$ and converges to $(\Upsilon^\epsilon-\Upsilon)_+$ in measure, uniformly in $v$, and since $f_n$ converges weakly in $L^1$, the integral of $\psi\,(\Upsilon^\epsilon-\Upsilon_n)_+f_n$ converges to the one of $\psi\,(\Upsilon^\epsilon-\Upsilon)_+f$. For $\epsilon\to0$ this tends to zero by Lemma~\ref{m:lem:Kmoll} below.

\emph{Collisions.} Those with $\mathsf e\le R_1^2$ change nothing. A fast-slow collision increases $\Pi$ at most by $C\int(\psi'+\psi'_*)\dd\sigma\le C\ell$. We consider a fast-fast collision with the index $j$ and $\delta=|v-w|$. For $\mathsf s>\mathsf s_0$ the increase is at most $C\int(\psi'+\psi'_*)\dd\sigma\le Cp_j\mathsf S+C\mathsf r$ by \textup{(W1)}. Let $\mathsf s\le\mathsf s_0$, and let $\mathsf a_V=(V_1^2+2x)^{1/2}$ with $V=\frac12(v+w)$. We claim that in the mean over $\sigma$ the increase is at most $Cp_j\,(\psi+\psi_*)\min\{1,\mathsf a_V+\delta\}+C\mathsf r$. By Lemma~\ref{m:lem:Tchi}(ii) this is at most $Cp_j\mathsf S+C\mathsf r$.
\begin{itemize}
\item[--] \emph{Let $\delta>\frac14(1+\mathsf a_V^2)^{1/2}$.} The new amplitudes are at most $\mathsf a_V+\delta\le5\delta$, and the new energies are comparable with $\mathsf e$. So $\varpi'\le C(\delta^2/\mathsf e)^{b/2}\le Cp_j$, and the new values $\Theta_j$ are at most $Cp_j\psi'$. Moreover $\delta\ge\frac14$.
\item[--] \emph{Let $\delta\le\frac14(1+\mathsf a_V^2)^{1/2}$.} Then the new amplitudes satisfy $1+\mathsf a'^2\ge3\delta^2$. Since $2^{-j}<\delta\,\mathsf e^{-1/2}$, this gives $p_j\le\varpi'$. So after the collision the values are the ones of $\Theta_\infty$, which has the factor $\varpi$ in place of $\tilde p_i$, and before it they were \emph{at least} these. It is enough to estimate the change of the sum of the two values of $\Theta_\infty$. Since $v+w$ does not change, it is of second order. As a function of $v$ at fixed $(t,x)$ $\Theta_\infty$ is smooth: in $E$ on the scale $E$, also with the factor $\xi(E/N)$ and uniformly in $N$, in $\mathsf a^2$ on the scale $1+\mathsf a^2$, and in $v_1$ by the terms $v_1$ and $k(v_1)$, where $0\le k''(z)\le\frac12(1+z^2)^{-3/2}$. ($\Gamma$ depends on $E$ only by $M^\epsilon_{\eta E/2}$, and $E\,\partial_EM_{\eta E/2}$ and $E^2\partial_E^2M_{\eta E/2}$ are bounded.) So the change is at most
\[
C\,(\psi+\psi_*)\,\varpi_V\Bigl(\frac{\delta^2}{1+\mathsf a_V^2}+\frac{\min\{\delta,\delta^2\}}{(1+\mathsf a_V^2)^{1/2}}\Bigr)+C\mathsf r\le C\,(\psi+\psi_*)\,\varpi_V\,\frac{\min\{\delta,\delta^2\}}{(1+\mathsf a_V^2)^{1/2}}+C\mathsf r,
\]
with $\varpi_V=((1+\mathsf a_V^2)/\mathsf e)^{b/2}$. (Here $\delta\le(1+\mathsf a_V^2)^{1/2}$ was used for $\delta\ge1$.) We divide the first term by $p_j\ge c\,(\delta^2/\mathsf e)^{b/2}$ and leave $C\mathsf r$ as it is. For $\delta\ge1$ the quotient is at most $C(\psi+\psi_*)(\delta/(1+\mathsf a_V^2)^{1/2})^{1-b}\le C(\psi+\psi_*)$. For $\delta\le1$ it is at most $C(\psi+\psi_*)\,\delta^{2-b}(1+\mathsf a_V^2)^{(b-1)/2}\le C(\psi+\psi_*)\min\{1,\delta\}$.
\end{itemize}
Now $\Pi(T)\ge0$ gives a bound for $\mathsf F_n^N$. We let $n\to\infty$, then $\epsilon\to0$ and then $N\to\infty$, and the proposition follows, if $Ch_0\le\frac14$.
\end{proof}
\begin{lemma}\label{m:lem:Kmoll}
For each $N$ and each bounded interval $I$ the integral of $|\Upsilon^\epsilon-\Upsilon|\,f$ over $t\in I$ and $R_1^2\le E\le2N$ tends to zero for $\epsilon\to0$.
\end{lemma}
\begin{proof}
Let $50\kappa=\min\{\frac18\mathsf a_2^2,\frac12\kappa_1\}$, and let $\xi^{\mathrm l}=\xi(E_1/\kappa)$. This function of $(x,v)$ is constant on the flights, it is $1$ for $E_1\le\kappa$ and $0$ for $E_1\ge2\kappa$. We use it always at the place where the particle is. Let
\[
f^{\mathrm l}=\xi^{\mathrm l}f,\qquad f^{\mathrm h}=(1-\xi^{\mathrm l})\,f\,\mathbf 1_{\{E\le3N\}},\qquad f^{\mathrm H}=f\,\mathbf 1_{\{E_1\ge50\kappa,\ E\le3N\}} .
\]
\emph{Step 1: three integrals.} For $0\le z\le\min\{\kappa,N\}$ let $\mathsf J_{\mathrm{hh}}(z)$, $\mathsf J_{\mathrm{Hl}}(z)$ and $\mathsf J_{\mathrm{lH}}(z)$ be the integrals
\[
\int_I\int_0^\infty\!\int\!\int|v_1-w_1|\,F(t,x,v)\,G(t,x+z,w)\dd w\dd v\dd x\dd t
\]
for $(F,G)=(f^{\mathrm h},f^{\mathrm h})$, $(f^{\mathrm H},f^{\mathrm l})$ and $(f^{\mathrm l},f^{\mathrm H})$. \emph{We claim that it is enough to show that each of them is finite and continuous at $z=0$.} Let $z_n\to0$. Since translations are continuous in $L^1$, we have $G(t,x+z_n,w)\to G(t,x,w)$ for a subsequence and almost all $(t,x,w)$. So the functions in the integrals converge almost everywhere to the one for $z=0$. If the integrals converge too, then by Scheff\'e's lemma the functions converge in $L^1$, and
\begin{equation}\label{m:eq:Kscheffe}
\int_I\iiint|v_1-w_1|\,F(t,x,v)\,|G(t,x+z_n,w)-G(t,x,w)|\dd w\dd v\dd x\dd t\to0 .
\end{equation}
Now let $E(x,v)\le2N$ and $w\in\mathsf W(x,v)$. We write $f(t,x+z,w)-f(t,x,w)$ as the sum of the same differences for $f^{\mathrm l}$ and $f^{\mathrm h}$. (The energy of $(x+z,w)$ is at most $3N$.) If $E_1(x,v)\le2\kappa$, then by the definition of $\mathsf W$ we have $E_1(x+z,w)\ge E_1(x,w)\ge50\kappa$, so that $f^{\mathrm h}=f^{\mathrm H}$ at both places and $f^{\mathrm l}=0$. The difference for $f^{\mathrm l}$ is not zero only if $E_1(x,w)\le2\kappa$, and then $E_1(x,v)\ge50\kappa$. So
\[
f(t,x,v)\,|f(t,x+z,w)-f(t,x,w)|
\]
is at most the sum of the three functions $F(t,x,v)\,|G(t,x+z,w)-G(t,x,w)|$. We take the mean over $z\in[0,\epsilon]$ and use \eqref{m:eq:Kscheffe}. This proves the lemma.

\emph{Step 2: paths.} We write a function on the paths as $f^\sharp(t)$. On paths with $E_1\ge\kappa$ it is continuous, and it is at most
\[
\bar f=f^\sharp(\inf I)+\int_IQ^+(f,f)^\sharp\dd t ,
\]
and $\bar f$ is integrable over these paths with respect to the invariant measure $\dd x\dd v$ at the time $\inf I$, by Theorem~\ref{m:thm:Iexist}(iii). For fixed $z$ the map that sends $(t,x,v_1,w_1)$ to the vertical paths through $(x,v_1)$ and $(x+z,w_1)$ at the time $t$ is, outside of a null set, locally one to one, with the Jacobian $|v_1-w_1|$. So null sets of paths do no harm, for each fixed $z$.

\emph{Both are high.} Hence $\mathsf J_{\mathrm{hh}}(z)$ is the integral over all pairs of paths $X$, $Y$ of the sum of $F^\sharp(t)\,G^\sharp(t)$ over the times $t\in I$ with $Y(t)-X(t)=z$. Between two contacts of the two paths $Y-X$ is an affine function of $t$. So there are at most $C(\kappa)(1+|I|)$ such times, if we leave out the pairs for which $Y-X$ is constant on an interval, a null set. For almost all pairs $Y-X$ is not zero at the contacts and at the ends of $I$. Then for $z\to0$ the times converge to the ones for $z=0$, and their number is the same for small $z$. Since $F^\sharp$ and $G^\sharp$ are continuous and at most $\bar f$, dominated convergence shows that $\mathsf J_{\mathrm{hh}}$ is finite and continuous at $z=0$.

\emph{One is low.} Let $Y$ be the path of the particle with $E_1\ge50\kappa$. In $\mathsf J_{\mathrm{Hl}}$ the low particle is at the height $Y+z$, and in $\mathsf J_{\mathrm{lH}}$ at the height $Y-z$. So we have to consider for $\varsigma=z$ and for $\varsigma=-z$ the integral over all these paths of
\begin{equation}\label{m:eq:Kcross}
\int_If^{\mathrm H\sharp}(t)\,\dd\mu_\varsigma(t),\qquad\dd\mu_\varsigma=\int|\dot Y-v_1|\,f^{\mathrm l}(t,Y+\varsigma,v)\dd v\dd t ,
\end{equation}
where $f^{\mathrm l}(t,y,\cdot)=0$ for $y<0$. \emph{There is no integrable majorant for the low gas, but its crossings can be counted.} For $x\ge0$ let
\[
L(t,x)=\int_0^x\!\int f^{\mathrm l}\dd v\dd y,\qquad S(t,x)=\int_0^x\!\int(1-\xi^{\mathrm l})\,Q(f,f)\dd v\dd y ,
\]
and let $L=S=0$ for $x<0$. The function $(1-\xi^{\mathrm l})Q(f,f)$ is integrable over $I\times(0,\infty)\times\R^3$ by Theorem~\ref{m:thm:Iexist}(iii). So $|S(t,x)|\le\mathsf s(t)$ with an integrable function $\mathsf s$, and $S(t,\cdot)$ is continuous for almost every $t$. In the sense of distributions
\begin{equation}\label{m:eq:Klow}
\partial_xL=\int f^{\mathrm l}\dd v,\qquad\partial_tL=-\int v_1\,f^{\mathrm l}\dd v-S .
\end{equation}
For the second equation we write $L$ as the whole mass $m$ minus the mass above $x$ and minus the mass below $x$ with the weight $1-\xi^{\mathrm l}$. For the mass above $x>0$ all vertical energies are at least $x$, so $Q(f,f)$ is integrable there, and its integral over $v$ is zero. For the last mass we use the equation for $(1-\xi^{\mathrm l})f$, and there is no flux at the wall, because $\xi^{\mathrm l}$ is even in $v_1$. \emph{So $Q(f,f)$ is never integrated down to the ground without the weight.} All derivatives in \eqref{m:eq:Klow} are locally integrable functions, also across $x=0$, since $L(t,0)=0$. Moreover $L$ is continuous, because $f$ is continuous in $t$ with values in $L^1$. Between a turn and a contact the map from the time and the initial phase of the path $Y$ to $(t,Y(t)+\varsigma)$, for a fixed vertical energy, is smooth and locally invertible. We use this near each point of such a branch, and countably many such pieces are enough. So for almost all paths $Y$, and for all $\varsigma$ in a given sequence that tends to zero and for $\varsigma=0$, the function $L(t,Y+\varsigma)$ is absolutely continuous there, and
\[
\frac{\dd}{\dd t}L(t,Y+\varsigma)=\int(\dot Y-v_1)\,f^{\mathrm l}(t,Y+\varsigma,v)\dd v-S(t,Y+\varsigma).
\]
Where $f^{\mathrm l}(t,Y+\varsigma,\cdot)\ne0$, we have $Y\le3\kappa$, so $\dot Y^2\ge2(50\kappa-3\kappa)=94\kappa$, while $v_1^2\le4\kappa$. \emph{Hence the integral has the sign of $\dot Y$.} Let $J$ be an interval in $I$ between two successive turns or contacts of $Y$, and let $[t_1,t_2]\subset J$. Then
\[
\mu_\varsigma([t_1,t_2])=\pm\Bigl(L(t_2,Y+\varsigma)-L(t_1,Y+\varsigma)+\int_{t_1}^{t_2}S(t,Y+\varsigma)\dd t\Bigr),
\]
with the sign of $\dot Y$ on $J$. For $\varsigma\to0$ this converges to the value for $\varsigma=0$, and it is at most $m+\int_I\mathsf s\dd t$. There are at most $C(\kappa)(1+|I|)$ intervals $J$. So for almost every path $Y$ the measures $\mu_\varsigma$ converge weakly to $\mu_0$, which has no atoms, and their total mass is bounded. Since $f^{\mathrm H\sharp}$ is continuous on $I$, the first integral in \eqref{m:eq:Kcross} converges, and it is at most $C\bar f$. By dominated convergence $\mathsf J_{\mathrm{Hl}}$ and $\mathsf J_{\mathrm{lH}}$ are finite and continuous at $z=0$.
\end{proof}

\subsection{Two particles that have flown freely}\label{m:sec:Khits}
Now we prove (H2). The danger is a pair that flies nearly in parallel, because it stays together for a long time. We average over the velocity of the particle that was born later. Above a mirror the two may meet in many flights, and there are velocities for which the flow focuses the particles. \emph{This does no harm, because it focuses either the velocities or the places, but not both.}
\begin{lemma}\label{m:lem:Kflight}
Let $\mathsf J$ be a bounded interval, $t_0\in\R$ and $y\ge0$. For $\zeta\in\mathsf J$ let $X_\zeta$ be the path that begins at the time $t_0$ at the height $y$ with the vertical velocity $\zeta$, and let $Y$ be any other vertical path. We leave out the at most two $\zeta$ for which $X_\zeta$ and $Y$ are at the same height during a whole interval of time. For $n\ge0$ and $\lambda>0$ let $\mathsf Z_n(\lambda)$ be the set of all other $\zeta\in\mathsf J$ such that $X_\zeta$ meets $Y$ between its $n$-th and its $(n+1)$-st contact with the mirror, with a vertical relative velocity of at most $\lambda$. (For $n=0$ this is the part of the path before the first contact.) Then $|\mathsf Z_n(\lambda)|\le C(n+1)^2\lambda$, where $C$ is a number. In each flight of $X_\zeta$ there are at most $C(n+1)$ meetings.
\end{lemma}
\begin{proof}
Let $u=(\zeta^2+2y)^{1/2}$ be the amplitude of $X_\zeta$, $\mathsf a$ the one of $Y$, and $q$ the difference of the vertical velocities $v_1$, $w_1$ at a meeting. Since the heights are equal, $q\,(v_1+w_1)=v_1^2-w_1^2=u^2-\mathsf a^2$.

\emph{Different amplitudes.} If $\mathsf a\le\frac12u$ or $\mathsf a\ge2u$, then $|q|\ge\frac38\max\{u,\mathsf a\}$. The sign of $q$ is the one of $v_1$ if $X_\zeta$ has the larger amplitude, and the opposite one of $w_1$ if $Y$ has it. So between two successive turns or contacts of the particle with the larger amplitude $q$ would have the same sign at all meetings, and there the difference of the heights is monotone near each meeting. Hence there is at most one meeting on each such half of a flight, and we count a meeting at its ends, which may be a touch, separately. So there are at most $C$ meetings in a flight of $X_\zeta$. And $|q|\le\lambda$ implies $|\zeta|\le u\le3\lambda$.

\emph{Comparable amplitudes.} During a flight the vertical velocity is the time that is left until the highest point. The highest point of the $n$-th flight is reached at the time $t_0+\zeta+2nu$. So if they meet in the flight of $Y$ with the highest point at the time $t_0+\tau$, then
\[
q=q(\zeta)=\zeta+2n\,u(\zeta)-\tau ,
\]
and they meet at most once in it. Since $|\zeta|\le u\le2\mathsf a$ and $|q|\le3\mathsf a$, only values of $\tau$ in an interval of the length $C(n+1)\mathsf a$ occur, and the values of $\tau$ for the flights of $Y$ have the distance $2\mathsf a$. So at most $C(n+1)$ flights of $Y$ have to be considered. We fix one of them and show that the set of the $\zeta$ with $|q|\le\lambda$ has at most the measure $C(n+1)\lambda$. We have $q'=1+2n\zeta/u$, and $\zeta/u$ does not decrease in $\zeta$. So the set where $|q'|\ge\frac12$ consists of at most two intervals, and there $|q|\le\lambda$ holds at most on a set of the measure $8\lambda$. In the remaining set $n\ge1$, $\zeta<0$ and $\frac1{4n}\le\frac{|\zeta|}u\le\frac3{4n}$. Here we use that the two meet: with $\beta=\mathsf a^2-2y$
\[
|\zeta^2-\beta|=|u^2-\mathsf a^2|\le3u\,|q|\le12\,n\,|\zeta|\,\lambda .
\]
If $\beta\le0$, then $|\zeta|\le12n\lambda$, and if $\beta>0$, then $\bigl||\zeta|-\beta^{1/2}\bigr|\le12n\lambda$.
\end{proof}
Let $\kappa_0\in(0,1]$ and $\Lambda=e^{\kappa_0\mathsf e}$ as in Lemma~\ref{m:lem:Tparallel}.
\begin{proposition}\label{m:prop:Khits}
Let also $\psi_0(t,E)\le1+E$ for all $E$ and $\psi_0(t,E')\le C_0(E'/E)^{1/4}\psi_0(t,E)$ for $1\le E'\le E$. For each $\varepsilon>0$ and all $l$, $k_0$, $b$ there are $\kappa_0>0$, $h_*>0$ and $R_*$ such that for $h_0\le h_*$ and $R_1\ge R_*$ each of the solutions $f_n$ satisfies \textup{(H2)} with
\[
\mathsf P=\frac C{\kappa_0}\,\mathsf D_B(I)+C\,\mathsf L ,
\]
where $C$ may depend on $l$, $k_0$ and $b$.
\end{proposition}
\begin{proof}
Constants $C_K$ may depend on $l$, $k_0$ and $b$ too. The collisions in (H2) are called \emph{hits}. In a hit two particles of the classes $i$ and $k$ with $|i-k|<k_0$ meet, and so $p_i$ and $p_k$ are comparable.

\emph{Step 1: pairs with $|v_1-w_1|<|v-w|/\Lambda$.} Lemma~\ref{m:lem:Tparallel} bounds them by $\frac\varepsilon4(\mathsf Y+\mathsf B)+\mathsf P$, if $\kappa_0R_1^2$ is large. (In a hit $p_i\le2^{bl}p_j$.)

\emph{Step 2: the later one.} From now on $|v_1-w_1|\ge|v-w|/\Lambda$. Let $X$ be the particle of the pair that was born later, at the time $t_0$ and at the height $y$, in a collision with $\delta_0=|v^0-w^0|$ and the energy $\mathsf e_0$, and let $i$ be its class. \emph{The other one, $Y$, was there at the time $t_0$, and until the hit it is on a free path.} (We insert \eqref{m:eq:Tbirths} for both classes in the number of the hits and split the integral over the two births according to which one is later. For a given later birth at the time $t_0$ the integral over the earlier ones is the part $f_k(t_0)\exp(-\int_{t_0}^t\nu\dd\tau)$ of the class $k$ along the path of $Y$. Particles that come into this class after the time $t_0$ do not belong to it: for them $Y$ is the later one.) The vertical velocity $\zeta$ of $X$ at its birth is uniformly distributed on an interval $\mathsf J$ of the length $\delta_0$. Let $\bar{\mathsf a}$ be the largest value of $u(\zeta)$ on $\mathsf J$. So $\bar{\mathsf a}\ge\frac12\delta_0$, and by Lemma~\ref{m:lem:Tchi}(i) the mean of $\chi(u(\zeta))$ is at least $\frac14\chi(\bar{\mathsf a})$. In a hit $|v-w|\le C_K\delta_0$, since the scales are comparable. Hence the amplitude of $Y$ is at most $\bar{\mathsf a}+C_K\delta_0\le C_K\bar{\mathsf a}$. So by \textup{(W1)} the weights of both particles are at most $C_Kp_i\,\chi(\bar{\mathsf a})\,\psi$, where $\psi$ belongs to $X$, up to $C\mathsf r$.

Let $n_0\ge1$. During $n_0+1$ flights $\psi$ increases at most by the factor two, if $h_0\le c/n_0$, by \eqref{m:eq:Kpsi} and because a flight takes the time $2u\le4E^{1/2}$.

\emph{Step 3: hits in the flights $n\le n_0$.} We need only an upper bound. We consider the particles $Y$ that are there at the time $t_0$. That $X$ and $Y$ may collide with others before they meet gives only factors that are at most one, and we leave them out. So the density of these $Y$ at the meeting is at most $f_k$ at the time $t_0$ on the same path, and for a fixed path $Y$ the number of the hits is at most the sum of $|v-w|/|q|$ over the meetings, because $B\le|v-w|$. (The number of the hits contains the integral of $B\,\delta(X(t)-Y(t))$ over the time, and this is the sum of $B/|q|$ over the meetings.) We sum over dyadic values $\lambda$ of $|q|$ between $|v-w|/\Lambda$ and $C_K\delta_0$. For each $\lambda$ Lemma~\ref{m:lem:Kflight} gives in the mean over $\zeta$ at most $C(n+1)\cdot(n+1)^2\,\frac\lambda{\delta_0}\cdot\frac{C_K\delta_0}\lambda$, where the first factor is the number of the meetings in one flight. Let $E$ be the energy of $X$. The number of the values $\lambda$ is at most $C_K+C\kappa_0E+C\log(\mathsf e_0/E)$, because $\mathsf e$ is comparable with $E$ and $|v-w|\ge c_K\delta_0(E/\mathsf e_0)^{1/2}$. The mass of the particles $Y$ with an energy comparable with $E$ is at most $C/E$ at the time $t_0$. So the mean number of the hits is at most
\[
C_K(n_0+1)^4\Bigl(\kappa_0+\frac1{R_1^2}\Bigr)\Bigl(1+\log\frac{\mathsf e_0}E\Bigr).
\]
(To be precise, we divide the sphere into the parts with $2^{-g-1}\mathsf e_0<E\le2^{-g}\mathsf e_0$, $g\ge0$, and use this bound for the integral over each part, always with the measure of $\zeta$ on the whole of $\mathsf J$.) Let $\bar\psi$ be the maximum of $\psi(t_0,E')$ over the newborn velocities, and \emph{in the rest of this step let $\mathsf s=\delta_0\,\mathsf e_0^{-1/2}$ be the scale of the birth.} For $\mathsf s\le\mathsf s_0$ only $g\le1$ occurs, and the weight is at most $2\bar\psi$. For $\mathsf s>\mathsf s_0$ it is at most $C2^{-g/4}\psi_0(t_0,\mathsf e_0)$, and the sum over $g$ converges. As in the proof of Lemma~\ref{m:lem:TH1} $\bar\psi\,\chi(\bar{\mathsf a})$, or $\psi_0(t_0,\mathsf e_0)\,\chi(\bar{\mathsf a})$ for $\mathsf s>\mathsf s_0$, is at most $C(\mathsf S+\mathsf r)$ for a fast-fast and at most $C\ell$ for a fast-slow collision. So we get at most $C_K(n_0+1)^4(\kappa_0+R_1^{-2})\sum_ip_i(\mathsf N_i+\mathsf L_i+\mathsf B_i)$, with $\mathsf L_i$ and $\mathsf B_i$ as in Lemma~\ref{m:lem:TH1}.

\emph{Step 4: hits after the flight $n_0$.} Each life of a particle between two births has at most one hit: here we keep the factor $\exp(-\int_{t_0}^t\nu\dd\tau)$ of $X$, and the integral over $t$ of the rate of its collisions times this factor is at most one. Let $K_2\ge1$. The part of the newborn particles with $u(\zeta)\le\bar{\mathsf a}/K_2$ is at most $C/K_2$: if $\bar{\mathsf a}\le4\delta_0$, then this requires $|\zeta|\le4\delta_0/K_2$, and if $\bar{\mathsf a}\ge4\delta_0$, then $u\ge\bar{\mathsf a}-\delta_0\ge\frac34\bar{\mathsf a}$ on the whole interval. These particles may live long, and $\psi$ may grow until the hit. We use $\psi(\text{hit})\le\psi(t_0)+\int(\partial_t\psi)_+\dd s$ over the life, as in the proof of Lemma~\ref{m:lem:TH1}. The first part contributes at most $\frac{C_K}{K_2}\sum_ip_i(\mathsf N_i+\mathsf L_i+\mathsf B_i)$, and the second one at most $C_K\mathsf T\le C_Kh_0\,\mathsf F$ by \eqref{m:eq:KT}. For the others $\chi(\bar{\mathsf a})\le K_2\,\chi(u)$. \emph{If such a particle has a hit after its flight $n_0$, then it has lived for $n_0$ flights.} During the last $n_0$ of them $\psi$ was at least half of its value at the hit, and they took the time $2n_0u$. Since $\chi(u)\le2u\,(1+u^2)^{-1/2}$,
\[
\chi(u)\,\psi(\text{hit})\le\frac2{n_0}\int_{\text{life}}\frac{\psi}{(1+u^2)^{1/2}}\dd t .
\]
So these hits contribute at most $\frac{C_KK_2}{n_0}\mathsf F$. We choose $K_2$, then $n_0$, then $\kappa_0$ and $h_*$, and at last $R_*$.
\end{proof}

\subsection{The energy does not escape}\label{m:sec:Ttail}
Now we add up. In this subsection $f$ is the solution that we have constructed in the proof of Theorem~\ref{m:thm:Iexist}, that is, a limit of the approximate solutions $f_n$ with the kernels $B_n$. \emph{We use this construction, and not only the properties {\upshape(i)} to {\upshape(iii)} in the theorem.} Their mass, their energy and their entropy at the time zero converge to the ones of $f_0$, and for every $t$ the functions $f_n(t)$ converge weakly in $L^1$ to $f(t)$. Let $\mathsf D_n(I)$ be the dissipation of $f_n$ on $I$, with the kernel $B_n$. For a subsequence the limits
\begin{equation}\label{m:eq:Tdk}
\mathsf d_k=\lim_{n\to\infty}\mathsf D_n([0,k])\qquad(k=1,2,\dots)
\end{equation}
exist. Let $\mathsf d_0=0$. These numbers do not decrease and are at most $H_0$, so they have a limit $\mathsf d_\infty$. Hence for integers $T_0<T$
\begin{equation}\label{m:eq:TDlim}
\lim_{n\to\infty}\mathsf D_n([T_0,T])=\mathsf d_T-\mathsf d_{T_0}\le\mathsf d_\infty-\mathsf d_{T_0},\qquad\text{and this tends to zero for }T_0\to\infty.
\end{equation}
\emph{So we first let $n\to\infty$ for a fixed time $T$, and we need nothing about the entropy of the limit.}
\begin{proposition}\label{m:prop:Ttail}
Let $f$ be a limit of the solutions $f_n$ as above, and let $\mathsf d_k$ be the numbers \eqref{m:eq:Tdk} for the subsequence. There are $C$ and a function $\mathsf h(R)$ with $\mathsf h(R)\to0$ for $R\to\infty$, which depend only on the mass, the energy and the entropy of $f_0$, such that for all integers $0\le T_0<T$ and all $R\ge C$
\[
\iint_{\{1+E\ge R^{5/3}\}}E\,f(T)\dd v\dd x\le C\iint(1+E)\min\Bigl\{1,\Bigl(\frac{1+E}{R^{5/3}}\Bigr)^{3/4}\Bigr\}\,f(T_0)\dd v\dd x+C\,(\mathsf d_\infty-\mathsf d_{T_0})+\mathsf h(R).
\]
\end{proposition}
\emph{The right side does not depend on $T$.}
\begin{proof}
\emph{The order of the numbers.} All constants depend on the mass, the energy and the entropy of $f_0$. First $\eta$ and $C_0$ are given by Section~\ref{m:sec:Tweight}, then we choose $\mathsf s_0$, $l\ge4$, $k_0$ (and so $b$) and $\varepsilon$ in Proposition~\ref{m:prop:Tbalance} such that the factor of $\mathsf B$ there is at most a small number $\epsilon_1$, then $\kappa_0$ and $R_1$ such that \textup{(W1)} to \textup{(W3)} and \textup{(H2)} to \textup{(H4)} hold with this $\varepsilon$, and then a small number $c_1$. All these numbers are now fixed, and $C$ may depend on them. The time $T_0$ is arbitrary, and $R$ is large. In particular the number $h_0=CR^{-1/6}$ in \eqref{m:eq:Kpsi}, which comes from Lemma~\ref{m:lem:Tweight}(iii), is as small as Propositions~\ref{m:prop:Kclock} and~\ref{m:prop:Khits} need it.

Let $I=[T_0,T]$, and let $\mathsf A_n$ be the integral of $(1+E)\min\{1,((1+E)/R^{5/3})^{3/4}\}\,f_n(T_0)$. By Lemma~\ref{m:lem:Tweight}(ii) the integrals of $u\,f_n$ and $\psi\,f_n$ at the time $T_0$ are at most $\mathsf A_n$, since $\tau\ge R$. The numbers $\mathsf B$, $\mathsf Y$, $\mathsf F$, $\mathsf T$ and $\mathsf L$ belong to $f_n$ and $I$, where $\mathsf F$ is defined in \eqref{m:eq:Kweight}. We denote by $\mathsf e_n$ numbers that tend to zero for $n\to\infty$ and fixed $T_0$, $T$ and $R$.

\emph{Low energies.} For $E\le2R_1^2$ and for $\mathsf e\le C_0R_1^2$ the numbers $\psi_0$ are at most $C\tau^{-5/4}$, and the integral of $\tau^{-5/4}$ over $t\le T$ is $4R^{-1/4}$. In each unit of time the number of the collisions with $\mathsf e\le C_0R_1^2$, with the weight $\mathsf s^{3/2}$ for $\mathsf e\ge\frac14R_1^2$ and with the weight $|v-w|^2$ for $\mathsf e\le R_1^2$, is at most $C$, by the end of Section~\ref{m:sec:Tbalance} and by Lemma~\ref{m:lem:Ecubic}. So
\[
\mathsf L+\mathsf L_0\le CR^{-1/4}
\]
with the number $\mathsf L_0$ in Lemma~\ref{m:lem:Tnonflat}, and the collisions with $\mathsf e\le R_1^2$ increase the integral of $u\,f_n$ at most by $CR^{-1/4}$, by the last claim of Lemma~\ref{m:lem:Tpovzner}.

\emph{The growth in time.} We have $\mathsf a^2\le2E$, and therefore $(1+\mathsf a^2)^{-1/2}\bigl(\frac{1+\mathsf a^2}{1+2E}\bigr)^{b/2}\ge(1+2E)^{-1/2}$. So the definition of $\mathsf F$ and $\psi_0\le8\psi$ for $E\ge2R_1^2$ give
\[
\int_I\iint(1+E)^{-1/2}\,\psi_0\,f_n\dd v\dd x\dd t\le C\,\mathsf F+CR^{-1/4} .
\]
By Lemma~\ref{m:lem:Tweight}(iii) and (iv) we get for large $R$
\[
\mathsf T\le CR^{-1/6}\,\mathsf F,\qquad\int_I\iint(\partial_tu)_+\,f_n\dd v\dd x\dd t\le c_1\,(\mathsf F+R^{-1/4}).
\]

\emph{The balance of $u$.} The energy $E$ is constant on the paths. For fast-fast collisions $\mathsf s^2\psi_0(t,\mathsf e)\le C\,\mathsf s^2(\psi+\psi_*)+C\,\mathsf r$ as in Lemma~\ref{m:lem:TW}, and the harm $\int\mathsf s^2(\psi+\psi_*)\dd\mu$ is at most $C(\mathsf Y+\mathsf L)$. Each collision is counted twice in $\dd\mu$. So Lemma~\ref{m:lem:Tpovzner} gives, with half of the number $c_0$ there,
\begin{equation}\label{m:eq:Tu}
\iint u(T,E)\,f_n(T)\dd v\dd x+c_0\,\mathsf B\le\mathsf A_n+c_1\,\mathsf F+C\,\mathsf Y+CR^{-1/4} .
\end{equation}
\emph{Here $c_0$ and the factor of $\mathsf Y$ depend only on $C_0$,} because $\mathsf s^2(\psi+\psi_*)\le2C_0\,p_j\,(\mathsf S+\mathsf r)$ by \textup{(W1)}. So $\epsilon_1$ can be chosen after them.
The hypotheses \textup{(H1)} to \textup{(H4)} are Lemma~\ref{m:lem:TH1}, Proposition~\ref{m:prop:Khits}, Proposition~\ref{m:prop:Kclock} and Lemma~\ref{m:lem:Tnonflat}. So by Proposition~\ref{m:prop:Tbalance}
\[
\mathsf Y\le C\,\bigl(\mathsf A_n+\mathsf T+\mathsf L+\mathsf L_0+\mathsf D_n(I)\bigr)+\epsilon_1\,\mathsf B+\mathsf e_n,\qquad\mathsf F\le C\,(\mathsf A_n+\mathsf T+\mathsf L+\mathsf B+\mathsf Y)+\mathsf e_n .
\]
We insert the bound for $\mathsf T$. If $R$ is large, then $\mathsf T$ is absorbed, and
\[
\mathsf Y\le C\,\bigl(\mathsf A_n+\mathsf D_n(I)+R^{-1/4}\bigr)+2\epsilon_1\,\mathsf B+\mathsf e_n,\qquad\mathsf F\le C\,\bigl(\mathsf A_n+\mathsf D_n(I)+R^{-1/4}+\mathsf B\bigr)+\mathsf e_n .
\]
If $\epsilon_1$ and $c_1$ are small, then the terms with $\mathsf B$ in \eqref{m:eq:Tu} are absorbed by $c_0\mathsf B$. So
\[
\iint u(T,E)\,f_n(T)\dd v\dd x\le C\,\bigl(\mathsf A_n+\mathsf D_n(I)+R^{-1/4}\bigr)+\mathsf e_n .
\]

\emph{The limit $n\to\infty$.} By Proposition~\ref{m:prop:Eenergy} the functions $E\,f_n(t)$, $n\ge1$, are uniformly integrable for $t=T_0$ and for $t=T$. So we may replace $f_n$ by $f$ on both sides, and \eqref{m:eq:TDlim} gives the limit of the dissipation. By Lemma~\ref{m:lem:Tweight}(ii) $u(T,E)\ge\frac14E$ for $1+E\ge R^{5/3}$.
\end{proof}
\begin{theorem}\label{m:thm:Ienergy}
Let $f$ be the solution that is constructed in the proof of Theorem~\ref{m:thm:Iexist} as a limit of the solutions $f_n$, let $m\,\mathsf w_2$ and $m\,\mathsf w_3$ be the horizontal components of the momentum of $f_0$, and let $\vartheta_*$ be given by
\[
m\,\Bigl(\frac{|\mathsf w|^2}2+\frac52\,\vartheta_*\Bigr)=\iint E\,f_0\dd v\dd x .
\]
Then the functions $E\,f(t)$, $t\ge0$, are uniformly integrable, and
\[
\lim_{t\to\infty}\iint(1+E)\,|f(t)-M_{\vartheta_*}|\dd v\dd x=0 .
\]
\end{theorem}
\begin{proof}
Let $\epsilon>0$. By \eqref{m:eq:TDlim} there is an integer $T_0$ with $C(\mathsf d_\infty-\mathsf d_{T_0})\le\epsilon$. The function $E\,f(T_0)$ is integrable. So by dominated convergence the other two terms on the right side in Proposition~\ref{m:prop:Ttail} are at most $\epsilon$ if $R$ is large, and then for all integers $T>T_0$ the integral of $E\,f(T)$ over $\{1+E\ge R^{5/3}\}$ is at most $3\epsilon$. By \eqref{m:eq:EPhi} the functions $E\,f(t)$ with $0\le t\le T_0+1$ are uniformly integrable too. For the other times we repeat the proof of Proposition~\ref{m:prop:Ttail} on the intervals $[T_0+\delta,T+\delta]$ with $0<\delta<1$. There $\mathsf D_n([T_0+\delta,T+\delta])\le\mathsf D_n([T_0,T+1])$, and the upper limit of this for $n\to\infty$ is at most $\mathsf d_\infty-\mathsf d_{T_0}$. The functions $E\,f(T_0+\delta)$ are uniformly integrable, and so $R$ does not depend on $\delta$. This proves the first claim, since $f(t)$, $t\ge0$, is uniformly integrable by the bound for the entropy.

Let $t_n\to\infty$. By the proof of Theorem~\ref{m:thm:Ilimit} there are a subsequence and $\vartheta>0$ with $f(t_n)\to M_\vartheta$ in $L^1$. By the first claim this convergence holds also in $L^1$ with the weight $1+E$. So the energy of $M_\vartheta$ is the limit of the energies of $f(t_n)$. By Proposition~\ref{m:prop:Eenergy} this is the energy of $f_0$, and so $\vartheta=\vartheta_*$. Since each sequence has such a subsequence, the theorem follows.
\end{proof}

\part{The critical mass}

\section{Setting of Part~III}\label{n:sec:column}
This section repeats what Part~III uses from Part~I. The symbols $E$, $e$, $M$, $M_w$, $j$, $\mathsf R$, $\alpha$, $e_1$, $\ang\cdot$ and $\norm\cdot_p$ have the same meaning as there, and the other ones are defined again.
\subsection{The column}
We measure velocities in units of $\theta^{1/2}$, heights in units of $\theta/g$, times in units of $\theta^{1/2}/g$ and $f$ in units of $g\,\theta^{-5/2}$, where $g$ is the acceleration of gravity and $\theta$ the temperature of the wall. Then
\begin{equation}\label{n:eq:G}
\partial_tf+v_1\partial_xf-\partial_{v_1}f=Q(f,f),\qquad t>0,\ x>0,\ v\in\R^3,
\end{equation}
and the wall has the temperature one. The mass does not change: \emph{the number $m$ is the same in all units.} Let $\mathsf Rv=(-v_1,v_2,v_3)$ and $M_w(v)=\frac1{2\pi}e^{-|v|^2/2}$, so that $\int_{\{v_1>0\}}v_1M_w\dd v=1$. At the wall
\begin{equation}\label{n:eq:Gwall}
\begin{gathered}
f(t,0,v)=(1-\alpha)f(t,0,\mathsf Rv)+\alpha M_w(v)\,j(t)\quad(v_1>0),\\
j(t)=\int_{\{v_1<0\}}|v_1|f(t,0,v)\dd v .
\end{gathered}
\end{equation}
\emph{In Part~III $0<\alpha\le1$.} Let
\begin{gather*}
E(x,v)=\tfrac12|v|^2+x,\qquad e(x,v)=(1+2E)^{1/2},\qquad M(x,v)=\frac{m}{(2\pi)^{3/2}}\,e^{-E(x,v)},\\
\norm f_p=\sup_{x>0,\,v}e(x,v)^p|f(x,v)| .
\end{gather*}
So $M$ is the equilibrium with the mass $m$, and its density is $\rho(x)=m\,e^{-x}$. For $f\ge0$ let $H(f|M)$ be the integral of $f\log\frac fM-f+M$ over $x$ and $v$.

\emph{Flights.} Between two contacts with the wall a particle that does not collide moves on a parabola,
\[
X(s)=x+v_1(s-t)-\tfrac12(s-t)^2,\qquad V(s)=(v_1-(s-t),v_2,v_3).
\]
We call the pieces of the path between two contacts \emph{flights}. The numbers $E$ and $e$ are constant on a flight, and they do not change if the particle is reflected as by a mirror. A flight that begins at the wall with the vertical speed $\mathsf a$ ends there after the time $2\mathsf a\le2e$, with the same vertical speed. \emph{As long as two particles are in the air and do not collide, their relative velocity is constant.} The motion with reflections as by a mirror preserves the measure $\dd x\dd v$. A prime denotes the derivative along a flight.

\emph{Solutions.} A solution $f\ge0$ is bounded in $\norm\cdot_p$ on bounded time intervals for a number $p>6$, it is absolutely continuous on almost every flight and satisfies \eqref{n:eq:G} there, and its limits at the ends of the flights satisfy \eqref{n:eq:Gwall} and are equal to $f_0$ at the time zero, for almost every flight. All suprema are essential suprema, and bounds along paths hold for almost every path. The set $\{e<\varrho\}$ has the measure $\frac{4\pi}{15}(\varrho^2-1)^{5/2}$, which is of the order $\varrho^5$ for large $\varrho$. \emph{So $e^{-q}$ is integrable over $x>0$ and $v$ if and only if $q>5$.} The mass is finite and constant in time. We use the following result.
\begin{theorem}[{Theorems~\ref{thm:Gbound} and~\ref{thm:Glimit}}]\label{n:thm:Gbound}
Let $p>6$, and let $f_0\ge0$ be measurable with the mass $m>0$, $\norm{f_0}_p<\infty$ and $H(f_0|M)<\infty$. Then there is exactly one solution $f$ with $f(0)=f_0$. It exists for all times, $\sup_{t\ge0}\norm{f(t)}_p<\infty$, and $\norm{f(t)-M}_q\to0$ for $t\to\infty$ and every $q<p$.
\end{theorem}
If $p>7$, then $H(f_0|M)$ is finite for every $f_0$ with $\norm{f_0}_p<\infty$, and for $f_0\ge c_0e^{-p}$ with $c_0>0$ it is finite only if $p>7$. From now on $f$ is the solution in this theorem and $d=f-M$. By $C\ge1$ and $c\in(0,1)$ we denote constants that may change from line to line. They depend on $\alpha$, $p$, on the datum $f_0$ and on the numbers that are named, but not on $t$, $x$ or $v$. So $|d|\le Ce^{-p}$. Let $j_M=\int_{\{v_1<0\}}|v_1|M(0,v)\dd v$. Since $M$ satisfies \eqref{n:eq:Gwall}, we have $M(0,v)=j_MM_w(v)$ and
\begin{equation}\label{n:eq:Ldwall}
\begin{gathered}
d(t,0,v)=(1-\alpha)\,d(t,0,\mathsf Rv)+\alpha M_w(v)\,(j(t)-j_M)\quad(v_1>0),\\
|j(t)-j_M|\le\int_{\{v_1<0\}}|v_1||d(t,0,v)|\dd v .
\end{gathered}
\end{equation}

\subsection{Collisions}
We write $Q(f,f)=Q^+(f,f)-\nu_ff$ with $\nu_f(v)=\int|v-w|f(w)\dd w$ and
\[
Q^+(g,k)(v)=\int|v-w|\,g(v')\,k(w')\dd\sigma\dd w,\qquad v'=\tfrac{v+w}2+\tfrac{|v-w|}2\sigma,\quad w'=\tfrac{v+w}2-\tfrac{|v-w|}2\sigma .
\]
This is symmetric in $g$ and $k$. We use Carleman's formula. It is \cite[(4.1)]{Zhu} with $v'$ as a variable in place of its polar coordinates around $v$:
\begin{equation}\label{n:eq:RCarl}
Q^+(g,k)(v)=\frac1\pi\int\frac{g(v')}{|v-v'|}\int_{\mathsf E(v,v')}k(w')\dd\pi(w')\dd v' ,
\end{equation}
where $\mathsf E(v,v')$ is the plane through $v$ that is orthogonal to $v-v'$, and $\dd\pi$ is the element of the area on it. Let $w'\in\mathsf E(v,v')$, and let $z$ be the square of the distance of $w'$ from the point of this plane that is closest to $0$. The components of $v$ and $v'$ orthogonal to $v-v'$ are the same. So the square of the distance of the plane from $0$ is at least $|v|^2-|v'|^2$, and
\begin{equation}\label{n:eq:Rplane}
e(x,w')^2\ge e(x,v)^2-|v'|^2+z,\qquad\int_{\mathsf E(v,v')}\phi(z)\dd\pi=\pi\int_0^\infty\phi(z)\dd z
\end{equation}
for functions $\phi$ of $z$ only.

\emph{Slow and fast partners.} Let $r\ge1$ and $\eta\in(0,\frac14)$. At a height $x$ let $g_{\mathrm s}=g\,\mathbf 1_{\{e(x,\cdot)\le\eta r\}}$ and $g_{\mathrm f}=g-g_{\mathrm s}$ for functions $g$ of the velocity. By the conservation of the energy one of the two partners in $Q^+$ is fast, that is, $Q^+(f_{\mathrm s},f_{\mathrm s})=0$ at a velocity with $e=r$. \emph{We use this before we subtract $M$.} So
\[
Q^+(f,f)-Q^+(M,M)=2Q^+(f_{\mathrm s},d_{\mathrm f})+2Q^+(d_{\mathrm s},M_{\mathrm f})+Q^+(f_{\mathrm f}+M_{\mathrm f},d_{\mathrm f}),
\]
and since $M$ is constant on the flights and $\nu_ff-\nu_MM=\nu_fd+\nu_dM$, we have on the flights with $e=r$
\begin{equation}\label{n:eq:Rfour}
|d|'\le2Q^+(f_{\mathrm s},|d|_{\mathrm f})+2Q^+(|d|_{\mathrm s},M_{\mathrm f})+Q^+(f_{\mathrm f}+M_{\mathrm f},|d|_{\mathrm f})+M\,\nu_{|d|}-\nu_f\,|d| .
\end{equation}
\emph{Two fast particles rarely meet.} At a velocity with $e(x,v)=r$ we have the following bounds. For the first one we consider $|v-v'|<r$ and $|v-v'|\ge r$ separately, and for the second one we use $e(x,w')^2\ge\max\{\eta^2r^2,z\}$:
\begin{equation}\label{n:eq:Rfast}
\begin{gathered}
\int_{\{e(x,v')\ge\eta r\}}\frac{e(x,v')^{-p}}{|v-v'|}\dd v'\le C(\eta)\,r^{2-p},\\
\int_{\mathsf E(v,v')\cap\{e(x,w')\ge\eta r\}}\Bigl(\frac r{e(x,w')}\Bigr)^q\dd\pi(w')\le C(\eta)\,r^2\quad(q>2).
\end{gathered}
\end{equation}

\subsection{Two tools}
\emph{The flux through a path.} The next lemma says how many particles a given particle passes, counted with the relative vertical velocity.
\begin{lemma}\label{n:lem:Gflux}
Let $F(t,y,w)\ge0$ have a bounded mass, let $F$ be absolutely continuous along almost every flight with $F'=\mathsf q$ and an integrable function $\mathsf q$, and let $(X(t),V(t))$, $t\in I$, be a part of a flight. Then for almost every flight
\[
\int_I\int|w_1-V_1(t)|\,F(t,X(t),w)\dd w\dd t\le2\,\sup_{t\in I}\iint F\dd w\dd y+\int_I\!\iint|\mathsf q|\dd w\dd y\dd t .
\]
\end{lemma}
\begin{proof}
We differentiate $\int_{\{y>X(t)\}}\int\operatorname{sgn}(w_1-V_1(t))\,F(t,y,w)\dd w\dd y$. The number $w_1-V_1$ does not change under gravity, and the free motion contributes the integral on the left side. (To have finite integrals one first multiplies $F$ by a cut-off function of $w+te_1$, which is constant on the flights, and then lets it increase to one.) The set $\{y>X(t)\}$ lies above the path. So it does not contain the wall, and there is no term from the wall. For details see Lemma~\ref{lem:Gflux}.
\end{proof}
\emph{The linearized equation} is
\begin{equation}\label{n:eq:Rlin}
\partial_tD+v_1\partial_xD-\partial_{v_1}D=2Q^+(M,D)-M\nu_D-\nu_MD
\end{equation}
with \eqref{n:eq:Gwall} for $D$, where the flux $j=j_D$ is defined with the sign of $D$. It is meant along the flights as before. Let $D$ be a function that satisfies \eqref{n:eq:Gwall} and $D'=\mathcal G-\nu D$ on the flights with $\nu\ge0$. We follow the path that ends in $(x,v)$ at the time $t$ back over $k$ contacts, as if it were reflected by a mirror. Let $s_k$ be the time of the last one of them. If $e(x,v)\le R$, then $t-2kR\le s_k<t$, and if $D$ is defined at these times, then
\begin{equation}\label{n:eq:Rback}
|D(t,x,v)|\le(1-\alpha)^k\sup_{\{e\le R\}}|D|+\sum_{l=1}^k\alpha(1-\alpha)^{l-1}M_w\,|j_D(s_l)|+\int_{s_k}^t|\mathcal G|\dd s ,
\end{equation}
where $s_l$ are the times of the contacts, $M_w$ is taken at the velocity of the particle at the wall, and the last integral is along the path.

\section{The critical exponent}\label{n:sec:Slab}
A particle with a large velocity crosses the gas near the ground on an almost straight line, and high above the ground it meets nobody until gravity brings it back. So for large velocities the column is a slab. We measure the height by the mass below it, $\tau=m(1-e^{-x})\in[0,m]$, and write $\omega\in\Sph$ for the direction of the velocity, $\mu=\omega_1$ for its vertical component and $\mathsf R\omega=(-\mu,\omega_2,\omega_3)$. Along the path of a fast particle the optical length $\ell$, that is, the mean number of its collisions if it is not deflected, satisfies $\dd\tau=\mu\dd\ell$ in the limit of large velocities.

\emph{The gain.} Let $\varphi\ge0$ be a function on $\Sph$, and consider a fast gas with the density $|w|^{-q}\varphi(w/|w|)$ that collides with particles at rest. Then \eqref{n:eq:RCarl} says that at the velocity $v$ the gain is the rate of the collisions times $|v|^{-q}K_q\varphi(v/|v|)$, where
\begin{equation}\label{n:eq:SK}
K_q\varphi(\omega)=\frac2\pi\int_{\{\omega\cdot\omega'>0\}}(\omega\cdot\omega')^{q-3}\varphi(\omega')\dd\omega',\qquad K_q1=\frac4{q-2}\qquad(q>2).
\end{equation}
For, if $w'=v+y$ with $y\perp v$ and $\omega\cdot\omega'=\cos\beta$, then $|w'|=|v|/\cos\beta$, and the element of the area on the plane is $|v|^2(\cos\beta)^{-3}\dd\omega'$. Here $\dd\omega'$ is the usual measure on the sphere, with the total mass $4\pi$, and in the following $s_+^{q-3}$ means $s^{q-3}$ for $s>0$ and zero for $s\le0$.

\emph{The motion.} Let $\Omega=[0,m]\times\Sph$. For a bounded measurable function $g$ on $\Omega$ let $\mathsf Lg$ be the solution of
\begin{equation}\label{n:eq:SL}
\mu\,\partial_\tau\varphi+\varphi=g,\qquad\varphi(m,\mathsf R\omega)=\varphi(m,\omega),\qquad\varphi(0,\omega)=(1-\alpha)\,\varphi(0,\mathsf R\omega)\quad(\mu>0).
\end{equation}
At $\tau=m$ gravity turns the particle around, and at the wall it keeps its energy with the probability $1-\alpha$. So for $\mu\ne0$
\[
\mathsf Lg(\tau,\omega)=\int_0^\infty e^{-\ell}\,(1-\alpha)^{n(\ell)}\,g(\text{the point at the optical length }\ell\text{ before }(\tau,\omega))\dd\ell,
\]
where $n(\ell)$ is the number of the contacts with the wall on this part of the path, and $0^0=1$. For $\mu=0$ let $\mathsf Lg=g$. (Below the values there do not matter.) In particular $\mathsf L$ is positive and $\mathsf L1\le1$. The first contact is at an optical length of at most $2m/|\mu|$ and two contacts have the distance $2m/|\mu|\ge2m$. Hence for $\mu\ne0$
\begin{equation}\label{n:eq:SL1}
1-\frac\alpha{1-e^{-2m}}\le\mathsf L1\le1-\alpha\,e^{-2m/|\mu|},\qquad\mathsf L1\le\frac{2m}{\alpha|\mu|}.
\end{equation}
Let $\mathsf T_q=K_q\mathsf L$, and let $r(q)=r(q;\alpha,m)$ be its spectral radius in $C(\Omega)$. If a fast particle with the energy $\frac12\varrho^2$ hits a slow one, then the two new energies are $\frac s2\varrho^2$ and $\frac{1-s}2\varrho^2$ with $s$ uniform in $[0,1]$, and the mean of $s^{(q-4)/2}+(1-s)^{(q-4)/2}$ is $\frac4{q-2}$. \emph{So $r(q)$ is the factor by which the mean number of the fast particles, counted with the weight $|v|^{q-4}$, grows in one step of the cascade after many steps.} In a single step it depends on the place and the direction. In the theory of neutrons $r=1$ is the condition for a critical slab.
\begin{proposition}\label{n:prop:Sq}
Let $0<\alpha\le1$ and $m>0$.
\begin{itemize}
\item[(i)] $\mathsf T_q$ is a compact operator in $C(\Omega)$, and it maps bounded measurable functions to continuous ones. There is exactly one $q_*=q_*(\alpha,m)\in(2,6)$ with $r(q_*)=1$. For $2<q<q_*$ we have $r(q)>1$, and for $q>q_*$ we have $r(q)<1$.
\item[(ii)] $q_*$ does not increase in $\alpha$, and
\[
q_*\ge6-\frac{4\alpha}{1-e^{-2m}} .
\]
So $q_*>5$ for $\alpha<\frac14(1-e^{-2m})$. (For $\alpha\ge1-e^{-2m}$ this bound says nothing.) On the other hand $q_*<5$ for $m\le\frac\alpha8$, and $q_*\to2$ for $m\to0$ and fixed $\alpha$. For $m\to\infty$ we have $q_*\to6$, uniformly in $\alpha\in(0,1]$.
\end{itemize}
\end{proposition}
For $\alpha=0$ we have $\mathsf L1=1$ and $r(q)=\frac4{q-2}$, and so $q_*=6$: this is the conservation of the energy.
\begin{proof}
(i) \emph{Compactness.} Let $|g|\le1$ and $\varphi=\mathsf Lg$, so $|\varphi|\le1$. The kernels $k_\omega(\omega')=(\omega\cdot\omega')_+^{q-3}$ are the rotations of one function in $L^1(\Sph)$. So $K_q\varphi$ is continuous in $\omega$ with a modulus of continuity that depends only on $q$. By \eqref{n:eq:SL} $\varphi(\cdot,\omega')$ is Lipschitz continuous with the constant $2/|\mu'|$, and the integral of $k_\omega$ over $\{|\mu'|<\kappa\}$ tends to zero for $\kappa\to0$, uniformly in $\omega$. So $K_q\varphi$ is equicontinuous in $\tau$ too, and the claim follows by the theorem of Arzel\`a and Ascoli.

\emph{Convexity.} Let $q=(1-\theta)q_0+\theta q_1$ with $0<\theta<1$. Since $(\omega\cdot\omega')^{q-3}$ is the product of the powers $1-\theta$ and $\theta$ of the kernels for $q_0$ and $q_1$, H\"older's inequality for the iterated integral $\mathsf T_q^n1$ gives $\mathsf T_q^n1\le(\mathsf T_{q_0}^n1)^{1-\theta}(\mathsf T_{q_1}^n1)^\theta$. For a positive operator in $C(\Omega)$ the norm of $\mathsf T^n$ is the maximum of $\mathsf T^n1$. So $r(q)\le r(q_0)^{1-\theta}r(q_1)^\theta$, that is, \emph{$\log r$ is a convex function of $q>2$}. It is finite: if $r(q_1)=0$, then $r=0$ on $(2,q_1)$ by this inequality, but we show now that $r\to\infty$ for $q\to2$. So it is continuous too.

\emph{The two ends.} By \eqref{n:eq:SL1} $\mathsf L1<1$ for $\mu\ne0$, and $K_61=1$. So the continuous function $\mathsf T_61$ is less than one at each point of the compact set $\Omega$, its maximum is less than one, and $r(6)<1$. For $q\to2$ we have $r(q)\to\infty$. For, let $g=1$ if $|\mu|\le\frac12$ and $g=0$ otherwise. If $-\frac12\le\mu'<0$, then the path goes back to the top first, and its first contact is at an optical length of at least $m$. So $\mathsf Lg\ge1-e^{-m}$ there. Let $|\mu|\le\frac12$. On the great circle orthogonal to $\omega$ the vertical component is a sine with an amplitude of at least $\frac{\sqrt3}2$. So at least a tenth of each circle $\{\omega\cdot\omega'=u\}$ with $0<u<\kappa$ satisfies $-\frac12\le\mu'<0$, if $\kappa$ is a small number. Since the integral of $k_\omega$ over $\{0<\omega\cdot\omega'<\kappa\}$ is $2\pi\kappa^{q-2}/(q-2)$ and $k_\omega$ is constant on the circles around $\omega$, we get $\mathsf T_qg\ge\frac{c\,(1-e^{-m})}{q-2}\,g$ for $2<q\le3$ with a number $c>0$. So $r(q)$ is at least this factor.

The function $\log r$ is convex, tends to $+\infty$ for $q\to2$ and is negative at $q=6$. So it has exactly one zero in $(2,6)$. It is positive before this zero, and between the zero and $6$ it is negative. Since $r$ does not increase in $q$, $\log r$ is negative also for $q>6$.

(ii) If $\alpha$ increases, then $\mathsf L$ decreases, and so do $r$ and $q_*$. By \eqref{n:eq:SL1} $r(q)\ge\min\mathsf T_q1\ge\frac4{q-2}\bigl(1-\frac\alpha{1-e^{-2m}}\bigr)$. For $q=q_*$ this gives the lower bound. Let $s=2m/\alpha\le1$ and $q=5$. The kernel is $(\omega\cdot\omega')^2$, and its mean over the angle around the vertical axis is $\mu^2\mu'^2+\frac12(1-\mu^2)(1-\mu'^2)$. The function $\min\{1,s/|\mu'|\}$ is even, and so an integral over $\{\omega\cdot\omega'>0\}$ is half of the one over the sphere. Therefore by \eqref{n:eq:SL1}
\[
\mathsf T_51\le4\int_0^1\Bigl(\mu^2z^2+\frac{(1-\mu^2)(1-z^2)}2\Bigr)\min\Bigl\{1,\frac sz\Bigr\}\dd z .
\]
This is an affine function of $\mu^2$. For $\mu^2=1$ it is $2s-\frac23s^3$, and for $\mu=0$ it is $s+2s\log\frac1s+\frac13s^3$. Both are less than one for $s\le\frac14$. So $r(5)<1$ for $m\le\frac\alpha8$. For each fixed $q>2$ the integral of $k_\omega\min\{1,s/|\mu'|\}$ tends to zero for $s\to0$, uniformly in $\omega$. So $r(q)\to0$ for $m\to0$, and $q_*\to2$.

\emph{Large masses.} Let $2<q<6$ and $\lambda_0=\frac4{q-2}>1$. We show that $r(q)>1$ if $m$ is large, for each $\alpha$. For small real $\theta$ let $\mathsf T^\theta\psi=K_q\bigl[\psi/(1+i\theta\mu)\bigr]$ in the space of the complex continuous functions on $\Sph$. This operator describes functions $e^{i\theta\tau}\psi(\omega)$ on the whole line without a wall. For $\theta=0$ it is $K_q$, which is compact and positive. Since $K_q1=\lambda_0$, the maximum principle shows that the only eigenfunctions for $\lambda_0$ are the constants, and since the kernel is symmetric, $\lambda_0$ is a simple eigenvalue. So for small $\theta$ there is one eigenvalue $\lambda(\theta)$ near $\lambda_0$, with an eigenfunction $\psi_\theta$ that converges uniformly to $1$ for $\theta\to0$. If we take the complex conjugate and replace $\omega$ by $-\omega$, then $\mathsf T^\theta$ does not change. So $\overline{\lambda(\theta)}$ is an eigenvalue near $\lambda_0$ too, and $\lambda(\theta)$ is real. We fix a small $\theta>0$ with $\lambda(\theta)>1$. Let
\[
\mathsf H(\tau,\omega)=\operatorname{Im}\bigl(e^{i\theta\tau}\psi_\theta(\omega)\bigr)=|\psi_\theta(\omega)|\,\sin(\theta\tau+\gamma(\omega)),\qquad|\gamma|\le\tfrac14 .
\]
\emph{For fixed $\omega$ this is a pure sine.} Let $\mathsf h(\tau,\omega)=\mathsf H$ for $0<\theta\tau+\gamma(\omega)<\pi$ and $\mathsf h=0$ for all other $\tau\in\R$. Let $\mathsf L_0g(\tau,\omega)=\int_0^\infty e^{-\ell}g(\tau-\mu\ell,\omega)\dd\ell$ be the operator without a wall. So $K_q\mathsf L_0\mathsf H=\lambda(\theta)\mathsf H$. \emph{We claim that $\mathsf L_0\mathsf h\ge\mathsf L_0\mathsf H$ at $(\tau,\omega)$, if} $-\frac\pi2\le\theta\tau+\gamma(\omega)\le\frac{3\pi}2$. The path back from $(\tau,\omega)$ is straight, and the phase $\theta\tau+\gamma$ changes along it at the constant rate $c=\theta|\mu|$, up or down. If the phase begins in one of the negative half waves next to $(0,\pi)$ and moves towards $(0,\pi)$, then $\mathsf h-\mathsf H=-\mathsf H\ge0$ until it comes there. In $(0,\pi)$ we have $\mathsf h=\mathsf H$. So it remains to consider a path that begins in such a half wave, or at its end next to $(0,\pi)$, and moves away from $(0,\pi)$. There $\mathsf h=0$, and
\[
\int_0^\infty e^{-\ell}\,\mathsf H\dd\ell=|\psi_\theta|\int_0^\infty e^{-\ell}\sin(-\beta-c\,\ell)\dd\ell=-|\psi_\theta|\,\frac{\sin\beta+c\cos\beta}{1+c^2}\le0\qquad\Bigl(0\le\beta\le\frac\pi2\Bigr).
\]
This proves the claim. Since $|\gamma|\le\frac14$, it holds for all $\omega'$ and all $\tau$ with $-\frac12\le\theta\tau\le\pi+\frac12$. So for these $\tau$ and all $\omega$ we get $K_q\mathsf L_0\mathsf h\ge\lambda(\theta)\,\mathsf H$, and $K_q\mathsf L_0\mathsf h\ge0$. Hence $K_q\mathsf L_0\mathsf h\ge\lambda(\theta)\,\mathsf h$ for all $\tau$. Now let $m\ge(\pi+1)/\theta$. We move $\mathsf h$ by $\frac1{2\theta}$ into the slab. A path in the slab is straight until it leaves the slab, and outside of the slab $\mathsf h=0$. So $\mathsf L\mathsf h\ge\mathsf L_0\mathsf h$ and $\mathsf T_q\mathsf h\ge\lambda(\theta)\mathsf h$. Therefore $r(q)\ge\lambda(\theta)>1$ and $q_*>q$, for all $\alpha$.
\end{proof}
\emph{For $q>q_*$ we need the following function.}
\begin{lemma}\label{n:lem:Sup}
Let $q>q_*$. There is a bounded function $\varphi\ge1$ on $\{(\tau,\omega)\in\Omega:\mu\ne0\}$ such that $K_q\varphi$ is continuous on $\Omega$ and
\[
\mu\,\partial_\tau\varphi+\varphi=K_q\varphi+1,\qquad\varphi(m,\mathsf R\omega)=\varphi(m,\omega),\qquad\varphi(0,\omega)=(1-\alpha)\,\varphi(0,\mathsf R\omega)+1\quad(\mu>0).
\]
\end{lemma}
\begin{proof}
Let $\varphi_0$ be the solution of this problem without the term $K_q\varphi$. The contacts contribute the sum of $(1-\alpha)^{n-1}e^{-\ell_n}$, where $\ell_n$ is the optical length back to the $n$-th contact. So $\varphi_0\le1+(1-e^{-2m})^{-1}$. If we follow the path only back to its first contact, then the source gives $1-e^{-\ell_1}$ and the contact at least $e^{-\ell_1}$, and so $\varphi_0\ge1$. Let $\varphi=\varphi_0+\sum_{n\ge0}\mathsf L\,\mathsf T_q^nK_q\varphi_0$. The sum converges, because $r(q)<1$, and $\varphi$ solves the problem. Since $\varphi$ is bounded and Lipschitz continuous in $\tau$ with a constant $C/|\mu|$, $K_q\varphi$ is continuous as in the proof of Proposition~\ref{n:prop:Sq}(i).
\end{proof}
For $\alpha=1$ each function $\mathsf T_qg$ vanishes at one point of $\Omega$, at the wall and in the direction $\omega=(1,0,0)$, because no fast particle leaves the wall. \emph{The eigenfunctions that we use have no other zero.}
\begin{lemma}\label{n:lem:Spos}
Let $q>2$, and let $h\ge0$, $h\ne0$, be an eigenfunction of $\mathsf T_q$ with a positive eigenvalue. Then $h(\tau,\omega)>0$ on $\Omega$, for $\alpha=1$ up to the point $\tau=0$, $\omega=(1,0,0)$.
\end{lemma}
\begin{proof}
Let $P$ be the set of the directions $\omega$ with $h(\tau,\omega)>0$ for all $\tau\in[0,m]$. If $\omega'$ or $\mathsf R\omega'$ belongs to $P$ and if $\mu'<0$, then $\mathsf Lh(\tau,\omega')>0$ for all $\tau$, because the path that ends in $(\tau,\omega')$ comes from the top, and there $h(m,\mathsf R\omega')=h(m,\omega')$, since $K_q$ commutes with $\mathsf R$. So
\begin{equation}\label{n:eq:SP}
\omega\in P,\quad\text{if }\omega\cdot\omega'>0\text{ for all }\omega'\text{ in an open set of directions with }\mu'<0\text{ and }\omega'\in P\cup\mathsf RP .
\end{equation}
\emph{$P$ contains an open set.} There is an open set $J\times V$ with $\mu\ne0$ in $V$ on which $h>0$. If $\mu>0$ in $V$, then every path that ends in $(\tau,\omega')$ with $\omega'\in\mathsf RV$ comes from the top and has crossed $J$ in the direction $\mathsf R\omega'\in V$. So $\mathsf Lh>0$ on $[0,m]\times\mathsf RV$, and $h>0$ for all $\tau$ and all $\omega$ near a direction in $\mathsf RV$. If $\mu<0$ in $V$, then $\mathsf Lh>0$ for $\omega'\in V$ and all $\tau$ below the upper end of $J$. So there $h>0$ for all directions $\omega$ with $\omega\cdot\omega'>0$ for some $\omega'\in V$, and some of them have $\mu>0$. This is the first case.

\emph{$P$ contains nearly everything.} Let $V_1\subset P\cup\mathsf RP$ be open with $\mu<0$ in $V_1$. We choose $\omega^1\in V_1$ with the horizontal part $\omega^1_\perp\ne0$. By \eqref{n:eq:SP} $P$ contains all $\omega$ with $\omega\cdot\omega^1>0$. Among them are the directions with a small $\mu<0$ whose horizontal part has an angle of at most $\frac\pi2$ with $\omega_\perp^1$. We use \eqref{n:eq:SP} for these and get all directions with a small $\mu<0$ whose horizontal part is not exactly opposite to $\omega^1_\perp$. We use it once more. Each direction $\omega\ne(\pm1,0,0)$ has a horizontal part that is not zero, and so there is an open set of directions $\omega'$ of the last kind with $\omega\cdot\omega'>0$. Hence $P$ contains all directions $\omega\ne(\pm1,0,0)$, and $\mathsf Lh>0$ for all $\tau$ and all $\omega'\ne(-1,0,0)$ with $\mu'<0$. For each $\omega\ne(1,0,0)$ there are such $\omega'$ with $\omega\cdot\omega'>0$, and so $h>0$ there.

\emph{The direction $(1,0,0)$.} If $\tau>0$, then $\mathsf Lh(\tau,\omega')>0$ for all $\omega'\ne(1,0,0)$ with $\mu'>0$, because $h>0$ on the path directly before this point. So $h(\tau,(1,0,0))>0$. If $\tau=0$ and $\alpha<1$, then $\mathsf Lh(0,\omega')=(1-\alpha)\,\mathsf Lh(0,\mathsf R\omega')>0$ for these $\omega'$, and the same follows.
\end{proof}

\subsection{The critical mass}\label{n:sec:Smass}
In the next sections the case $q_*=5$ is the limit between two kinds of relaxation, because $e^{-q}$ is integrable over $x$ and $v$ for $q>5$ only. We show that for each wall it belongs to exactly one mass. \emph{For $\alpha=1$ it is clear that $r(q)$ does not decrease in $m$,} because the larger slab contains the smaller one, and a particle that leaves the smaller one at the bottom is lost there. For $\alpha<1$ such a particle may come back, and a new layer between the slab and the wall holds it up. Then the question is not elementary, and we use the conservation of the momentum.
\begin{proposition}\label{n:prop:Smass}
For each $\alpha\in(0,1]$ there is exactly one number $m_{\mathrm c}=m_{\mathrm c}(\alpha)>0$ with
\[
q_*(\alpha,m)<5\quad(m<m_{\mathrm c}),\qquad q_*(\alpha,m_{\mathrm c})=5,\qquad q_*(\alpha,m)>5\quad(m>m_{\mathrm c}).
\]
For $m\ge m_{\mathrm c}$ the exponent $q_*(\alpha,m)$ is strictly increasing in $m$. The function $m_{\mathrm c}$ does not decrease in $\alpha$. We have $m_{\mathrm c}>\frac\alpha8$, and $m_{\mathrm c}\le\frac12\log\frac1{1-4\alpha}$ for $\alpha<\frac14$.
\end{proposition}
\begin{proof}
For functions on $\Omega$ let $(g,k)=\iint g\,k\dd\omega\dd\tau$ and $\mathsf Jg(\tau,\omega)=g(\tau,-\omega)$. The kernel of $K_q$ is symmetric, and $K_q$ commutes with $\mathsf J$. The motion with the reflections at $\tau=0$ and $\tau=m$ preserves $\dd\omega\dd\tau$, and $\mathsf J$ reverses it. So the adjoint operator of $\mathsf L$ is $\mathsf J\mathsf L\mathsf J$.

\emph{Step 1: $r(q)$ is a simple eigenvalue, if it is positive.} By the theorem of Krein and Rutman there is $h\ge0$, $h\ne0$, with $\mathsf T_qh=rh$, where $r=r(q)$. Let $\varphi=\mathsf Lh$. By Lemma~\ref{n:lem:Spos} both functions are positive almost everywhere. Since $K_q\varphi=rh$, we have for bounded functions $g$
\begin{equation}\label{n:eq:Sadj}
(\mathsf J\varphi,\mathsf T_qg)=(\mathsf JK_q\varphi,\mathsf Lg)=r\,(\mathsf Jh,\mathsf Lg)=r\,(\mathsf J\mathsf Lh,g)=r\,(\mathsf J\varphi,g).
\end{equation}
Let $g$ be a real continuous function with $\mathsf T_qg=rg$. Then $\mathsf T_q|g|\ge r|g|$, and by \eqref{n:eq:Sadj} the integral of the difference against $\mathsf J\varphi$ is zero. So $\mathsf T_q|g|=r|g|$. Hence each of the functions $|g|+g$ and $|g|-g$ is zero or an eigenfunction that is positive almost everywhere. Their product is zero, and so one of them is zero. Therefore $g$ does not change its sign. If we use this for $g-ch$ with the number $c$ for which $(\mathsf J\varphi,g-ch)=0$, then we get $g=ch$. There is no $g$ with $\mathsf T_qg-rg=h$ either, since the left side has the integral zero against $\mathsf J\varphi$. So $r$ is a simple eigenvalue, and it is isolated, because $\mathsf T_q$ is compact.

\emph{Step 2: the derivative.} We use $\varsigma=\tau/m\in[0,1]$ as the height. Then
\[
\mathsf Lg(\varsigma,\omega)=\int_0^\infty m\,e^{-m\sigma}(1-\alpha)^{n}\,g(\text{the point on the path }\varsigma'=\mu\text{ before the time }\sigma)\dd\sigma,
\]
and neither the path nor the number $n$ of its contacts depends on $m$. So $\mathsf L$ is a continuously differentiable function of $m$ in the norm of the operators on the bounded measurable functions, and $\mathsf T_q$ is one of $(q,m)$ in the norm of the operators in $C(\Omega)$. Since $\mathsf L^2$ has the factor $m^2\sigma e^{-m\sigma}$ in place of $me^{-m\sigma}$, we have $m\,\partial_m\mathsf L=\mathsf L-\mathsf L^2$. Therefore $r$ is a continuous function of $(q,m)$, and where it is positive, it is continuously differentiable \cite[Chapter IV, Section 3.5, and Chapter II, Section 5]{Kato}. (The spectral radius is an eigenvalue by the theorem of Krein and Rutman, and so it is the simple eigenvalue near $r$ of the operators for the numbers near $(q,m)$.) By \eqref{n:eq:Sadj}
\begin{equation}\label{n:eq:Sder}
m\,\partial_mr=\frac{(\mathsf J\varphi,m\,\partial_m\mathsf T_q\,h)}{(\mathsf J\varphi,h)}=\frac{(\mathsf J\varphi,\mathsf T_q(h-\varphi))}{(\mathsf J\varphi,h)}=r\,\frac{(\mathsf J\varphi,h-\varphi)}{(\mathsf J\varphi,h)} .
\end{equation}

\emph{Step 3: the sign.} Let $q=q_*(\alpha,m)\ge5$, so that $r=1$ and $h=K_q\varphi$. Let $\varphi_\pm=\frac12(\varphi\pm\mathsf J\varphi)$. We have $\mu\,\partial_\tau\varphi=h-\varphi$, and $\mu$ is odd. So
\[
\mu\,\partial_\tau\varphi_-=K_q\varphi_+-\varphi_+,\qquad\mu\,\partial_\tau\varphi_+=K_q\varphi_--\varphi_- .
\]
Since even and odd functions are orthogonal to each other,
\begin{align*}
(\mathsf J\varphi,h-\varphi)&=(\varphi_+,\mu\,\partial_\tau\varphi_-)-(\varphi_-,\mu\,\partial_\tau\varphi_+)\\
&=(\varphi_+,\mu\,\partial_\tau\varphi_-)+(\varphi_-,\mu\,\partial_\tau\varphi_+)+2\,(\varphi_-,\varphi_--K_q\varphi_-).
\end{align*}
Since $\mu\,\partial_\tau\varphi$ is bounded, we can integrate by parts for each $\omega$ with $\mu\ne0$. So the sum of the first two terms is the difference of the integrals of $\mu\varphi_+\varphi_-$ over $\Sph$ at $\tau=m$ and $\tau=0$. Since $\varphi_+\varphi_-=\frac14(\varphi^2-(\mathsf J\varphi)^2)$, these integrals are $\frac12\int\mu\varphi^2\dd\omega$. At $\tau=m$ this is zero, and at $\tau=0$ the condition \eqref{n:eq:SL} gives
\[
-\frac12\int\mu\,\varphi(0,\omega)^2\dd\omega=\frac{\alpha(2-\alpha)}2\int_{\{\mu<0\}}|\mu|\,\varphi(0,\omega)^2\dd\omega>0 .
\]
\emph{It remains to show that $K_q\le1$ on the odd functions.} Let $P_l$ be the polynomials of Legendre. By the formula of Funk and Hecke the spherical harmonics of the degree $l$ are eigenfunctions of $K_q$ with the eigenvalue
\[
\lambda_l=4\int_0^1s^{q-3}P_l(s)\dd s,\quad\lambda_1=\frac4{q-1}\le1,\quad|\lambda_l|\le\frac4{((2q-5)(2l+1))^{1/2}}\le\frac4{\sqrt{35}}<1\ \ (l\ge3),
\]
by the Cauchy--Schwarz inequality, because $q\ge5$. So $(\varphi_-,\varphi_--K_q\varphi_-)\ge0$, and by \eqref{n:eq:Sder} $\partial_mr>0$. \emph{The number $5$ is the right one here for a second reason: for $q=5$ we have $\lambda_1=1$, and this is the conservation of the momentum, as $K_61=1$ is the one of the energy.}

\emph{Step 4: the end.} The function $\log r$ is convex in $q$, zero at $q_*$ and negative at $6$. So $\partial_qr<0$ at $q=q_*$. Hence $q_*(\alpha,m)$, the only solution of $r=1$ in $(2,6)$, is a continuous function of $m$, and by Step 3 it is strictly increasing near each $m$ with $q_*(\alpha,m)\ge5$. If it is equal to $5$ at some $m$, then it is larger than $5$ directly after $m$, and it cannot come back to $5$, because it would have to be smaller than $5$ directly before that point. By Proposition~\ref{n:prop:Sq}(ii) it tends to $2$ for $m\to0$ and to $6$ for $m\to\infty$. So it is equal to $5$ exactly once. The other claims follow from Proposition~\ref{n:prop:Sq}(ii), too.
\end{proof}
\emph{Numerical values.} The table shows more values of $q_*$ than the one in Section~\ref{n:sec:results}. \emph{They are not a part of any proof.} We computed the spectral radius of $\mathsf T_q$ for functions of $\tau$ and $\mu$ that are constant in $\tau$ on $60$ cells, with $48$ nodes of Gauss for $0<\mu<1$ and for $-1<\mu<0$. For such sources we used the exact solution of \eqref{n:eq:SL} and its means over the cells. The kernel was integrated over the angle around the vertical axis by the midpoint rule, and for each $\mu$ it was multiplied by a factor near one so that $K_q1=\frac4{q-2}$ holds exactly. The largest eigenvalue was found by the method of Arnoldi. With $120$ cells and $64$ nodes the values of $q_*$ change by less than $0.003$, and those above $2.7$ by at most $0.0001$. The values of $m_{\mathrm c}(\alpha)$ in Section~\ref{n:sec:results} are the solutions $m$ of $q_*(\alpha,m)=5$, computed with the same program.
\begin{center}
\begin{tabular}{r|cccccc}
$m$&$\alpha=0.05$&$\alpha=0.1$&$\alpha=0.25$&$\alpha=0.5$&$\alpha=0.75$&$\alpha=1$\\\hline
$0.01$&4.046&3.427&2.747&2.40&2.25&2.17\\
$0.1$&5.573&5.245&4.553&3.832&3.354&3.004\\
$1$&5.950&5.900&5.749&5.494&5.228&4.941\\
$3$&5.983&5.966&5.913&5.818&5.710&5.584\\
$10$&5.995&5.990&5.976&5.953&5.931&5.909
\end{tabular}
\end{center}

\section{The exact rate for every weight}\label{n:sec:Urate}
\begin{theorem}\label{n:thm:Urate}
Let $p>6$ and $0<\alpha\le1$, let $f$ be the solution in Theorem~\ref{n:thm:Gbound}, and let $q_*=q_*(\alpha,m)\in(2,6)$ be the critical exponent in Proposition~\ref{n:prop:Sq}. The numbers $C'$ depend on $f_0$ and on the numbers $q$, $q'$, $k$ that are named.
\begin{itemize}
\item[(i)] If $\max\{5,q_*\}<q<p$, then $|f(t,x,v)-M(x,v)|\le C'\,e^{-q}\,(e+t)^{-(p-q)}$ for all $t\ge0$ and almost all $(x,v)$.
\item[(ii)] If $q_*<5$, $\max\{4,q_*\}<q<5$ and $5<q'<p$, then
\[
|f(t,x,v)-M(x,v)|\le C'\,\bigl(e^{-q}\,(e+t)^{-(p-q)}+e^{-q'}\,(e+t)^{-(p-5)}\bigr).
\]
\item[(iii)] If $q_*\ge5$, then there is $q'\in(q_*,p)$ such that for all $t\ge0$ and almost all $(x,v)$
\[
|f(t,x,v)-M(x,v)|\le C'\,\bigl(e^{-q_*}+\Lambda(t)\,e^{-q'}\bigr)\,(e+t)^{-(p-q_*)},
\]
where $\Lambda(t)=1$ if $q_*>5$, and $\Lambda(t)=1+\log(1+t)$ if $q_*=5$.
\item[(iv)] Let $0\le k<p-5$. For $t\ge2$
\[
\iint e^k\,|f(t)-M|\dd v\dd x\le C'\cdot\begin{cases}t^{-(p-5-k)}&\text{if }5+k>q_*,\\t^{-(p-q_*)}\,\log t&\text{if }5+k=q_*,\\t^{-(p-q_*)}&\text{if }5+k<q_*.\end{cases}
\]
\item[(v)] Let $p>7$ and $f_0\ge c_0\,e^{-p}$ with $c_0>0$. Then for $0\le k<p-5$ there are $c'>0$ and $T$, depending on $f_0$ and $k$, such that for $t\ge T$ the integral in \textup{(iv)} is at least $c'$ times the same function of $t$.
\end{itemize}
\end{theorem}
\emph{So for $p>7$ and data between two multiples of $e^{-p}$ the order of the disturbance is known for every weight $e^k$ with $0\le k<p-5$, without any gap.} The exponent is $p-\max\{5+k,\,q_*\}$. For $k>1$ this is Theorem~\ref{thm:Grate}, and there the exponent does not depend on the wall. By Proposition~\ref{n:prop:Smass} the distance in $L^1$ is of the order $t^{-(p-5)}$ below the critical mass, $m<m_{\mathrm c}(\alpha)$, and of the order $t^{-(p-q_*)}$ above it. At the critical mass it is of the order $t^{-(p-5)}\log t$. \emph{Below the critical mass the slowest part of the gas consists of the particles that have kept their energy since the beginning. Above it, it is the cascade that they feed:} a fast particle divides its energy with a slow one, and before the wall has taken the energy, the number of the fast particles has grown, if each of them is counted with the time that it is in the air. (A flight that begins at the wall takes twice the vertical speed there. So for a given direction this time is proportional to $|v|=|v|^{q-4}$ with $q=5$.) \emph{This is a picture that explains the orders. We do not prove a decomposition of $f-M$ into such parts.} For every weight $e^k$ with $0\le k<1$ there is a critical mass of its own, the only $m$ with $q_*(\alpha,m)=5+k$. It exists and is unique, because $q_*$ is continuous and strictly increasing in $m$ for $m\ge m_{\mathrm c}$ and tends to $6$. For $k\ge1$ there is none.

We prove (i) and (ii) in Sections~\ref{n:sec:Uhigh} and~\ref{n:sec:Ubounded}. There $q$ is larger than $q_*$, and there is room for small errors. The rest is proved from Section~\ref{n:sec:Wexact} on, with (i) as the first step. \emph{In (ii), and in (iii) for $q_*=5$, one weight is not enough.} There $e^{-q}$ is not integrable over $x$ and $v$, and the mass of the fast particles, of the order $t^{5-p}$ or $t^{5-p}\log t$, is missing at bounded energies. The second term describes this.

\subsection{Large energies}\label{n:sec:Uhigh}
Let $p>6$ and $q>\max\{4,q_*\}$. We take the function $\varphi$ of Lemma~\ref{n:lem:Sup} and define
\[
\mathsf k(x,v)=K_q\varphi\Bigl(\tau(x),\frac v{|v|}\Bigr)\quad(v\ne0),\qquad\tau(x)=m\,(1-e^{-x}).
\]
This function is bounded, and it is uniformly continuous as a function of $\tau(x)$ and $v/|v|$. \emph{The slab is only a model for the flights, but a very good one for large velocities.} We go from it to the real flights in the following way. Let $\mathsf B(x,v)$ be the solution of
\begin{equation}\label{n:eq:UB}
\mathsf B'=e\,\rho(x)\,(\mathsf k+1-\mathsf B)\ \text{ on the flights},\qquad\mathsf B(0,v)=(1-\alpha)\,\mathsf B(0,\mathsf Rv)+1\quad(v_1>0).
\end{equation}
The prime is the derivative with respect to the time along a flight. If we follow a path back over all its contacts, we find such a function, and
\begin{equation}\label{n:eq:UBb}
1\le\mathsf B\le C_{\mathsf B}=1+\sup\mathsf k+\frac1\alpha .
\end{equation}
\begin{lemma}\label{n:lem:Uslab}
For each $\varepsilon>0$ there are $\zeta\in(0,1)$ and $R\ge1$ such that for all $r\ge R$, $0\le x\le\zeta r^2$, $\omega\in\Sph$ and all measurable functions $\varrho(\omega')\ge r$
\[
\Bigl|\frac2\pi\int_{\{\omega\cdot\omega'>0\}}(\omega\cdot\omega')^{q-3}\,\mathsf B(x,\varrho(\omega')\,\omega')\dd\omega'-K_q\varphi(\tau(x),\omega)\Bigr|\le\varepsilon .
\]
\end{lemma}
\begin{proof}
Let $\kappa\in(0,1)$. The directions with $|\mu'|<\kappa$ contribute at most $C$ times the integral of $(\omega\cdot\omega')_+^{q-3}$ over $\{|\mu'|<\kappa\}$, and this is small for small $\kappa$, uniformly in $\omega$. So it is enough to show that $\mathsf B(x,\varrho\,\omega')-\varphi(\tau(x),\omega')$ is small, uniformly for $|\mu'|\ge\kappa$, $x\le\zeta r^2$ and $\varrho\ge r$, if first $\zeta$ is small and then $R$ is large.

Let $\zeta<\frac14\kappa^2$, so that each flight rises above the height $\zeta\varrho^2$. We follow the path back from $(x,\varrho\,\omega')$ and use $\ell=\int e\rho\dd s$ as parameter. Then $\dd\tau/\dd\ell=v_1/e$. The part of a flight at heights above $\zeta\varrho^2$ has a length in $\ell$ of at most $Ce^2\exp(-\zeta\varrho^2)$, which is small. At heights $y\le\zeta\varrho^2$ we have
\[
v_1^2=\varrho^2\mu'^2+2x-2y,\qquad|v|^2=\varrho^2+2x-2y,\qquad e^2=1+\varrho^2+2x .
\]
So $|v_1|/e$ differs from $|\mu'|$, and the direction $v/|v|$ differs from $\omega'$ or from $\mathsf R\omega'$, at most by $C(\zeta+R^{-2})/\kappa$. The same is true on the next flights, because $|\mu'|$ and the horizontal velocity do not change. Hence, for each $\ell_0$, the path in the coordinates $(\tau,v/|v|)$ and the path of the slab problem \eqref{n:eq:SL} from the same point stay as near to each other as we like for $\ell\le\ell_0$, outside of a set of the $\ell$ with a small measure near the turning points, and their contacts take place at nearly the same values of $\ell$. Both $\mathsf B$ and $\varphi$ are the integral of $e^{-\ell}(1-\alpha)^{n(\ell)}(K_q\varphi+1)$ along the path plus the sum of $(1-\alpha)^{n-1}e^{-\ell_n}$ over the contacts, and $K_q\varphi$ is uniformly continuous. The part with $\ell\ge\ell_0$ is at most $Ce^{-\ell_0}$, because for $|\mu'|\ge\kappa$ two contacts have at least the distance $m$ in $\ell$. This proves the claim.
\end{proof}

\emph{The comparison function.} Let $c_1\in(0,1)$, which we choose below, and $\tau_1(t)=1+c_1t$. Let $J$ be $1$ or $2$. For $j\le J$ let $q_j>\max\{4,q_*\}$, $s_j\ge0$ and $N_j\ge0$, and let $\mathsf B_j$, $\mathsf k_j$ be the functions above for $q=q_j$. Let $q_1<p$, $s_1=p-q_1$, $N_1=1$, and
\begin{equation}\label{n:eq:UZ}
\begin{gathered}
Z(t,x,v)=\sum_{j\le J}N_j\,z_j(t,e)\,\mathsf B_j(x,v),\qquad z_j(t,e)=e^{-q_j}\,(e+\tau_1(t))^{-s_j},\\
A(t)=\sup_{0\le s\le t}\ \sup_{x,v}\ \frac{|d(s,x,v)|}{Z(s,x,v)} .
\end{gathered}
\end{equation}
These are essential suprema. By Fubini's theorem and the continuity along the flights the same bounds hold on almost every flight at all times, and also for the values at the wall. Since $|d|\le Ce^{-p}$ and $z_1(t,e)\ge c(t)\,e^{-p}$, the number $A(t)$ is finite. The functions $z_j$ do not increase in $t$ or $e$, and they change slowly in time: if $0\le t-s\le2r$ and $\varrho\ge\frac r2$, then
\begin{equation}\label{n:eq:Uslow}
z_j(s,\varrho)\le(1+4c_1)^{s_j}\,z_j(t,\varrho).
\end{equation}
\begin{proposition}\label{n:prop:Uhigh}
There are $\delta_0\in(0,1)$, $c_1$, $R_0$ and $C$, \emph{which do not depend on} $N_2$, such that for all $t\ge0$ and almost all $(x,v)$ with $e(x,v)\ge R_0$
\[
|d(t,x,v)|\le\bigl((1-\delta_0)\,A(t)+C\bigr)\,Z(t,x,v).
\]
\end{proposition}
\begin{proof}
Let $r=e(x,v)$ and $A=A(t)$. The number $T_0\ge1$ will be chosen below. If $t\le2r+T_0$, then $z_1(t,r)\ge c(T_0)\,r^{-p}$, and $|d|\le Cr^{-p}$ gives the claim. \emph{Now let $t\ge2r+T_0$.} We follow the path back to its last contact with the wall, at the time $t'$. This is a part $I=[t',t]$ of one flight, $t-t'\le2r$, and so $t'\ge T_0$. \emph{Therefore the gas is already near $M$ on the whole of $I$.} Let $z_j=z_j(t,r)$.

\emph{Step 1: the inequality on the flight.} Let $\eta\in(0,\frac18)$. As before the slow partners are those with $e(x,\cdot)\le\eta r$, and \eqref{n:eq:Rfour} holds:
\[
|d|'\le2Q^+(f_{\mathrm s},|d|_{\mathrm f})+2Q^+(|d|_{\mathrm s},M_{\mathrm f})+Q^+(f_{\mathrm f}+M_{\mathrm f},|d|_{\mathrm f})+M\,\nu_{|d|}-\nu_f\,|d| .
\]
The first term is zero unless $1+2x\le\eta^2r^2$. Then $|v|\ge(1-\eta)r$. Let $|v'|\le\eta r$ and $\tilde\omega=(v-v')/|v-v'|$. The plane $\mathsf E(v,v')$ has the distance $\mathsf p=v\cdot\tilde\omega\ge(1-3\eta)r$ from zero, and its points are $w'=\mathsf p\,\omega'/(\tilde\omega\cdot\omega')$ with the element of the area $\mathsf p^2(\tilde\omega\cdot\omega')^{-3}\dd\omega'$. We have $e(x,w')\ge|w'|\ge\mathsf p\ge\frac r2$. So by the definition of $A$, by \eqref{n:eq:Uslow} and by Lemma~\ref{n:lem:Uslab}
\begin{align*}
\int_{\mathsf E(v,v')}|d(s,x,w')|\dd\pi(w')&\le A\sum_jN_j\,(1+4c_1)^{s_j}\,(\mathsf p+\tau_1(t))^{-s_j}\int_{\mathsf E(v,v')}|w'|^{-q_j}\,\mathsf B_j(x,w')\dd\pi(w')\\
&\le A\sum_jN_j\,(1+4c_1)^{s_j}\,(\mathsf p+\tau_1(t))^{-s_j}\,\mathsf p^{2-q_j}\,\frac\pi2\,\bigl(K_{q_j}\varphi_j(\tau(x),\tilde\omega)+\varepsilon\bigr) .
\end{align*}
The angle between $\tilde\omega$ and $v$ is at most $C\eta$. Hence with $\mathsf n_{\mathrm s}(s,x)=\int f_{\mathrm s}\dd v'$ and \eqref{n:eq:RCarl}
\[
2Q^+(f_{\mathrm s},|d|_{\mathrm f})\le r\,\mathsf n_{\mathrm s}\,A\sum_jN_jz_j\,(\mathsf k_j+\varepsilon_1),\qquad\nu_f\ge(1-2\eta)\,r\,\mathsf n_{\mathrm s},
\]
where $\varepsilon_1$ is as small as we like: we choose $\varepsilon$, then $\zeta$ and $R$ by Lemma~\ref{n:lem:Uslab}, then $\eta$ with $\eta^2\le\frac12\zeta$, then $c_1$, and later $R_0\ge2R$. \emph{The same density $\mathsf n_{\mathrm s}$ stands in both places.} Let $\beta=r\,\mathsf n_{\mathrm s}$ where $1+2x\le\eta^2r^2$ and $\beta=0$ elsewhere on the flight.

\emph{The other terms} are small. In the second one $e(x,v')\le\eta r$, and so $e(x,w')^2=r^2+e(x,w)^2-e(x,v')^2\ge\frac{15}{16}r^2+|w|^2$, where $w$ is the velocity of the partner after the collision. Hence $M(x,w')\le Ce^{-r^2/4}e^{-|w|^2/2}$. The fourth one contains the factor $M\le Ce^{-r^2/2}$ itself. In both of them we use $|d(s,\cdot)|\le CA\sum_jN_j\,e^{-q_j}\,\tau_1(s)^{-s_j}$ with $q_j>4$ and $r+\tau_1(t)\le4r\,\tau_1(s)$. In the third one both partners are fast, $f+M\le Ce^{-p}$, and $r+\tau_1(t)\le\frac C\eta(e(x,w')+\tau_1(s))$ for $e(x,w')\ge\eta r$. So $|d(s,x,w')|\le C(\eta)A\sum_jN_jz_j\,(r/e(x,w'))^{q_j}$, and we use \eqref{n:eq:RCarl} and \eqref{n:eq:Rfast}. Together these terms are at most $C(\eta)\,A\,(r^{4-p}+r^Ce^{-r^2/4})\sum_jN_jz_j$. Since $|d|\le CA\sum_jN_jz_j$ on $I$, we have shown
\begin{equation}\label{n:eq:Uode}
|d|'\le\beta\,\Bigl(A\sum_jN_jz_j\,(\mathsf k_j+\varepsilon_2)-|d|\Bigr)+A\,r^{-1-c}\sum_jN_jz_j ,
\end{equation}
with $\varepsilon_2=\varepsilon_1+C\eta+Cc_1$ and for large $r$. Let $\bar v$ be the velocity directly after the contact at the time $t'$. The equation \eqref{n:eq:Ldwall} at the wall and \eqref{n:eq:UB} give in the same way
\[
|d|\le(1-\alpha)\,A\,(1+4c_1)^C\sum_jN_jz_j\,\mathsf B_j(0,\mathsf R\bar v)+CA\,r^Ce^{-r^2/2}\sum_jN_jz_j\le A\sum_jN_jz_j\,\bigl(\mathsf B_j(0,\bar v)-1+\varepsilon_2\bigr).
\]
For each $j$ let $\mathsf U_j$ and $\mathsf V_j$ be the solutions on $I$ of
\begin{equation}\label{n:eq:UUV}
\mathsf U'=\beta\,(\mathsf k_j-\mathsf U),\qquad\mathsf V'=r\rho\,(\mathsf k_j-\mathsf V),\qquad\mathsf U=\mathsf V=\mathsf B_j(0,\bar v)-1\ \text{ at the time }t' .
\end{equation}
Then $|d|\le A\sum_jN_jz_j(\mathsf U_j+2\varepsilon_2+Cr^{-c})$ at the time $t$, and by \eqref{n:eq:UB} $\mathsf V_j=\mathsf B_j-1$. \emph{We show in Step 2 that} $|\mathsf U_j-\mathsf V_j|\le\varepsilon_2$, if $T_0$ and $R_0$ are large. So
\[
|d(t,x,v)|\le A\sum_jN_jz_j\,(\mathsf B_j-1+4\varepsilon_2)\le\Bigl(1-\frac1{2C_{\mathsf B}}\Bigr)A\,Z(t,x,v)
\]
for $4\varepsilon_2\le\frac12$, by \eqref{n:eq:UBb}, where $C_{\mathsf B}$ is the largest one of these constants for $j\le J$. This is the proposition.

\emph{Step 2: the gas and its clock.} In \eqref{n:eq:UUV} the same function $\mathsf k_j$ is averaged with two clocks, $\beta$ and $r\rho$. \emph{Where these clocks differ much, there is so little gas that it does not matter, or the particle has forgotten its past.} We leave out the index $j$. Let $C$ be a bound for $\mathsf k$, $\mathsf U$ and $\mathsf V$. We fix $q'\in(5,p)$. By Theorem~\ref{n:thm:Gbound} $\norm{f(s)-M}_{q'}\le\varepsilon_3$ for $s\ge T_0$, where $\varepsilon_3\to0$ for $T_0\to\infty$. So
\begin{equation}\label{n:eq:Udens}
|\mathsf n_{\mathrm s}(s,x)-\rho(x)|\le C\varepsilon_3\,(1+x)^{-1-c_2}+C(\eta)\,r^{3-p},\qquad c_2=\tfrac12(q'-5)>0 .
\end{equation}
The last term contributes at most $C(\eta)r^{5-p}$ to $\int_I\beta\dd s$. For large $R_0$ this is less than each of the small numbers below, also after a division by $\rho(X_1)$, and we do not write it any more. Let $\mathsf a$ be the vertical speed of the flight at the wall and $H=\frac12\mathsf a^2$ its height. Let $1\le X_0<X_0+1\le X_1$ be numbers.

\emph{Below $X_1$.} For large $T_0$ and $R_0$, depending on $X_1$, we have $|\beta-r\rho|\le\varepsilon_4\,r\rho$ there. Since $(\mathsf U-\mathsf V)'=-\beta(\mathsf U-\mathsf V)+(\beta-r\rho)(\mathsf k-\mathsf V)$, the number $|\mathsf U-\mathsf V|$ increases at most by $C\varepsilon_4$ on each of the two parts of the flight below $X_1$.

\emph{Above $X_1$.} Let $H>X_1$. Let $g(y)=\rho(y)+\varepsilon_3(1+y)^{-1-c_2}$. The time in which the flight is between $y$ and $y+\dd y$ is $2(2(H-y))^{-1/2}\dd y$. If $H\ge2X_1$, then we split the integral at $\frac12H$, and if $H<2X_1$, then we use that $g$ decreases. In both cases
\begin{equation}\label{n:eq:Uthick}
\int_{\{x\ge X_1\}}(\beta+r\rho)\dd s\le\frac{C\,r}{H^{1/2}}\,\Bigl(\int_{X_1}^\infty g\dd y+\sup_{y\ge X_1/2}y\,g(y)\Bigr)\le\frac{C\,r}{H^{1/2}}\,\gamma,\qquad\gamma=X_1e^{-X_1/2}+\varepsilon_3 .
\end{equation}
Let $\varepsilon_5>0$. \emph{If the left side is at most $\varepsilon_5$,} then $\mathsf U$ and $\mathsf V$ change at most by $C\varepsilon_5$ there. \emph{Otherwise} $\mathsf a/r=(2H)^{1/2}/r\le C\gamma/\varepsilon_5$. During the rise the particle needs at least the time $1/\mathsf a$ between $X_0$ and $X_0+1$, and so
\[
\int_{\{X_0\le x\le X_0+1\}}r\rho\dd s\ge\frac{m\,r}{\mathsf a}\,e^{-X_0-1}\ge\frac{c\,\varepsilon_5}\gamma\,e^{-X_0} .
\]
On the whole part with $x\ge X_0$ the number $\tau(x)$ differs from $m$ at most by $me^{-X_0}$, and the direction $v/|v|$ differs at most by $C\mathsf a/r\le C\gamma/\varepsilon_5$ from a fixed horizontal one. So there $|\mathsf k-\mathsf k_0|\le\varepsilon_6$ with a constant $\mathsf k_0$, and $\varepsilon_6$ is small if $X_0$ is large and $\gamma/\varepsilon_5$ is small. Hence, as soon as the particle has come to the height $X_0+1$, the numbers $|\mathsf U-\mathsf k_0|$ and $|\mathsf V-\mathsf k_0|$ are at most $\varepsilon_6+C\exp(-\frac{c\,\varepsilon_5}{2\gamma}e^{-X_0})$, and this remains true as long as $x\ge X_0$.

\emph{The order of the numbers.} We choose $\varepsilon_5$, then $X_0$, then $X_1$ and a bound for $\varepsilon_3$ such that $\gamma$ is small enough, then $\varepsilon_4$, and at last $T_0$ and $R_0$. The time $T_0$ must be so large that $\varepsilon_3$ is below its bound and also below $c\,\varepsilon_4\,e^{-X_1}$. Then $|\mathsf U-\mathsf V|\le\varepsilon_2$ on the whole flight. None of these numbers depends on $N_2$, and the constant $C$ in the proposition comes from the times $t\le2r+T_0$, where we used only $Z\ge z_1$.
\end{proof}
\emph{For one weight with $q>6$ this is Lemma~\ref{lem:Rhigh}.} There the slab was not necessary, because $K_q1<1$. For $q\le6$ a particle in the gas far from the wall produces in the mean at least one particle, counted with the weight $|v|^{q-4}$, and more than one for $q<6$. Only the wall makes the balance negative.

\subsection{Bounded energies}\label{n:sec:Ubounded}
At bounded energies we use compactness. \emph{We look at the solutions only at points with bounded energies. The partners in the collisions may have any velocity, and for them we need only that $\ang w\,e^{-\bar q}$ is integrable in the velocity, that is, $\bar q>4$.} The first lemma was proved in Part~I for larger exponents and for the case that the limit is zero (Lemma~\ref{lem:Rcompact}), and we give the whole proof.
\begin{lemma}\label{n:lem:Ucompact}
Let $q>5$, $\bar q>4$, $q'>5$, $\epsilon_n\to0$ and $T_n\to\infty$. Let $D_n$ be functions on $(-T_n,0)\times(0,\infty)\times\R^3$ with
\[
|D_n|\le e^{-q}+\epsilon_n\,e^{-\bar q} .
\]
Let $D_n$ satisfy \eqref{n:eq:Gwall} and on the flights $D_n'=\mathcal G_n-\nu_{f_n}D_n$ with $\mathcal G_n=Q^+(f_n+M,D_n)-M\nu_{D_n}$, where $f_n\ge0$ and $\sup_{-T_n<t<0}\norm{f_n(t)-M}_{q'}\to0$. Then a subsequence converges weakly-$*$ to a solution $D$ of \eqref{n:eq:Rlin} on $(-\infty,0)$ with \eqref{n:eq:Gwall} and $|D|\le e^{-q}$. For this subsequence and every $R$ the supremum of $|D_n-D|$ over $-R<t<0$ and $e(x,v)\le R$ tends to zero.
\end{lemma}
\begin{proof}
We may suppose $\bar q\le q$ and $\epsilon_n\le1$, so that $|D_n|\le2e^{-\bar q}$. By \eqref{n:eq:RCarl} the number $2Q^+(M,D_n)-M\nu_{D_n}$ at $(t,x,v)$ is the integral of $D_n(t,x,w)$ against a kernel $\mathsf k_x(v,w)$ with
\[
|\mathsf k_x(v,w)|\le C\bigl(|v-w|^{-1}+\ang w\bigr),
\]
and $\ang w^{1-\bar q}$ is integrable over $\R^3$, since $\bar q>4$. The integral of $e^{-\bar q}$ over a plane is bounded too. So $Q^+(f_n-M,D_n)$ and $(\nu_{f_n}-\nu_M)D_n$ tend to zero uniformly on bounded sets of $(x,v)$, uniformly in $t$.

\emph{The limit.} A subsequence of $D_n$ converges weakly-$*$ on every bounded time interval, and we may suppose that the values at the wall for $v_1<0$ and for $v_1>0$ do so too. We multiply the equations by smooth functions with compact support in $\{t<0,\ x\ge0\}\times\R^3$ and integrate by parts. All terms are linear in $D_n$, up to those that tend to zero, and $\ang w^{1-\bar q}$ controls the integrals over large velocities. So $D$ satisfies \eqref{n:eq:Rlin} in the sense of distributions, and $|D|\le e^{-q}$. Since the right side of \eqref{n:eq:Rlin} is locally bounded, $D$ is absolutely continuous on almost every flight after a change on a set of measure zero, and by Green's formula its limits at the wall are the weak limits of the values of $D_n$ there. So $D$ satisfies \eqref{n:eq:Gwall}, and the fluxes $j_n$ of $D_n$ converge weakly-$*$ to $j_D$. Let $\mathcal G=2Q^+(M,D)-M\nu_D$.

\emph{Strong convergence of the gain terms and of the flux.} We claim that for all $T$ and $R$
\begin{equation}\label{n:eq:Ustrong}
\int_{-T}^0\iint_{\{e\le R\}}|\mathcal G_n-\mathcal G|\dd v\dd x\dd t\to0,\qquad\sup_{-T<t<0}|j_n(t)-j_D(t)|\to0 .
\end{equation}
In the coordinates $z=x+\frac12t^2$ and $\zeta=v+te_1$ of a falling frame gravity disappears, and the functions $D_n$ satisfy $\partial_tD_n+\zeta_1\partial_zD_n=\mathcal G_n-\nu_{f_n}D_n$ with right sides that are bounded on bounded sets. So velocity averaging \cite{GLPS} shows that $\int D_n\psi(w)\dd w$ converges in $L^1$ on compact subsets of $\{x>0\}$ for every bounded function $\psi$ with bounded support. (In the falling frame $\psi$ becomes $\psi(\cdot-te_1)$. This is continuous in $t$ as a function with values in $L^1$, and so we may replace it by a function that is constant on short time intervals.) As an element of $L^1(\ang w^{-\bar q}\dd w)$ the kernel $\mathsf k_x(v,\cdot)$ depends continuously on $(x,v)$. So on compact sets of $(x,v)$ we can approximate it uniformly in this space by finite sums of products of bounded functions of $(x,v)$ and functions $\psi(w)$ as above. Hence $\mathcal G_n$ converges to $\mathcal G$ in $L^1$ on compact subsets of $\{x>0\}$. For $e\le R$ and $x$ near $0$ these functions are bounded, and this proves the first claim.

\emph{The flux at the wall is an integral of $D_n$ over the velocities only, and so the weak convergence does not say much about it.} We go back over many flights. Let $R\ge1$, $\kappa'\in(0,1)$ and $k\ge1$. The velocities with $|v|>R$ or $|v_1|<\kappa'$ contribute to $j_n$ at most $C(R^{4-q}+\epsilon_n+\kappa'^2)$. Let $v_1=-a$ with $\kappa'\le a\le R$ and $|v|\le R$, and let $-T<t<0$. Let $n$ be so large that $T_n\ge T+2kR$. We follow the particles that hit the wall at the time $t$ with the velocity $v$ back over $k$ flights, as if they were reflected by a mirror. At the time $t-2la-\sigma$ with $0\le l<k$ and $0<\sigma<2a$ they are at the height $a\sigma-\frac12\sigma^2$ and have the velocity $V_\sigma=(-a+\sigma,v_2,v_3)$. By \eqref{n:eq:Gwall} $D_n(t,0,v)$ is the sum of
\begin{gather*}
\sum_{l=1}^k\alpha(1-\alpha)^{l-1}\,\mathsf e_l\,M_w(v)\,j_n(t-2la),\qquad
\sum_{l=0}^{k-1}(1-\alpha)^l\int_0^{2a}\mathsf e_{l,\sigma}\,\mathcal G_n\bigl(t-2la-\sigma,a\sigma-\tfrac12\sigma^2,V_\sigma\bigr)\dd\sigma
\end{gather*}
and of a term whose absolute value is at most $C(1-\alpha)^k$. The numbers $\mathsf e_l,\mathsf e_{l,\sigma}\in[0,1]$ describe the loss by collisions. If we replace $\nu_{f_n}$ by $\nu_M$ in them, the error tends to zero uniformly, and then they do not depend on $t$. Now we multiply by $a$ and integrate over these $v$. In the first sum we use $2la$ as a variable in place of $a$ and get $\int K(\zeta)\,j_n(t-\zeta)\dd\zeta$ with a bounded function $K$ that has a bounded support. In the second sum we write $\mathcal G_n$, up to an error that tends to zero uniformly, as an integral of $D_n$ against its kernel. The map $(a,\sigma)\mapsto(\zeta,y)=(2la+\sigma,a\sigma-\frac12\sigma^2)$ has the Jacobian $2l(a-\sigma)-\sigma$, which is zero only on a line, and each point has at most two preimages. So we get, as a finite sum, an integral $\iiint\mathcal K(\zeta,y,w)\,D_n(t-\zeta,y,w)\dd w\dd y\dd\zeta$, and $\mathcal K(\zeta,y,w)\ang w^{-\bar q}$ is integrable. (The Jacobian cancels, if we compute this integral in the old variables.) \emph{Here the collisions supply the integration over the velocity that is missing in the flux.} Both integrals converge for each $t$. They are equicontinuous in $t$, uniformly in $n$, because the translations of an integrable function are continuous in $L^1$. So they converge uniformly for $-T<t<0$. The function $D$ has the same representation. We let first $n\to\infty$, then $k\to\infty$ and then $\kappa'\to0$ and $R\to\infty$, and the second claim follows.

\emph{In the mean.} Let $\Delta_n=D_n-D$. On the flights $\Delta_n'=\mathcal G_n-\mathcal G-\nu_M\Delta_n-(\nu_{f_n}-\nu_M)D_n$. We use \eqref{n:eq:Rback} for $\Delta_n$ and $k$ contacts. The motion with reflections as by a mirror preserves $\dd x\dd v$ \emph{and the set $\{e\le R\}$}. So for $-T<t<0$ the integral of $|\Delta_n(t)|$ over $\{e\le R\}$ is at most
\[
C(R)\Bigl((1-\alpha)^k+\sup_{-T-2kR<s<0}|j_n-j_D|\Bigr)+\int_{-T-2kR}^0\iint_{\{e\le R\}}\bigl(|\mathcal G_n-\mathcal G|+|\nu_{f_n}-\nu_M||D_n|\bigr)\dd v\dd x\dd s .
\]
We let $n\to\infty$ and then $k\to\infty$. Hence for all $T$ and $R$
\begin{equation}\label{n:eq:UL1}
\sup_{-T<t<0}\iint_{\{e\le R\}}|\Delta_n(t)|\dd v\dd x\to0 .
\end{equation}

\emph{At each point.} By \eqref{n:eq:Rback} for $\Delta_n$ it is enough to show that for every $R$ the integral of $|\mathcal G_n-\mathcal G|$ along each part $I$ of a flight with $e\le R$ and $-R'<t<0$, $R'=R+2kR$, tends to zero, uniformly. Up to an error that tends to zero, it is at most the integral over $I$ of
\[
C(R)\int\bigl(\ang w+|V-w|^{-1}\bigr)\,|\Delta_n(s,X,w)|\dd w .
\]
Let $\vartheta\in(0,1)$ and $\varrho\ge R$. The velocities with $e(X,w)\ge\varrho$ contribute at most $C(k,R)(\varrho^{4-q}+\epsilon_n)$, and the ones with $|w_1-V_1|<\vartheta$ and $e(X,w)\le\varrho$ at most $C(k,R)\,\vartheta$. For the others $\ang w+|V-w|^{-1}\le2\varrho\,\vartheta^{-2}|w_1-V_1|$, and we use Lemma~\ref{n:lem:Gflux} for $F=|\Delta_n|\mathbf 1_{\{e\le\varrho\}}$. The indicator is constant on the flights. So their contribution to the integral over $I$ is at most
\[
C(R)\,\varrho\,\vartheta^{-2}\Bigl(\sup_{s\in I}\iint_{\{e\le\varrho\}}|\Delta_n(s)|\dd v\dd x+\int_I\iint_{\{e\le\varrho\}}\bigl(|\mathcal G_n-\mathcal G|+C\varrho|\Delta_n|+|\nu_{f_n}-\nu_M||D_n|\bigr)\dd v\dd x\dd s\Bigr) .
\]
By \eqref{n:eq:Ustrong} and \eqref{n:eq:UL1} this tends to zero for fixed $\varrho$, $\vartheta$ and $k$. We let $n\to\infty$, then $\varrho\to\infty$ and $\vartheta\to0$, and at last $k\to\infty$.
\end{proof}

\emph{A solution without a beginning contains no particles that remember one.} This is the idea of the next lemma. It is Lemma~\ref{lem:Reternal} for smaller exponents, and the slab gives the first step.
\begin{lemma}\label{n:lem:Ueternal}
Let $q>\max\{5,q_*\}$. Let $D$ be a solution of \eqref{n:eq:Rlin} on $(-\infty,0)$ with \eqref{n:eq:Gwall}, $|D|\le e^{-q}$ and $\iint D(t)\dd v\dd x=0$ for almost every $t$. Then $D=0$.
\end{lemma}
\begin{proof}
\emph{Step 1: a Gaussian bound.} Let $\frac12<\beta<1$. We show $|D|\le Ce^{-\beta E}$. For $\varrho\ge(q/\beta)^{1/2}$ let $\mathsf W=e^{\beta E}$ for $e\le\varrho$, and for $e\ge\varrho$ let $\mathsf W$ be the multiple of $e^q$ with the same value at $e=\varrho$. We consider $\mathsf W$ as a function of the number $e$. The function $\mathsf W(e)\,e^{-q}$ is nondecreasing for $e\ge(q/\beta)^{1/2}$, and $e^{\beta e^2/2}/\mathsf W(e)$ is nondecreasing for all $e$. In particular $\mathsf W\le e^{\beta E}$. The function $\mathsf W$ is nondecreasing too. Hence for $r\ge(q/\beta)^{1/2}$
\begin{equation}\label{n:eq:RW}
\frac{\mathsf W(r)}{\mathsf W(\varrho')}\le\Bigl(\frac r{\varrho'}\Bigr)^q\quad(\varrho'\ge r),\qquad\frac{\mathsf W(r)}{\mathsf W(\varrho')}\le e^{\beta(r^2-\varrho'^2)/2}\quad(\varrho'<r).
\end{equation}
Let $\mathsf B$ be the function \eqref{n:eq:UB} for $q$, and let $\mathsf S=\sup\mathsf W|D|/\mathsf B$. This is finite, because $\mathsf W\le C(\varrho)\,e^q$, and we look for a bound that does not depend on $\varrho$.

Let $r=e(x,v)$ be large, let $\eta$ and $\zeta$ be small numbers, and let first $x\le\zeta r^2$. Let $|v'|\le\eta r$ and $w'\in\mathsf E(v,v')$. By \eqref{n:eq:Rplane} $e(x,w')<r$ holds only on a disk of the area $\pi|v'|^2$, and there $\mathsf W(r)/\mathsf W(e(x,w'))\le e^{\beta|v'|^2/2}$ by \eqref{n:eq:RW}. At the other points this quotient is at most $(r/e(x,w'))^q\le(r/|w'|)^q$. So as in Step 1 in the proof of Proposition~\ref{n:prop:Uhigh}, by Lemma~\ref{n:lem:Uslab},
\[
\mathsf W(r)\int_{\mathsf E(v,v')}|D(s,x,w')|\dd\pi(w')\le\mathsf S\,\Bigl(\frac\pi2\,r^2\,(\mathsf k+\varepsilon)+C\,|v'|^2e^{\beta|v'|^2/2}\Bigr) .
\]
We multiply by $\frac2\pi M(x,v')/|v-v'|$ and integrate over $v'$. Since $\beta<1$, the last term gives at most $C\rho(x)\,\mathsf S/r$. For $|v'|>\eta r$ we use the same two bounds for the quotient without the slab, and since $M(x,v')e^{\beta|v'|^2/2}\le Ce^{-(1-\beta)|v'|^2/2}$, these velocities contribute at most $Ce^{-cr^2}\mathsf S$. So $\mathsf W(r)\,2Q^+(M,|D|)\le r\rho\,\mathsf S\,(\mathsf k+2\varepsilon)+Ce^{-cr^2}\mathsf S$ for large $r$. Moreover $\nu_M\ge|v|\rho\ge(1-\varepsilon)\,r\rho$, and $\mathsf W\,M\,\nu_{|D|}\le Ce^{-cr^2}$. For $x\ge\zeta r^2$ all terms with $M$ are at most $Ce^{-cr^2}(\mathsf S+1)$. We follow the path back to the last contact, where $\mathsf W|D|\le(1-\alpha)\mathsf S\,\mathsf B(0,\mathsf Rv)+C=\mathsf S\,(\mathsf B(0,v)-1)+C$. On the flight $\mathsf y=\mathsf W|D|$ satisfies
\[
\mathsf y'\le r\rho\,\bigl(\mathsf S\,(\mathsf k+C\varepsilon)-\mathsf y\bigr)+Ce^{-cr^2}(\mathsf S+1),\qquad(\mathsf B-1)'=r\rho\,\bigl(\mathsf k-(\mathsf B-1)\bigr).
\]
\emph{Here the gas is $M$, and there is only one clock.} So $\mathsf y\le\mathsf S\,(\mathsf B-1+C\varepsilon)+C\le(1-\frac1{2C_{\mathsf B}})\,\mathsf S\,\mathsf B+C$ for $r\ge R_1$, where $R_1$ does not depend on $\varrho$. For $r\le R_1$ we have $\mathsf W|D|\le C(R_1)$. So $\mathsf S\le C$, and $\varrho\to\infty$ gives the bound.

\emph{Step 2: the quadratic entropy.} Let $D=Mh$. By Step 1 $M|h|^2\le Ce^{-(2\beta-1)E}$, and
\[
\mathsf Y(t)=\frac12\iint M\,h(t)^2\dd v\dd x
\]
is finite and bounded for $t<0$. Since $M$ is constant on flights, we have $h'=-\mathcal L_xh$ there, where $M\mathcal L_xh=M\nu_{Mh}+\nu_MMh-2Q^+(M,Mh)$ at the height $x$. At the wall $M=j_MM_w$. Let $\bar h(t)=\int_{\{v_1<0\}}|v_1|M_wh(t,0,v)\dd v$. Then $h(t,0,v)=(1-\alpha)h(t,0,\mathsf Rv)+\alpha\bar h(t)$ for $v_1>0$. The measure $|v_1|M_w\dd v$ on $\{v_1<0\}$ is a probability measure, and $|v_1|M|h|^2$ is integrable at the wall by Step 1, so that the sum over the contacts converges also for slow particles. Hence
\begin{equation}\label{n:eq:RY}
\mathsf Y'=-\iint M\,h\,\mathcal L_xh\dd v\dd x-\frac{\alpha(2-\alpha)}2\,j_M\int_{\{v_1<0\}}|v_1|M_w\,(h-\bar h)^2\dd v ,
\end{equation}
where
\[
\int M\,h\,\mathcal L_xh\dd v=\frac14\int|v-w|\,M\,M_*\,(h'+h'_*-h-h_*)^2\dd\sigma\dd w\dd v\ge0 .
\]
(In this formula $h'$ and $h'_*$ are the values at $v'$ and $w'$.) So $\mathsf Y$ is nonincreasing, and the integral of the right side of \eqref{n:eq:RY} over $(-\infty,0)$ converges.

\emph{Step 3: far back in time.} Let $s_n\to-\infty$ and $D^{(n)}(t)=D(s_n+t)$. We use Lemma~\ref{n:lem:Ucompact} with $f_n=M$ and $\epsilon_n=0$. Let $D^\infty=Mh^\infty$ be the limit of a subsequence on $(-\infty,0)$. By Step 1 the functions $D^{(n)}$ are bounded in $L^2$ with the weight $e/M$ on bounded time intervals, and their values at the wall in $L^2$ with the weight $|v_1|/M_w$. So for a subsequence they converge weakly in these spaces too. There the two quadratic forms in \eqref{n:eq:RY} are continuous, and since they are not negative, they are lower semicontinuous for the weak convergence. Their integrals over $s_n+[-T,0]$ tend to zero for each $T$. Hence $\mathcal L_xh^\infty=0$, so that $h^\infty$ is constant on flights, and at the wall $h^\infty(t,0,v)=\bar h^\infty(t)$ for almost all $v$. A flight with the vertical speed $\mathsf a$ at the wall connects the time $t$ with the time $t+2\mathsf a$. So $\bar h^\infty(t)=\bar h^\infty(t+2\mathsf a)$ for almost all $\mathsf a>0$ and $t<-2\mathsf a$, and $\bar h^\infty$ is constant. Every flight begins at the wall, and so $h^\infty$ is constant. The integral of $D^\infty$ is zero, and hence $D^\infty=0$. By Lemma~\ref{n:lem:Ucompact} $D^{(n)}(-1)\to0$ uniformly on $\{e\le R\}$ for each $R$, and with the bound of Step 1 we get $\mathsf Y(s_n-1)\to0$. Since $\mathsf Y$ is nonincreasing and not negative, $\mathsf Y=0$.
\end{proof}
\begin{lemma}\label{n:lem:Ulow}
Let $\max\{5,q_*\}<q<p$. For every $R\ge1$ and $\epsilon\in(0,1)$ there are $T\ge1$ and $t_1\ge0$ such that the following holds. Let $t\ge t_1+T$ and $B>0$, and let $\norm{d(s)}_q\le B$ for all $s\in[t-T,t]$. Then $|d(t,x,v)|\le\epsilon B$ for almost all $(x,v)$ with $e(x,v)\le R$.
\end{lemma}
\begin{proof}
Otherwise there are $R$ and $\epsilon$ and for each $n$ a time $t_n\ge2n$ and a number $B_n$ with $\norm{d(s)}_q\le B_n$ for $s\in[t_n-n,t_n]$, such that $|d(t_n,x,v)|>\epsilon B_n$ on a set of positive measure in $\{e\le R\}$. Let $D_n(t)=d(t_n+t)/B_n$ and $f_n(t)=f(t_n+t)$ for $-n<t<0$. We have $d'=Q^+(f+M,d)-M\nu_d-\nu_fd$ on the flights. So these functions satisfy the hypotheses of Lemma~\ref{n:lem:Ucompact} with $\epsilon_n=0$ and any $q'\in(5,p)$, by Theorem~\ref{n:thm:Gbound}. The integral of $D_n(t)$ over $x$ and $v$ is zero, because $f$ and $M$ have the same mass, and this holds for the limit $D$ too, since $e^{-q}$ is integrable. By Lemma~\ref{n:lem:Ueternal} $D=0$, and Lemma~\ref{n:lem:Ucompact} gives a contradiction. (On almost every flight the solution is continuous in time. So the bound for $-R<t<0$ there holds at $t=0$ too.)
\end{proof}

\subsection{Proof of Theorem \ref{n:thm:Urate}(i) and (ii)}
\begin{proof}
(i) We take $J=1$ and $q_1=q$ in \eqref{n:eq:UZ}. For $e\ge R_0$ we have Proposition~\ref{n:prop:Uhigh}. Let $T$ and $t_1$ be the numbers of Lemma~\ref{n:lem:Ulow} for $R=R_0$ and an $\epsilon$ that we choose now. Let $t_2\ge t_1+T$ be so large that $\tau_1(t)\le2\tau_1(t-T)$ for $t\ge t_2$. For these $t$ and $s\in[t-T,t]$ we have $\norm{d(s)}_q\le C\,A(t)\,\tau_1(s)^{q-p}\le C\,A(t)\,\tau_1(t)^{q-p}$. So Lemma~\ref{n:lem:Ulow} gives $|d(t,x,v)|\le C\,\epsilon\,A(t)\,\tau_1(t)^{q-p}$ for $e\le R_0$. On the other hand $Z(t,x,v)\ge c\,\tau_1(t)^{q-p}$ there, with a number $c$ that depends on $R_0$. Hence for a small $\epsilon$ we have $|d|\le\frac12A(t)Z$ for $e\le R_0$ and $t\ge t_2$. For $t\le t_2$ we have $|d|\le C(t_2)Z$. Together, for all $t\ge0$ and almost all $(x,v)$
\[
|d(t,x,v)|\le\bigl(\max\{1-\delta_0,\tfrac12\}\,A(t)+C(t_2)\bigr)\,Z(t,x,v) ,
\]
and since $A$ does not decrease, $A(t)\le\max\{1-\delta_0,\frac12\}\,A(t)+C(t_2)$. \emph{Since $A(t)$ is finite, it is bounded by a number that does not depend on $t$.} This is (i), because $\mathsf B_1$ is bounded and $e+\tau_1(t)\ge c_1(e+t)$.

(ii) \emph{Now $e^{-q}$ is not integrable, and the gas at bounded energies has lost the mass of the fast particles.} We take $J=2$, $q_1=q$, $q_2=q'$, $s_2=p-5$ and a number $N=N_2\ge1$, which will be large. Proposition~\ref{n:prop:Uhigh} holds with numbers $\delta_0$ and $R_0$ that do not depend on $N$. We claim that there are $N$ and $t_2$ with
\begin{equation}\label{n:eq:Ulow}
|d(t,x,v)|\le\tfrac12A(t)\,Z(t,x,v)\qquad\text{for }e(x,v)\le R_0,\ t\ge t_2 .
\end{equation}
Then $A(t)$ is bounded as before, and this is (ii). We fix $N$, whose value is given at the end. It is enough to show that each sequence $t_n\to\infty$ has a subsequence for which \eqref{n:eq:Ulow} holds at the times $t_n$. Where $A(t_n)=0$, this is trivial. So let $A_n=A(t_n)>0$, let $\tau_n=\tau_1(t_n)$ and
\[
D_n(t)=\frac{d(t_n+t)}{C_3\,A_n\,N\,\tau_n^{5-p}}\qquad(-T_n<t<0),
\]
where $T_n\to\infty$ slowly, so that $\tau_1(t_n-T_n)\ge\frac12\tau_n$. If $C_3\ge1$ is a large number that does not depend on $N$, then by the definition of $A$
\[
|D_n|\le e^{-q_2}+\frac1N\,g_n,\qquad g_n=\tau_n^{q_1-5}\,e^{-q_1}\Bigl(1+\frac e{\tau_n}\Bigr)^{q_1-p}\le\tau_n^{q_1-5}\,e^{-q_1} .
\]
Since $4<q_1<5$, Lemma~\ref{n:lem:Ucompact} can be used with $\bar q=q_1$ and $\epsilon_n=\tau_n^{q_1-5}$. So a subsequence converges to a function $D$, uniformly on bounded sets of energies. \emph{What is the mass of $D$?} The set $\{e<\varrho\}$ has a measure of the order $\varrho^5$. So the integral of $g_n$ over all $(x,v)$ is at most
\[
C\int_1^\infty\varrho^{4}\,\tau_n^{q_1-5}\,\varrho^{-q_1}\Bigl(1+\frac\varrho{\tau_n}\Bigr)^{q_1-p}\dd\varrho\le C\int_0^\infty u^{4-q_1}(1+u)^{q_1-p}\dd u=C .
\]
The integral of $D_n(t)$ is zero. Hence the absolute value of the integral of $D_n$ over $\{e\le R\}$ is at most $CR^{5-q_2}+\frac CN$, and with $n\to\infty$ and $R\to\infty$ we get $|\iint D(t)|\le\frac CN$. (The limit may have a mass although the functions $D_n$ have none. The mass that is missing sits at energies $e$ of the order $\tau_n$, which the limit does not see.) The integral of $D(t)$ does not depend on $t$, because the linearized equation conserves the mass: since $q_2>5$, the collision terms are integrable for bounded $x$, and the flux through the height $x$ is at most $Cx^{(4-q_2)/2}$. So Lemma~\ref{n:lem:Ueternal} for $q_2$, and for a multiple of $D-\frac1m(\iint D)\,M$, gives $D=\frac1m(\iint D)\,M$ and $|D|\le\frac{C_4}N$, where $C_4\ge1$ does not depend on $N$. The convergence holds at the time $0$ too, because on almost every flight the solution is continuous in time. Therefore for $e\le R_0$ and large $n$
\[
|d(t_n,x,v)|\le2C_3C_4\,A_n\,\tau_n^{5-p},\qquad\text{while}\quad Z(t_n,x,v)\ge N\,R_0^{-q_2}\,(R_0+\tau_n)^{5-p}\ge N\,R_0^{-q_2}\,2^{5-p}\,\tau_n^{5-p}
\]
for $\tau_n\ge R_0$. With $N=4C_3C_4R_0^{q_2}2^{p-5}$ this proves \eqref{n:eq:Ulow}.
\end{proof}

\subsection{Two barriers}\label{n:sec:Wexact}
\emph{Until the end of the lower bound $q_*\ge5$.} We write $q=q_*$, $\bar t=1+t$ and $g=g(t,e)=e/\bar t$. Let $\Lambda(t)=1$ if $q>5$ and $\Lambda(t)=1+\log(1+t)$ if $q=5$. At the exponent $q$ the slab is critical, and there is no room for the small errors of the last subsections. We make room with two other exponents, a smaller one and a larger one.

\emph{Three functions.} By Step 1 in the proof of Proposition~\ref{n:prop:Smass} the number one is a simple isolated eigenvalue of $\mathsf T_q$. Let $h\ge0$ be the eigenfunction with the maximum one and $\varphi_*=\mathsf Lh$. So $K_q\varphi_*=h$. For small $\sigma>0$ the only point of the spectrum of $\mathsf T_{q-\sigma}$ near one is $r(q-\sigma)$, and this is larger than one. We fix such a $\sigma\le\frac12$. \emph{So one is not in the spectrum of} $\mathsf T_{q-\sigma}$. Let $\varphi_0$ be the function in the proof of Lemma~\ref{n:lem:Sup} and $\varphi_1=\varphi_0+\mathsf L(1-\mathsf T_{q-\sigma})^{-1}K_{q-\sigma}\varphi_0$. This is a bounded solution of
\begin{equation}\label{n:eq:Wphi}
\begin{gathered}
\mu\,\partial_\tau\varphi_1+\varphi_1=K_{q-\sigma}\varphi_1+1,\\
\varphi_1(m,\mathsf R\omega)=\varphi_1(m,\omega),\qquad\varphi_1(0,\omega)=(1-\alpha)\,\varphi_1(0,\mathsf R\omega)+1\quad(\mu>0).
\end{gathered}
\end{equation}
It need not be positive, because $r(q-\sigma)>1$. This does no harm. Let $\sigma'\in(0,1)$ be a small number, which we choose in Lemma~\ref{n:lem:Wflight}, and let $\varphi_2\ge1$ be the function in Lemma~\ref{n:lem:Sup} for $q+\sigma'$. Let $\mathsf k_1=K_{q-\sigma}\varphi_1$ and $\mathsf k_2=K_{q+\sigma'}\varphi_2$. We regard $h$, $\mathsf k_1$ and $\mathsf k_2$ also as functions of $(x,v)$, with $\tau=\tau(x)$ and $\omega=v/|v|$. As in \eqref{n:eq:UB} let $\mathsf B_*$, $\mathsf B_1$ and $\mathsf B_2$ be the bounded solutions of
\begin{gather*}
\mathsf B_*'=e\rho\,(h-\mathsf B_*),\qquad\mathsf B_i'=e\rho\,(\mathsf k_i+1-\mathsf B_i)\quad\text{on the flights},\\
\mathsf B_*(0,v)=(1-\alpha)\,\mathsf B_*(0,\mathsf Rv),\qquad\mathsf B_i(0,v)=(1-\alpha)\,\mathsf B_i(0,\mathsf Rv)+1\qquad(v_1>0).
\end{gather*}
So $0\le\mathsf B_*\le1$, $|\mathsf B_1|\le C$ and $1\le\mathsf B_2\le C$. For $\kappa_0\in(0,1)$ and $N\ge1$ let
\begin{equation}\label{n:eq:WZ}
Z_\pm(t,x,v)=\bar t^{\,-(p-q)}\,e^{-q}\,\bigl[\mathsf B_*\pm\bigl(\kappa_0\,g^\sigma\,\mathsf B_1+N\,\Lambda(t)\,e^{-\sigma'}\,\mathsf B_2\bigr)\bigr]\qquad(e\le\bar t).
\end{equation}
In the brackets stand three powers of $e$, with the exponents $q$, $q-\sigma$ and $q+\sigma'$ of the whole term, each with its own function of the direction. \emph{The second and the third function have the additional source one, also at the wall, and the gain of $Z_\pm$ does not contain it. So Lemma~\ref{n:lem:Wflight} will show the following. If we begin a flight with $Z_+$ and use the gain of $Z_+$, then we come back below $Z_+$, by the margin}
\begin{equation}\label{n:eq:Wd}
\mathsf G(t,e)=\bar t^{\,-(p-q)}\,e^{-q}\,\bigl(\kappa_0\,g^\sigma+N\,\Lambda(t)\,e^{-\sigma'}\bigr)
\end{equation}
\emph{and with $Z_-$ we come back above $Z_-$ by it, at each point.} The first term is large at energies $e$ of the order $\bar t$, where the time matters. The second one is large at bounded energies, where the gas is not a slab.
\begin{lemma}\label{n:lem:Wpos}
There are $\kappa_0\in(0,1)$ and $c_9>0$, which depend only on $\alpha$, $m$ and $\sigma$, such that for $e(x,v)\ge4$ and $0\le\theta\le1$
\begin{itemize}
\item[(i)] $\mathsf B_*+\kappa_0\theta\,\mathsf B_1\ge\frac12\kappa_0\theta$,
\item[(ii)] $\mathsf B_*\ge\frac14\kappa_0\theta$, if $\mathsf B_*>\kappa_0\theta\,\mathsf B_1$,
\item[(iii)] $\mathsf B_*\ge c_9$, if $v_1<0$ and $\mathsf a\ge\frac12e$. Here $\mathsf a=(v_1^2+2x)^{1/2}$ is the vertical speed at the wall.
\end{itemize}
\end{lemma}
\begin{proof}
By Lemma~\ref{n:lem:Spos} $h$ is continuous and positive on $\Omega$, for $\alpha=1$ up to the point $\tau=0$, $\omega=(1,0,0)$. For $\alpha=1$ and $\vartheta>0$ let $\mathcal U_\vartheta$ be the set of all $(x,v)$ with $\tau(x)<\vartheta$ and $|v/|v|-(1,0,0)|<\vartheta$, and for $\alpha<1$ let $\mathcal U_\vartheta$ be empty. So $h\ge c(\vartheta)>0$ outside of $\mathcal U_\vartheta$. For small $\vartheta$ we have $e\le2v_1$ in $\mathcal U_\vartheta$, since $e\ge4$. Therefore a flight is in this set only directly after a contact with the wall, and the integral of $e\rho\dd s$ over this part of the flight is at most $2\int_0^\vartheta\dd\tau=2\vartheta$.

(i) The function $\Phi=\mathsf B_*+\kappa_0\theta\mathsf B_1$ satisfies $\Phi'=e\rho(\mathsf s-\Phi)$ with $\mathsf s=h+\kappa_0\theta(\mathsf k_1+1)$. We choose $\vartheta$ so small that $e^{-2\vartheta}-2\vartheta\sup|\mathsf k_1+1|\ge\frac12$, and then $\kappa_0$ so small that $\mathsf s\ge\frac12c(\vartheta)\ge\kappa_0$ outside of $\mathcal U_\vartheta$. Let $\mathsf i$ be the infimum of $\Phi$ over $e\ge4$, which is finite. Directly after a contact $\Phi\ge(1-\alpha)\,\mathsf i+\kappa_0\theta$. If $\alpha=1$, then $\Phi=\kappa_0\theta$ there, and so $\Phi\ge\frac12\kappa_0\theta$ as long as the particle is in $\mathcal U_\vartheta$, and also later in this flight. If $\alpha<1$, then $\Phi\ge\min\{(1-\alpha)\,\mathsf i+\kappa_0\theta,\kappa_0\}$ on the whole flight. So $\mathsf i\ge\min\{(1-\alpha)\,\mathsf i+\kappa_0\theta,\kappa_0\}$, and this gives $\mathsf i\ge\kappa_0\theta$.

(ii) By (i) with $\theta=1$ we have $\kappa_0\mathsf B_1\ge\frac12\kappa_0-\mathsf B_*$. So $\mathsf B_*>\kappa_0\theta\mathsf B_1$ gives $(1+\theta)\,\mathsf B_*>\frac12\kappa_0\theta$.

(iii) Here $\mathsf a\ge2$. Since its last contact the particle has risen through the heights between $\frac12$ and $1$. These are outside of $\mathcal U_\vartheta$ for small $\vartheta$, and the integral of $e\rho\dd s$ over this part is at least $c$. There and later $h\ge c(\vartheta)$.
\end{proof}

\subsection{One flight}
\begin{lemma}\label{n:lem:Wflight}
Let $\kappa_0$ be as in Lemma~\ref{n:lem:Wpos}. There are numbers $c_7$, $c_8$ and $\sigma'$ in $(0,\frac12)$ with $c_8\le c_7$ and $\sigma'<\min\{c_8,p-q\}$, all as small as we like, and numbers $\varepsilon_1\in(0,\frac18)$ and $R_0\ge4$, \emph{which do not depend on} $N\ge1$, such that the following holds for $\lambda\in\{0,1\}$. Let $r=e(x,v)$ and $R_0\le r\le\varepsilon_1\bar t$. Let $t'$ be the time of the last contact of the path that ends in $(x,v)$ at the time $t$, and let $\bar v$ be the velocity directly after it. Let $f_{\mathrm s}$ be the part of $f$ with $e(y,\cdot)\le r^{1-c_7}$. Let $Y_\pm$ be the solution on this part of the flight of
\[
Y'=2Q^+\bigl(f_{\mathrm s},\,(1+s)^{-\lambda}Z_\pm(s,\cdot)\,\mathbf 1_{\{e\le1+s\}}\bigr)-\nu_f\,Y,\qquad Y(t')=(1-\alpha)\,(1+t')^{-\lambda}\,Z_\pm(t',0,\mathsf R\bar v).
\]
Then at the time $t$
\begin{equation}\label{n:eq:Wflight}
Y_+\le\bar t^{\,-\lambda}\bigl(Z_+(t,x,v)-\tfrac34\,\mathsf G(t,r)\bigr),\qquad Y_-\ge\bar t^{\,-\lambda}\bigl(Z_-(t,x,v)+\tfrac34\,\mathsf G(t,r)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
We write $N_t=N\,\Lambda(t)$ and $g=r/\bar t\le\varepsilon_1$. We have $t-t'\le2r\le\frac14\bar t$, and so $t'>0$ and $1+s\ge\frac34\bar t$ for $s\in[t',t]$. Each of the powers of $1+s$ and $\Lambda(s)$ in the lemma differs from its value at the time $t$ by a factor $1+O(g)$. Let
\[
\varpi=(r^{-c_8}+g)\,(1+N_t\,r^{-\sigma'}).
\]
\emph{It is enough to show \eqref{n:eq:Wflight} with the whole of $\mathsf G$ in place of $\frac34\mathsf G$ and with an error of at most $C\,\bar t^{\,-\lambda-(p-q)}r^{-q}\,\varpi$.} Since $\sigma<1$ and $\sigma'<c_8$, we have $C\,\varpi\le\frac14(\kappa_0g^\sigma+N_t\,r^{-\sigma'})$ for large $r$ and small $g$, for all $N_t\ge1$.

\emph{Step 1: the slab and the flights.} Let $\eta=r^{-c_7}$. The gain is zero unless $1+2y\le\eta^2r^2$ at the height $y$ of the path. Let this be true, let $u$ be the velocity there, $|v'|\le\eta r$, $\tilde\omega=(u-v')/|u-v'|$ and $\mathsf p=u\cdot\tilde\omega$. So $(1-3\eta)\,r\le\mathsf p\le r$. Let $(\mathsf B,\varphi,\mathsf k,\tilde q)$ be one of the triples with their exponents, $(\mathsf B_*,\varphi_*,h,q)$, $(\mathsf B_1,\varphi_1,\mathsf k_1,q-\sigma)$ or $(\mathsf B_2,\varphi_2,\mathsf k_2,q+\sigma')$. We claim that
\begin{equation}\label{n:eq:Wgain}
\int_{\mathsf E(u,v')}e(y,w')^{-\tilde q}\,\mathsf B(y,w')\dd\pi(w')=\frac\pi2\,r^{2-\tilde q}\,\Bigl(\mathsf k\Bigl(\tau(y),\frac u{|u|}\Bigr)+O(r^{-c_8})\Bigr),
\end{equation}
and that the part of this integral with $e(y,w')\ge\frac34\bar t$ is at most $C\,r^{2-\tilde q}g^{\tilde q-2}$. The second claim is clear, since $\tilde q>2$. For the first one we note that $e(y,w')^2=|w'|^2+1+2y$ and $|w'|\ge\mathsf p$, so that $e(y,w')^{-\tilde q}=|w'|^{-\tilde q}(1+O(\eta^2))$. As in the proof of Proposition~\ref{n:prop:Uhigh} the integral is $\mathsf p^{2-\tilde q}$ times the integral of $(\tilde\omega\cdot\omega')^{\tilde q-3}\mathsf B(y,|w'|\omega')$ over $\omega'$, up to an error of at most $C\eta^2\int_{\mathsf E(u,v')}|w'|^{-\tilde q}\dd\pi\le C\eta^2r^{2-\tilde q}$. (The function $\mathsf B_1$ may change its sign, and so the error is additive.)

The functions $\mathsf k$ are H\"older continuous with the exponent $\frac12$ on $\Omega$: the power $(\omega\cdot\omega')_+^{\tilde q-3}$ is Lipschitz continuous in $\omega$, because $\tilde q>4$, and since $|\mu\,\partial_\tau\varphi|\le C$, a change of $\tau$ by $\delta$ changes $\mathsf k$ at most by $C\int\min\{1,\delta/|\mu'|\}\dd\omega'\le C\delta^{1/2}$. The angle between $\tilde\omega$ and $u$ is at most $C\eta$. So it remains to compare $\mathsf B(y,\varrho\,\omega')$ with $\varphi(\tau(y),\omega')$ for $\varrho\ge\frac r2$. The directions with $|\mu'|\le\eta^{1/4}$ contribute at most $C\eta^{1/4}$. For the other ones we follow the proof of Lemma~\ref{n:lem:Uslab} with powers of $r$. Each flight rises above the height $\eta\varrho^2$, and the optical length $\int e\rho\dd s$ of the part above it is at most $C\varrho^2e^{-\eta\varrho^2}\le Cr^{-1}$. Below it $v_1^2=\varrho^2\mu'^2+O(\eta\varrho^2)$ and $e^2=\varrho^2(1+O(\eta))$. So $|v_1|/e=|\mu'|\,(1+O(\eta^{1/2}))$, and the direction of the velocity differs from $\omega'$ or $\mathsf R\omega'$ by $O(\eta^{1/2})$. Up to the optical length $\ell_0=\log r$ there are at most $C\log r$ contacts. Hence the points of the two paths at the same optical length $\ell\le\ell_0$ differ in $\tau$ by at most $C\eta^{1/2}\log r$, the contacts take place at optical lengths that differ by at most $C\eta^{1/4}\log r$, and the directions are nearly the same outside of a set of the $\ell$ whose measure is at most $C\eta^{1/4}(\log r)^2$. The part with $\ell\ge\ell_0$ contributes at most $Cr^{-1}$ to each source and $Cr^{-1}$ to the sum over the contacts, because two contacts have at least the distance $m$. So $|\mathsf B-\varphi|\le Cr^{-c_8}$ if $c_8$ is small compared with $c_7$. This proves \eqref{n:eq:Wgain}.

\emph{Step 2: the gain and the loss.} Let $\mathsf n_{\mathrm s}(s,y)$ be the density of $f_{\mathrm s}$, and let $\beta=r\,\mathsf n_{\mathrm s}$ where $1+2y\le\eta^2r^2$ and $\beta=0$ elsewhere. We insert \eqref{n:eq:Wgain} in \eqref{n:eq:RCarl}, where $|u-v'|=r(1+O(\eta))$. So the gain is
\[
\beta\,\bar t^{\,-\lambda-(p-q)}\,r^{-q}\,\bigl[h\pm(\kappa_0\,g^\sigma\,\mathsf k_1+N_t\,r^{-\sigma'}\,\mathsf k_2)+O(\varpi)\bigr] .
\]
(The parts with $e(y,w')\ge\frac34\bar t$ contribute $O(g^{q-2})$, also in the second term, where $g^\sigma g^{q-\sigma-2}=g^{q-2}$, and $N_t\,r^{-\sigma'}O(g^{q+\sigma'-2})$ in the third one.) Moreover $\nu_f=\beta\,(1+O(\eta))$ plus the part of the fast partners, which is at most $C\eta^{-C}r^{4-p}$. Since $p>6$ and the flight takes at most the time $2r$, the integral of this part is at most $Cr^{-c_8}$, if $c_7$ is small. Let $\mathsf y=Y_\pm\,\bar t^{\,\lambda+p-q}\,r^q$, whose absolute value is at most $C(1+N_t\,r^{-\sigma'})$. At the time $t'$ we have, by the conditions at the wall,
\begin{align*}
\mathsf y&=(1-\alpha)\bigl[\mathsf B_*\pm(\kappa_0g^\sigma\mathsf B_1+N_t\,r^{-\sigma'}\mathsf B_2)\bigr](0,\mathsf R\bar v)+O(\varpi)\\
&=\bigl[\mathsf B_*\pm\bigl(\kappa_0g^\sigma(\mathsf B_1-1)+N_t\,r^{-\sigma'}(\mathsf B_2-1)\bigr)\bigr](0,\bar v)+O(\varpi).
\end{align*}
So up to $O(\varpi)$ the number $\mathsf y$ is the solution of $\mathsf U'=\beta(\mathsf s-\mathsf U)$ with this initial value and the source $\mathsf s=h\pm(\kappa_0g^\sigma\mathsf k_1+N_t\,r^{-\sigma'}\mathsf k_2)$. If we replace the clock $\beta$ by $r\rho$, then the solution is
\[
\mathsf B_*\pm\bigl(\kappa_0g^\sigma(\mathsf B_1-1)+N_t\,r^{-\sigma'}(\mathsf B_2-1)\bigr)
\]
on the whole flight, because $(\mathsf B_i-1)'=e\rho\,(\mathsf k_i-(\mathsf B_i-1))$. \emph{At the time $t$ this is the bracket in \eqref{n:eq:WZ} minus or plus the bracket in \eqref{n:eq:Wd}.} It remains to show that the change of the clock costs at most $Cr^{-c_8}$ for each of the three sources.

\emph{Step 3: the two clocks.} We use Step 2 in the proof of Proposition~\ref{n:prop:Uhigh} with powers of $r$. Let $\hat q\in(q,p)$. By Theorem~\ref{n:thm:Urate}(i) $\norm{f(s)-M}_{\hat q}\le C(1+s)^{-(p-\hat q)}$, and since $1+s\ge\frac34\bar t\ge r$ on the flight, this is at most $\varepsilon_3=Cr^{-c_3}$ with $c_3=p-\hat q$. So \eqref{n:eq:Udens} holds with this $\varepsilon_3$ and with $\hat q$ in place of $q'$, and its last term contributes at most $Cr^{-c}$, because $p>6$. We take $X_1=c_4\log r$ with a small $c_4\le\frac12c_3$, so that this remains true after a division by $\rho(X_1)=m\,r^{-c_4}$. Then $|\beta-r\rho|\le Cr^{-c}\,r\rho$ below $X_1$, and the number in \eqref{n:eq:Uthick} satisfies $r^{-c_4/2}\le\gamma\le Cr^{-c}$. Let $\varepsilon_5=\gamma^{1/2}$. If the left side of \eqref{n:eq:Uthick} is at most $\varepsilon_5$, then the part above $X_1$ costs at most $C\varepsilon_5$. Otherwise $\mathsf a/r\le C\gamma^{1/2}$. Let $e^{-X_0}=\gamma^{1/8}$, so that $X_0+1\le X_1$ for large $r$. During the rise through the heights between $X_0$ and $X_0+1$ the integral of $r\rho$ is at least $c\,\gamma^{-1/2}\gamma^{1/8}$, and on the part with $x\ge X_0$ the source is constant up to $C\gamma^{1/16}$, by its H\"older continuity. So both solutions are equal to this constant up to $C\gamma^{1/16}$ from the height $X_0+1$ on, until the particle comes back to the height $X_0$. All these errors are at most $Cr^{-c_8}$, if $c_8$ is small.

We choose first $c_7$, for example $c_7<\min\{\frac14,\frac{p-5}{2(p+5)}\}$, then $c_8\le c_7$, then $\sigma'<\min\{c_8,p-q\}$. The constants $C$ depend on $\sigma'$ too, but not on $N$. At last we choose $R_0$ and $\varepsilon_1$.
\end{proof}

\subsection{The upper bound}
At bounded energies there is a new difficulty for $q>5$. \emph{We cannot conclude any more that a solution of the linearized equation without a beginning is zero, if it only satisfies $|D|\le Ce^{-q}$: it could be a stationary cascade that comes from infinity.} But its size at bounded energies is controlled by its tail.
\begin{lemma}\label{n:lem:Wcascade}
Let $q=q_*>5$. There is $C_5$ with the following property. Let $D$ be a solution of \eqref{n:eq:Rlin} on $(-\infty,0)$ with \eqref{n:eq:Gwall} and $\iint D(t)\dd v\dd x=0$ for almost every $t$, and let $|D|\le e^{-q}\,\mathsf B_*+a\,e^{-(q+\sigma')}\,\mathsf B_2$ for some $a\ge1$. Then $|D|\le C_5\,e^{-q}$. \emph{The number $C_5$ does not depend on $a$ and $D$.}
\end{lemma}
\begin{proof}
Let $a$ be the smallest number in $[1,\infty)$ for which the bound holds. Let $r=e(x,v)\ge R_0$. We follow the path back to its last contact as in Lemma~\ref{n:lem:Wflight}, with $M$ in place of $f$, without the powers of $\bar t$ and with $\kappa_0=0$. The proof is the same with $g=0$. The two clocks differ only by the fast part of $M$ and at large heights, and this and all terms with a fast velocity in $M$ cost at most $C\,a\,e^{-r}$. So for large $R_0$, which does not depend on $a$,
\begin{equation}\label{n:eq:Wcas}
|D(t,x,v)|\le e^{-q}\,\mathsf B_*+C\,e^{-q-c_8}+a\,e^{-(q+\sigma')}\bigl(\mathsf B_2-\tfrac34\bigr)\le e^{-q}\,\mathsf B_*+a\,e^{-(q+\sigma')}\bigl(\mathsf B_2-\tfrac12\bigr)\quad(e\ge R_0).
\end{equation}
Suppose that the lemma is false. Then there are such functions $D_k$, $k\ge1$, whose smallest numbers $a_k$ tend to infinity. Let $c>0$ with $2c\sup\mathsf B_2\le1$. Since $a_k$ is the smallest number and $(1-c)\,a_k\ge1$ for large $k$, $|D_k|>e^{-q}\mathsf B_*+(1-c)\,a_k\,e^{-(q+\sigma')}\mathsf B_2$ on a set of positive measure. By \eqref{n:eq:Wcas} it lies in $\{e<R_0\}$. We move the time such that a part of it with a positive measure has $-1<t<0$. The functions $D_k/a_k$ are at most $C\,e^{-(q+\sigma')}+a_k^{-1}e^{-q}$. By Lemma~\ref{n:lem:Ucompact} with $f_n=M$ a subsequence converges to a solution $D$ with $|D|\le C\,e^{-(q+\sigma')}$, uniformly for $e\le R_0$ and $-1<t<0$. The integral of $D$ is zero, because $e^{-q}$ is integrable. So $D=0$ by Lemma~\ref{n:lem:Ueternal}. But $|D_k/a_k|\ge(1-c)\,R_0^{-(q+\sigma')}$ at some points with $e\le R_0$, a contradiction. So the numbers $a$ are bounded for all functions $D$ as in the lemma.
\end{proof}
\begin{proposition}\label{n:prop:Wup}
There are $N\ge1$ and $C'$ with $|f(t)-M|\le C'\,Z_+(t)$ for all $t\ge0$ and almost all $(x,v)$ with $e\le\bar t$. For $e\ge\bar t$ we have $|f(t)-M|\le C\,e^{-p}$.
\end{proposition}
\begin{proof}
The last claim is known. For $N\ge N_0$ with a constant $N_0$ we have
\begin{equation}\label{n:eq:Wlowb}
Z_+\ge\tfrac12\,\mathsf G(t,e)\qquad(e\le\bar t),
\end{equation}
by Lemma~\ref{n:lem:Wpos}(i) with $\theta=g^\sigma$ for $e\ge4$ and because $\mathsf B_2\ge1$ for $e\le4$. We consider only such numbers $N$. Let
\[
\mathsf A(t)=\max\Bigl\{1,\ \sup_{0\le s\le t}\ \sup_{e\le1+s}\frac{|d(s,x,v)|}{Z_+(s,x,v)}\Bigr\} .
\]
This number is finite and does not decrease. We estimate $|d(t,x,v)|$ in four cases, with $r=e(x,v)$ and $\mathsf A=\mathsf A(t)$.

\emph{Large energies, $\varepsilon_1\bar t\le r\le\bar t$.} Here $|d|\le Cr^{-p}\le C(\varepsilon_1)\,Z_+$ by \eqref{n:eq:Wlowb}.

\emph{The cascade, $R_0\le r\le\varepsilon_1\bar t$.} We follow the path back to the last contact and use \eqref{n:eq:Rfour} with $\eta=r^{-c_7}$. In the first term the partners with $e(y,w')\le1+s$ have $|d|\le\mathsf A\,Z_+$, and the other ones, $|d|\le Ce^{-p}$, contribute at most $C\beta r^{-2}\bar t^{\,2-p}=C\beta\,\bar t^{\,-(p-q)}r^{-q}g^{q-2}$. The other three terms are estimated as in the proof of Proposition~\ref{n:prop:Uhigh}, also for partners with energies above $1+s$, where $|d|\le Ce^{-p}\le Ce^{-q}\,\bar t^{\,-(p-q)}$: the ones with $M$ are at most $C\mathsf A\,N_t\,\bar t^{\,-(p-q)}e^{-cr^2}$, and the one with two fast partners is at most $C\mathsf A\,\bar t^{\,-(p-q)}r^{-q}(1+N_t\,r^{-\sigma'})\,\eta^{-C}r^{4-p}$ by \eqref{n:eq:Rfast}, where $N_t=N\,\Lambda(t)$. The integral of $\eta^{-C}r^{4-p}$ over the flight is at most $Cr^{-c_8}$, because $p>6$. At the wall we use \eqref{n:eq:Ldwall}. Hence with Lemma~\ref{n:lem:Wflight} for $\lambda=0$
\[
|d(t,x,v)|\le\mathsf A\,Y_+(t)+C\,\mathsf A\,\bar t^{\,-(p-q)}\,r^{-q}\,(r^{-c_8}+g)\,(1+N_t\,r^{-\sigma'})\le\mathsf A\,\bigl(Z_+-\tfrac12\,\mathsf G(t,r)\bigr),
\]
if $R_0$ is larger and $\varepsilon_1$ smaller than before, independently of $N$.

\emph{Bounded energies, $r\le R_0$ and $t\ge t_2$.} We claim that for some $N$ and $t_2$
\begin{equation}\label{n:eq:Wbounded}
|d(t,x,v)|\le\tfrac12\,\mathsf A(t)\,Z_+(t,x,v)\qquad(e(x,v)\le R_0,\ t\ge t_2).
\end{equation}
Suppose that for a fixed $N$ this is false for every $t_2$. Then there are $t_n\to\infty$ such that it is false at the time $t_n$ on a set of positive measure. Let $A_n=\mathsf A(t_n)$, $\bar t_n=1+t_n$ and
\[
D_n(t)=\frac{d(t_n+t)}{A_n\,\Lambda(t_n)\,\bar t_n^{\,-(p-q)}}\qquad(-T_n<t<0),
\]
where $T_n\to\infty$ and $T_n/\bar t_n\to0$. For $e\ge1+t_n+t$ we have $|D_n|\le Ce^{-q}/\Lambda(t_n)$, and for smaller energies $|D_n|$ is at most $1+o(1)$ times
\[
\Lambda(t_n)^{-1}\,e^{-q}\,(\mathsf B_*+Cg^\sigma)+N\,e^{-(q+\sigma')}\,\mathsf B_2 .
\]
By Lemma~\ref{n:lem:Ucompact} a subsequence converges to a solution $D$ of \eqref{n:eq:Rlin}, uniformly for $e\le R_0$ and $-1<t<0$. On almost every flight $D_n$ is continuous in time up to the time $0$, and so a bound for $D_n$ and $-1<t<0$ holds also at the time $0$. (For $q>5$ we use it with the exponent $q$ and $\epsilon_n=0$, for $q=5$ with the exponent $5+\sigma'$, $\bar q=5$ and $\epsilon_n=C/\Lambda(t_n)$. A constant factor in the bound does no harm.) \emph{We show that $|D|\le C_{10}$ for $e\le R_0$, where $C_{10}$ does not depend on $N$.} Let first $q>5$. Then $|D|\le e^{-q}\mathsf B_*+N\,e^{-(q+\sigma')}\mathsf B_2$, and the integral of $D$ is zero, because $|D_n|\le C(N)\,e^{-q}$ and $e^{-q}$ is integrable. So this is Lemma~\ref{n:lem:Wcascade}. Now let $q=5$. Then $|D|\le N\,e^{-(5+\sigma')}\mathsf B_2$. The integral of $D_n$ is zero, and the part of the bound with $e^{-5}$ has an integral of at most $C\,\Lambda(t_n)^{-1}(1+\log\bar t_n)\le C$ over $e\le\bar t_n$ and at most $C$ over $e\ge\frac12\bar t_n$, where we use $|d|\le Ce^{-p}$. So, as in the proof of (ii) above, $|\iint D|\le C$ with a constant that does not depend on $N$. This integral does not depend on $t$, and Lemma~\ref{n:lem:Ueternal} for a multiple of $D-\frac1m(\iint D)\,M$ gives $D=\frac1m(\iint D)\,M$. This proves the claim. For large $n$ we get $|d(t_n)|\le2C_{10}\,A_n\,\Lambda(t_n)\,\bar t_n^{\,-(p-q)}$ for $e\le R_0$. On the other hand $Z_+(t_n)\ge\frac12N\,\Lambda(t_n)\,\bar t_n^{\,-(p-q)}R_0^{-(q+\sigma')}$ there, by \eqref{n:eq:Wlowb}. We choose $N=8\,C_{10}\,R_0^{q+\sigma'}$ or larger. \emph{This is possible, because $R_0$ and $C_{10}$ do not depend on $N$.} Then \eqref{n:eq:Wbounded} holds at the time $t_n$, a contradiction.

\emph{Bounded times, $t\le t_2$.} Here $|d|\le C(t_2)\,Z_+$ for $e\le\bar t$.

\emph{The end.} For fixed $t$ the quotient $\mathsf G(s,e)/Z_+$ has a positive lower bound for $s\le t$ and $e\le1+s$. So there is $\delta(t)\in(0,\frac12)$ such that in all cases $|d(s,x,v)|\le\max\{C'',(1-\delta(t))\,\mathsf A(t)\}\,Z_+(s,x,v)$ for $s\le t$, where $C''$ does not depend on $t$. Hence $\mathsf A(t)\le\max\{1,C'',(1-\delta(t))\,\mathsf A(t)\}$. \emph{Since $\mathsf A(t)$ is finite, it is at most $\max\{1,C''\}$, although $\delta(t)$ may tend to zero.}
\end{proof}

\subsection{The lower bound}
In this subsection $p>7$ and $f_0\ge c_0e^{-p}$. The constants depend on $f_0$. \emph{We show first that at energies $e$ of the order $t$ the gas still has the tail $e^{-p}$, up to the outgoing directions at the wall.}
\begin{lemma}\label{n:lem:Wdirect}
For each $K\ge1$ and $\delta\in(0,1)$ there are $c(K,\delta)>0$ and $R(K,\delta)$ such that $f(t,x,v)\ge c(K,\delta)\,e^{-p}$ for all $t\ge0$ and almost all $(x,v)$ with $e\ge\max\{R(K,\delta),\frac tK\}$ and $\mathsf B_*(x,v)\ge\delta$.
\end{lemma}
\begin{proof}
\emph{Falling particles.} Let $\kappa_2\in(0,1)$, and consider at a time $s$ a particle at the height $y$ with the velocity $w$, where $-w_1\ge\kappa_2|w|$, $\kappa_2|w|\ge s$ and $y\le|w|^2$. It has not met the wall since the time zero, because it needs at least the time $|w_1|$ to fall from the top of its flight. At the time $s-\tau$ its height was $y+|w_1|\tau-\frac12\tau^2\ge\frac12|w_1|\tau$, since $\tau\le s\le|w_1|$. By $f\le Ce^{-p}$ $\nu_f$ is at most $C|w|\,(1+x)^{(3-p)/2}$ at the height $x\le C|w|^2$, and since $p>5$, the integral of $\nu_f$ along its path since the time zero is at most $C(\kappa_2)$. So $f(s,y,w)\ge c(\kappa_2)\,e^{-p}$.

\emph{Particles that are not nearly vertical.} Let $\mathcal V$ be the set of all $(x,v)$ with $\mathsf a\le\frac78e$. It does not change on flights and at contacts. Let $\mathsf b$ be the bounded solution of $\mathsf b'=e\rho\,(1-\mathsf b)$ on the flights with $\mathsf b(0,v)=(1-\alpha)\,\mathsf b(0,\mathsf Rv)$ for $v_1>0$. We show for a number $c'=c'(K)>0$
\begin{equation}\label{n:eq:Wone}
f(t,x,v)\ge c'\,e^{-p}\,\mathsf b(x,v)\qquad\text{for }t\ge0\text{ and }(x,v)\in\mathcal V\text{ with }r=e(x,v)\ge\max\{R(K),\tfrac tK\}.
\end{equation}
Let $\eta$ and $\zeta$ be small constants, let $s\le t$, and let the path be at $(y,u)$ with $y\le\zeta r^2$. Let $f_{\mathrm s}$ be the slow gas, $e(y,\cdot)\le\eta r$, with the density $\mathsf n_{\mathrm s}(s,y)$, and $|v'|\le\eta r$. The plane $\mathsf E(u,v')$ is not nearly horizontal. So for a small number $\kappa_2$ it contains a set of points $w'$ with an area of at least $cr^2$, with $-w'_1\ge\kappa_2|w'|$ and $Kr/\kappa_2\le|w'|\le C(K)\,r$. These are falling particles as above. Hence the gain $2Q^+(f_{\mathrm s},f)$ is at least $c(K)\,r\,\mathsf n_{\mathrm s}\,r^{-p}$, while $\nu_f\le2r\,\mathsf n_{\mathrm s}+C\,r^{4-p}$. Let $\beta=r\,\mathsf n_{\mathrm s}$ and $\mathsf y=r^pf$ along the path. So
\[
\mathsf y'\ge\beta\,(c(K)-2\mathsf y)-C\,r^{4-p}\,\mathsf y\quad(y\le\zeta r^2),\qquad\mathsf y(0,\bar v)\ge(1-\alpha)\,\mathsf y(0,\mathsf R\bar v)\quad\text{at contacts},
\]
and $\mathsf y\ge c_0$ at the time zero.
For $y\ge\zeta r^2$ the integral of $\nu_f$ over a flight is at most $Cr^{5-p}$. A flight takes at most the time $2r$. So during one flight the last term and the part above $\zeta r^2$ change $\mathsf y$ only by factors that are near $1$, if $r$ is large. We have $\mathsf n_{\mathrm s}(s,y)\ge c$ for $y\le1$ and all $s\ge0$: for large $s$ because $f(s)\to M$, and for bounded $s$ because of the lower bound for the falling particles. So for $y\le1$ and $\mathsf y=c'\mathsf b\le c'$ we get $\mathsf y'\ge cr\,(c(K)-2c')-Cc'r^{4-p}\ge c'r\rho\ge(c'\mathsf b)'$, if $c'$ is small. Hence $\mathsf y\ge c'\mathsf b$ remains true for $y\le1$, also at the contacts, however many there are. If the particle rises from the wall to the height $1$, then it passes at least the optical length $\int\beta\dd s\ge c$, and so there $\mathsf y\ge c_5(K)$, whatever $\mathsf y$ was at the wall. Above the height $1$ the inequality for $\mathsf y$ gives $\mathsf y\ge\frac12\min\{c_5(K),c_0,\frac13c(K)\}$ until the particle comes back to this height in the same flight, and this is at least $c'$, if $c'$ is small. Then the comparison begins again with the same number $c'$. This proves \eqref{n:eq:Wone}. Since $h\le1$, we have $\mathsf B_*\le\mathsf b$, and this is the lemma for $(x,v)\in\mathcal V$.

\emph{Nearly vertical particles.} Let $\mathsf a>\frac78e$. We use the partners in $\mathcal V$. Let $\mathcal U_\vartheta$ be as in the proof of Lemma~\ref{n:lem:Wpos}, where for $\alpha=1$ the number $\vartheta$ is so small that $h\le\frac12\delta$ in $\mathcal U_\vartheta$. Let the path be at $(y,u)$ outside of $\mathcal U_\vartheta$, $y\le\zeta r^2$ and $|v'|\le\eta r$, now with a number $\eta$ that is small compared with $\vartheta$. So the directions of $u$ and $u-v'$ differ by much less than $\vartheta$. \emph{We claim that $\mathsf E(u,v')$ contains a set of points $w'$ with $(y,w')\in\mathcal V$, $|w'|\le C(\vartheta)\,r$ and $\mathsf b(y,w')\ge c(\vartheta)$, whose area is at least $c(\vartheta)\,r^2$.} If $\alpha<1$ or $\tau(y)\ge\vartheta$, then we take points with $\frac14\le|w_1'|/|w'|\le\frac34$. For $\alpha<1$ the function $\mathsf b$ is at least $c$ there, because during its last whole flight such a particle has passed at least the optical length $c$. For $\alpha=1$ it has passed at least the optical length $\tau(y)\ge\vartheta$ since its last contact. If $\alpha=1$, $\tau(y)<\vartheta$ and $|u/|u|-(1,0,0)|\ge\vartheta$, then the half space $\{w':w'\cdot u>0\}$ contains falling particles, and we take points with $-\frac34\le w_1'/|w'|\le-c(\vartheta)$. They come from the top, and so $\mathsf b\ge c$ there. This proves the claim. For $r\ge C(\vartheta)$ and with \eqref{n:eq:Wone} for a larger number $K$ we get as above
\[
\mathsf y'\ge\beta\,(c(K,\vartheta)-2\mathsf y)-Cr^{4-p}\,\mathsf y\quad\text{outside of }\mathcal U_\vartheta .
\]
In $\mathcal U_\vartheta$ and above $\zeta r^2$ the number $\mathsf y$ becomes smaller at most by a bounded factor. Each flight passes the heights between $\frac12$ and $1$, which are outside of $\mathcal U_\vartheta$, and there $\int\beta\dd s\ge c$. So after this, in the whole rest of the flight, $\mathsf y\ge c(K,\delta)$. The same is true before the first contact after the time zero, because $\mathsf y\ge c_0$ at the beginning. If $\alpha<1$, then therefore $\mathsf y\ge c(K,\delta)$ also after the contacts, and so everywhere. If $\alpha=1$, it remains to consider a particle that rises at a height $x\le1$, with $\mathsf B_*(x,v)\ge\delta$. The part of its path in $\mathcal U_\vartheta$ contributes at most $\frac12\delta$ to $\mathsf B_*$, because $h\le\frac12\delta$ there. So the integral of $r\rho\dd s$ over the part outside of $\mathcal U_\vartheta$ since the last contact is at least $\frac12\delta$. There $\mathsf n_{\mathrm s}\ge c\rho$, and so $\mathsf y\ge c(K,\delta)$ again.
\end{proof}
\begin{proposition}\label{n:prop:Wlow}
There are $c$, $\varepsilon_2$, $R_2$ and $T$ such that for all $t\ge T$ and almost all $(x,v)$ with $v_1<0$, $\mathsf a\ge\frac12e$ and $R_2\,\Lambda(t)^{1/\sigma'}\le e\le\varepsilon_2t$
\[
f(t,x,v)-M(x,v)\ge c\,e^{-q_*}\,t^{-(p-q_*)} .
\]
\end{proposition}
\begin{proof}
\emph{We compare $d=f-M$ with a small multiple of $Z_-$, where $N$ is a new number that will be large.} The number $N$ in Proposition~\ref{n:prop:Wup} is fixed from now on, and it occurs only in the constant $C_6$ with
\begin{equation}\label{n:eq:Wknown}
|d(t,x,v)|\le C_6\,\Lambda(t)\,\bar t^{\,-(p-q)}\,e^{-q}\qquad(e\le\bar t).
\end{equation}
Let $\varepsilon_1$ and $R_0$ be as in Lemma~\ref{n:lem:Wflight}. They do not depend on $N$. We use Lemma~\ref{n:lem:Wdirect} with $K=2/\varepsilon_1$ and $\delta=\frac14\kappa_0\varepsilon_1^\sigma$. We have $Z_-\le C\,\bar t^{\,-(p-q)}e^{-q}\le Ce^{-p}$ for $e\le\bar t$. So there is $c_6>0$, \emph{which does not depend on $N$}, with $c_6Z_-\le\frac12c(K,\delta)\,e^{-p}$ for $e\le\bar t$. Let $T_0$ be large and
\[
X=c_6\,Z_--d,\qquad a(t)=\max\Bigl\{1,\ \sup_{T_0\le s\le t}\ \sup_{R_0\le e\le1+s}\frac{X(s,x,v)}{(1+s)^{-1}\,Z_+(s,x,v)}\Bigr\} .
\]
By \eqref{n:eq:Wlowb} this number is finite. \emph{We show that it is bounded.} Because of the factor $(1+s)^{-1}$ this means that $d\ge c_6Z_-$ up to an error that becomes small. We estimate $X(t,x,v)$ with $r=e(x,v)$ and $a=a(t)$.

\emph{Large energies, $\varepsilon_1\bar t\le r\le\bar t$, $t\ge T_0$.} If $Z_-\le0$, then $X\le-d\le M\le\bar t^{\,-1}Z_+$ for large $T_0$ by \eqref{n:eq:Wlowb}. If $Z_->0$, then $\mathsf B_*>\kappa_0g^\sigma\mathsf B_1$, and Lemma~\ref{n:lem:Wpos}(ii) gives $\mathsf B_*\ge\delta$. So $f\ge c(K,\delta)\,e^{-p}$, and since $M\le\frac12c(K,\delta)\,e^{-p}$ for large $T_0$, we have $X\le0$.

\emph{The cascade, $R_0\le r\le\varepsilon_1\bar t$ and $t\ge2T_0$.} The path back to the last contact lies in the times $s\ge t-2r\ge t-\frac14\bar t\ge T_0$. As for \eqref{n:eq:Rfour} we have on the flight
\begin{align*}
(-d)'&=2Q^+\bigl(f_{\mathrm s},(-d)_{\mathrm f}\bigr)-\nu_f\,(-d)+\mathsf z,\\
\mathsf z&=-2Q^+(d_{\mathrm s},M_{\mathrm f})-Q^+(f_{\mathrm f}+M_{\mathrm f},d_{\mathrm f})+M\,\nu_d .
\end{align*}
We use \eqref{n:eq:Wknown} as in the last proof. The integral of $|\mathsf z|$ over the flight and the term with $j-j_M$ at the wall are at most
\[
C\,C_6\,\Lambda(t)\,r^{-c_8}\,\bar t^{\,-(p-q)}\,r^{-q} .
\] In the first term let $w'\in\mathsf E(u,v')$ be the velocity of the fast partner.
\begin{itemize}
\item[--] If $r\le e(y,w')\le1+s$, then $-d=X-c_6Z_-\le a\,(1+s)^{-1}Z_+-c_6Z_-$ at this point.
\item[--] If $e(y,w')>1+s$, then $-d\le M$, and this is smaller than every power of $1/\bar t$.
\item[--] If $e(y,w')<r$, then $w'$ is in a disk of the area $\pi|v'|^2\le\pi\eta^2r^2$ by \eqref{n:eq:Rplane}. There we use \eqref{n:eq:Wknown}, and we add the two terms with $Z_\pm$ and subtract them again. \emph{So the energies below $r$ contribute only an error.}
\end{itemize}
Therefore, with $N_t=N\,\Lambda(t)$ and Lemma~\ref{n:lem:Wflight} for $Z_+$ with $\lambda=1$ and for $Z_-$ with $\lambda=0$,
\begin{align*}
-d(t,x,v)&\le a\,Y_+(t)-c_6\,Y_-(t)\\
&\quad+C\bigl(C_6\,\Lambda(t)+(a\,\bar t^{\,-1}+c_6)(1+N_t\,r^{-\sigma'})\bigr)\,r^{-c_8}\,\bar t^{\,-(p-q)}\,r^{-q}\\
&\le a\,\bar t^{\,-1}\bigl(Z_+-\tfrac12\,\mathsf G(t,r)\bigr)-c_6\,Z_-\\
&\quad-\tfrac14c_6\,\mathsf G(t,r)+C\,C_6\,\Lambda(t)\,r^{-c_8}\,\bar t^{\,-(p-q)}\,r^{-q},
\end{align*}
if $R_0$ is large, independently of $N$. \emph{Now we choose $N$ so large that} $\frac14c_6N\ge C\,C_6$. Since $\sigma'<c_8$, the last two terms together are not positive. So $X(t,x,v)\le a(t)\,\bar t^{\,-1}(Z_+-\frac12\mathsf G(t,r))$.

\emph{Bounded times, $T_0\le t\le2T_0$.} Here $X\le C(T_0,N)\,\bar t^{\,-1}Z_+$.

As in the last proof there is $\delta(t)>0$ with $a(t)\le\max\{1,C(T_0,N),(1-\delta(t))\,a(t)\}$. So $a(t)\le C(T_0,N)$ for all $t$. Hence for $t\ge T_0$ and $R_0\le e\le\bar t$
\[
f-M\ge c_6\,Z_--C(T_0,N)\,\bar t^{\,-1}\,Z_+ .
\]
Let $v_1<0$ and $\mathsf a\ge\frac12e$. By Lemma~\ref{n:lem:Wpos}(iii) $Z_-\ge\bar t^{\,-(p-q)}e^{-q}\bigl(c_9-Cg^\sigma-CN\,\Lambda(t)\,e^{-\sigma'}\bigr)$, and $Z_+\le C\,(1+N\,\Lambda(t))\,\bar t^{\,-(p-q)}e^{-q}$. For small $g$, for $e\ge R_2\,\Lambda(t)^{1/\sigma'}$ and for large $t$ this gives the proposition.
\end{proof}

\subsection{Proof of Theorem \ref{n:thm:Urate}(iii) to (v)}
\begin{proof}
(iii) This is Proposition~\ref{n:prop:Wup} with $q'=q_*+\sigma'<p$, because $e+t\le2\bar t$ for $e\le\bar t$, and $e^{-p}\le C\,e^{-q_*}(e+t)^{-(p-q_*)}$ for $e\ge\bar t$.

(iv) If $5+k>q_*$ and $k>0$, then we use (i) with a number $q\in(\max\{5,q_*\},5+k)$. The set $\{e<\varrho\}$ has a measure of the order $\varrho^5$. So the integral is at most $C\int_1^\infty\varrho^{4+k-q}(\varrho+t)^{q-p}\dd\varrho\le Ct^{5+k-p}$, because $4+k-q>-1$ and $4+k-p<-1$. If $k=0$ and $q_*<5$, then we use (ii). The first term gives $Ct^{5-p}$ in the same way, and the second one at most $Ct^{5-p}$, since $e^{-q'}$ is integrable. If $5+k\le q_*$, then we use (iii). For $5+k<q_*$ both terms are integrable with the weight $e^k$ and give $Ct^{-(p-q_*)}$, and $\Lambda=1$ because $q_*>5$. For $5+k=q_*$ the first term gives $C\,t^{-(p-q_*)}\int_1^t\varrho^{-1}\dd\varrho$ and a term $Ct^{-(p-q_*)}$ for $\varrho\ge t$. The second one is integrable with the weight $e^k$ and gives $C\,\Lambda(t)\,t^{-(p-q_*)}$.

(v) \emph{The particles that have kept their energy} give the first bound. Let $t\ge1$, and consider the $(x,v)$ with $\frac32t\le\mathsf a\le2t$, $v_1<\mathsf a-t$ and $v_2^2+v_3^2\le t^2$. These particles have not met the wall since the time zero, because $\mathsf a-v_1$ is the time since they were at the wall. By $f\le Ce^{-p}$ and since $p>5$, the integral of $\nu_f$ along their paths since the time zero is at most $C$: the vertical speed is at least $c\,t$ below the height $ct^2$. So $f(t,x,v)\ge c\,e^{-p}\ge c\,t^{-p}$, while $M\le Ce^{-t^2/2}$. The measure of this set is at least $ct^5$. This gives the first bound. For the other two we use Proposition~\ref{n:prop:Wlow}. The measure of its set with $\varrho\le e\le2\varrho$ is at least $c\varrho^5$. For $5+k<q_*$ we have $q_*>5$, so that $\Lambda=1$, and we take $\varrho=R_2$. For $5+k=q_*$ we take the sum over the numbers $\varrho=2^j$ between $R_2\,\Lambda(t)^{1/\sigma'}$ and $\frac12\varepsilon_2t$. Each of them contributes at least $c\,t^{-(p-q_*)}$, and there are at least $c\log t$ of them for large $t$.
\end{proof}

\section{The shape of the disturbance}\label{n:sec:Vshape}
We know how fast $d=f-M$ decreases. Now we ask what it looks like. \emph{In a light column the gas near the ground is the equilibrium with a little less mass, and everything else is far away. In a heavy column the disturbance has a shape of its own, a stationary cascade, and this shape does not depend on the initial state.}
\begin{theorem}\label{n:thm:Vcascade}
Let $m>m_{\mathrm c}(\alpha)$, so that $q_*=q_*(\alpha,m)>5$, and let $\sigma'>0$ be a small number. There is exactly one function $D_*(x,v)$ that solves the linearized equation \eqref{n:eq:Rlin} with \eqref{n:eq:Gwall}, does not depend on $t$, has the integral zero over $x$ and $v$, and satisfies
\[
|D_*-e^{-q_*}\,\mathsf B_*|\le C\,e^{-(q_*+\sigma')} .
\]
Every solution $D$ of \eqref{n:eq:Rlin} on $(-\infty,0)$ with \eqref{n:eq:Gwall}, with $|D|\le Ce^{-q_*}$ and with $\iint D(t)\dd v\dd x=0$ for almost every $t$ is a multiple of $D_*$. So $D_*$ does not depend on $\sigma'$.
\end{theorem}
Here $\mathsf B_*$ is the function in Section~\ref{n:sec:Wexact}, which belongs to the critical slab, and $\sigma'$ is as in Lemma~\ref{n:lem:Wflight}, for example with $p=8$. \emph{We think of $D_*$ as a cascade: energy comes from infinity, is carried by collisions to smaller and smaller energies and is taken by the wall.} (This is a picture. We do not prove a statement on the flux of the energy.) Since $\iint D_*=0$, it contains a lack of particles at bounded energies. (Its integral over $\{e\ge R\}$ is at least $cR^{5-q_*}-CR^{5-q_*-\sigma'}$, and this is positive for large $R$.)
\begin{theorem}\label{n:thm:Vshape}
Let $p>7$ and $c_0e^{-p}\le f_0\le C_0e^{-p}$ with $c_0>0$, let $f$ be the solution in Theorem~\ref{n:thm:Gbound}, and let $d=f-M$.
\begin{itemize}
\item[(i)] If $m\le m_{\mathrm c}(\alpha)$, then for every $R$ and for $t\to\infty$
\[
\frac{d(t)}{\norm{d(t)}_{L^1}}\to-\frac1{2m}\,M\qquad\text{uniformly for }e(x,v)\le R .
\]
\item[(ii)] If $m>m_{\mathrm c}(\alpha)$, then for $t\to\infty$
\[
\frac{d(t)}{\norm{d(t)}_{L^1}}\to\frac{D_*}{\norm{D_*}_{L^1}}\qquad\text{in }L^1 .
\]
\end{itemize}
\end{theorem}
In (i) one half of the norm of $d$ is the mass that is missing near the ground. \emph{The other half belongs to particles whose energies tend to infinity with $t$:} by (i) the integral of the positive part of $d(t)$ over $\{e\le R\}$ is for each $R$ small compared with $\norm{d(t)}_{L^1}$. In (ii) no part of the $L^1$ mass goes to infinity. So a heavy column remembers in the end only one number, the size of the disturbance. This number may depend on the time: we do not prove that $t^{p-q_*}\norm{d(t)}_{L^1}$ converges, and for data for which $e^pf_0$ oscillates slowly at large energies we do not expect it.

We begin with the short proof of (i).
\begin{proof}[Proof of Theorem \ref{n:thm:Vshape}(i)]
Let $\Lambda(t)=1$ if $q_*<5$ and $\Lambda(t)=1+\log(1+t)$ if $q_*=5$, and $\lambda_0(t)=t^{-(p-5)}\Lambda(t)$. Let $d_-=\max\{-d,0\}$. Since $\iint d=0$, we have $\iint d_-=\frac12\norm d_{L^1}$. By Theorem~\ref{n:thm:Urate}(iv) and (v) this is between $c\lambda_0(t)$ and $C\lambda_0(t)$ for large $t$.

\emph{No mass is missing at large energies.} We show that
\begin{equation}\label{n:eq:Vminus}
\lim_{R\to\infty}\ \limsup_{t\to\infty}\ \frac1{\lambda_0(t)}\iint_{\{e\ge R\}}d_-(t)\dd v\dd x=0 .
\end{equation}
Since $f\ge0$, we have $d_-\le M$. So the part with $e\ge C_{11}(\log t)^{1/2}$ is less than $t^{-p}$, if $C_{11}$ is large. For smaller energies we use Theorem~\ref{n:thm:Urate}(ii) and (iii). If $q_*<5$, then with $\max\{4,q_*\}<q<5<q'<p$ the integral over $R\le e\le C_{11}(\log t)^{1/2}$ is at most
\[
C\,t^{-(p-5)}\,\bigl(R^{5-q'}+t^{q-5}\,(\log t)^{(5-q)/2}\bigr),
\]
and if $q_*=5$, then it is at most $C\,t^{-(p-5)}\,(\log\log t+\Lambda(t)\,R^{5-q'})$ for large $t$. This proves \eqref{n:eq:Vminus}.

\emph{The limit.} Let $t_n\to\infty$ and $D_n(t)=d(t_n+t)/\lambda_0(t_n)$. By Theorem~\ref{n:thm:Urate}(ii) and (iii) $|D_n|$ is on $(-\frac12t_n,0)$ at most $C\,(e^{-q'}+t_n^{q-5}\,e^{-q})$ if $q_*<5$, and at most $C\,(e^{-q'}+\Lambda(t_n)^{-1}\,e^{-5})$ with some $q'>5$ if $q_*=5$. So by Lemma~\ref{n:lem:Ucompact} a subsequence converges to a solution $D$ of \eqref{n:eq:Rlin} on $(-\infty,0)$ with $|D|\le Ce^{-q'}$, whose integral does not depend on $t$, and Lemma~\ref{n:lem:Ueternal} for a multiple of $D-\frac1m(\iint D)\,M$ gives $D=-\frac\kappa mM$ with $\kappa=-\iint D$, as in the proof of Theorem~\ref{n:thm:Urate}(ii). Hence $D_n(0)\to-\frac\kappa mM$, uniformly for $e\le R$ and for every $R$. By \eqref{n:eq:Vminus}
\[
\frac{\norm{d(t_n)}_{L^1}}{2\,\lambda_0(t_n)}=\iint(D_n(0))_-\dd v\dd x\to\max\{\kappa,0\} .
\]
The left side is at least $c$. So $\kappa>0$, and $d(t_n)/\norm{d(t_n)}_{L^1}\to-\frac\kappa mM/(2\kappa)$, uniformly for $e\le R$. This holds for a subsequence of every sequence $t_n\to\infty$.
\end{proof}

\subsection{Comparison far from the origin}\label{n:sec:Vtools}
\emph{In the rest of this section $m>m_{\mathrm c}(\alpha)$ and $q=q_*>5$.} The numbers $\sigma$, $\sigma'$, $c_7$ and $c_8$ and the functions $h$, $\mathsf B_*$, $\mathsf B_1$ and $\mathsf B_2$ are the ones of Section~\ref{n:sec:Wexact} and of Lemma~\ref{n:lem:Wflight}, with $p=8$. Let
\[
\Phi=e^{-q}\,\mathsf B_*,\qquad\Psi=e^{-(q-\sigma)}\,\mathsf B_1,\qquad\Xi=e^{-(q+\sigma')}\,\mathsf B_2 .
\]
On the flights with $e=r$ let $M_{\mathrm s}$ be the part of $M$ with $e(y,\cdot)\le r^{1-c_7}$, and for a function $X$ that is absolutely continuous on the flights let
\[
\mathcal AX=X'-2Q^+(M_{\mathrm s},X)+\nu_MX,\qquad\mathsf l=r\rho+e^{-r/2} .
\]
The second term in $\mathsf l$ covers all errors of the order $e^{-r}$, also after a division by a power of $r$.
By \eqref{n:eq:Rplane} $\mathcal AX$ on a flight with $e=r$ depends only on the values of $X$ at energies $e\ge(1-r^{-2c_7})^{1/2}r\ge\frac12r$. We suppose that $R_0$ is large.
\begin{lemma}\label{n:lem:Vslab}
For $r\ge R_0$ we have $|\mathcal A\Phi|\le C\,r^{-q-c_8}\,\mathsf l$ and
\[
\begin{gathered}
|\mathcal A\Psi-r^{-(q-\sigma)}\,r\rho|\le C\,r^{-(q-\sigma)-c_8}\,\mathsf l,\\
\mathcal A\Xi\ge\tfrac12\,r^{-(q+\sigma')}\,r\rho-C\,e^{-r},\qquad|\nu_M-r\rho|\le C\,r^{-c_7}\,\mathsf l .
\end{gathered}
\]
At the wall, for $v_1>0$, $\Phi(0,v)=(1-\alpha)\Phi(0,\mathsf Rv)$, $\Psi(0,v)=(1-\alpha)\Psi(0,\mathsf Rv)+r^{-(q-\sigma)}$ and $\Xi(0,v)=(1-\alpha)\Xi(0,\mathsf Rv)+r^{-(q+\sigma')}$. For a solution $D$ of \eqref{n:eq:Rlin} with \eqref{n:eq:Gwall} and $|D|\le Ce^{-q}$ we have $|\mathcal AD|\le Ce^{-r}$ and $|D(t,0,v)-(1-\alpha)D(t,0,\mathsf Rv)|\le Ce^{-r}$ for $v_1>0$. Moreover for each part $[t',t]$ of a flight
\begin{equation}\label{n:eq:Vdamp}
\int_{t'}^t\mathsf l\,e^{-\int_s^t\nu_M}\dd s\le C,\qquad e^{-\int_{t'}^t\nu_M}+\int_{t'}^tr\rho\,e^{-\int_s^t\nu_M}\dd s\ge1-C\,r^{-c_7} .
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathsf n_{\mathrm s}$ be the density of $M_{\mathrm s}$. At the heights $y$ with $1+2y\le r^{2-2c_7}$ we have $|r\mathsf n_{\mathrm s}-r\rho|\le Ce^{-r}$, because $c_7<\frac14$, and by \eqref{n:eq:Wgain} and \eqref{n:eq:RCarl}, as in Step 2 in the proof of Lemma~\ref{n:lem:Wflight},
\[
2Q^+(M_{\mathrm s},\Phi)=r\,\mathsf n_{\mathrm s}\,r^{-q}\,(h+O(r^{-c_8})),
\]
and in the same way for $\Psi$ and $\Xi$, with $\mathsf k_1$ and $\mathsf k_2$. The equations for $\mathsf B_*$, $\mathsf B_1$ and $\mathsf B_2$ on the flights give the claims there. At larger heights $\rho$ and all terms with $M$ are smaller than $e^{-r}$. So all errors that are not proportional to $r\rho$ are of the order $e^{-r}$, as in the bound for $\mathcal A\Xi$. For $D$ the terms $2Q^+(M-M_{\mathrm s},D)$, $M\nu_D$ and $\alpha M_wj_D$ are at most $Ce^{-r}$ too. The bounds \eqref{n:eq:Vdamp} follow from the one for $\nu_M-r\rho$, because the integral of $\nu_Me^{-\int_s^t\nu_M}$ is $1-e^{-\int_{t'}^t\nu_M}$ and a flight takes at most the time $2r$. \emph{They hold for nearly horizontal flights too, whose optical length may be large.}
\end{proof}
\emph{Steep flights.} Let $\kappa\in(0,1)$, $L\ge2R_0/\kappa$, and consider a flight with $\kappa L\le\mathsf a\le e\le L/\kappa$. The integrals of $\mathsf l$ and $\nu_M$ over the whole flight are at most $C(\kappa)$. So if $X\ge0$ and $\mathcal AX\ge-K\,r^{-q-c_8}\mathsf l$, then for the times $s'<s$ of this flight, with $c=c(\kappa)>0$,
\begin{equation}\label{n:eq:Vsteep}
X(s)\ge c\,X(s')+c\int_{s'}^s2Q^+(M_{\mathrm s},X)\dd s''-C(\kappa)\,K\,L^{-q-c_8} .
\end{equation}

\subsection{Two collisions and one flight between them}\label{n:sec:Vtwo}
The numbers $\varepsilon_0$, $\varepsilon_1$, $\varepsilon_2$ and $\lambda$ in the rest of this section are new. In this subsection and the next two ones let $K\ge1$ and $L\ge1$, and let $X(t,x,v)$ be a function for $-3L\le t<0$ and $e\ge R_0$ that is bounded, absolutely continuous on the flights and satisfies
\begin{equation}\label{n:eq:Vsuper}
\begin{gathered}
X\ge0\quad(r\ge R_0),\qquad\mathcal AX\ge-K\,r^{-q-c_8}\,\mathsf l\quad(r\ge2R_0),\\
X(t,0,v)\ge(1-\alpha)\,X(t,0,\mathsf Rv)-K\,e^{-r}\quad(v_1>0).
\end{gathered}
\end{equation}
\emph{Constants $c$ and $C$ do not depend on $L$, $K$ and $X$,} and $C(K)$ may depend on $K$. Let
\[
\hat v=(-1,2,0),\qquad\hat w=(-1,2,1),\qquad\hat W=(-1,3,1).
\]
A collision with a particle at rest can bring a particle from the velocity $\hat w$ to the velocity $\hat v$, and another one from $\hat W$ to $\mathsf R\hat w$, because $\hat w\cdot\hat v=|\hat v|^2$ and $\hat W\cdot\mathsf R\hat w=|\hat w|^2$. For $\varepsilon_0>0$ let
\[
\mathfrak B_L=\{(s,y,w):|s+2L|\le\varepsilon_0L,\ 0\le y\le1,\ |w-L\hat W|\le\varepsilon_0L\} .
\]
\begin{lemma}\label{n:lem:Vtwo}
There are $\varepsilon_0,\varepsilon_1,c\in(0,1)$ and $L_0$ such that for $L\ge L_0$, $-\varepsilon_1L\le t<0$, $0\le y\le20$ and $|v-L\hat v|\le\varepsilon_1L$
\[
X(t,y,v)\ge c\,L^{-4}\int_{\mathfrak B_L}X(s,y_1,w)\dd w\dd y_1\dd s-C(K)\,L^{-q-c_8} .
\]
\end{lemma}
\begin{proof}
\emph{All flights in this proof are steep.} The particle with the velocity $v$ falls. In the last time, of the order $1/L$, it has passed the heights $z$ between $20$ and $21$. There we use \eqref{n:eq:Vsteep} and Carleman's formula \eqref{n:eq:RCarl} with the slow partners $|v'|\le1$, for which $M_{\mathrm s}\ge c$. So $X(t,y,v)$ is at least
\[
\frac c{L^2}\int_{20}^{21}\int_{\{|v'|\le1\}}\int_{\mathsf E(u,v')}X(s,z,w')\dd\pi(w')\dd v'\dd z-C(K)\,L^{-q-c_8},
\]
where $u=v+O(1/L)$ is the velocity at the height $z$ and $s=t+O(1/L)$ is the time there. We keep only the $w'$ near $L\hat w$. These particles fall too. We follow them back to the rise in the same flight, when they passed the heights $y_1$ between $0$ and $1$ with the velocity $u_1$, at the time $s_1$, where
\[
u_1=(w_1'^2+2z-2y_1)^{1/2}\,e_1+(0,w'_2,w'_3),\qquad s_1=s-|w'_1|-(w_1'^2+2z-2y_1)^{1/2} .
\]
We use \eqref{n:eq:Vsteep} once more, for the part of the flight from there. So up to the same error $X(t,y,v)$ is at least $cL^{-4}$ times the integral over $z$, $y_1$, $|v'|\le1$ and $|v''|\le1$ of
\begin{equation}\label{n:eq:Vpairs}
\int_{\mathsf E(u,v')}\int_{\mathsf E(u_1,v'')}X(s_1,y_1,w'')\dd\pi(w'')\dd\pi(w') .
\end{equation}
\emph{These are four variables of integration, and $(s_1,w'')$ are four numbers.} We measure velocities and times in units of $L$. For $L\to\infty$ the map $(w',w'')\mapsto(s_1,w'')$ converges together with its derivatives, uniformly in the other variables, to the map
\[
\mathsf G:\ (w',w'')\mapsto(s-2|w'_1|,\,w'')\qquad\text{on the set}\quad w'\cdot v=|v|^2,\quad w''\cdot\mathsf Rw'=|w'|^2 .
\]
For $s=0$ and $v=\hat v$ it maps $(\hat w,\hat W)$ to $(-2,\hat W)$. \emph{Its derivative is injective there.} For, let $(\delta w',\delta w'')$ be in the kernel. Then $\delta w''=0$ and $\delta w'_1=0$. The two conditions give $\delta w'\cdot\hat v=0$ and $\hat W\cdot\mathsf R\delta w'=2\,\hat w\cdot\delta w'$ (the two integrals in \eqref{n:eq:Vpairs} are taken only over small neighbourhoods of $L\hat w$ and $L\hat W$, with a radius that is a small multiple of $L$). So $\delta w'$ is orthogonal to the three vectors
\[
e_1,\qquad\hat v=(-1,2,0),\qquad\mathsf R\hat W-2\hat w=(3,-1,-1),
\]
and these are linearly independent. Hence $\delta w'=0$. By the theorem on inverse functions there are $\varepsilon_0$ and then $\varepsilon_1$, small compared with $\varepsilon_0$, such that for large $L$ and all $v$ and $t$ in the lemma the pairs $(w',w'')$ near $L(\hat w,\hat W)$ cover the set of all $(s_1,w'')$ with $|s_1+2L|\le\varepsilon_0L$ and $|w''-L\hat W|\le\varepsilon_0L$, and $\dd\pi(w')\dd\pi(w'')\ge c\dd s_1\dd w''$. This gives the lemma.
\end{proof}

\subsection{From one direction to all directions}\label{n:sec:Vspread}
\begin{lemma}\label{n:lem:Vspread}
Let $\varepsilon_1$ be as in Lemma~\ref{n:lem:Vtwo}. For all $\varepsilon_2,\delta_0\in(0,1)$ there are arbitrarily small $\lambda>0$ with the following property. \emph{The numbers $\lambda$ and $c_B$ do not depend on $K$, and $c_B$ does not depend on $A_0$.} There is $c_B>0$, and for each $A_0\in(0,1)$ there is $L_1$, which may depend on $K$, such that for $L\ge L_1$ and $A_0\le A\le1$ the bound
\begin{equation}\label{n:eq:Vball}
X(t,y,v)\ge A\,L^{-q}\qquad(-\varepsilon_1L\le t<0,\ 0\le y\le20,\ |v-L\hat v|\le\varepsilon_1L)
\end{equation}
implies $X(t,x,v)\ge c_B\,A\,\Phi(x,v)$ for $-\frac14\varepsilon_1L\le t<0$ and all $(x,v)$ with $\varepsilon_2\lambda L\le e\le\lambda L$ and $\mathsf B_*(x,v)\ge\delta_0$.
\end{lemma}
\begin{proof}
\emph{Step 1: all steep directions.} For an open set $\mathcal N\subset\R^3$ let $\mathcal N^\sharp$ be the set of all $v$ with $v_1\ne0$ for which there is $w\in\mathcal N$ with $w\cdot v=|v|^2$. This is open. Let $\mathcal N_0=\{|v-\hat v|<\varepsilon_1\}$ and $\mathcal N_{k+1}=\mathcal N_k^\sharp$. \emph{We claim that $\mathcal N_4$ contains all $\varrho\,\omega$ with a unit vector $\omega$, $\omega_1>0$, and $0<\varrho\le\varrho_2=\min\{\frac18|\hat v|,\frac18\varepsilon_1\}$.} The $v$ with $w\cdot v=|v|^2$ form the sphere with the diameter $w$, that is, the vectors $|w|\cos\beta\,\omega'$, where $\beta$ is the angle between $\omega'$ and $w$. So with two steps of $50$ degrees or less we can come from $\hat v$ to a vector $v^2$ with $|v^2|\ge\frac14|\hat v|$ and $v^2\cdot\omega>0$. On the sphere with the diameter $v^2$ the function $v\cdot\omega$ takes all values between $\frac12(v^2\cdot\omega-|v^2|)\le0$ and $\frac12(v^2\cdot\omega+|v^2|)>\varrho$. So there is $v^3$ on it with $v^3\cdot\omega=\varrho$, and $\varrho\,\omega$ is on the sphere with the diameter $v^3$. We can choose $v^1$ and $v^2$ with first components that are not zero. The $v^3$ that are possible form a circle in a plane orthogonal to $\omega$ that does not contain the point zero, and so not all of them have the first component zero.

For each compact set $\mathcal K\subset\mathcal N_k$ we have $X(t,y,Lv)\ge c(\mathcal K)\,A\,L^{-q}-C(K,\mathcal K)L^{-q-c_8}$ for $v\in\mathcal K$, $k\le y\le20-k$ and $-\varepsilon_1L+\frac k4\le t<0$, if $L$ is large. For $k=0$ this is \eqref{n:eq:Vball}. If it is true for $k$, and $v\in\mathcal K\subset\mathcal N_{k+1}$, then the particle has passed the heights between $k$ and $k+1$ directly before, if it rises, and the ones between $19-k$ and $20-k$, if it falls. There the planes $\mathsf E(u,v')$ with $|v'|\le1$ contain a set of an area of at least $c(\mathcal K)L^2$ of velocities in $L\mathcal K'$, with a compact set $\mathcal K'\subset\mathcal N_k$ that depends on $\mathcal K$ only, by compactness. So \eqref{n:eq:Vsteep} gives the claim for $k+1$.

We use this for $k=4$ and rising particles, and then \eqref{n:eq:Vsteep} for the rest of their flight. So for all $\kappa_2,\varrho_1\in(0,1)$ there is $c>0$ such that for large $L$
\begin{equation}\label{n:eq:Vfall}
X(t,y,w)\ge c\,A\,L^{-q}\quad\text{if }-\tfrac12\varepsilon_1L\le t<0,\ -w_1\ge\kappa_2|w|,\ \varrho_1L\le|w|\le\tfrac12\varrho_2L,\ y\le|w|^2 .
\end{equation}
For, such a particle was at the height $4$ during its rise, not earlier than at the time $t-2e\ge t-2\varrho_2L$ and with a speed of at most $\varrho_2L$.

\emph{Step 2: partners for every direction.} For $\alpha=1$ and $\vartheta>0$ let $\mathcal U_\vartheta$ be the set in the proof of Lemma~\ref{n:lem:Wpos}, with $\vartheta$ so small that $h\le\frac12\delta_0$ there, and for $\alpha<1$ let it be empty. Let $\mathcal V=\{\mathsf a\le\frac78e\}$, and let $\mathsf b$ be the function in the proof of Lemma~\ref{n:lem:Wdirect}. In that proof, with $K=1$ there, we have seen the following. There are $\kappa_2,c>0$, $\zeta\in(0,\frac14)$ and $C_7\ge1$, which depend on $\delta_0$, such that for large $r=e(y,u)$, $y\le\zeta r^2$ and $|v'|\le r^{1-c_7}$ the plane $\mathsf E(u,v')$ contains a set with an area of at least $c\,r^2$ of velocities $w'$ with $\frac12r\le|w'|\le C_7r$ and
\begin{itemize}
\item[--] $-w'_1\ge\kappa_2|w'|$, if $(y,u)\in\mathcal V$,
\item[--] $(y,w')\in\mathcal V$ and $\mathsf b(y,w')\ge c$, if $(y,u)\notin\mathcal V\cup\mathcal U_\vartheta$.
\end{itemize}
\emph{Step 3: comparison with $\mathsf B_*$.} Let first $(x,v)\in\mathcal V$ with $\frac12\varepsilon_2\lambda L\le r=e(x,v)\le2C_7\lambda L$. If $\lambda$ is small and $\varrho_1$ is small, depending on $\lambda$ and $\varepsilon_2$, then the partners in Step 2 satisfy \eqref{n:eq:Vfall}. So $\mathsf y=r^qX$ satisfies along the path, for the times $t\ge t_b=-\frac12\varepsilon_1L$, with a constant $c_+>0$ that depends on $\lambda$ and $\varepsilon_2$,
\[
\mathsf y'\ge r\rho\,\bigl(c_+A-(1+Cr^{-c_7})\,\mathsf y\bigr)-C(K)\,L^{-c_8}\,\mathsf l ,
\]
and $\mathsf y\ge(1-\alpha)\,\mathsf y-C(K)L^{-c_8}$ at the contacts. (Above the height $\zeta r^2$ we have $r\rho\le e^{-r}$.) Let $\tilde{\mathsf b}$ be the solution of the equation for $\mathsf b$ along this path that is zero at the time $t_b$. Let $\mathsf z=\max\{c_+A\,\tilde{\mathsf b}-\mathsf y,0\}$. Where $\mathsf z>0$, we have $\mathsf y\le1$, and so $\mathsf z'\le-r\rho\,\mathsf z+C(K)L^{-c_8}\,\mathsf l$, because $c_8\le c_7$. (For all $u$ with $e=r$ we have $\nu_M\le\rho\,(|u|+C)\le(1+Cr^{-1})\,r\rho$, at every height. So the bracket needs no bound for $\mathsf y$.) \emph{The part of the error with $r\rho$ is damped by the first term, also if the flight is nearly horizontal and has a large optical length.} So during one flight $\mathsf z$ rises at most to the maximum of its initial value and of $C(K)L^{-c_8}$, up to another $C(K)L^{-c_8}$, and a contact multiplies it by $1-\alpha$, up to such an error. Hence $\mathsf z\le C(K)L^{-c_8}$ at all times, where $C(K)$ depends on $\alpha$, $\lambda$, $\varepsilon_2$ and $\delta_0$ too, that is, $\mathsf y\ge c_+A\,\tilde{\mathsf b}-C(K)L^{-c_8}$. Moreover $\mathsf b-\tilde{\mathsf b}\le(1-\alpha)^n$, where $n$ is the number of the contacts since the time $t_b$ and $0^0=1$. A flight takes at most the time $2r$. So for $t\ge-\frac38\varepsilon_1L$ this difference is as small as we like, if $\lambda$ is small, and where $\mathsf b\ge c$, we get $X\ge c\,c_+A\,r^{-q}-C(K)L^{-q-c_8}$.

Now let $(x,v)$ be arbitrary with $\varepsilon_2\lambda L\le r\le\lambda L$. By Step 2, by \eqref{n:eq:Vfall} and by what we have just shown, the same inequality for $\mathsf y'$ holds for $t\ge-\frac38\varepsilon_1L$ outside of $\mathcal U_\vartheta$, with a smaller number $c_+$, and in $\mathcal U_\vartheta$ it holds without the term $c_+A$. Let $\mathsf b_\vartheta$ be the bounded solution of $\mathsf b_\vartheta'=e\rho\,(\mathbf 1_{\{(x,v)\notin\mathcal U_\vartheta\}}-\mathsf b_\vartheta)$ on the flights with $\mathsf b_\vartheta(0,v)=(1-\alpha)\mathsf b_\vartheta(0,\mathsf Rv)$ for $v_1>0$. As before we get for $t\ge-\frac14\varepsilon_1L$
\[
r^qX\ge c_+A\,\bigl(\mathsf b_\vartheta-\tfrac14\delta_0\bigr)-C(K)\,L^{-c_8} .
\]
Since $h\le1$ and $h\le\frac12\delta_0$ in $\mathcal U_\vartheta$, we have $\mathsf B_*\le\mathsf b_\vartheta+\frac12\delta_0$. So $\mathsf b_\vartheta\ge\frac12\delta_0$ where $\mathsf B_*\ge\delta_0$. Since $\Phi\le r^{-q}$, this is the lemma for $L\ge L_1(A_0,K)$.
\end{proof}

\subsection{Down to bounded energies}\label{n:sec:Vdown}
\begin{lemma}\label{n:lem:Vdown}
There are $c_*\in(0,1)$ and $\lambda\in(0,1)$, \emph{which do not depend on $K$}, and for each $A_0\in(0,1)$ there are $L_1$ and $b$, which may depend on $K$ and $A_0$, such that the following holds for $L\ge L_1$ and $A_0\le A\le1$. If \eqref{n:eq:Vball} holds, then
\[
X\ge c_*\,A\,\bigl(\tfrac12\,\Phi-C\,(e/L)^\sigma e^{-q}\bigr)-b\,\Xi\qquad\text{for }-\tfrac18\varepsilon_1L\le t<0\text{ and }R_0\le e\le\lambda L .
\]
\end{lemma}
\begin{proof}
We take one half of the number $\kappa_0$ in Lemma~\ref{n:lem:Wpos} and call it $\kappa_0$ again. So this lemma holds for $2\kappa_0$, and with $\frac12\theta$ in place of $\theta$ also for $\kappa_0$. Let $\hat L=\lambda L$, $g=e/\hat L$ and $t_a=-\frac14\varepsilon_1L$, and for $t_a\le t<0$
\[
\mathsf Z=\Phi-\kappa_0\,\hat L^{-\sigma}\,\Psi=e^{-q}\,(\mathsf B_*-\kappa_0g^\sigma\mathsf B_1),\qquad\mathsf S=3\,\chi(t)\,(\Phi+\kappa_0\,\hat L^{-\sigma}\,\Psi),\qquad\chi(t)=e^{-(t-t_a)/\hat L} .
\]
\emph{The function $\mathsf Z$ is a barrier from below. We subtract $\mathsf S$, because at the time $t_a$ we know nothing about $X$ at smaller energies.} By Lemma~\ref{n:lem:Wpos}(i) $\mathsf S\ge0$ for $e\le\hat L$, and at the time $t_a$
\begin{equation}\label{n:eq:Vstart}
\mathsf Z-\mathsf S=-2\,e^{-q}\,(\mathsf B_*+2\kappa_0\,g^\sigma\,\mathsf B_1)\le-2\,\kappa_0\,g^\sigma\,e^{-q}\qquad(4\le e\le\hat L).
\end{equation}
Let $\varepsilon_2\in(0,1)$ be a small number, which depends only on the constants $C$ in the estimates below. (These do not contain $\lambda$, $c_B$, $c_*$ or $K$, because $|\mathsf Z|+\mathsf S\le Ce^{-q}$ for $e\le\hat L$ and $2r/\hat L=2g$.) Let $\delta_0=\frac14\kappa_0\varepsilon_2^\sigma$, and let $\lambda$ and $c_B$ be as in Lemma~\ref{n:lem:Vspread}, with $\lambda$ so small that $3\,e^{-\varepsilon_1/(8\lambda)}\le\frac14$. Let $c_*\in(0,1)$ and $\mathsf W=c_*A\,(\mathsf Z-\mathsf S)-X$, and let $b_1\ge0$ be the smallest number with $\mathsf W\le b_1\Xi$ for $t_a\le t<0$ and $R_0\le e\le\hat L$. It is finite, since $X\ge0$, $\mathsf Z$ is bounded and $\mathsf B_2\ge1$. We estimate $\mathsf W$ at a point with $r=e(x,v)$.

\emph{Bounded energies, $R_0\le r\le2R_0$.} Since $X\ge0$ and $\mathsf S\ge0$, we have $\mathsf W\le C\le C\,\Xi$.

\emph{Energies of the order $\hat L$, $\varepsilon_2\hat L\le r\le\hat L$.} Here $\mathsf W\le0$. This is clear if $\mathsf Z\le0$. If $\mathsf Z>0$, then $\mathsf B_*>\kappa_0g^\sigma\mathsf B_1$, and Lemma~\ref{n:lem:Wpos}(ii) gives $\mathsf B_*\ge\frac14\kappa_0g^\sigma\ge\delta_0$. So $X\ge c_BA\,\Phi$ by Lemma~\ref{n:lem:Vspread}, while $\mathsf Z\le(1+C/\delta_0)\,\Phi$. We choose $c_*$ such that $c_*(1+C/\delta_0)\le c_B$.

\emph{The energies between them, $2R_0\le r\le\varepsilon_2\hat L$.} We follow the path back to its last contact with the wall or to the time $t_a$, if this is later. The partners have energies $e\ge R_0$. For $e\le\hat L$ we have $\mathsf W\le b_1\Xi$ there, and for $e>\hat L$ we have $\mathsf W\le c_*A\,(|\mathsf Z|+|\mathsf S|)\le C\,c_*A\,e^{-q}(e/\hat L)^\sigma$. As in the proof of Lemma~\ref{n:lem:Wflight} the latter ones contribute at most $C\,c_*A\,r\rho\,r^{-q}\,g^{q-2}$ to the gain. By Lemma~\ref{n:lem:Vslab}, by \eqref{n:eq:Vsuper} and since $\chi'=-\chi/\hat L$, the function $\tilde{\mathsf W}=\mathsf W-b_1\Xi$ satisfies on the flight
\begin{align*}
\tilde{\mathsf W}'\le-\nu_M\,\tilde{\mathsf W}&-r\rho\,r^{-q}\,\Bigl(c_*A\,\bigl(\tfrac12\kappa_0\,g^\sigma-C\,g^{q-2}\bigr)+\tfrac12\,b_1\,r^{-\sigma'}\Bigr)\\
&+C\,c_*A\,\frac{r^{-q}}{\hat L}+C(K)\,r^{-q-c_8}\,\mathsf l+C\,b_1\,e^{-r} .
\end{align*}
At a contact it is at most $(1-\alpha)$ times its value before it, which is not positive, minus $r^{-q}\,(c_*A\,\kappa_0g^\sigma+b_1r^{-\sigma'})$, up to $C(K)e^{-r}$. At the time $t_a$ it is at most $-r^{-q}\,(2c_*A\,\kappa_0g^\sigma+b_1r^{-\sigma'})$ by \eqref{n:eq:Vstart}. The flight takes at most the time $2r$, and $2r/\hat L=2g$. So at the given point, by \eqref{n:eq:Vdamp},
\[
\tilde{\mathsf W}\le-r^{-q}\,\Bigl(c_*A\,\bigl(\tfrac14\kappa_0\,g^\sigma-C\,g\bigr)+\tfrac14\,b_1\,r^{-\sigma'}\Bigr)+C(K)\,r^{-q-c_8} .
\]
\emph{Here $g\le\varepsilon_2$ and $\sigma<1$, and so the first bracket is not negative if $\varepsilon_2$ is small.} Since $\sigma'<c_8$, the last term is at most $\frac18b_1r^{-q-\sigma'}$, if $b_1\ge C(K)$. Then $\mathsf W\le b_1\Xi-\frac18b_1r^{-(q+\sigma')}\le(1-c)\,b_1\,\Xi$.

In all cases $\mathsf W\le\max\{C(K),(1-c)b_1\}\,\Xi$. So $b_1\le C(K)$, a number that does not depend on $L$. Hence $X\ge c_*A\,(\mathsf Z-\mathsf S)-C(K)\,\Xi$ for $R_0\le e\le\hat L$, where $\hat L^{-\sigma}$ gives the factor $\lambda^{-\sigma}$ in the constant of the lemma. For $t\ge-\frac18\varepsilon_1L$ we have $3\chi\le\frac14$, so that $\mathsf Z-\mathsf S\ge\frac34\Phi-C\,g^\sigma e^{-q}$, and the claim follows.
\end{proof}

\subsection{Proof of Theorem \ref{n:thm:Vcascade}}
\begin{lemma}\label{n:lem:Vfirst}
Let $D$ be a solution of \eqref{n:eq:Rlin} on $(-\infty,0)$ with \eqref{n:eq:Gwall} and $|D|\le e^{-q}$. Then $|D|\le C\,(\Phi+\Xi)$.
\end{lemma}
\begin{proof}
For $e\le2R_0$ this is clear. Let $r=e(x,v)\ge2R_0$. The gain $2Q^+(M_{\mathrm s},e^{-q})$ is at most $C\,r\rho\,r^{-q}+Ce^{-r}$. We follow the path back over all its contacts and get $|D|\le Cr^{-q}(\mathsf b+r^{-c_8})$ with the function $\mathsf b$ in the proof of Lemma~\ref{n:lem:Wdirect}. Now we use this for the partners. The function $\mathsf b$ is related to $\mathsf L1$ in the same way as $\mathsf B_*$ to $\varphi_*$, and \eqref{n:eq:Wgain} holds for it with $\mathsf T_q1$ in place of $\mathsf k$, with the same proof. So the gain is at most $C\,r\rho\,r^{-q}(\mathsf T_q1+Cr^{-c_8})+Ce^{-r}$. \emph{We claim that} $\mathsf T_q1\le C\,h$. Then we get $|D|\le Cr^{-q}(\mathsf B_*+Cr^{-c_8})$, and this is the lemma.

For $\alpha<1$ the claim is clear, because $h\ge c$. Let $\alpha=1$. Outside of each neighbourhood of the point $\tau=0$, $\omega=e_1$ we have $h\ge c$. So let $\tau$ be small and $\omega$ near $e_1$. For the directions $\omega'$ with $|\omega'-e_1|\ge\vartheta$ and $\mu'>0$ the path from the wall to $(\tau,\omega')$ is outside of a neighbourhood of this point, so that $\mathsf Lh\ge c\,\mathsf L1$ there, and the same holds for all $\omega'$ with $\mu'<0$, because for $\tau\le\frac m2$ the path comes from the top through directions and heights where $h\ge c$. For $|\omega'-e_1|<\vartheta$ we have $\mathsf L1\le2\tau$, while $\mathsf L1\ge c\tau$ and $\omega\cdot\omega'\ge c$ for the $\omega'$ with $\frac14\le\mu'\le\frac12$ whose horizontal part is any. So these $\omega'$ with $|\omega'-e_1|<\vartheta$ contribute to $\mathsf T_q1=K_q\mathsf L1$ at most a constant times the other ones. Hence $\mathsf T_q1\le C\,K_q\mathsf Lh=C\,h$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{n:thm:Vcascade}]
Let $\mathcal S$ be the linear space of all solutions $D$ of \eqref{n:eq:Rlin} on $(-\infty,0)$ with \eqref{n:eq:Gwall}, $\sup e^q|D|<\infty$ and $\iint D(t)=0$ for almost every $t$.

\emph{Step 1: each $D\in\mathcal S$ has one number.} All inequalities in this step are meant for $t<0$ and $e\ge R_0$. Let $\kappa^+$ be the infimum of all $\kappa$ for which there is $a$ with $D\le\kappa\Phi+a\Xi$, and $\kappa^-$ the supremum of all $\kappa$ for which there is $a$ with $D\ge\kappa\Phi-a\Xi$. By Lemma~\ref{n:lem:Vfirst} they are finite. We have $\kappa^-\le\kappa^+$, because $\Phi\ge c\,e^{-q}$ for the falling particles with $\mathsf a\ge\frac12e$, by Lemma~\ref{n:lem:Wpos}(iii), and there $\Xi/\Phi\to0$ for $e\to\infty$. \emph{We show that they are equal.} Let $\Delta=\kappa^+-\kappa^->0$. For the integers $L$ we compare the integral of $D$ over $\mathfrak B_L$ with the one of $\frac12(\kappa^++\kappa^-)\,\Phi$. It is not larger for infinitely many $L$, or it is not smaller for infinitely many $L$. In the second case we consider $-D$ in place of $D$. So let the first case be true. Let $\theta_0\in(0,1)$ be a small number, which we choose at the end, and let $a\ge0$ be a number with $D\le(\kappa^++\theta_0)\,\Phi+a\,\Xi$, and let
\[
X=(\kappa^++\theta_0)\,\Phi+a\,\Xi-D\ge0 .
\]
By Lemma~\ref{n:lem:Vslab} it satisfies \eqref{n:eq:Vsuper} with some $K$ that depends on $D$ and $a$, but not on $L$. For $(s,y,w)\in\mathfrak B_L$ we have $\Phi\ge c\,L^{-q}$, as in the proof of Lemma~\ref{n:lem:Wpos}(iii), because these particles fall and have risen steeply and not vertically before. (Here $\mathsf a/e\ge c$. During the rise through the heights between $\frac12$ and $1$ the function $h$ is at least a constant and the optical length is too, and the optical length of the rest of the path is bounded.) So for infinitely many $L$
\[
\int_{\mathfrak B_L}X\dd w\dd y\dd s\ge\frac\Delta2\int_{\mathfrak B_L}\Phi\dd w\dd y\dd s\ge c\,\Delta\,L^{4-q} .
\]
By Lemma~\ref{n:lem:Vtwo} \eqref{n:eq:Vball} holds for large $L$ of this kind with $A=c\min\{\Delta,1\}$, \emph{where $c$ does not depend on $\theta_0$ and $a$}. Then we use Lemma~\ref{n:lem:Vdown} and let $L\to\infty$. So $X\ge\frac12c_*A\,\Phi-b\,\Xi$ for all $t<0$ and $e\ge R_0$, that is,
\[
D\le\bigl(\kappa^++\theta_0-\tfrac12c_*A\bigr)\,\Phi+(a+b)\,\Xi .
\]
For $\theta_0<\frac12c_*A$ this contradicts the definition of $\kappa^+$.

Let $\kappa(D)=\kappa^+=\kappa^-$. So for every $\epsilon>0$ there is $a_\epsilon$ with
\begin{equation}\label{n:eq:Vnumber}
|D-\kappa(D)\,\Phi|\le\epsilon\,\Phi+a_\epsilon\,\Xi\qquad(t<0,\ e\ge R_0),
\end{equation}
and $\kappa(D)$ is the only number with this property. Therefore it is a linear function of $D\in\mathcal S$.

\emph{Step 2: if $\kappa(D)=0$, then $D=0$.} For every $\epsilon\in(0,1)$ the function $D/\epsilon$ satisfies the hypothesis of Lemma~\ref{n:lem:Wcascade} with some number $a$, which is so large that the bound holds for $e\le R_0$ too. So $|D|\le C_5\,\epsilon\,e^{-q}$, where $C_5$ does not depend on $\epsilon$.

\emph{Step 3: the space $\mathcal S$.} By Step 2 its dimension is at most one. If $D\in\mathcal S$ and $s>0$, then $D(\cdot-s)$ belongs to $\mathcal S$ and has the same number by \eqref{n:eq:Vnumber}. So $D(\cdot-s)=D$. \emph{Each solution in $\mathcal S$ is independent of $t$.}

\emph{Step 4: it is not zero.} Let $f_0$ be the multiple of $e^{-8}$ with the mass $m$, let $p=8$, and let $t_n\to\infty$. By Proposition~\ref{n:prop:Wup} the functions $t_n^{p-q}\,d(t_n+t)$ are at most $C\,e^{-q}$ on $(-\frac12t_n,0)$. By Lemma~\ref{n:lem:Ucompact} a subsequence converges to a function in $\mathcal S$, because $e^{-q}$ is integrable. By Proposition~\ref{n:prop:Wlow} the limit is at least $c\,e^{-q}$ for $v_1<0$, $\mathsf a\ge\frac12e$ and $e\ge R_2$. So its number is positive. We divide by it and get $D_*\in\mathcal S$ with $\kappa(D_*)=1$.

\emph{Step 5: the error.} Let $U=D_*-\Phi$. For $\epsilon\in(0,1)$ let $b_\epsilon\ge0$ be the smallest number with $|U|\le\epsilon\,\Phi+b_\epsilon\,\Xi$ for $e\ge R_0$. By Lemma~\ref{n:lem:Vslab} $|\mathcal AU|\le C\,r^{-q-c_8}\,\mathsf l$. We follow the paths back to their last contact as in the last proof. For $r\ge2R_0$ the partners have energies of at least $\frac12r\ge R_0$, and there the bound with $b_\epsilon$ holds. So for $r\ge2R_0$
\[
|U|\le\epsilon\,\Phi+b_\epsilon\,\bigl(\Xi-\tfrac14\,r^{-(q+\sigma')}\bigr)+C\,r^{-q-c_8} ,
\]
and for $r\le2R_0$ we have $|U|\le C\,\Xi$. Hence $b_\epsilon\le C$, where $C$ does not depend on $\epsilon$. For $\epsilon\to0$ we get $|U|\le C\,\Xi$. If another function has the properties of $D_*$ in the theorem, then it belongs to $\mathcal S$ and has the number one, and so it is $D_*$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{n:thm:Vshape}(ii)]
Let $t_n\to\infty$. As in Step 4 above a subsequence of the functions $t_n^{p-q}\,d(t_n+t)$ converges to a function $D\in\mathcal S$ with $\kappa(D)>0$, uniformly for $-1<t<0$ and $e\le R$, for every $R$, and so also at the time $0$, because on almost every flight the solution is continuous in time. By Theorem~\ref{n:thm:Vcascade} $D=\kappa(D)\,D_*$. By Theorem~\ref{n:thm:Urate}(iii) the integral of $t_n^{p-q}|d(t_n)|$ over $\{e\ge R\}$ is at most $C\,R^{5-q}$. So $t_n^{p-q}\,d(t_n)\to\kappa(D)\,D_*$ in $L^1$, and the norms converge to $\kappa(D)\norm{D_*}_{L^1}>0$. Hence $d(t_n)/\norm{d(t_n)}_{L^1}\to D_*/\norm{D_*}_{L^1}$ in $L^1$, for a subsequence of every sequence $t_n\to\infty$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}